\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,bm,microtype,booktabs,array,enumitem,xcolor,graphicx,caption}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks,linkcolor=black,citecolor=black,urlcolor=blue!50!black,pdftitle={Thermally and perturbatively stable phase of the passive quantum memory in three dimensions},pdfauthor={Shankar Balasubramanian, Margarita Davydova, Ting-Chun Lin}]{hyperref}
\renewcommand{\thesection}{\Roman{section}}
\renewcommand{\thesubsection}{\Alph{subsection}}
\makeatletter
\renewcommand{\p@subsection}{\thesection\,}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\normvol}[2]{\lVert #1\rVert_{\mathrm{vol},#2}}
\newcommand{\normlin}[2]{\lVert #1\rVert_{\mathrm{lin},#2}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\cL}{\mathcal L}\newcommand{\cE}{\mathcal E}\newcommand{\cD}{\mathcal D}\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}\newcommand{\cG}{\mathcal G}\newcommand{\cS}{\mathcal S}
\newcommand{\RR}{\mathbb R}\newcommand{\ZZ}{\mathbb Z}\newcommand{\CC}{\mathbb C}
\newcommand{\bstar}{\beta_*}
\newcommand{\sT}{\mathsf T}
\newcommand{\nc}{n_{\mathrm c}}
\newcommand{\vel}{v_{\scriptscriptstyle\mathrm{LR}}}

\newcommand{\step}[1]{\smallskip\noindent\emph{#1}\enspace}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\makeatletter
\renewcommand{\l@section}[2]{\addpenalty{-\@highpenalty}\@dottedtocline{1}{0em}{2.6em}{#1}{#2}}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries Thermally and perturbatively stable phase of\\[2pt] the passive quantum memory in three dimensions\par}
\medskip
{\large Shankar Balasubramanian, Margarita Davydova, and Ting-Chun Lin\par}
\end{center}
\begin{abstract}
\noindent
A self-correcting quantum memory is a many-body system that stores quantum information passively when it is coupled to a thermal bath at nonzero temperature. The first three-dimensional example, a stabilizer Hamiltonian, was constructed recently (arXiv:2605.10943). We prove that this model is simultaneously thermally and perturbatively stable under arbitrary weak finite-range perturbations. We show stability of the spectral gap, vanishing splitting of the ground state subspace in the thermodynamic limit, and a memory lifetime of at least $\exp(N^\eta)$ in an $O(1)$ range of temperatures and perturbation strengths, where $N$ is the number of qubits and $\eta>0$ is a constant. This paper was produced by AI, and the main results have been verified in Lean.
\end{abstract}
\subsection*{Contents}
{\small\setlength{\parskip}{0pt}\makeatletter\@starttoc{toc}\makeatother}
\section{Introduction}\label{sec:intro}

A self-correcting quantum memory is a quantum many-body system that stores quantum information passively, that is, in contact with a thermal bath at nonzero temperature and without active error correction \cite{DKLP,Brown}. The information is encoded in the initial state of the system, which then evolves under its local Hamiltonian and the coupling to the bath, and it is recovered at the end by a single readout. The memory lifetime is the maximal time after which the encoded state can be recovered reliably. In a self-correcting memory the lifetime diverges with the system size at all sufficiently low temperatures.

The first self-correcting quantum memory in three dimensions was constructed recently in \cite{BDL}. It is given by a family of stabilizer Hamiltonians, which we call the BDL code. The properties of a particular Hamiltonian characterize a phase of matter only if they persist under small changes of the Hamiltonian. In this paper we prove that the BDL code is simultaneously thermally and perturbatively stable. Its memory lifetime remains exponential in a power of the number of qubits for all temperatures and all finite-range perturbations below thresholds that do not depend on the system size. The Gibbs states in this region are long-range entangled, and at sufficiently low temperature and for sufficiently weak perturbations the encoded states are equivalent to the ground states of the BDL code under local quantum channels. At sufficiently high temperature, by contrast, the Gibbs state is a mixture of product states, and the memory lifetime with the same encoding is bounded uniformly in the number of qubits, for every readout. In this sense the BDL code defines a thermally and perturbatively stable phase of matter in three dimensions, and this phase has a boundary at a nonzero temperature.

\paragraph{Thermal stability in two and four dimensions.} In the two-dimensional toric code \cite{Kitaev} the excitations are point-like anyons, which can be separated at a constant energy cost. The memory lifetime at nonzero temperature is bounded uniformly in the system size \cite{AFH}. More generally, Bravyi and Terhal \cite{BT} proved that the energy barrier of two-dimensional local stabilizer Hamiltonians is bounded by a constant. In the four-dimensional toric code the excitations are loops with an energy proportional to their length. Dennis, Kitaev, Landahl and Preskill \cite{DKLP} argued that this code is thermally stable, and Alicki, Horodecki, Horodecki and Horodecki \cite{AHHH} proved it.

\paragraph{Thermal stability in three dimensions.} The question whether a self-correcting quantum memory exists in fewer than four dimensions was raised already in \cite{DKLP}. In three dimensions it remained open for about 25 years. Translation invariance imposes strong restrictions on the energy barrier. Yoshida \cite{Yoshida} proved that translation-invariant stabilizer Hamiltonians in three dimensions whose ground state degeneracy does not depend on the system size have string-like logical operators, so that their energy barrier is bounded. Haah \cite{Haah13} showed that translation-invariant stabilizer Hamiltonians with topological order in three dimensions always have nontrivial point-like charges, and that such charges can be separated at an energy cost that is at most logarithmic in the distance.

For Haah's cubic code \cite{Haah}, Bravyi and Haah \cite{BH3D} proved a lower bound on the memory lifetime that grows with the linear size up to a temperature-dependent cutoff. At fixed temperature this bound does not establish self-correction in the thermodynamic limit. The welded code \cite{Mich} and layer codes \cite{WB} have energy barriers that grow as a power of the linear size. Siva and Yoshida \cite{SY} showed that at any fixed positive temperature the Gibbs states of the cubic and welded codes can be approximated by applying shallow quantum circuits to classical ensembles. For layer codes, Baspin \cite{Baspin} ruled out self-correction by bounding the free energy barrier.

Brell \cite{Brell} suggested products of two codes on Sierpinski carpets as memories in three dimensions. These codes are defined on subsets of a four-dimensional lattice, but their fractal dimension can be smaller than three. Their thermal stability has not been proved, and heuristic arguments indicate that it fails because of the boundary conditions at the holes \cite{LWH,BDL}. A local realization in $\RR^3$ was not given. We refer to \cite{Brown} for a review of the earlier literature.

Balasubramanian, Davydova and Lin \cite{BDL} settled the question of self-correction in three dimensions. The BDL code is a stabilizer code that is constructed recursively from a five-qubit surface code and has a geometrically local realization in $\RR^3$. At sufficiently low temperature its memory lifetime is at least $\exp(N^\eta)$, where $N$ is the number of qubits and $\eta>0$ is a constant. Building on the ideas of \cite{BDL}, Yuan \cite{Yuan} subsequently constructed codes whose parameters are optimal up to powers of $\log N$. In three dimensions they encode $\tilde\Omega(N^{1/3})$ logical qubits with a code distance of $\tilde\Omega(N^{2/3})$ and a memory lifetime of $\exp(\tilde\Omega(N^{1/3}))$, where the tilde means up to powers of $\log N$.

\paragraph{Perturbative stability at zero temperature.} External fields, disorder and deviations of the interactions from their ideal form are present in every physical system, and only properties that are stable under such perturbations are of physical relevance. At zero temperature one asks whether the spectral gap above the ground state subspace remains open, and the splitting of the ground state subspace vanishes in the thermodynamic limit, when a sum of weak local terms is added to the Hamiltonian. The norm of each term is small, but the norm of the sum is extensive. For the toric code this form of stability was argued by Kitaev \cite{Kitaev}. Bravyi, Hastings and Michalakis \cite{BHM} proved it for commuting projector Hamiltonians that satisfy conditions of topological quantum order; see also \cite{BHshort}. The result was extended to frustration-free Hamiltonians \cite{MZ,NSY}. This form of stability concerns the low-energy spectrum only, and it holds also for models that are not thermally stable, such as the two-dimensional toric code. For the BDL code, perturbative stability at zero temperature was proved in \cite[Sec.~7]{BDL}.

\paragraph{Simultaneous thermal and perturbative stability.} At nonzero temperature the Gibbs state contains a nonzero density of excitations, which become dynamical in the presence of a perturbation, and the stability of the spectral gap is not sufficient to control it. For the four-dimensional toric code, simultaneous thermal and perturbative stability has long been expected on heuristic grounds, since a weak perturbation should only renormalize the energy per unit length of the loop-like excitations. The question was raised in \cite{Brown}. Recent work \cite{LMF,DLV,YLKR} established stability for the four-dimensional toric code with a threshold on the perturbation strength that is uniform at low temperatures. The results of \cite{DLV,YLKR} also cover classes of quantum LDPC codes that are not realized in a finite-dimensional Euclidean space.

In three dimensions, the BDL code is the first example of a self-correcting quantum memory. It has been shown in \cite{BDL} to be thermally stable and, separately, to be perturbatively stable at zero temperature. Whether it is simultaneously thermally and perturbatively stable has remained open. In this paper we answer this question affirmatively. In addition, Hayden studied a modification of the BDL code. For this model, thermal stability and perturbative stability at zero temperature were proved in \cite{HI}, and simultaneous thermal and perturbative stability appears as a Lean statement in \cite{HII}. We compare our results with those of Hayden in Section~\ref{sec:comparison}.

\paragraph{Summary of results.} We consider Hamiltonians $H=H_0+V$, where $H_0$ is the stabilizer Hamiltonian of the BDL code and $V=\sum_FV_F$ is a finite-range interaction. Here $V_F$ is a Hermitian operator supported on the set $F$ of qubits, and $V_F=0$ if the diameter of $F$ exceeds the range $R_0$. The strength $J$ of the interaction is the maximum of $\sum_{F\ni x}\norm{V_F}$ over all qubits $x$. We prove that for every $R_0$ there are constants $J_0>0$ and $T_0>0$ such that the following holds for every interaction $V$ of range $R_0$ and strength $J\le J_0$, if the number $N$ of qubits is sufficiently large.
\begin{itemize}
\item The spectral gap above the two lowest energy levels is bounded from below uniformly in $N$, and the splitting of these two levels is at most $\exp(-N^\eta)$ for a constant $\eta>0$.
\item For all temperatures $0<T\le T_0$ the memory lifetime is at least $\exp(N^\eta)$. Here the coupling to the bath is described by the Lindbladian of \cite{CKG}, whose stationary state is the Gibbs state of $H$.
\item For all temperatures $0<T\le T_0$ the Gibbs state is long-range entangled. Above a temperature $T_1>T_0$ that depends neither on $N$ nor on $V$, the Gibbs state is a mixture of product states. The phase therefore has a boundary at a nonzero temperature. In the stable region $T\le T_0$, $J\le J_0$ the free energy density has no nonanalyticity.
\end{itemize}
The precise statements are Theorem~\ref{thm:main}, with $J_0=\varepsilon$ and $T_0=1/\beta_0$, Theorem~\ref{thm:phase}, with $T_1=1/\beta_{\mathrm h}$, and Proposition~\ref{prop:analytic}. The logical qubit is initialized by the thermal encoding of \cite{AHHH,CLBT}, and it is recovered by a readout map that depends neither on the temperature nor on $V$. The results for $T\le T_0$ hold also for interactions that decay exponentially in the size of their support (Theorem~\ref{thm:decay} and Section~\ref{sec:phase}) and, with other constants and except for the statement on the free energy, for interactions that decay exponentially in the diameter of their support (Theorem~\ref{thm:diameter} and Section~\ref{sec:phase}).

We say that two families of states belong to the same phase if local quantum channels of range at most a power of $\log N$ can convert one family into the other in both directions with an error that vanishes as $N$ grows. At sufficiently low temperature and for sufficiently weak perturbations we construct such channels between the encoded states and the corresponding ground states of $H_0$ (Theorems~\ref{thm:channels} and~\ref{thm:reverse}). The Gibbs states at temperatures above $T_1$ lie outside this phase.

The proof of the main result of this work, Theorems~\ref{thm:main} and~\ref{thm:decay}, takes about 30 pages and is contained in Sections~\ref{sec:code} to~\ref{sec:bdl} and Appendices~\ref{app:generator} and~\ref{app:propagation}.

\paragraph{Physical picture and strategy.} Let $H_0=\sum_c(1-S_c)$ with commuting stabilizers $S_c$. The excitations are the violated stabilizers, and $n$ excitations have the energy $2n$. Quantum information is safe if the excitations form small groups, each of which can be removed by a local operator without affecting the others. For $V=0$ this can be shown by a Peierls argument. At the inverse temperature $\beta=1/T$ a group of $n$ excitations that can be removed by itself occurs with a probability of at most $e^{-2\beta n}$. If at most $C^n$ such groups contain a given point, large groups are rare at low temperature. In the two-dimensional toric code the argument fails, since a single anyon cannot be removed locally. In the four-dimensional toric code it applies, because the excitations form closed loops. The reason is that the stabilizers are not independent. A set $m$ of stabilizers with $\prod_{c\in m}S_c=1$ is called a \emph{metacheck} \cite{DLV}, and every error violates an even number of its elements. In the four-dimensional toric code the stabilizers of one type are the edges of a lattice, and the edges at every vertex form a metacheck (on a torus with $N$ qubits $N/6-1$ of these are independent, and there are four global ones).

\begin{figure}[t]
\centering\includegraphics[width=\linewidth]{figures/codes.pdf}
\caption{Excitations (red) and metachecks. Dotted blue lines show examples of excitations that are constrained by a metacheck. (a) Two anyons in the two-dimensional toric code on a torus. The only metacheck for each type of stabilizers is the product of all of them. (b) A loop in the four-dimensional toric code. (c) A domain wall in the Ising model on the Sierpinski carpet. It costs no energy inside the holes (dashed), and the bonds around every hole form a metacheck. (d) A loop in the BDL code. The red dots on the outer ring are the physical excitations, and only they cost energy. The white dots on the inner rings are coarse-grained excitations in $\cC_{2k-2}$ and $\cC_{2k-4}$, connected to the finer excitations from which they arise. Large metachecks constrain distant physical excitations, and they can be understood as small metachecks of the coarse-grained ones.}\label{fig:codes}
\end{figure}

The excitations of the BDL code are best understood as loops in a self-similar geometry. A simple example is the Ising model on the Sierpinski carpet (Fig.~\ref{fig:codes}(c)). The bonds around every hole form a metacheck, so that a domain wall that enters a hole has to leave it, but inside the hole it costs no energy. Still, the energy of a wall grows as a power of its diameter, and the model is magnetized at low temperature \cite{Vezzani}.

The BDL code is the last one in a sequence of codes $\cC_0,\cC_1,\dots,\cC_{2k}$. In every step qubits and stabilizers are replaced by configurations of bounded size with two parallel sheets. A loop that enters the space between two sheets has to leave it, and there it costs no energy. The corresponding metachecks have bounded size in the code $\cC_\ell$ in which they first appear, but in the BDL code their size grows exponentially with $2k-\ell$ (for every $\ell$ there are of order $N^{\ell/2k}$ independent ones). We therefore consider the excitations together with their coarse-grained images in all codes $\cC_\ell$, and we impose every metacheck at the level where it first appears. In the resulting \emph{incidence graph} excitations are joined to the metachecks of their level that contain them, and to each other if they take part in the same local step of the coarse-graining. The physical excitations in a connected component of this graph form a \emph{loop}. Its pieces can be far from each other, since they are connected through the coarser levels (Fig.~\ref{fig:codes}(d)), but its energy grows at least as a power of its diameter.

In the presence of a perturbation $V$ we want to show that large loops are still rare in the Gibbs state, that the splitting of the two lowest levels is at most $\exp(-N^\eta)$, and that the spectral gap above them remains open, with constants that do not depend on $N$. These bounds follow from a convergent expansion of the partition function. To obtain it we extend the \emph{spacetime cluster expansion} of Yin, Li, Khemani and Rakovszky \cite{YLKR}. De Roeck, Lucas and Vandenbosch \cite{DLV} developed a similar method at about the same time, and Liu, Ma and Fang \cite{LMF} obtained similar results, also with an expansion in imaginary time. A perturbation creates, moves and annihilates excitations. We divide the interval $[0,\beta]$ of imaginary time into slices, whose length is of the order of a large constant $\beta_0$, and write
\[
 \tfrac12\tr e^{-\beta H}=\sum_\Gamma w(\Gamma),\qquad|w(\Gamma)|\le e^{-2\beta_0|\Gamma|} ,
\]
where $\Gamma$ runs over the histories of the excitations, and $|\Gamma|$ counts the excitations and the qubits on which $V$ acts, in all slices. The bound holds if $V$ is sufficiently weak, uniformly in the temperature. For a Peierls argument the weight has to factorize over distant parts of $\Gamma$, although excitations that move around each other acquire a braiding phase. In \cite{YLKR} this is shown for codes with the following two properties.
\begin{itemize}
\item[(i)] \emph{Local topological order.} A Pauli operator on a small region that commutes with all stabilizers is a product of stabilizers near this region.
\item[(ii)] \emph{Syndrome removability.} Every small connected component of the set of excitations can be removed by an operator near it.
\end{itemize}
The BDL code has property (i) \cite[Lemma~7.6]{BDL}, but not property (ii), since the pieces of a loop can be far from each other and occur only together. The main new element of our proof is that (ii) can be replaced by the following property.
\begin{itemize}
\item[(ii)$^*$] \emph{Syndrome removability in space and scale.} For every set $s$ of excitations that can occur, the incidence graph contains at most $C_*|s|$ excitations on all levels together, with a constant $C_*$. Every connected component of it can be removed by an operator near it in space and scale, without changing the other components.
\end{itemize}
This is similar to the step from the condition TQO-2 of \cite{BHM,BHshort} to TQO-2$^*$ in \cite[Sec.~7]{BDL}, where a larger neighborhood is admitted as well, and the operators are also found by passing to the coarser codes and back. We prove (i) and (ii)$^*$ for \emph{hierarchical} codes, that is, codes that are constructed recursively as the last one in a family $\cC_0,\cC_1,\dots,\cC_{2k}$, if consecutive codes are related as follows: (A)~the excitations and (B)~the Pauli operators that commute with all stabilizers can be mapped locally from each code to the previous one, such that their size is at least halved in every two steps.

For codes with the properties (i) and (ii)$^*$ the expansion converges at all temperatures between $T_0$ and a negative power of $N$. At the lowest of these temperatures the two lowest levels dominate the partition function, and this gives the bounds on the spectrum. For the memory lifetime we use an argument of \cite{AHHH,CLBT}, which was extended to $V\ne0$ in \cite{LMF}: up to exponentially small errors the bath can change the logical qubit only in the presence of a large loop. At still lower temperatures it can neither excite the system across the spectral gap nor distinguish the two ground states. A more detailed sketch of the proof is given in Section~\ref{sec:outline}.

\paragraph{Plan of the paper.} In Section~\ref{sec:main} we discuss the model, state the main theorems, sketch the proof, and compare our results with related work.

The proof of Theorems~\ref{thm:main} and~\ref{thm:decay} is organized as follows. In Section~\ref{sec:code} we consider hierarchical codes with the properties (A) and (B), and we show that they have the properties (i) and (ii)$^*$. In Section~\ref{sec:clusters} we extend the proof of convergence in \cite{YLKR} to codes with the properties (i) and (ii)$^*$. We show the stability of the ground state subspace and of the spectral gap in Section~\ref{sec:equilibrium}, and the stability of the memory at nonzero temperature in Section~\ref{sec:storage}. In Section~\ref{sec:bdl} we show that the BDL code has the properties (A) and (B), which completes the proof of the two main theorems.

The remaining sections contain further results. Section~\ref{sec:diameter} treats interactions that decay exponentially in the diameter of their support. In Section~\ref{sec:phase} we show that the Gibbs states in the region of the main theorems are long-range entangled, that at sufficiently low temperature and for weak perturbations the encoded states belong to the same phase as the ground states of $H_0$, and that this phase differs from the high-temperature phase.

\paragraph{Formal proof.} The main results, Theorems~\ref{thm:main} and~\ref{thm:decay}, have been formalized and verified in Lean 4. The Lean source is available at \url{https://github.com/msc-q-dev/3D-quantum-memory-stability}. The formal theorem assumes that the BDL construction admits a geometrically local embedding of bounded density into $\RR^3$ (see (G1)--(G3) in Section~\ref{sec:geometry}), which was proven in \cite{BDL}. The formal proof uses Lean 4.12.0 with Mathlib and depends only on the three standard axioms of Lean. The natural language proof differs from the one given in Lean in how it defines the connected components of the syndrome, which makes the argument more elegant; however, this does not affect any conclusions. The additional results were not formalized.

\paragraph{Note on Hayden's work.} Our proof was obtained without access to, or reference to, either part of Hayden's work, the paper \cite{HI} or the Lean formalization \cite{HII}. The comparison in Section~\ref{sec:comparison} was written afterward. For Part II it uses only the Lean formalization \cite{HII}.

\paragraph{Contributors and use of AI.} The main results, Theorems~\ref{thm:main} and~\ref{thm:decay}, and their proofs were developed and formalized in Lean 4 by GPT-6.3 Astra. Some of the ideas were shaped by the contributors. The main method is an extension of that of Yin, Li, Khemani and Rakovszky \cite{YLKR}, which was used in the search for the proof, and it is similar to that of De Roeck, Lucas and Vandenbosch \cite{DLV}. The rest of the results (not verified in Lean) were developed by Claude Opus 5.6 and GPT-6.3 Astra. The text was written by Claude Opus 5.6, with the proof of Theorems~\ref{thm:main} and~\ref{thm:decay} originating from the Lean source, and with the \emph{enslopification} writing guidelines of S.~Armstrong (\url{https://github.com/scottnarmstrong/enslopification}). The contributors guided the text through several rounds of comments.

\section{Main results}\label{sec:main}

\subsection{Setting}\label{sec:setting}

\textbf{The code.} The BDL code \cite{BDL} is defined recursively. We describe its main features here and recall the construction in Section~\ref{sec:bdl}. The recursion starts from the five-qubit surface code $\cC_0$, which has four stabilizer generators, called \emph{checks}, and one logical qubit. It consists of $2k$ steps, in which two transformations $\mathsf R_X$ and $\mathsf R_Z$ are applied alternately. Each transformation replaces every qubit and every check by a configuration of qubits and checks of bounded size. These configurations have two parallel layers, called \emph{sheets}. Under $\mathsf R_X$ every $Z$ check gives rise to two $Z$ checks, one on each sheet, so that the number of violated $Z$ checks is doubled. Every $X$ check gives rise to a set of $X$ checks, and a violated $X$ check is represented by a single violated check in this set. Under $\mathsf R_Z$ the roles of $X$ and $Z$ are exchanged. The result is a stabilizer code on a set $\Lambda$ of $N$ qubits with one logical qubit and commuting checks $S_c$, which are products of Pauli operators and have eigenvalues $\pm1$. The code has a geometrically local realization in $\RR^3$: the qubits have positions with bounded density, and the diameter of the support of every check is bounded, uniformly in $k$. We denote by $\cC_\ell$ the code after $\ell$ steps, so that $\cC_{2k}$ is the BDL code. The number of qubits grows at most exponentially in $k$, so $2^k\ge N^{\eta}$ for some $\eta>0$ and all large $k$. The Hamiltonian
\begin{equation}\label{eq:H0}
 H_0=\sum_c(1-S_c)
\end{equation}
has a two-dimensional ground state subspace, and every violated check costs energy $2$. We call a violated check an \emph{excitation}. A set $s$ of checks is called a \emph{syndrome}, and it is \emph{attainable} if it is the set of violated checks of some Pauli error.

\textbf{Metachecks.} A \emph{metacheck} is a set of checks whose product is $1$. An error violates an even number of the checks in every metacheck. Conversely, by linear algebra over $\ZZ_2$, a set of checks is attainable if it has an even number of elements in common with every metacheck. If there are many metachecks of small size, they force the excitations to form closed loops, as in the four-dimensional toric code. The BDL code has metachecks on all scales that are not generated by smaller ones (Section~\ref{sec:count}). They can be counted level by level. Let $N_\ell$ be the number of qubits after $\ell$ of the $2k$ steps, so that $N_{2k}=N$. It grows exponentially with $\ell$ and is of order $N^{\ell/2k}$. For $1\le\ell\le2k$ the number of independent metachecks that first appear at level $\ell$ is of the same order $N^{\ell/2k}$ (Corollary~\ref{cor:count}). They can be chosen with bounded size at level $\ell$, where they connect the coarse-grained excitations (Section~\ref{sec:erasure}). On the physical level each of them gives rise to a metacheck whose size is at least $3^{2k-\ell}$ and at most exponential in $2k-\ell$. The total number of independent metachecks is therefore of order $N$. Most of them come from the finest levels and have bounded size. The coarsest level contributes only a bounded number, with sizes that are powers of $N$.

\textbf{The perturbation.} We consider Hamiltonians $H=H_0+V$, where the perturbation $V$ is given by an interaction on $\Lambda$, that is, by a family of Hermitian operators $V_F$ supported on the nonempty subsets $F\subseteq\Lambda$,
\begin{equation}\label{eq:V}
 V=\sum_{F\subseteq\Lambda}V_F .
\end{equation}
Let $\operatorname{diam}F$ be the largest distance between the positions of two qubits in $F$. The interaction has \emph{finite range} $R_0$ if $V_F=0$ whenever $\operatorname{diam}F>R_0$. Its \emph{strength} is
\begin{equation}\label{eq:J}
 J=\max_{x\in\Lambda}\,\sum_{F\ni x}\norm{V_F}.
\end{equation}
Examples are external fields, disorder, and changes of the terms of $H_0$ itself. We do not assume any symmetry of $V$. We shall assume that $J$ is small, whereas the norm of $V$ is in general proportional to $N$. In Theorems~\ref{thm:decay} and~\ref{thm:diameter} we also consider interactions of infinite range.

We denote the eigenvalues of $H$ by $E_1\le E_2\le E_3\le\cdots$, with multiplicity. The splitting of the ground state subspace is $E_2-E_1$, and the spectral gap above it is $E_3-E_2$.

\textbf{The thermal Lindbladian.} The coupling to the bath is described by the Lindbladian of Chen, Kastoryano and Gily\'en \cite{CKG}, together with the evolution $-i[H,\cdot\,]$ of the system itself, which leaves the Gibbs state invariant. The jump operators are obtained from the single-qubit Pauli operators $A$ by a Gaussian filter in the transferred energy, whose width is of order $1/\beta$. In the eigenbasis of $H$ they are
\begin{equation}\label{eq:jump}
 (A_\omega)_{ij}=e^{-(\omega-\beta(E_i-E_j))^2/4}\,A_{ij},\qquad \omega\in\RR,
\end{equation}
weighted with a Gaussian of unit variance centered at $\omega=-1$, which favors transitions that lower the energy. The generator $\cL_\beta$ is the sum of $-i[H,\cdot\,]$ and of the corresponding dissipators, multiplied by a rate $\gamma$, with a correction to the Hamiltonian that makes the Gibbs state $\rho_\beta=e^{-\beta H}/\tr e^{-\beta H}$ exactly stationary. In the time domain, $A_\omega$ is an average of the Heisenberg operators $e^{iHu}Ae^{-iHu}$ over times $u$ of order $\beta$. Appendix~\ref{app:generator} gives the formulas.

\textbf{Encoding and readout maps.} The BDL decoder assigns to every attainable syndrome $s$ a Pauli correction $C_s$. Every state of the system is a combination of states $C_s\ket\psi$ with $\psi$ in the code space, so the Hilbert space is $\CC^2\otimes\CC^{\cS}$. The first factor is the logical qubit after correction and $\cS$ is the set of attainable syndromes. The readout map $\cR$ is the partial trace over $\CC^{\cS}$: one measures the checks, applies $C_s$, and returns the logical qubit. For the initial state we use the thermal encoding of \cite{CLBT,BDL}, here with respect to the Gibbs state of the perturbed Hamiltonian as in \cite{LMF},
\begin{equation}\label{eq:encoder}
 \cE_\beta(X)=X\otimes\rho_\beta^{\cS},\qquad \rho_\beta^{\cS}=\tr_{\CC^2}\rho_\beta .
\end{equation}
Thus $\cR\,\cE_\beta=\id$. The readout map depends neither on $V$ nor on $\beta$. The encoding map depends on both through $\rho_\beta$.

\subsection{Main theorems}

\begin{theorem}[Thermally and perturbatively stable memory]\label{thm:main}
Fix a range $R_0$ and a rate $\gamma\ge0$. There are constants $\varepsilon,\beta_0,c,\Delta>0$ and $k_0$ such that the following holds for every $k\ge k_0$ and every interaction $V$ of finite range $R_0$ and strength $J\le\varepsilon$.
\begin{enumerate}
\item[(i)] The splitting of the ground state degeneracy of $H_0$ by $V$ is exponentially small in a positive power of the system size, and the spectral gap of $H=H_0+V$ is bounded from below by a constant:
\begin{equation}\label{eq:spectrum}
 E_2-E_1\le e^{-c2^k},\qquad E_3-E_2\ge\Delta .
\end{equation}
\item[(ii)] The memory lifetime is at least exponentially large in a positive power of the system size, in an $O(1)$ range of temperatures and perturbation strengths: for all $\beta\ge\beta_0$ and $t\ge0$
\begin{equation}\label{eq:storage}
 \norm{\cR\,e^{t\cL_\beta}\,\cE_\beta-\id}_\diamond\le t\,e^{-c2^k}.
\end{equation}
\end{enumerate}
\end{theorem}

Recall that $2^k\ge N^\eta$ for all large $k$. By \eqref{eq:storage}, for every $\delta>0$ the error is at most $\delta$ up to the time $\delta e^{c2^k}\ge\delta\exp(cN^\eta)$, which is a lower bound on the memory lifetime. The diamond norm $\norm\Phi_\diamond$ is the supremum of $\norm{(\Phi\otimes\id)(X)}_1$ over operators $X$ with $\norm X_1\le1$, without a factor $\frac12$. It allows the stored qubit to be entangled with a reference system.

The constants depend on $R_0$, on $\gamma$ and on the local realization of the code in $\RR^3$, which we take from \cite[Secs.~3 and~7.3]{BDL}. They do not depend on $k$, $V$, $\beta$ or $t$. We have not optimized them, and the values that follow from the proof are far from realistic: $\beta_0>300$ and $\varepsilon<e^{-4800}$ (Appendix~\ref{app:constants}). We do not address the preparation of $\rho_\beta^{\cS}$ or other models of the bath. Codes with more than one logical qubit are discussed in Section~\ref{sec:several}.

\textbf{Exponentially decaying perturbations.} Theorem~\ref{thm:main} extends to interactions of infinite range whose terms decay exponentially, either in the number $|F|$ of qubits in their support or in its diameter. For $\kappa\ge0$ and $\mu>0$ let
\begin{align}
 \normvol{V}{\kappa}&=\max_{x\in\Lambda}\,\sum_{F\ni x}e^{\kappa|F|}\norm{V_F},\label{eq:norm}\\
 \normlin{V}{\mu}&=\max_{x\in\Lambda}\,\sum_{F\ni x}e^{\mu\operatorname{diam}F}\norm{V_F}.\label{eq:Jmu}
\end{align}
The subscripts refer to the volume and to the linear size of the support. We call a set $F\subseteq\Lambda$ \emph{connected} if it cannot be divided into two nonempty parts at distance larger than $R_0$ from each other.

\begin{theorem}[Exponential decay in the size of the support]\label{thm:decay}
Fix $R_0$ and $\gamma\ge0$. There is a constant $\kappa>0$ such that \eqref{eq:spectrum} and \eqref{eq:storage} hold, with the constants of Theorem~\ref{thm:main}, for every $k\ge k_0$, every interaction $V$ such that $\normvol{V}{\kappa}\le1$ and $V_F=0$ unless $F$ is connected, and all $\beta\ge\beta_0$ and $t\ge0$.
\end{theorem}

\begin{theorem}[Exponential decay in the diameter of the support]\label{thm:diameter}
Fix $\mu>0$ and $\gamma\ge0$. There are constants $\varepsilon,\beta_0,c,\Delta>0$ and $k_0$ such that \eqref{eq:spectrum} and \eqref{eq:storage} hold for every $k\ge k_0$, every interaction $V$ with $\normlin{V}{\mu}\le\varepsilon$, and all $\beta\ge\beta_0$ and $t\ge0$.
\end{theorem}

Theorem~\ref{thm:main} is a special case of Theorem~\ref{thm:decay}, because a set of diameter at most $R_0$ is connected and contains a bounded number of qubits. The condition of Theorem~\ref{thm:diameter} requires less decay, since the diameter of a connected set is at most $R_0|F|$, while a set of diameter $r$ can contain of order $r^3$ qubits. The constants, including $\beta_0$, are different. Theorem~\ref{thm:diameter} is proved in Section~\ref{sec:diameter}, with the result of \cite[Sec.~7]{BDL} for the spectrum and a Peierls argument for the perturbed Gibbs state at positive temperature. It has not been formalized.

\textbf{A phase of matter.} The region of Theorem~\ref{thm:main} differs from high temperatures not only in the memory lifetime, but also in the properties of the Gibbs state, and at sufficiently low temperature and for sufficiently weak interactions it belongs to the same phase of matter as the ground states. In Section~\ref{sec:phase} we prove the following for interactions of finite range, with a constant $\beta_{\mathrm h}>0$ that does not depend on $V$.
\begin{itemize}
\item \emph{Long-range entanglement.} For $\beta\ge\beta_0$ the Gibbs state is long-range entangled, and for $\beta\le\beta_{\mathrm h}$ it is a mixture of product states. No channel whose range is smaller than a certain fraction of the linear size of the system maps a Gibbs state with $\beta\le\beta_{\mathrm h}$ to an approximation of a Gibbs state or an encoded state with $\beta\ge\beta_0$ (Theorem~\ref{thm:phase}).
\item \emph{Equivalence to the ground states.} At sufficiently low temperature and for sufficiently weak interactions, the encoded states and the corresponding ground states of $H_0$ are connected by local channels in both directions, up to errors of at most $1/N$ (Theorems~\ref{thm:channels} and~\ref{thm:reverse}). They therefore belong to the same phase under local channels. The previous item excludes the Gibbs states with $\beta\le\beta_{\mathrm h}$ from this phase.
\item \emph{Order parameter.} The order parameter is the analogue of a dressed Wilson loop, which we prove behaves differently at low and high temperatures (Theorem~\ref{thm:dressed}).
\item \emph{Memory lifetime.} With the encoding \eqref{eq:encoder} the lifetime is exponentially large for $\beta\ge\beta_0$ and at most $14/\gamma$ for $\beta\le\beta_{\mathrm h}$, for every readout (Theorem~\ref{thm:phase}). For an arbitrary encoding it grows at most logarithmically with $N$ if $\beta\le\beta_{\mathrm h}$ (Proposition~\ref{prop:encodings}).
\end{itemize}

The results on the phase have not been formalized in Lean.

\begin{conjecture}[Thermodynamic transition]\label{conj:transition}
Consider a family of qubit Hamiltonians with interactions of finite range and bounded strength, where the qubits have positions with bounded density in a finite-dimensional Euclidean space, and the coupling to the bath of Section~\ref{sec:setting} with $\gamma>0$. Suppose that in some range of temperatures the lifetime of a stored qubit is exponentially large in a positive power of the system size. Then there is at least one thermodynamic phase transition between this range and the trivial phase at high temperature: the expectation values of local observables in the Gibbs state are not all analytic in the temperature, in the thermodynamic limit, on the interval between them.
\end{conjecture}

\subsection{Sketch of the proof}\label{sec:outline}

We now turn the picture of Section~\ref{sec:intro} into a proof of Theorem~\ref{thm:main}. We first recall the expansion of \cite{YLKR} for codes with the properties (i) and (ii) (step 1). The main new step is to replace (ii) by a property (ii)$^*$ that the BDL code has (step 2). Then we explain what changes in the proofs of convergence, of the bounds on the spectrum and of the bound on the memory lifetime (steps 3 to 5), and how one shows that the BDL code has the required properties (step 6). We use the language of homology with coefficients in $\ZZ_2$, as in \cite{BDL}.

\paragraph{The chain complex of the code.} The perturbation can create excitations of both types, and their braiding gives rise to signs. We therefore treat $X$ and $Z$ operators together, in the \emph{symplectic description} of the code \cite[Sec.~2.1.2]{DLV}. A pair $E=(a,b)$ of sets of qubits, regarded as a vector in $\mathsf E=\ZZ_2^N\oplus\ZZ_2^N$, stands for the Pauli operator, up to a phase, that is the product of Pauli $X$ operators on $a$ and Pauli $Z$ operators on $b$. Products of operators correspond to sums in $\mathsf E$. The symplectic form
\begin{equation}\label{eq:sk-symp}
 \langle E,E'\rangle=a\cdot b'+b\cdot a'\in\ZZ_2,\qquad E=(a,b),\quad E'=(a',b'),
\end{equation}
is $0$ if $E$ and $E'$ commute and $1$ if they anticommute. If $M$ is the number of checks, the code is described by the complex
\begin{equation}\label{eq:sk-complex}
 \ZZ_2^M\xrightarrow{\ \partial_2\ }\mathsf E\xrightarrow{\ \partial_1\ }\ZZ_2^M,\qquad\partial_2y=\prod_{c\in y}S_c,\qquad\partial_1 E=\{c:\ S_cE=-ES_c\} .
\end{equation}
So $\partial_1E$ is the set of excitations that $E$ creates from a ground state of $H_0$, and $\partial_2y$ is the product of the checks in $y$. In the two-dimensional toric code $E$ consists of strings, $\partial_1E$ of their end points, where the anyons are, and $\partial_2y$ is the closed string around the region $y$. Operators with $\partial_1E=0$ are called \emph{closed}. Products of checks are closed, and the other closed operators are the nontrivial logical operators. The elements of $\ker\partial_2$ are the metachecks.

\paragraph{1. The expansion of Yin et al.} One divides the interval $[0,\beta]$ into $m$ slices of length $\beta_1\in[\beta_0,2\beta_0]$, where $\beta_0$ is a large constant, expands every slice according to the set $R$ of qubits on which $V$ acts, $e^{-\beta_1H}=\sum_R\sT(R)$, and inserts $\sum_sP_s=1$ between the slices, where $P_s$ is the projection onto the states with the attainable syndrome $s$. This gives
\begin{equation}\label{eq:sk-Z}
 \tfrac12\tr e^{-\beta H}=\sum_\Gamma w(\Gamma),\qquad w(\Gamma)=\tfrac12\tr\prod_{\tau=1}^mP_{s_\tau}\sT(R_\tau) ,
\end{equation}
where the sum is over all \emph{histories} $\Gamma=(s_\tau,R_\tau)_{\tau\in\ZZ_m}$. The syndrome $s_\tau$ is the set of excitations at the time $\tau$, and $V$ acts in the region $R_\tau$ between the times $\tau$ and $\tau+1$ (Fig.~\ref{fig:histories}).

The operator $P_{s_\tau}\sT(R_\tau)$ is a linear combination of operators $P_{s_\tau}E_\tau$ with Pauli operators $E_\tau$ on $R_\tau$, and only those contribute that change $s_\tau$ into $s_{\tau+1}$,
\begin{equation}\label{eq:sk-cycle}
 \partial_1 E_\tau=s_\tau+s_{\tau+1},\qquad\tau\in\ZZ_m .
\end{equation}
So $w(\Gamma)$ is a sum over chains $z=(s_\tau,E_\tau)_\tau$, which consist of the world lines of the excitations and of the operators $E_\tau$ that connect them in space. By \eqref{eq:sk-cycle} such a chain has no boundary. It is a one-dimensional cycle in the product of the complex \eqref{eq:sk-complex} with the circle $\ZZ_m$ of imaginary time, or a contour in the language of spin systems. Excitations and the action of $V$ make the weight of a history smaller: if $V$ is sufficiently weak, depending on $\beta_0$, then
\begin{equation}\label{eq:sk-weight}
 \norm{P_s\sT(R)}\le e^{-2\beta_0(|s|+|R|)} .
\end{equation}
This holds in every slice separately, so the condition on $V$ does not depend on the temperature.

\begin{figure}[t]
\centering\includegraphics[width=.86\linewidth]{figures/histories.pdf}
\caption{Histories in imaginary time, with one spatial dimension drawn. The gray lines separate the slices, colored vertical lines are excitations, and horizontal bars are the regions $R_\tau$ in which $V$ acts. (a) A pair of virtual excitations is created and annihilated. (b) Two fluctuations with excitations of different types. The interrupted lines show which one passes behind the other in a second spatial dimension. Their linking number is odd, and their joint weight contains a sign, the braiding phase. (c) Thermal excitations are present in all slices. If they are pieces of one loop, they cannot occur separately, even if they are far from each other.}\label{fig:histories}
\end{figure}

Let $\Gamma_a$ be the connected components of $\Gamma$ in space and imaginary time. If $w(\Gamma)$ were the product of their weights, the components would form a dilute gas, and the logarithm of the partition function would have a convergent expansion. Apart from very large components, which are exponentially rare, there are two obstructions.
\begin{enumerate}
\item[1.] \emph{Braiding.} For a cycle $z$ let $\varphi(z)=\frac12\tr(P_{s_1}E_1\cdots E_m)$, where a phase of every $E_\tau$ is fixed. Let $z$ and $z'$ be the cycles of two components, and suppose that both are boundaries. For $z$ this means that there is a chain of operators $F_\tau\in\mathsf E$ and sets $y_\tau$ of checks with
\[
 \partial_1 F_\tau=s_\tau,\qquad\partial_2y_\tau=E_\tau+F_\tau+F_{\tau+1} .
\]
Then (Lemma~\ref{lem:linking})
\begin{equation}\label{eq:sk-lk}
 \varphi(z+z')=(-1)^{\operatorname{lk}(z,z')}\,\varphi(z)\,\varphi(z'),\qquad
 \operatorname{lk}(z,z')=\sum_\tau\bigl(\langle F_\tau,E'_\tau\rangle+|y_\tau\cap s'_{\tau+1}|\bigr)\bmod2 .
\end{equation}
Here $\operatorname{lk}(z,z')$ is the parity of the number of intersections of $z'$ with the chain, that is, the linking number modulo $2$, and the sign is the braiding phase (Fig.~\ref{fig:histories}(b) and \cite[Sec.~6.4]{DLV}). In the two-dimensional toric code $F_\tau$ consists of strings between the anyons at the time $\tau$, and $y_\tau$ is the region over which they sweep between $\tau$ and $\tau+1$.
\item[2.] \emph{Thermal excitations.} In the two-dimensional toric code two distant anyons can be present in all slices (Fig.~\ref{fig:histories}(c)). Since a single anyon is not attainable, the weight of such a history is not a product of two weights. This does not occur for virtual excitations, since their component contains the operators $E_\tau$ that create them.
\end{enumerate}
Yin et al.\ \cite[Defs.~6.2, 6.3 and~6.5]{YLKR} overcome both obstructions for codes with the following two properties. Here small means of size below a bound that grows at least logarithmically with the system, and near means at a distance of at most a constant times the size.
\begin{itemize}
\item[(i)] \emph{Local topological order.} A closed Pauli operator with small connected support is a product of checks near its support.
\item[(ii)] \emph{Syndrome removability.} Every small connected component of an attainable syndrome is itself attainable, and it can be erased by a Pauli operator near it.
\end{itemize}
Then every small component is the boundary of a chain near it, and its linking number with another component can be nonzero only if the two are \emph{neighbors}, that is, if
\begin{equation}\label{eq:sk-link}
 \operatorname{dist}(\Gamma_a,\Gamma_{a'})\le f\min\{|\Gamma_a|,|\Gamma_{a'}|\}
\end{equation}
where $|\Gamma_a|$ is the number of excitations and qubits in $\Gamma_a$ and $f$ is a constant. This is necessary for a nonzero linking number, but not sufficient. Neighbors are combined into clusters $Q_1,Q_2,\dots$, and all components that are not small are put into one cluster. If one erases the components one after the other, beginning with the smallest one, each step gives a phase that depends only on the neighbors of the erased component, and therefore $w(\Gamma)=\prod_jw(Q_j)$. By the criterion of Koteck\'y and Preiss \cite{KP} the logarithm of $\tr e^{-\beta H}$ has a convergent expansion for all $\beta$ between $\beta_0$ and a power of $N$.

By (i) a small component has the same weight in all ground states, so that no symmetry of $V$ is needed. In the expansion, property (ii) is needed only for components that are present in all slices. In the four-dimensional toric code it holds because a small set of checks is attainable if it satisfies the metachecks of bounded size, and each such metacheck meets at most one component \cite[Assumption~2]{DLV}.

\paragraph{2. Hierarchical codes and property (ii)$^*$.} Property (ii) fails for the BDL code. A single excitation of the coarsest code gives rise to $2^k$ physical excitations in small groups that are far from each other, and no nonempty proper subset of them is attainable (Fig.~\ref{fig:scale}(a), Appendix~\ref{app:distance}). The groups are the pieces of one loop as in Fig.~\ref{fig:codes}(d). In space nothing shows that they belong together, but on the coarser levels they come from the same excitation. We therefore record the excitations on all levels and consider components in space and scale.

We do this for \emph{hierarchical} codes, which are constructed recursively, $\cC_0\to\cC_1\to\cdots\to\cC_{2k}$. The physical code is $\cC_{2k}$, and we assume that consecutive codes of the family are related by the following two properties.
\begin{itemize}
\item[(A)] \emph{Coarse-graining of excitations.} A local decoder maps every set of checks of $\cC_{\ell+1}$ to a set of checks of $\cC_\ell$, and attainable syndromes to attainable ones, after a Pauli correction near the excitations. The number of excitations does not increase, and in every two steps it is at least halved.\footnote{The factor two is that of the BDL code. Any factor $1+\epsilon$ with an arbitrarily small constant $\epsilon>0$ is sufficient, and the memory lifetime is then still exponential in a power of $N$. More generally, suppose that in (A) and (B) a factor $q_i\in[1,2]$ takes the place of two in the two steps from $\cC_{2i+2}$ to $\cC_{2i}$, and let $D_i=q_iq_{i+1}\cdots q_{k-1}$. If $\sum_i1/D_i$ is bounded uniformly in $k$ and $D_0/k\to\infty$, the proof applies with $D_0$ in place of $2^k$ and with other constants, where the coarse level $\ell_0$ in \eqref{eq:level0} now depends on $k$ and is chosen such that $D_0/D_{\ell_0/2}$ is of the order of a large constant. The memory lifetime is at least $\exp(cD_0)$. So the factors can also tend to one on the coarser levels. For $q_{k-j}=\min\{2,1+a/j\}$ with a constant $a>1$, for example, $D_0$ is at least of order $(\log N)^a$.} A set of checks of $\cC_{\ell+1}$ is attainable if and only if its image is attainable and it has an even number of elements in common with each of certain metachecks of bounded size, which we call \emph{local}.
\item[(B)] \emph{Coarse-graining of closed operators.} A closed Pauli operator of $\cC_{\ell+1}$ is mapped to a closed operator of $\cC_\ell$ near it. In every two steps the size of its $X$ part and that of its $Z$ part are at least halved. If the image is a product of checks, then so is the operator, with checks near it or near those of the image.
\end{itemize}
The code $\cC_0$ has bounded size, the qubits and checks of all codes have positions of bounded density in $\RR^3$, and from each code to the next distances grow by a factor $\lambda\ge2$, up to bounded displacements (Section~\ref{sec:geometry}).

\begin{figure}[t]
\centering\includegraphics[width=.88\linewidth]{figures/scale.pdf}
\caption{Why the expansion includes the scale. The four excitations marked by discs come from a single coarse excitation and are two distant pieces of one loop. The two marked by squares belong to an unrelated error on a few qubits. (a) A group of excitations cannot be erased alone, even when it is far from all others, because the pattern that remains is not attainable. (b) In the record the four excitations belong to one connected component. If the whole component is erased, the record of an attainable syndrome remains. The picture shows $k=2$.}\label{fig:scale}
\end{figure}

Property (B) implies property (i). A closed operator on fewer than $2^k$ qubits becomes trivial on the way to the coarsest level, and by (B) one can return to the physical level with products of checks (Lemma~\ref{lem:fill}),
\begin{equation}\label{eq:sk-B}
 \partial_1 O=0,\quad|\supp O|<2^k\qquad\Longrightarrow\qquad O=\theta\prod_{c\in y}S_c,\quad y\ \text{near}\ \supp O .
\end{equation}
Here $\theta$ is a phase, and ``near'' refers to the distance in a graph $\cG$ of bounded degree that contains the qubits and checks of all levels (Section~\ref{sec:geometry}). For the BDL code and operators in balls this was shown in the same way in \cite[Lemma~7.6]{BDL}.

Property (A) leads to the substitute for (ii). The decoder maps an attainable syndrome step by step to syndromes of the smaller codes,
\begin{equation}\label{eq:sk-decoder}
 s=s^{(2k)}\mapsto s^{(2k-1)}\mapsto\cdots\mapsto s^{(0)},\qquad s^{(\ell+1)}=\partial_1 e^{(\ell+1)}+\iota s^{(\ell)} ,
\end{equation}
where $e^{(\ell+1)}$ is the correction applied in this step and $\iota$ places the excitations of level $\ell$ on level $\ell+1$. By (A)
\begin{equation}\label{eq:sk-A}
 2\,|s^{(\ell)}|\le|s^{(\ell+2)}| .
\end{equation}
The set of the excitations in all $s^{(\ell)}$ is called the \emph{record} $\operatorname{rec}(s)$. A local step of the decoder computes from $s^{(\ell+1)}$ whether one check of $\cC_\ell$ is excited. We join two excitations if they take part in the same local step, and we join an excitation to every local metacheck that contains it. The result is the \emph{incidence graph} of $s$. In it the distant pieces of a loop are connected through the coarser levels (Fig.~\ref{fig:scale}(b)), and each of its connected components can be removed (Proposition~\ref{prop:removable}):
\begin{itemize}
\item[(ii)$^*$] \emph{Syndrome removability in space and scale.} The record of an attainable syndrome $s$ has at most $C_*|s|$ elements, with a constant $C_*$. The set $s_{\mathfrak r}$ of the physical excitations in a connected component $\mathfrak r$ of $\operatorname{rec}(s)$ is attainable. It can be erased by a Pauli operator near $\mathfrak r$ in $\cG$, and this removes $\mathfrak r$ from the record and does not change the rest.
\end{itemize}
The bound follows from (A) with $C_*=4$. The rest holds because attainability, which is not a local condition on $s$, is a local condition on the record. By (A) a set of excitations on all levels is the record of an attainable syndrome if and only if it satisfies the local metachecks and is compatible with every local step of the decoder (Lemma~\ref{lem:rules}). The excitations that occur in one of these conditions all lie in the same component. Hence each component satisfies all conditions by itself, and so does the rest of the record if a component is removed.

We call the sets $s_{\mathfrak r}$ the \emph{loops} of $s$. The pieces of a loop can be far from each other, but in contrast to a pair of anyons in the two-dimensional toric code its energy grows at least as a power of its diameter $d$ in space (Section~\ref{sec:erasure}),
\begin{equation}\label{eq:sk-conf}
 |s_{\mathfrak r}|\ge c\,d^{\,\zeta},\qquad c,\zeta>0 .
\end{equation}

\paragraph{3. Convergence.} If (ii)$^*$ is used in place of (ii), a history contains the record of every $s_\tau$ instead of $s_\tau$ alone. Its components are connected in space, scale and imaginary time, and by (ii)$^*$ each of them is itself a history. The argument of \cite{YLKR} changes in three points. First, $|\Gamma|$ now includes the coarse excitations, which have no energy of their own. By (ii)$^*$ a record has at most $C_*|s_\tau|$ elements, so that \eqref{eq:sk-weight} still gives
\begin{equation}\label{eq:sk-size}
 |w(\Gamma)|\le e^{-\beta_0|\Gamma|/2} .
\end{equation}
Second, a component that is present in all slices is removed from one of them by the operator in (ii)$^*$. This operator can act far from the excitations in space, but not in $\cG$. So the resulting sign still depends only on neighbors if distances are measured in $\cG$. Third, with their coarse-grained images the distant pieces of a loop form a connected set in $\cG$, which has bounded degree. So at most $C^n$ components with $n$ elements contain a given element.

Let $\bstar=\beta_02^k$. For $\beta\le3\bstar$ all components with at least $2^k$ elements are neighbors of each other and belong to one cluster. Therefore the expansion converges for $\beta_0\le\beta\le3\bstar$, with constants that depend neither on $k$ nor on $\beta$. We call a syndrome \emph{good} if its record contains no excitation at a certain coarse level $\ell_0$, which does not depend on $k$, and \emph{bad} otherwise. Let $G$ be the projection onto the states with good syndrome. By \eqref{eq:sk-A} a bad syndrome has at least of order $2^k$ excitations, and the expansion bounds the probability of such a record as in \cite[Sec.~7.2]{YLKR},
\begin{equation}\label{eq:sk-bad}
 \tr[(1-G)\rho_\beta]\le e^{-c2^k},\qquad\beta_0\le\beta\le\bstar .
\end{equation}

\paragraph{4. The spectrum.} At temperatures of order $1/\bstar$ thermal excitations are exponentially rare, and only the two lowest levels should contribute to the partition function, $Z(\beta)=\tr e^{-\beta H}\approx2e^{-\beta E_1}$. To show this we compare circles of different lengths. A history on the circle of length $j\bstar$ with fewer than $2^k$ elements can be cut, at slices in which it is empty, into $j$ histories on the circle of length $\bstar$, and by \eqref{eq:sk-B} the weights multiply. This uses only slices without excitations and not (ii)$^*$. In $\log Z$ the terms with at least $2^k$ elements are $O(e^{-c2^k})$, since the expansion converges, and only this requires (ii)$^*$. We obtain
\begin{equation}\label{eq:sk-three}
 \log\tfrac12Z(j\bstar)=j\,\log\tfrac12Z(\bstar)+O(e^{-c2^k}),\qquad j=2,3 .
\end{equation}
The Gibbs weights $p_i=e^{-\bstar E_i}/Z(\bstar)$ satisfy $\sum_ip_i^j=Z(j\bstar)/Z(\bstar)^j$. So $\sum_ip_i^2$ and $\sum_ip_i^3$ are close to $\frac12$ and $\frac14$, their values for two levels with equal weights, and
\begin{equation}\label{eq:sk-moments}
 \sum_ip_i\bigl(p_i-\tfrac12\bigr)^2=\sum_ip_i^3-\sum_ip_i^2+\tfrac14=O(e^{-c2^k}) .
\end{equation}
It follows that $p_1$ and $p_2$ are exponentially close to $\frac12$ and that the sum of all other weights is exponentially small. Since $\bstar$ is proportional to $2^k$, this implies \eqref{eq:spectrum}.

\paragraph{5. The memory lifetime.} Following \cite[Thm.~1]{CLBT}, we bound the error at time $t$ by $t$ times the rate at time zero,
\begin{equation}\label{eq:sk-rate}
 \norm{\cR\,e^{t\cL_\beta}\,\cE_\beta-\id}_\diamond\le t\,\norm{\cL_\beta\,\cE_\beta}_\diamond .
\end{equation}
Since $\rho_\beta$ is stationary, the right side vanishes if $H$ and the jump operators do not act on the logical qubit.

When does a Pauli operator $O$ act on it? Let $O$ change the syndrome $s$ into $s'$. Together with the corrections of $s$ and $s'$ it forms a closed operator, and the logical qubit is unchanged if this is a product of checks. In \cite[Sec.~7]{YLKR} this follows from (i) and (ii) if $O$ acts on few qubits and all components of $s$ and $s'$ are small. Here $O$ acts in a ball of radius of order $4^k$, with more than $2^k$ qubits, and we use the scale instead. In every step the decoder contracts distances by at least a factor of two. So the coarse-grained syndromes of $s$ and $s'$ differ only in a ball that shrinks and has bounded size at the level $\ell_0$. If $s$ is good, by (A) both are empty at still coarser levels. There the closed operator has an image on a bounded number of qubits, and by (B) it is a product of checks. Hence (Lemma~\ref{lem:ball})
\begin{equation}\label{eq:sk-C}
 (OL-LO)\,G=0\qquad\text{for all operators $L$ on the logical qubit.}
\end{equation}

For $\beta\le\bstar$ this suffices, by the argument of \cite{LMF}: the jump operators have a range of order $\beta\le\beta_02^k$, much smaller than $4^k$, and by \eqref{eq:sk-bad} bad syndromes are exponentially rare. At lower temperatures the encoded state is close to the span of the two lowest eigenvectors $\psi_1$ and $\psi_2$. Each of them has Gibbs weight at least $\frac14$ at $\bstar$ and inherits the bound \eqref{eq:sk-bad},
\begin{equation}\label{eq:sk-vectors}
 \tfrac14\norm{(1-G)\psi_i}^2\le\tr[(1-G)\rho_{\bstar}]\le e^{-c2^k},\qquad i=1,2 .
\end{equation}
By \eqref{eq:sk-C} and the spectral gap a single-qubit Pauli operator $A$ cannot distinguish them: if $\Pi$ is the projection onto their span, then
\begin{equation}\label{eq:sk-KL}
 \norm{\Pi A\Pi-\alpha\Pi}\le e^{-c2^k}
\end{equation}
with a number $\alpha$, which drops out of the Lindbladian. Transitions to higher levels are suppressed by the spectral gap, as in \cite[Sec.~8]{CLBT}.

\paragraph{6. The BDL code.} Steps 1 to 5 apply to every hierarchical code with the properties (A) and (B). To complete the proof of Theorem~\ref{thm:main} we show in Section~\ref{sec:bdl} that the BDL code has these properties, by considering one replacement at a time. Under $\mathsf R_X$ every $Z$ check is replaced by two copies, one on each sheet, and other $Z$ checks are added. For (A), a local correction moves all violated $Z$ checks to the copies without increasing their number. The local metachecks relate the two copies of every check, so that both sheets then carry the same syndrome, and coarse-graining halves the number of violated checks. For (B), a closed $X$ operator has one coarse image for each sheet, and the smaller one has at most half of the operator's size. For violated $X$ checks and closed $Z$ operators there is no such gain, but their size does not increase. Under $\mathsf R_Z$ the roles of $X$ and $Z$ are exchanged. Since $\mathsf R_X$ and $\mathsf R_Z$ alternate, both types are halved in every two steps.

\paragraph{Further results.} \emph{Interactions that decay with the diameter} (Theorem~\ref{thm:diameter}). Here a single term can act on a large number of qubits, and \eqref{eq:sk-weight} is not available. We therefore prove \eqref{eq:sk-bad} without an expansion, by a Peierls argument for the quantum Gibbs state that starts from the energy--entropy balance inequality (Lemma~\ref{lem:eeb}). The spectrum is taken from \cite[Sec.~7]{BDL}, and step 5 is essentially unchanged.

\emph{Properties of the phase} (Section~\ref{sec:phase}). A state that is prepared from a product state by a circuit of small range is the only state annihilated by certain operators on small balls. If its syndrome were good, by \eqref{eq:sk-C} it would be an eigenvector of all logical operators, which is impossible since they do not commute. So \eqref{eq:sk-bad} implies that the Gibbs state is long-range entangled. The order parameter is a check of a coarse code $\cC_\ell$, evaluated after the decoder has corrected all finer levels. At low temperature it is rarely violated, because this requires many physical excitations, and at high temperature its expectation value is exponentially small. By (ii)$^*$ loops can be corrected independently of each other, and large loops are rare. This gives a local channel from the encoded thermal states to the ground states. For the opposite direction an expansion of $e^{-\beta H/2}$ on an interval of imaginary time yields a local circuit that adds the fluctuations to the ground states. At high temperature correlations in time decay at a rate that does not depend on $N$, and this bounds the memory lifetime.

\paragraph{What is new.} To our knowledge the following results are new.
\begin{itemize}
\item The BDL code is simultaneously thermally and perturbatively stable, with a bound on the strength of the perturbation that is the same for all temperatures below a constant. In \cite{BDL} thermal stability was proved for $V=0$ and perturbative stability at zero temperature. Section~\ref{sec:comparison} compares our result with Hayden's result for a modified code.
\item The same holds for every hierarchical code with the properties (A) and (B). The BDL code violates the usual syndrome removability condition even for components of bounded size (Corollary~\ref{cor:pieces}).
\item We show that this corresponds to a stable phase of matter. The Gibbs states in the stable region are long-range entangled, dressed Wilson loops are an order parameter for all weak perturbations, and at sufficiently low temperature and for sufficiently weak $V$ local channels connect the encoded thermal states and the ground states in both directions. For $V=0$ the free energy cost per excitation of half a large loop becomes nonanalytic at a nonzero temperature as $k\to\infty$ (Theorem~\ref{thm:charge}).
\end{itemize}
The proof extends the method of \cite{YLKR}. To our knowledge its main new elements are the following.
\begin{itemize}
\item Property (ii) is replaced by property (ii)$^*$. The Peierls estimate of \cite[Sec.~5]{BDL} uses components in space and scale at $V=0$. We include imaginary time in the same construction to treat $V\ne0$.
\item The bound on the memory lifetime holds uniformly down to zero temperature. For $\beta>\bstar$ the jump operators are no longer local enough for the argument that is used at higher temperatures. There we show by \eqref{eq:sk-vectors} that the two lowest eigenvectors of $H$ have good syndromes up to an exponentially small error, so that the bath cannot distinguish them.
\item The expansion does not apply to interactions that decay only with the diameter of their support. We bound the probability of large loops directly in the quantum Gibbs state, by a Peierls argument without an expansion (Section~\ref{sec:diameter}).
\end{itemize}

\subsection{Relation to other three-dimensional memories}\label{sec:comparison}

\begin{figure}[t]
\centering\includegraphics[width=.86\linewidth]{figures/phase.pdf}
\caption{Region in which simultaneous thermal and perturbative stability is proved as $L\to\infty$, for finite-range interactions of strength $J$. In (b) the strength is \eqref{eq:J}, in (a) it is the largest norm of an interaction term. Stability refers to the memory lifetime at $T>0$, and to the spectral gap and the ground state splitting at $T=0$. (a) Part II covers two ranges of temperature. For fixed $J$ the first range extends from a temperature $T_{\min}(J)>0$, which goes to zero with $J$, up to $T_c$. Its lower boundary is a limit of the proof and not a transition. The second range $T\le1/(C\log L)$, with the linear size $L$ and a constant $C$, shrinks onto the axis. (b) The bound on the strength is uniform for all temperatures up to $1/\beta_0$. Schematic: neither the two panels nor the two strengths in (a) are on a common scale.}\label{fig:phase}
\end{figure}

\textbf{Yuan's construction} \cite{Yuan} builds on \cite{BDL}. It uses the thermal encoding and the same argument for the memory lifetime, and it replaces the random embedding by an explicit nested one. The resulting codes have a nearly optimal number of logical qubits, distance and memory lifetime in every dimension $D\ge3$. Perturbations of the Hamiltonian are not considered.

\textbf{Hayden's Part I} \cite{HI} treats a variant of the BDL code with three sheets instead of two. It proves thermal stability at $V=0$ and perturbative stability at $T=0$. \textbf{Part II} \cite{HII}, available as a Lean formalization, treats simultaneous thermal and perturbative stability. It is the closest result to ours.

The modification from two to three sheets in the BDL construction simplifies one step of the decoder. It is not needed for thermal or perturbative stability, because the original two-sheet code already has the properties (A) and (B) (Theorem~\ref{thm:bdl}). The gain is that a majority among three copies has no ties, which makes the first step easier to analyze \cite[Sec.~1.2]{HI}.

Neither result contains the other. Part II allows a more general class of thermal noise. On the other hand, our result addresses the stability of the original BDL construction, and our bound on the strength of the interaction and our readout map are the same for all temperatures $T\le1/\beta_0$ (Fig.~\ref{fig:phase}).

\textbf{General theorems.} General criteria for simultaneous thermal and perturbative stability of quantum codes were shown by Yin, Li, Khemani and Rakovszky \cite{YLKR}, by Liu, Ma and Fang \cite{LMF} and by De Roeck, Lucas and Vandenbosch \cite{DLV}. In these works the condition on the strength of the perturbation does not depend on the temperature either. All three use an expansion in space and imaginary time and local properties of the code that correspond to (i) and (ii) in Section~\ref{sec:outline}. We extend the method of Yin et al., who use the expansion to control the low-energy spectrum and the probability of large groups of excitations.

A result similar to \eqref{eq:storage} was obtained in \cite{LMF} for the four-dimensional toric code and for codes with two such properties, also with the decoder of the unperturbed code. The bound on the memory lifetime holds there for every quasi-local dynamics that leaves the Gibbs state invariant. For the bath considered here its constants are uniform on fixed intervals of temperature.

The obstacle to applying these results to the BDL code is the condition on syndromes. Liu et al.\ and Yin et al.\ require that every sufficiently small connected component of an attainable syndrome be attainable by itself and erasable by a nearby operator. De Roeck et al.\ require that every sufficiently small set of checks satisfying the metachecks of bounded size be attainable \cite[Assumption~2]{DLV}. In both cases the admissible size grows with the system. Corollary~\ref{cor:pieces} shows that both conditions fail for sets of bounded size. We discuss the weaker Assumption~$2'$ at the end of Appendix~\ref{app:distance}. Yin et al.\ \cite[Sec.~12]{YLKR} ask for a condition adapted to excitations on many scales. In property (ii)$^*$ we take connected components of the record across all levels, so that excitations far apart in space can belong to the same component.

\section{Hierarchical codes}\label{sec:code}

\subsection{Section outline}

In this section we consider hierarchical codes and show that the properties (A) and (B) of Section~\ref{sec:outline} imply local topological order (i) and syndrome removability in space and scale (ii)$^*$. A hierarchical code is constructed recursively. It is the last one in a family of stabilizer codes $\cC_0,\dots,\cC_{2k}$ of increasing size, and (A) and (B) describe how consecutive codes of this family are related (Definition~\ref{def:AB}). In Section~\ref{sec:bdl} we prove (A) and (B) for the BDL code. Distances are measured in the space--scale graph $\cG$, whose vertices are the qubits and checks of all codes in the family (Section~\ref{sec:geometry}).

\emph{Property (i), local topological order.} From (B) we deduce property (i) of Section~\ref{sec:outline} in the form \eqref{eq:sk-B} (Lemma~\ref{lem:fill}),
\[
 \partial_1 O=0,\quad|\supp O|<2^k\qquad\Longrightarrow\qquad O=\theta\prod_{c\in y}S_c,\quad y\ \text{near}\ \supp O .
\]
In the toric code a contractible closed string is the product of the checks in its interior. Here the interior is found by coarse-graining. By (B) the weight of a closed error is at least halved in every two steps, so that an error on fewer than $2^k$ qubits is trivial at the latest at the coarsest level, and one returns to the fine levels by multiplication with nearby checks.

\emph{Property (ii)$^*$, syndrome removability in space and scale.} The decoder assigns to an attainable syndrome $s$ syndromes of all coarser codes. Their excitations, together with those of $s$, form the record $\operatorname{rec}(s)$. Two excitations in the record are connected if they belong to a common local metacheck, one of the metachecks of bounded size in (A), or take part in the same local step of the coarse-graining. From (A) we deduce (Proposition~\ref{prop:removable}) that, for every union $\mathfrak r$ of connected components of $\operatorname{rec}(s)$,
\[
 |\operatorname{rec}(s)|\le C_*|s|,\qquad\operatorname{rec}(s+s_{\mathfrak r})=\operatorname{rec}(s)\setminus\mathfrak r .
\]
Here $C_*=4$, and $s_{\mathfrak r}$ is the set of the physical excitations in $\mathfrak r$. It is attainable, and it is removed by a Pauli operator near $\mathfrak r$ in $\cG$. With $s$ in place of its record this would be property (ii), which does not hold in general, since a component can contain groups of physical excitations that are far from each other. The excitations at the coarser levels show which groups belong together. For the proof we characterize the records of attainable syndromes by local conditions, which the empty set satisfies as well (Lemma~\ref{lem:rules}).

\emph{Loops.} If $\mathfrak r$ is a single component, we call $s_{\mathfrak r}$ a \emph{loop} of $s$. Every attainable syndrome is the disjoint union of its loops, and each of them satisfies the conditions of all metachecks by itself. If the diameter of $\cC_0$ is bounded, the energy of a loop grows at least as a power of its diameter $d$, and for $V=0$ large loops are rare,
\[
 |s_{\mathfrak r}|\ge c\,d^{\,\zeta},\qquad\operatorname{Prob}\bigl[\mathfrak r\text{ is a component of }\operatorname{rec}(s)\bigr]\le e^{-2\beta|s_{\mathfrak r}|} .
\]
These two estimates are not used in the proof of the main theorems.

The expansion in Section~\ref{sec:clusters} uses only the properties (i) and (ii)$^*$. The bounds \eqref{eq:spectrum} on the spectrum need nothing more. For local operators on the two lowest states and for the memory lifetime we also need the bound \eqref{eq:bad} on bad syndromes, which follows from (A), and the following consequence of (A) and (B).

\emph{Protected balls.} An operator $O$ in a ball of radius of order $4^k$ does not act on the logical qubit if the syndrome is good, that is, if there is no excitation at a certain coarse level (Lemma~\ref{lem:ball}),
\[
 (OL-LO)\,G=0 .
\]
In the terminology of \cite[Def.~1]{CLBT}, the logical operators $L$ are protected from $O$ on the range of $G$. Liu, Ma and Fang prove the corresponding identity for balls in the four-dimensional toric code \cite[Lemma~S6]{LMF}. Here the decoder confines the effect of $O$ to a ball whose diameter shrinks by a constant factor at each step until it is of order one. At that scale we use (A) and (B) to show that the closed error is a product of checks.

For the BDL code, the decomposition in Proposition~\ref{prop:removable}(b) extends the component argument used in the unperturbed Peierls estimate \cite[Lemma~5.6]{BDL}. The corresponding result for property (i) on balls is \cite[Lemma~7.6]{BDL}.

\subsection{Definition}\label{sec:levels}

For $\ell=0,\dots,2k$ let $\cC_\ell$ be a stabilizer code whose checks are products of Pauli $X$ operators or products of Pauli $Z$ operators. The code $\cC_{2k}$ is the physical one. For simplicity we assume that it encodes one qubit; codes with several logical qubits are discussed in Section~\ref{sec:several}. We call the qubits and checks of $\cC_\ell$ the \emph{elements of level $\ell$}. An error at level $\ell$ is a pair of sets of qubits, on which Pauli $X$ and Pauli $Z$ act, as in the symplectic description \eqref{eq:sk-complex}. We add errors modulo $2$ and write $\partial_1 e$ for the syndrome of $e$, the set of checks it violates. An error with $\partial_1 e=0$ is \emph{closed}. A set of checks determines an error, the product of these checks, which is closed. In the language of homology, the closed errors are cycles, and the products of checks are boundaries. A syndrome is attainable if it equals $\partial_1 e$ for some $e$. We write $|e|$ and $|s|$ for the number of qubits in $e$ and of excitations in $s$, both types together.

The complex \eqref{eq:sk-complex} is the direct sum of two complexes, one for each type of Pauli operators \cite[Sec.~2.1]{BDL}. For a code with $N$ qubits, $M_X$ $X$ checks and $M_Z$ $Z$ checks they are
\begin{equation}\label{eq:sk-css}
\begin{aligned}
 \text{$X$ operators:}&\qquad\ZZ_2^{M_X}\xrightarrow{\ \partial_2^X\ }\ZZ_2^N\xrightarrow{\ \partial_1^X\ }\ZZ_2^{M_Z},\\
 \text{$Z$ operators:}&\qquad\ZZ_2^{M_Z}\xrightarrow{\ \partial_2^Z\ }\ZZ_2^N\xrightarrow{\ \partial_1^Z\ }\ZZ_2^{M_X}.
\end{aligned}
\end{equation}
In the first one, $\partial_2^X$ maps a set of $X$ checks to their product, and $\partial_1^X$ maps an $X$ operator to the set of $Z$ checks that it violates. In the second one the roles of $X$ and $Z$ are exchanged. Each complex is the transpose of the other, $\partial_1^Z=(\partial_2^X)^{T}$ and $\partial_2^Z=(\partial_1^X)^{T}$, because a Pauli $Z$ operator on a single qubit violates an $X$ check if and only if the check acts on this qubit. For sets $y_X$ and $y_Z$ of checks of the two types and an error $(a,b)$ we have
\[
 \partial_2(y_X,y_Z)=(\partial_2^Xy_X,\;\partial_2^Zy_Z),\qquad\partial_1(a,b)=(\partial_1^Zb,\;\partial_1^Xa) .
\]
In the two-dimensional toric code, with qubits on the edges of a square lattice, $X$ checks at the vertices and $Z$ checks on the faces, the second complex is the usual one of faces, edges and vertices, and the first one describes strings on the dual lattice.

Let $\iota$ denote local linear maps that place excitations of level $\ell$ on level $\ell+1$, and errors of level $\ell$ on level $\ell+1$, with $\partial_1(\iota e)=\iota(\partial_1 e)$. We call the codes $\cC_0,\dots,\cC_{2k}$, with maps $\iota$ and with positions of all elements in $\RR^3$ that satisfy the bounds (G1)--(G3) of Section~\ref{sec:geometry}, a \emph{hierarchical family}, and the code $\cC_{2k}$ \emph{hierarchical}. Such a family is assumed to be given for every $k$, with constants in (G1)--(G3) that do not depend on $k$. We think of $\cC_{\ell+1}$ as constructed from $\cC_\ell$, and the construction enters only through the following properties. In the following definition the two types of excitations and errors are treated separately, that is, the two complexes \eqref{eq:sk-css}, and all bounds hold for each type.

A metacheck of level $\ell$ is a set of checks of $\cC_\ell$ with product $1$. We say that a set of checks \emph{satisfies} a metacheck if it has an even number of elements in common with it. As noted in Section~\ref{sec:setting}, a set of checks is attainable if and only if it satisfies all metachecks.

\begin{definition}[Properties (A) and (B)]\label{def:AB}
A hierarchical code $\cC_{2k}$ has the properties (A) and (B) if the following holds at all levels, with constants independent of $k$.

\textbf{(A) Coarse-graining of excitations.} Local maps send every set $s^{(\ell+1)}$ of checks to a correction $e^{(\ell+1)}$ and a set $s^{(\ell)}$ of checks, and empty sets to empty sets. There are \emph{local metachecks} of level $\ell+1$, each near one element of level $\ell$. A set $s^{(\ell+1)}$ is attainable if and only if it satisfies them and $s^{(\ell)}$ is attainable, and then $s^{(\ell+1)}=\partial_1 e^{(\ell+1)}+\iota s^{(\ell)}$ and
\begin{equation}\label{eq:decode}
 |s^{(\ell)}|\le|s^{(\ell+1)}|,\qquad 2|s^{(\ell)}|\le|s^{(\ell+2)}| .
\end{equation}

\textbf{(B) Coarse-graining of closed operators.} Every closed error $e$ of level $\ell+1$ has a closed image $b$ at level $\ell$, supported near $e$, with $|b|\le|e|$. In at least one of any two consecutive steps $2|b|\le|e|$. If $b$ is the product of a set $y$ of checks, then $e$ is the product of a set of checks, each at distance at most $r_0$ from $e$ or from $y$.
\end{definition}

The words \emph{local}, \emph{near} and \emph{distance} are made precise in Section~\ref{sec:geometry}. Property (A) says that at each level only metachecks of bounded size have to be considered, and that the conditions of all others concern the coarser levels. At level $0$ we call all metachecks of $\cC_0$ local. From here on we assume that $\cC_{2k}$ has the properties (A) and (B). All bounds depend on the code only through the constant $r_0\ge1$ and those in (G1)--(G3). At level $0$ we choose, once and for all, a correction $e^{(0)}$ for every set $s^{(0)}$ of checks, with $s^{(0)}=\partial_1 e^{(0)}$ if $s^{(0)}$ is attainable and $e^{(0)}=0$ if it is empty. We call the maps in (A), together with this choice, the \emph{decoder}.

\subsection{Geometry}\label{sec:geometry}

Every element $v$ of every level has a position $x(v)\in\RR^3$. The constants $\lambda\ge2$, $r_1\ge1$ and $\varrho$ below do not depend on $k$ or on the level.
\begin{itemize}
\item[(G1)] A check and a qubit in it, at the same level, have positions at distance at most $r_1$.
\item[(G2)] Every element $w$ of level $\ell+1$ has a parent $v$ at level $\ell$ with $|x(w)-\lambda x(v)|\le\lambda r_1$.
\item[(G3)] At every level each unit ball contains at most $\varrho$ elements. Level $0$ has at most $\varrho$ elements.
\end{itemize}
So level $\ell$ looks like level $\ell+1$ after a contraction by $\lambda$, up to bounded displacements. We call an element $v$ of level $\ell$ and an element $w$ of level $\ell'\in\{\ell,\ell+1\}$ \emph{near} if $|x(w)-\lambda^{\ell'-\ell}x(v)|\le\lambda r_1$. A map from bits on some elements to bits on others is \emph{local} if every output bit depends only on input bits at elements near it. This is the meaning of local for $\iota$ and in property (A). A metacheck is near an element if all its checks are. In property (B), $b$ is supported near $e$ in the sense that every qubit of $b$ is near a qubit of $e$.

The \emph{space--scale graph} $\cG$ has all elements of all levels as vertices. Two elements $v$ of level $\ell$ and $w$ of level $\ell'\in\{\ell,\ell+1\}$ are joined if $|x(w)-\lambda^{\ell'-\ell}x(v)|\le r_2$, where
\begin{equation}\label{eq:r2}
 r_2=\max\{4\lambda^2r_1,R_0\}.
\end{equation}
In addition all elements of level $0$ are joined to each other. The range $r_2$ is so large that the following elements are pairwise joined: an element whose bit is computed by the decoder and the elements from which this bit is computed; the checks of a local metacheck; a check and its qubits; and physical qubits at distance at most $R_0$. By (G3) the degree of $\cG$ is bounded. Distances in property (B) are distances in $\cG$ for $r_2=4\lambda^2r_1$. A larger $r_2$ only adds edges and shortens distances, so that (B) holds with the same $r_0$ for every $R_0$. Two inputs of the same output bit have positions at distance at most $2\lambda r_1$, and so have two checks of a local metacheck. The other pairs in this list are closer still, so $r_2$ is as large as required. An element and its parent are joined, and one can pass from any element to level $0$ through its ancestors. Hence
\begin{equation}\label{eq:diameter}
 \text{any two elements have distance at most }4k+1\text{ in }\cG .
\end{equation}

By (G2) and (G3) an element has a bounded number of children, and level $\ell$ has at most a constant times $\lambda^{3\ell}$ elements. For $\ell=2k$ this gives $2^k\ge N^\eta$ for every $\eta<1/(6\log_2\lambda)$ and all large $k$. Every physical qubit lies in at most $\nc$ checks, for a constant $\nc$.

\subsection{Property (i): local topological order}\label{sec:fill}

\begin{lemma}[Property (i)]\label{lem:fill}
Let $2d\le\ell\le2k$ and let $e$ be a closed error of level $\ell$ whose $X$ part and whose $Z$ part each contain fewer than $2^d$ qubits. Then $e$ is the product of a set of checks at distance at most $4dr_0$ from $e$ in $\cG$. In particular, a closed Pauli operator that acts on $w<2^k$ physical qubits is, up to a phase, a product of checks at distance at most $4r_0\lceil\log_2(w+1)\rceil$ from these qubits, and the code has distance at least $2^k$.
\end{lemma}
\begin{proof}
Applying property (B) $2d$ times gives closed images of $e$ at the levels $\ell-1,\dots,\ell-2d$. In the last one each of the two types has fewer than $2^{-d}\,2^d=1$ qubits. It is therefore empty, and it is the product of the empty set of checks. By property (B), the image at level $\ell-2d+1$ is then a product of checks at distance at most $r_0$ from it. Repeating this step toward level $\ell$ gives checks for $e$. Each check at level $\ell$ is reached from a qubit of one of the images by at most $2d$ steps of length at most $r_0$. Near elements are joined in $\cG$, so every image lies at distance at most $2d$ from $e$, and the claim follows.

For an operator on $w<2^k$ physical qubits each type of its error has at most $w<2^d$ qubits with $d=\lceil\log_2(w+1)\rceil\le k$. A closed error that is a product of checks acts trivially on the code space, so a nontrivial one acts on at least $2^k$ qubits.
\end{proof}

\subsection{Property (ii)\texorpdfstring{$^*$}{*}: syndrome removability in space and scale}\label{sec:erasure}

For an attainable physical syndrome $s=s^{(2k)}$ the decoder produces attainable syndromes $s^{(\ell)}$ and corrections $e^{(\ell)}$ at all levels. The correction of $s$ is the error
\begin{equation}\label{eq:correction}
 c(s)=\sum_{\ell=0}^{2k}\iota^{2k-\ell}e^{(\ell)},\qquad \partial_1 c(s)=s,
\end{equation}
and $C_s$ is the corresponding product of Pauli operators. We call the elements of $s^{(\ell)}$ the excitations of $s$ at level $\ell$. The set of the excitations of $s$ at all levels is the \emph{record} of $s$, denoted by $\operatorname{rec}(s)$. Every check of every level carries one bit, which tells whether it is excited, and we also regard $\operatorname{rec}(s)$ as the set of those bits that are equal to $1$.

\begin{lemma}[Records are short]\label{lem:record}
The record of $s$ has at most $C_*|s|$ elements, where $C_*=4$. If $s^{(\ell)}\ne0$, then $|s|\ge2^{\lfloor(2k-\ell)/2\rfloor}$.
\end{lemma}
\begin{proof}
By \eqref{eq:decode}, $|s^{(2k-2j)}|\le2^{-j}|s|$ and $|s^{(2k-2j-1)}|\le|s^{(2k-2j)}|$. Summing over $j$ gives $\sum_\ell|s^{(\ell)}|\le4|s|$. For the second claim, a nonzero $s^{(\ell)}$ has at least one excitation, and \eqref{eq:decode} at least doubles the number for each two levels toward the physical one.
\end{proof}

\textbf{The incidence graph.} Attainability is in general not a local condition on the physical excitations, because of the large metachecks. It becomes local once the excitations of all levels are recorded. For every check $c$ of a level $\ell<2k$ we fix a set of checks of level $\ell+1$ near $c$, such that the value of $s^{(\ell)}$ at $c$ is computed from the values of $s^{(\ell+1)}$ at these checks. The \emph{coarse-graining rule} of $c$ is the condition that $c$ has the value computed in this way. It reads $c$ and the checks in this set. The condition of a metacheck is that the excitations of its level satisfy it.

The \emph{incidence graph} of $s$ has a vertex for every excitation in $\operatorname{rec}(s)$ and for every local metacheck that contains an excitation (Fig.~\ref{fig:incidence}). A metacheck is joined to all excitations that it contains. Two excitations are joined if the same coarse-graining rule reads both, that is, if one of them is computed from the other, or if both enter the computation of the same value at the next coarser level. The \emph{components} of $\operatorname{rec}(s)$ are the sets of excitations in the connected components of the incidence graph. We call two bits \emph{tied} if a local metacheck contains both or a coarse-graining rule reads both. So the components are the maximal subsets of $\operatorname{rec}(s)$ that are connected by ties. By the choice \eqref{eq:r2} of $r_2$, tied bits belong to elements that are equal or joined in $\cG$. The \emph{loops} of $s$ are the sets of physical excitations in the components of $\operatorname{rec}(s)$.

\begin{figure}[t]
\centering\includegraphics[width=.72\linewidth]{figures/incidence.pdf}
\caption{The component of a loop with four excitations (discs) in the incidence graph, for $Z$ checks of the BDL code with $k=2$. Circles are coarse-grained excitations, and squares are local metachecks. Solid lines join a coarse-grained excitation to the excitations from which it is computed. If there are two of them, they are also joined to each other, which is not drawn. The two kinds of steps are explained in Section~\ref{sec:bdl}. The two pairs of physical excitations can be far from each other. They belong to one loop because their images in $\cC_1$ belong to a common metacheck. Horizontal distances are schematic.}\label{fig:incidence}
\end{figure}

\begin{lemma}[Records are characterized by local conditions]\label{lem:rules}
A set of bits is the record of an attainable syndrome if and only if it satisfies the conditions of all local metachecks and all coarse-graining rules. The syndrome is then uniquely determined. The empty set satisfies all conditions.
\end{lemma}
\begin{proof}
The record of an attainable syndrome satisfies the conditions by property (A), and the empty set does because the decoder sends $0$ to $0$. Conversely, let a set of bits satisfy all conditions, and let $t^{(\ell)}$ be its part at level $\ell$. Then $t^{(0)}$ is attainable, since it satisfies the conditions of all metachecks of $\cC_0$. If $t^{(\ell)}$ is attainable, then so is $t^{(\ell+1)}$ by property (A), because $t^{(\ell)}$ is computed from $t^{(\ell+1)}$. Hence $t^{(2k)}$ is attainable, and the set is its record.
\end{proof}

In the four-dimensional toric code one can take the local metachecks alone and omit the coarser levels, as long as the loops are small compared with the system. The checks of one type are then the edges of a lattice, a local metacheck consists of the edges at a vertex, and the loops are the connected components of the set of violated edges. For a hierarchical code with the property (A) the conditions of large metachecks are passed from level to level. If $m$ is a metacheck of $\cC_{\ell+1}$, then
\begin{equation}\label{eq:mprime}
 m'=\{c:\ |m\cap\iota\{c\}|\text{ is odd}\}
\end{equation}
is a metacheck of $\cC_\ell$, because $\partial_1\iota=\iota\partial_1$. Whenever $s^{(\ell+1)}=\partial_1e^{(\ell+1)}+\iota s^{(\ell)}$,
\begin{equation}\label{eq:transfer}
 |m\cap s^{(\ell+1)}|\equiv|m'\cap s^{(\ell)}|\pmod2 .
\end{equation}
So the condition of $m$ becomes that of $m'$ at the next coarser level. It would not be useful to join all physical excitations in a large metacheck to one vertex, since this would connect distant loops that satisfy the condition separately. By the next proposition every loop is attainable and therefore satisfies the conditions of all metachecks by itself. In this sense it is closed, even if it consists of groups of excitations that are far from each other. Loops can branch.

The following proposition is property (ii)$^*$. If the record of every syndrome $s$ were equal to $s$, the statements (b) and (c) would be property (ii), for components of every size.

\begin{proposition}[Property (ii)$^*$]\label{prop:removable}
Let $s$ be an attainable syndrome, let $\mathfrak r$ be a union of components of $\operatorname{rec}(s)$, and let $s_{\mathfrak r}$ be the set of its physical excitations, a union of loops of $s$.
\begin{itemize}
\item[(a)] $|\operatorname{rec}(s)|\le C_*|s|$.
\item[(b)] $s_{\mathfrak r}$ is attainable, $\operatorname{rec}(s_{\mathfrak r})=\mathfrak r$, and $\operatorname{rec}(s+s_{\mathfrak r})=\operatorname{rec}(s)\setminus\mathfrak r$.
\item[(c)] The correction of $s_{\mathfrak r}$ acts only on qubits at distance at most $|\mathfrak r|$ from $\mathfrak r$ in $\cG$.
\end{itemize}
Conversely, if $\mathfrak r'$ and $\mathfrak r''$ are records of attainable syndromes, and no bit of $\mathfrak r'$ is equal or tied to a bit of $\mathfrak r''$, then $\mathfrak r'\cup\mathfrak r''$ is the record of the union of the two syndromes, which is attainable.
\end{proposition}
\begin{proof}
Part (a) is Lemma~\ref{lem:record}. For (b) we note that the excitations that a local metacheck contains lie in one component of $\operatorname{rec}(s)$, and so do the excitations that a rule reads. If this component is part of $\mathfrak r$, the metacheck contains, or the rule reads, the same excitations in $\mathfrak r$ as in $\operatorname{rec}(s)$. Otherwise it contains or reads none. In both cases its condition is satisfied. The same argument applies to $\operatorname{rec}(s)\setminus\mathfrak r$. By Lemma~\ref{lem:rules} both sets are records, and the physical excitations in them are $s_{\mathfrak r}$ and $s+s_{\mathfrak r}$. For the converse, every metacheck and every rule contains or reads bits of at most one of the two sets, so in the union its condition is the same as in this set alone, and it is satisfied.

For (c) let the correction \eqref{eq:correction} of $s_{\mathfrak r}$ act on a qubit. This comes from a qubit $q$ of some level $\ell$ with $e^{(\ell)}(q)\ne0$ by $2k-\ell$ applications of $\iota$. Since the decoder is local and sends $0$ to $0$, $\mathfrak r$ contains an excitation of level $\ell$ near $q$, or any excitation of level $0$ if $\ell=0$. So the distance of the physical qubit from $\mathfrak r$ in $\cG$ is at most $2k-\ell+1$. By \eqref{eq:decode} $\mathfrak r$ contains an excitation at each of the $2k-\ell+1$ levels $\ell,\dots,2k$, so that this number is at most $|\mathfrak r|$.
\end{proof}

In particular every component contains a physical excitation, so that components and loops correspond to each other, and $s$ is the disjoint union of its loops. A loop can be removed by its own correction, and the other loops do not change.

\textbf{Two remarks.} The following two estimates concern the probability and the geometry of loops. They are not used in the proof of Theorems~\ref{thm:main} and~\ref{thm:decay}, and they are not part of the Lean formalization.

\emph{The unperturbed model.} Let $V=0$, and let $\mathfrak r$ be the record of an attainable syndrome $s_{\mathfrak r}\ne0$. Then
\begin{equation}\label{eq:peierlszero}
 \operatorname{Prob}\bigl[\mathfrak r\text{ is a union of components of }\operatorname{rec}(s)\bigr]\le e^{-2\beta|s_{\mathfrak r}|}\le e^{-\beta|\mathfrak r|/2} .
\end{equation}
Indeed, the probability of an attainable syndrome $s$ is proportional to $e^{-2\beta|s|}$, since all attainable syndromes have the same multiplicity $2$. By Proposition~\ref{prop:removable}(b) the map $s\mapsto s+s_{\mathfrak r}$ is injective on the syndromes in question and removes $|s_{\mathfrak r}|$ excitations. This is the first bound, and the second one is Lemma~\ref{lem:record} for $s_{\mathfrak r}$. Tied bits belong to elements that are equal or joined in $\cG$. Since the degree of $\cG$ is bounded, at most $K_0^n$ connected sets of $n$ bits contain a given bit, for a constant $K_0$, and large loops are exponentially rare if $e^{-\beta/2}K_0<1$.

\emph{Energy and diameter.} The energy of a loop grows at least as a power of its diameter. Let $\mathfrak r$ be a component of a record, let $\ell$ be the coarsest level at which it has a bit, and let $n=|s_{\mathfrak r}|$. We assign to an element $v$ of level $\ell'$ the physical position $\lambda^{2k-\ell'}x(v)$. If two bits are tied and the finer one has level $\ell'$, then their physical positions have distance at most $C\lambda^{2k-\ell'}$. At level $0$ this requires that the diameter of $\cC_0$ is bounded. By \eqref{eq:decode}, $\mathfrak r$ has at most $C2^{-j/2}n$ excitations at level $2k-j$. Hence $2k-\ell\le2\log_2n+1$. A path of ties can be chosen so that it visits every bit at most once, and therefore the diameter of $\mathfrak r$ in the physical positions is at most
\[
 C\,n\sum_{j=0}^{2k-\ell}\bigl(\lambda/\sqrt2\bigr)^j\le C'\,n^{2\log_2\lambda} .
\]
The maps $\iota$ that lead from level $\ell'$ to the physical level move a bit by at most $2r_1\lambda^{2k-\ell'}$, so that the correction of $s_{\mathfrak r}$ lies within the same distance of $\mathfrak r$, up to a constant. If $d$ is the diameter of the loop $s_{\mathfrak r}$, or that of its component or its correction, we obtain
\begin{equation}\label{eq:confinement}
 |s_{\mathfrak r}|\ge c\,d^{\,\zeta},\qquad\zeta=\frac1{2\log_2\lambda} .
\end{equation}
For comparison, in the two-dimensional toric code two anyons can be arbitrarily far apart at a fixed energy cost.

\subsection{Protected balls}

We now fix a coarse level $\ell_0$ that does not depend on $k$.
Let $k_1$ and $k_2$ be integers such that, at every level, every ball of radius $1+3r_1$ contains fewer than $2^{k_1}$ checks, and every ball of radius $1+(7+\lambda)r_1$ contains fewer than $2^{k_2}$ qubits. These two radii occur in the proof of Lemma~\ref{lem:ball}. By (G3) they can be chosen depending only on $\varrho,\lambda,r_1$. Put
\begin{equation}\label{eq:level0}
 \ell_0=2k_1+2k_2,\qquad c_0=2^{-k_1-k_2},
\end{equation}
and let $k\ge k_1+k_2$. As in Section~\ref{sec:setting}, the states $C_s\ket\psi$ identify the Hilbert space with $\CC^2\otimes\CC^{\cS}$. We call an attainable syndrome $s$ \emph{good} if $s^{(\ell_0)}=0$, and \emph{bad} otherwise. Let $G$ be the orthogonal projection onto the states with good syndrome. By Lemma~\ref{lem:record},
\begin{equation}\label{eq:bad}
 |s|\ge c_02^k\qquad\text{for every bad }s .
\end{equation}
So $s$ is bad if and only if the component of one of its loops has an excitation at level $\ell_0$, and this loop has at least $c_02^k$ excitations.

\begin{lemma}[Protected balls]\label{lem:ball}
Let $O$ be an operator on qubits in a ball of radius $r=\lambda^{2k-\ell_0}$, and let $L$ act on the logical factor $\CC^2$. Then $(OL-LO)\,G=0$.
\end{lemma}
\begin{proof}
The left side is linear in $O$, so we may take for $O$ a Pauli operator, with error $e$ in the ball. Let $s$ be good, $\psi$ in the code space, and $s'=s+\partial_1 e$. Up to a phase,
\[
 O\,C_s\ket\psi=C_{s'}\,\bigl(C_{s'}OC_s\bigr)\ket\psi ,
\]
and $C_{s'}OC_s$ is, up to a phase, the Pauli operator with the closed error $\hat e=e+c(s)+c(s')$. We show that $\hat e$ is a product of checks. Then $C_{s'}OC_s$ acts on the code space as a phase that does not depend on $\psi$, and $O$ maps $\psi\otimes s$ to a multiple of $\psi\otimes s'$ with a factor that does not depend on $\psi$. This is the claim.

\step{Both records vanish at coarse levels.} Let $p$ be the center of the ball and $p_\ell=\lambda^{\ell-2k}p$. The syndromes $s$ and $s'$ differ only at distance at most $r+r_1$ from $p$, by (G1). If $s^{(\ell+1)}$ and $s'^{(\ell+1)}$ differ only at distance at most $a$ from $p_{\ell+1}$, then $s^{(\ell)}$ and $s'^{(\ell)}$ differ only at distance at most $a/\lambda+r_1$ from $p_\ell$, because decoding is local. Since $\lambda\ge2$, the difference at level $\ell$ lies at distance at most
\begin{equation}\label{eq:cone}
 \lambda^{\ell-2k}(r+r_1)+2r_1\le\lambda^{\ell-\ell_0}+3r_1
\end{equation}
from $p_\ell$. At level $\ell_0$ the radius is $1+3r_1$. Since $s^{(\ell_0)}=0$, all excitations of $s'^{(\ell_0)}$ lie in this ball, and there are fewer than $2^{k_1}$ of them. By \eqref{eq:decode}, a nonzero $s'^{(\ell)}$ with $\ell\le\ell_0-2k_1$ would give at least $2^{k_1}$ excitations at level $\ell_0$. Hence $s'^{(\ell)}=0$ for all $\ell\le2k_2$, and the same holds for $s$.

\step{So $\hat e$ is a product of checks.} The terms of $c(s)$ and $c(s')$ in \eqref{eq:correction} with $\ell\le2k_2$ vanish. The corrections $e^{(\ell)}$ of the two syndromes differ only at distance at most $\lambda^{\ell-\ell_0}+3r_1+\lambda r_1$ from $p_\ell$. One application of $\iota$ multiplies such a radius by $\lambda$ and adds at most $\lambda r_1$. After $2k-\ell$ applications the difference lies at distance at most
\[
 \lambda^{2k-\ell}\bigl(\lambda^{\ell-\ell_0}+(5+\lambda)r_1\bigr)\le\lambda^{2k-2k_2}\bigl(1+(5+\lambda)r_1\bigr)
\]
from $p$, for every $\ell\ge2k_2$. Hence $\hat e$ lies in this ball. Passing with property (B) from level $2k$ to the coarser level $2k_2$ gives a closed image of $\hat e$ at distance at most $1+(5+\lambda)r_1+2r_1$ from $p_{2k_2}$. Each of its two types has weight less than $2^{k_2}$. By Lemma~\ref{lem:fill}, with $\ell=2k_2$ and $d=k_2$, it is a product of checks. By property (B) so is $\hat e$.
\end{proof}

\section{Cluster expansion of the spacetime partition function}\label{sec:clusters}

\subsection{Section outline}

In this section we extend the proof of convergence in \cite[Secs.~4--6]{YLKR} from codes with the properties (i) and (ii) to codes with the properties (i) and (ii)$^*$. In this section and in Sections~\ref{sec:equilibrium} and~\ref{sec:storage} we consider $H=H_0+V$ for a hierarchical code with the properties (A) and (B), which for simplicity has one logical qubit. The Hamiltonian, the bath, and the encoding and readout maps are defined as in Section~\ref{sec:setting}, with the corrections $C_s$ after \eqref{eq:correction}. We show that virtual fluctuations and thermal excitations form a dilute gas, that is, we prove that the expansion of $\tr e^{-\beta H}$ described in steps 1 and 3 of Section~\ref{sec:outline} converges. We divide $[0,\beta]$ into slices (Section~\ref{sec:slices}), assign to every term of the expansion a history $\Gamma$ (Section~\ref{sec:histories}), and combine neighboring components of $\Gamma$ into clusters $Q_1,Q_2,\dots$. For $\beta_0\le\beta\le3\bstar$ we show that the weights factorize (Proposition~\ref{prop:factor}),
\[
 \tfrac12\tr e^{-\beta H}=\sum_\Gamma w(\Gamma),\qquad w(\Gamma)=\prod_jw(Q_j) ,
\]
and that the expansion of the resulting polymer model converges, with constants that depend neither on $k$ nor on $\beta$ (Theorem~\ref{thm:expansion}). We draw two consequences, the analyticity of the free energy (Proposition~\ref{prop:analytic}) and the Peierls estimate for bad syndromes (Proposition~\ref{prop:rare}),
\[
 \tr[(1-G)\rho_\beta]\le M_k\,e^{-c_02^k},\qquad\beta_0\le\beta\le\bstar ,
\]
where $M_k$ is at most exponential in $k$.

\emph{What is used of the code.} Up to Section~\ref{sec:convergence} we use only the following. The code has one logical qubit, so that every $P_s$ has rank $2$. It has property (i) (Lemma~\ref{lem:fill}) and property (ii)$^*$ (Proposition~\ref{prop:removable}, whose parts we denote by (ii)$^*$(a) to (c)). The graph $\cG$ has bounded degree, any two of its elements have distance at most $4k+1$, and their number is at most exponential in $k$. Its vertices include the qubits of the coarser levels, which carry no bit. Tied bits belong to equal or joined elements, and a physical check is joined to its qubits. We include in each history the excitations at all coarser levels. Property (ii)$^*$ enters in three places.

\emph{Energy.} The excitations at the coarse levels have no energy of their own. But by (ii)$^*$(a) the record of $s$ has at most $C_*|s|=4|s|$ elements, and this gives the bound \eqref{eq:weight} on the weights,
\[
 |w(\Gamma)|\le e^{-\beta_0|\Gamma|/2} .
\]

\emph{Erasure.} The components of a history are connected in space, scale and imaginary time. By (ii)$^*$(b) each of them is itself a history, and it can be erased (Lemma~\ref{lem:erase}).

\emph{Components that are present in all slices.} In the proof of the factorization the Pauli operators of the smallest component $\Gamma_a$ are moved to a single slice. By (i) their product is a braiding phase, which measures the parity of the excitations at checks near $\Gamma_a$. If $\Gamma_a$ is present in all slices, its thermal excitations have to be removed from this slice. We use the correction in (ii)$^*$(c). Its support can be far in space from the excitations of $\Gamma_a$, but its distance from $\Gamma_a$ in $\cG$ is at most of order $|\Gamma_a|$, and this is sufficient.

\subsection{Slices}\label{sec:slices}

From here on we assume that $V_F=0$ unless $F$ is connected, as in Theorem~\ref{thm:decay}. Let $\beta=m\beta_1$ with an integer $m\ge1$ and $\beta_0\le\beta_1\le2\beta_0$. We call $\beta_1$ the length of a slice. The constant $\beta_0$ is chosen in Theorem~\ref{thm:expansion}. For $U\subseteq\Lambda$ let $V[U]=\sum_{F\subseteq U}V_F$ and $H[U]=H_0+V[U]$. For $R\subseteq\Lambda$ let $\sT(R)$ collect all processes in one slice in which $V$ touches exactly the qubits in $R$. By inclusion and exclusion,
\begin{equation}\label{eq:T}
 \sT(R)=\sum_{U\subseteq R}(-1)^{|R\setminus U|}e^{-\beta_1H[U]},\qquad\text{so that}\qquad e^{-\beta_1H}=\sum_{R\subseteq\Lambda}\sT(R).
\end{equation}
Let $P_s$ be the projection onto the syndrome $s$. It has rank $2$. Inserting $\sum_sP_s=1$ between the slices gives
\begin{equation}\label{eq:Z}
 \tfrac12\tr e^{-\beta H}=\sum_{(s_\tau,R_\tau)}w,\qquad w=\tfrac12\tr\prod_{\tau\in\ZZ_m}P_{s_\tau}\sT(R_\tau),
\end{equation}
where the sum is over all choices of an attainable syndrome $s_\tau$ and a set $R_\tau$ for every $\tau\in\ZZ_m$, and the product is ordered in $\tau$. For a set $R$ of qubits let $\mathcal N(R)$ be the set of checks that meet $R$. We have $|\mathcal N(R)|\le\nc|R|$.

We use the inclusion--exclusion formula of \cite[Eq.~(8.5)]{YLKR} to bound the cost of a slice. The proof is similar to that of \cite[Lemma~S20]{LMF}.

\begin{lemma}[Cost of a slice]\label{lem:slice}
Let $\normvol{V}{\kappa}\le1$ and $\kappa\ge(4\nc+4)\beta_0$. Then, for every syndrome $s$ and every $R\subseteq\Lambda$,
\[
 \norm{P_s\sT(R)}\le e^{-2\beta_0(|s|+|R|)} .
\]
\end{lemma}
\begin{proof}
Let $n_R=|\mathcal N(R)|$. Write $H_0=H_{\rm far}+n_R-S_R$, where $S_R$ is the sum of $S_c$ over $c\in\mathcal N(R)$ and $H_{\rm far}$ is the sum of $1-S_c$ over the other checks. $H_{\rm far}$ commutes with $S_R$ and with $V_F$ for $F\subseteq R$, and on the syndrome $s$ it equals $2|s\setminus\mathcal N(R)|\ge2(|s|-\nc|R|)$. Hence
\[
 \norm{P_s\sT(R)}\le e^{-2\beta_1(|s|-\nc|R|)}\,e^{-\beta_1n_R}\,\Bigl\|\sum_{U\subseteq R}(-1)^{|R\setminus U|}e^{\beta_1(S_R-V[U])}\Bigr\| .
\]
The expansion of the exponentials is a sum over words in the letters $S_c$ and $-V_F$. The alternating sum keeps exactly the words whose sets $F$ cover $R$. In such a word $\sum|F|\ge|R|$, so its norm is at most $e^{-\kappa|R|}$ times the product of $e^{\kappa|F|}\norm{V_F}$ over its letters $V_F$. The sum of the norms of all words is therefore at most
\[
 e^{-\kappa|R|}\exp\Bigl(\beta_1n_R+\beta_1\sum_{F\subseteq R}e^{\kappa|F|}\norm{V_F}\Bigr)\le e^{-\kappa|R|+\beta_1n_R+\beta_1|R|},
\]
since every nonempty $F\subseteq R$ contains a point of $R$. The factors $e^{\pm\beta_1n_R}$ cancel. The exponent that remains is $-2\beta_1|s|+(2\beta_1\nc+\beta_1-\kappa)|R|$, and $\beta_0\le\beta_1\le2\beta_0$ gives the claim.
\end{proof}

The temperature enters only through the number $m$ of slices.

\subsection{Histories and erasure}\label{sec:histories}

To a choice $(s_\tau,R_\tau)_{\tau}$ we assign its \emph{history} $\Gamma$. It is the union of the records of the $s_\tau$ and of the sets $R_\tau$, where every element is labeled by its time $\tau$. A history is thus a subset of a finite set $\mathcal V_m$ of bits. At every time $\tau\in\ZZ_m$ there is one bit for every check of every level, which tells whether it is excited, and one bit for every physical qubit, which tells whether it belongs to $R_\tau$. By Proposition~\ref{prop:removable}(a),
\begin{equation}\label{eq:size}
 |\Gamma|\le4\sum_\tau\bigl(|s_\tau|+|R_\tau|\bigr).
\end{equation}
Only those choices contribute for which $s_\tau$ and $s_{\tau+1}$ differ at most at checks that meet $R_\tau$ (Lemma~\ref{lem:local}),
\begin{equation}\label{eq:valid}
 s_\tau\setminus\mathcal N(R_\tau)=s_{\tau+1}\setminus\mathcal N(R_\tau)\qquad\text{for all }\tau\in\ZZ_m .
\end{equation}
We call a subset of $\mathcal V_m$ \emph{valid} if it is the history of a choice with \eqref{eq:valid}.

\begin{lemma}[Valid histories]\label{lem:local}
If a choice $(s_\tau,R_\tau)_\tau$ has $w\ne0$, then its history is valid. Every valid set is the history of exactly one choice.
\end{lemma}
\begin{proof}
If a check $c$ does not meet $R_\tau$, then $S_c$ commutes with $\sT(R_\tau)$. So $P_{s_\tau}\sT(R_\tau)P_{s_{\tau+1}}=0$ if $c$ belongs to exactly one of $s_\tau$ and $s_{\tau+1}$. This is the first claim. The second one holds because a history contains the sets $R_\tau$ and the excitations in $s_\tau$.
\end{proof}

We add imaginary time to the space--scale graph. Let $\cG_m$ be the graph whose vertices are the pairs of an element of $\cG$ and a time in $\ZZ_m$. Two pairs are joined if their times are equal or consecutive in $\ZZ_m$ and their elements are equal or joined in $\cG$. Every bit belongs to one vertex, and we regard $\mathcal V_m$ as a subset of the vertices of $\cG_m$. The qubits of the coarser levels carry no bit, but paths may pass through them. Distances between bits are distances in $\cG_m$. The degree of $\cG_m$, counting the vertex itself, is at most a constant $\mathfrak d$. By \eqref{eq:diameter}, for $m\le3\cdot2^k$ the distance between any two bits is at most $4k+1+\tfrac32\,2^k\le7\cdot2^k$.

\begin{definition}\label{def:component}
Two bits of $\mathcal V_m$ are \emph{tied} in each of the following cases.
\begin{itemize}
\item[(a)] They belong to the same time and are tied in the sense of Section~\ref{sec:erasure}.
\item[(b)] For some physical check $c$ and some time $\tau$, each of them is the bit of $c$ at the time $\tau$ or $\tau+1$ or the bit for membership in $R_\tau$ of a qubit of $c$.
\item[(c)] They are bits for membership in $R_\tau$, at the same time $\tau$, of two qubits whose positions have distance at most $R_0$.
\end{itemize}
A \emph{component} of a history $\Gamma$ is a maximal subset that is connected by ties within $\Gamma$. We write $\Gamma_a$, $a=1,2,\dots$, for the components.
\end{definition}

This adds imaginary time to the incidence graph of Section~\ref{sec:erasure}. Condition \eqref{eq:valid} joins excitations at consecutive times in the same way as a coarse-graining rule joins excitations at consecutive levels.

Tied bits are joined in $\cG_m$, by the choice \eqref{eq:r2} of $r_2$. So is a physical check with any qubit in it, at the same or at consecutive times.

\begin{lemma}[Erasure]\label{lem:erase}
Every union of components of a valid set is valid. Conversely, if $\Gamma'$ and $\Gamma''$ are valid, and no bit of $\Gamma'$ is equal or tied to a bit of $\Gamma''$, then $\Gamma'\cup\Gamma''$ is valid.
\end{lemma}
\begin{proof}
Let $\Gamma'$ be a union of components of the history $\Gamma$ of $(s_\tau,R_\tau)_\tau$, and let $R'_\tau$ be the part of $R_\tau$ in $\Gamma'$. By (a) the other bits of $\Gamma'$ at the time $\tau$ form a union of components of $\operatorname{rec}(s_\tau)$. By Proposition~\ref{prop:removable}(b) this is the record of an attainable syndrome $s'_\tau$, which consists of the physical excitations of $s_\tau$ in $\Gamma'$. To verify \eqref{eq:valid} let $c$ be a check that does not meet $R'_\tau$. If $c$ meets $R_\tau$ at a qubit $q$, then the bit of $q$ is not in $\Gamma'$. The bits of $c$ at the times $\tau$ and $\tau+1$ are tied to it by (b), so that $c$ belongs to neither of $s'_\tau$ and $s'_{\tau+1}$. If $c$ does not meet $R_\tau$, it belongs to both or to neither of $s_\tau$ and $s_{\tau+1}$. If it belongs to both, its two bits are tied by (b), and $\Gamma'$ contains both or neither of them.

For the converse, by the last statement of Proposition~\ref{prop:removable} the bits of $\Gamma'\cup\Gamma''$ at the time $\tau$, without the membership bits, are the record of $s'_\tau\cup s''_\tau$. A check that meets neither $R'_\tau$ nor $R''_\tau$ belongs to both or to neither of $s'_\tau$ and $s'_{\tau+1}$, and similarly for $s''_\tau$ and $s''_{\tau+1}$. So \eqref{eq:valid} holds for the union.
\end{proof}

By Lemma~\ref{lem:local} we may write $w(\Gamma)$ for the weight in \eqref{eq:Z}. Then $\tfrac12\tr e^{-\beta H}=\sum_\Gamma w(\Gamma)$, where the sum is over all valid $\Gamma\subseteq\mathcal V_m$. The empty set is valid and has weight $1$: its syndrome is $0$ at all times, and $\sT(\emptyset)=e^{-\beta_1H_0}$ equals $1$ there. Since the $P_s$ have rank $2$, Lemma~\ref{lem:slice} and \eqref{eq:size} give
\begin{equation}\label{eq:weight}
 |w(\Gamma)|\le\prod_\tau\norm{P_{s_\tau}\sT(R_\tau)}\le e^{-\beta_0|\Gamma|/2}.
\end{equation}

\subsection{Factorization}\label{sec:signs}

From here on $\Gamma$ is a valid history. For a component $\Gamma_a$ of $\Gamma$ let $R_{\tau,a}$ be the part of $R_\tau$ in $\Gamma_a$, and $s_{\tau,a}$ the set of physical excitations at time $\tau$ in $\Gamma_a$. Then $R_\tau=\bigcup_aR_{\tau,a}$ and $s_\tau=\bigcup_as_{\tau,a}$ are disjoint unions. By Lemma~\ref{lem:erase}, each $\Gamma_a$ is itself a history, and $s_{\tau,a}$ is attainable. Following \cite[Sec.~6.5.1]{YLKR}, we expand the weight in Pauli operators that belong to single components. The coefficients are products of numbers that belong to single components, and one trace contains all interaction between them.

\begin{lemma}[Pauli operators of a history]\label{lem:words}
To every valid history $\Gamma_a$ that consists of one component one can assign a finite set $\mathcal X(\Gamma_a)$ of families $\xi_a=(\sigma_{\tau,a})_\tau$ of Pauli operators $\sigma_{\tau,a}$ on $R_{\tau,a}$ with
\begin{equation}\label{eq:shift}
 \partial_1\sigma_{\tau,a}=s_{\tau,a}+s_{\tau+1,a},
\end{equation}
and numbers $\mathsf c_a(\xi_a)$, such that for every valid $\Gamma$ with components $\Gamma_a$
\begin{equation}\label{eq:words}
 w(\Gamma)=\sum_\xi\Bigl(\prod_a\mathsf c_a(\xi_a)\Bigr)\,\varphi(\Gamma,\xi),\qquad
 \varphi(\Gamma,\xi)=\tfrac12\tr\Bigl(P_{s_0}\prod_{\tau\in\ZZ_m}\sigma_\tau\Bigr),\qquad\sigma_\tau=\prod_a\sigma_{\tau,a},
\end{equation}
where the sum is over all $\xi=(\xi_a)_a$ with $\xi_a\in\mathcal X(\Gamma_a)$.
\end{lemma}
\begin{proof}
Fix $\tau$ and drop it from the notation. Points of different $R_a$ are not tied, so their positions have distance larger than $R_0$. If $F\subseteq R$ and $V_F\ne0$, then $F$ is connected and therefore lies in one $R_a$. By case (b) of Definition~\ref{def:component} a check that meets $R_a$ and $R_{a'}$ would tie them, so the sets $\mathcal N(R_a)$ are disjoint. Therefore, for $U=\bigcup_aU_a$ with $U_a\subseteq R_a$,
\[
 e^{-\beta_1H[U]}=e^{-\beta_1H_{\rm far}}\prod_a\exp\Bigl(-\beta_1\sum_{c\in\mathcal N(R_a)}(1-S_c)-\beta_1V[U_a]\Bigr),
\]
and the factors commute. Summing over $U$ with signs gives $\sT(R)=e^{-\beta_1H_{\rm far}}\prod_a\Theta_a$, where $\Theta_a$ is the alternating sum over $U_a$ of the factor for $\Gamma_a$. The operator $\Theta_a$ is a linear combination of products $\sigma\varpi$, where $\sigma$ is a Pauli operator on $R_a$ and $\varpi$ is a polynomial in the checks $S_c$ with $c\in\mathcal N(R_a)$. We fix one such decomposition for every set $R_a$. Operators $\sigma$ and $\varpi$ of different components commute, because the sets $R_a$ are disjoint and so are the sets $\mathcal N(R_a)$. All $\varpi$ can therefore be moved next to $P_{s_{\tau+1}}$, where they are numbers. The number for $\Gamma_a$ depends only on $s_{\tau+1}\cap\mathcal N(R_a)$, and these excitations belong to $\Gamma_a$, because by (b) they are tied to points of $R_a$. Next to $P_{s_\tau}$ the operator $e^{-\beta_1H_{\rm far}}$ is the number $\exp(-2\beta_1\,|s_\tau\setminus\mathcal N(R_\tau)|)$. The excitations of $s_{\tau}$ in $\mathcal N(R_a)$ belong to $\Gamma_a$ for the same reason, so this number is the product over $a$ of $\exp(-2\beta_1\,|s_{\tau,a}\setminus\mathcal N(R_{\tau,a})|)$. Finally $P_{s_\tau}\sigma P_{s_{\tau+1}}$ vanishes unless $\partial_1\sigma=s_\tau+s_{\tau+1}$. For $\sigma=\prod_a\sigma_a$ this is \eqref{eq:shift}. On $\mathcal N(R_a)$ only $\partial_1\sigma_a$ can be nonzero, and all excitations of $s_\tau$ and $s_{\tau+1}$ there belong to $\Gamma_a$. A check outside $\mathcal N(R_\tau)$ is violated at both times or at neither, by \eqref{eq:valid}. If it is violated, its two bits are tied and belong to the same component, so they cancel on the right of \eqref{eq:shift}. Collecting the numbers for all times defines $\mathsf c_a$, and the remaining trace is $\varphi$, because $P_{s_\tau}\sigma_\tau=\sigma_\tau P_{s_{\tau+1}}$.
\end{proof}

The factor $\varphi$ is a phase or zero. Indeed, by \eqref{eq:shift} the product of all $\sigma_{\tau,a}$ has trivial syndrome. On the range of $P_{s_0}$ it is therefore a phase times a logical Pauli operator, and $\frac12$ of the trace of a logical Pauli operator on this range is $1$ or $0$. The next constant sets how far the phase of a component can reach, relative to its size. Let
\begin{equation}\label{eq:f}
 f=\max\{7,\,4r_0+1\}.
\end{equation}
For components $\Gamma_a,\Gamma_{a'}$ let $\operatorname{dist}(\Gamma_a,\Gamma_{a'})$ be their distance in $\cG_m$.

We adapt the erasure argument of \cite[Secs.~6.5.3 and~6.5.4]{YLKR}. The key point is to localize the sign produced by erasing a component, as in \cite[Lemma~7.4]{DLV} and \cite[Lemma~S30]{LMF}. Here the distance is measured in the space--scale graph, and the last step uses property (ii)$^*$.

\begin{lemma}[Erasing a small component]\label{lem:delete}
Let $\Gamma$ be valid, $\xi$ as in Lemma~\ref{lem:words}, and $\Gamma_a$ a component of $\Gamma$ with $|\Gamma_a|<2^k$. Then
\[
 \varphi(\Gamma,\xi)=\theta\,\varphi(\Gamma\setminus\Gamma_a,\xi),
\]
where $\xi$ is restricted to the components of $\Gamma\setminus\Gamma_a$ on the right. The phase $\theta$ depends only on $\Gamma_a$ and $\xi_a$, and on the components $\Gamma_{a'}$ with $\operatorname{dist}(\Gamma_a,\Gamma_{a'})\le f|\Gamma_a|$ and their $\xi_{a'}$.
\end{lemma}
\begin{proof}
\step{The cut.} Since $\Gamma_a$ is connected by ties, the times at which $\Gamma_a$ has bits form an interval of $\ZZ_m$ with at most $|\Gamma_a|$ elements. If it is not all of $\ZZ_m$, let $\tau_0$ be the first time after it. Otherwise $|\Gamma_a|\ge m$, and we take $\tau_0=0$. The identity $P_{s_\tau}\sigma_\tau=\sigma_\tau P_{s_{\tau+1}}$ and cyclicity of the trace allow us to start the product in \eqref{eq:words} at $\tau_0$, with $P_{s_{\tau_0}}$ in front.

\step{Collecting $\Gamma_a$.} We move the operators $\sigma_{\tau,a}$ to the right end of the product, starting with the last one. In the first case they pass only operators $\sigma_{\tau',a'}$ with $\tau'$ in the interval of $\Gamma_a$. So $\tau$ and $\tau'$ differ by less than $|\Gamma_a|$ steps, and in the second case by at most $m\le|\Gamma_a|$ steps. Each exchange gives a sign, which is $1$ unless $R_{\tau,a}$ and $R_{\tau',a'}$ have a common qubit. In that case $\operatorname{dist}(\Gamma_a,\Gamma_{a'})\le|\Gamma_a|$. After this step the product ends with $O_a=\prod_\tau\sigma_{\tau,a}$.

\step{$O_a$ is a product of nearby checks.} By \eqref{eq:shift}, $\partial_1 O_a=\sum_\tau(s_{\tau,a}+s_{\tau+1,a})=0$. The operator $O_a$ acts on qubits in $\bigcup_\tau R_{\tau,a}$, and there are at most $|\Gamma_a|<2^k$ of them. By property (i) (Lemma~\ref{lem:fill}), $O_a$ is a phase times $\prod_{c\in y}S_c$, where every $c\in y$ has distance at most $4r_0\lceil\log_2(|\Gamma_a|+1)\rceil\le4r_0|\Gamma_a|$ in $\cG$ from a qubit of $\Gamma_a$. We fix one such phase and one such $y$ for every operator $O_a$, so they depend only on $\xi_a$. By cyclicity the product of checks acts next to $P_{s_{\tau_0}}$, where it equals $(-1)^{|y\cap s_{\tau_0}|}$. An excitation of a component $\Gamma_{a'}$ in $y\cap s_{\tau_0}$ implies $\operatorname{dist}(\Gamma_a,\Gamma_{a'})\le(4r_0+1)|\Gamma_a|$, since $\tau_0$ is at most $|\Gamma_a|$ steps from every time of $\Gamma_a$.

\step{Removing the excitations of $\Gamma_a$ at the cut.} In the first case $s_{\tau_0,a}=\emptyset$, so $s_{\tau_0}$ is also the syndrome of $\Gamma\setminus\Gamma_a$, and what remains is $\varphi(\Gamma\setminus\Gamma_a,\xi)$. In the second case let $C'$ be the Pauli correction of the attainable syndrome $s_{\tau_0,a}$. Then $P_{s_{\tau_0}}=C'P_{s'}C'^{-1}$ with $s'=s_{\tau_0}+s_{\tau_0,a}$. Moving $C'$ around the trace, past the operators of all other components, gives a sign for every $\sigma_{\tau',a'}$ that meets the support of $C'$. By property (ii)$^*$, Proposition~\ref{prop:removable}(c), the qubits in this support have distance at most $|\Gamma_a|$ in $\cG$ from elements of $\Gamma_a$ at the time $\tau_0$. Since times differ by at most $m\le|\Gamma_a|$, such a $\Gamma_{a'}$ has $\operatorname{dist}(\Gamma_a,\Gamma_{a'})\le2|\Gamma_a|$. What remains is again $\varphi(\Gamma\setminus\Gamma_a,\xi)$.
\end{proof}

\textbf{Linking numbers.} The factor $\varphi$ has a homological meaning. Consider families $z=(s_\tau,\sigma_\tau)_{\tau\in\ZZ_m}$ of attainable syndromes and Pauli operators with $\partial_1\sigma_\tau=s_\tau+s_{\tau+1}$. They are the one-dimensional cycles with attainable $s_\tau$ in the product of the complex \eqref{eq:sk-complex} with the circle $\ZZ_m$. By \eqref{eq:shift} every component of $\Gamma$ together with $\xi_a$ is such a cycle. Let $\varphi(z)=\frac12\tr(P_{s_0}\sigma_0\sigma_1\cdots\sigma_{m-1})$. Then $\varphi(\Gamma,\xi)=\varphi(z)$ for the sum $z$ of the cycles of all components. A \emph{filling} of $z$ consists of Pauli operators $F_\tau$ and sets $y_\tau$ of checks with $\partial_1 F_\tau=s_\tau$ and $\partial_2y_\tau=\sigma_\tau+F_\tau+F_{\tau+1}$ modulo phases. For a cycle $z'=(s'_\tau,\sigma'_\tau)_\tau$ let
\begin{equation}\label{eq:lk}
 \operatorname{lk}(z,z')=\sum_\tau\bigl(\langle F_\tau,\sigma'_\tau\rangle+|y_\tau\cap s'_{\tau+1}|\bigr)\bmod2 ,
\end{equation}
where $\langle F,\sigma\rangle$ is the symplectic form \eqref{eq:sk-symp}, which is $1$ if $F$ and $\sigma$ anticommute, and $0$ otherwise. This is the parity of the number of intersections of $z'$ with the filling. For the next lemma we note that an operator $E$ anticommutes with $\partial_2y$ if and only if it anticommutes with an odd number of the checks in $y$. So the two boundary maps are the transposes of each other with respect to the symplectic form,
\begin{equation}\label{eq:sk-dual}
 \langle\partial_2y,E\rangle=|y\cap\partial_1E|\bmod2 .
\end{equation}

\begin{lemma}[Linking number]\label{lem:linking}
Let $z$ and $z'$ be cycles for which $\prod_\tau\sigma_\tau$ and $\prod_\tau\sigma'_\tau$ are products of checks, up to phases. Then $\operatorname{lk}(z,z')$ does not depend on the filling of $z$. If in addition $\sigma_\tau$ and $\sigma'_\tau$ commute for every $\tau$, then
\[
 \varphi(z+z')=(-1)^{\operatorname{lk}(z,z')}\,\varphi(z)\,\varphi(z') ,
\]
where $z+z'$ has the syndromes $s_\tau+s'_\tau$ and the operators $\sigma_\tau\sigma'_\tau$.
\end{lemma}
\begin{proof}
\step{Independence.} The difference of two fillings consists of closed $\bar F_\tau$ and of $\bar y_\tau$ with $\partial_2\bar y_\tau=\bar F_\tau+\bar F_{\tau+1}$. Let $Y_\tau=\sum_{\tau'=0}^{\tau-1}\bar y_{\tau'}$ for $0\le\tau\le m$. Then $\bar F_\tau=\bar F_0+\partial_2Y_\tau$ for $0\le\tau<m$, and $\partial_2Y_m=0$. The closed operator $\bar F_0$ commutes with $\prod_\tau\sigma'_\tau$, and by \eqref{eq:sk-dual} $\langle\partial_2Y_\tau,\sigma'_\tau\rangle$ is the parity of $|Y_\tau\cap(s'_\tau+s'_{\tau+1})|$. So the difference of the linking numbers is the parity of
\[
 \sum_{\tau=0}^{m-1}\bigl(|Y_\tau\cap s'_\tau|+|Y_\tau\cap s'_{\tau+1}|+|\bar y_\tau\cap s'_{\tau+1}|\bigr)\equiv\sum_{\tau=0}^{m-1}\bigl(|Y_\tau\cap s'_\tau|+|Y_{\tau+1}\cap s'_{\tau+1}|\bigr)\equiv|Y_m\cap s'_0| .
\]
This is even, because $Y_m$ is a metacheck and $s'_0$ is attainable.

\step{The sign.} Let $\prod_\tau\sigma_\tau=\theta\,\partial_2y$ and $\prod_\tau\sigma'_\tau=\theta'\,\partial_2y'$ with phases $\theta,\theta'$. We use the filling in which $\partial_1 F_0=s_0$, $F_{\tau+1}=F_\tau+\sigma_\tau$ for $\tau<m-1$, $y_{m-1}=y$, and all other $y_\tau$ are empty. Since $\langle F_0,\partial_2y'\rangle$ is the parity of $|y'\cap s_0|$, we obtain
\[
 \operatorname{lk}(z,z')\equiv|y'\cap s_0|+|y\cap s'_0|+p,\qquad p=\sum_{\tau'<\tau}\langle\sigma_{\tau'},\sigma'_\tau\rangle .
\]
On the other hand, $\prod_\tau\sigma_\tau\sigma'_\tau$ is equal to $\prod_\tau\sigma_\tau\prod_\tau\sigma'_\tau$ times the sign $(-1)^{p'}$ with $p'=\sum_{\tau'>\tau}\langle\sigma_{\tau'},\sigma'_\tau\rangle$. We have $p+p'\equiv0$, since $\sigma_\tau$ and $\sigma'_\tau$ commute and the two products of checks commute. On the range of $P_{s_0+s'_0}$ the operator $\partial_2y$ is $(-1)^{|y\cap s_0|+|y\cap s'_0|}$, and similarly for $y'$. Since $\varphi(z)=\theta(-1)^{|y\cap s_0|}$ and $\varphi(z')=\theta'(-1)^{|y'\cap s'_0|}$, the claim follows.
\end{proof}

For a component with fewer than $2^k$ bits the assumption on the product holds by Lemma~\ref{lem:fill}. In the proof of Lemma~\ref{lem:delete} the filling consists of the operators $F_\tau=C'\prod_{\tau'}\sigma_{\tau',a}$, where $\tau'$ runs from $\tau_0$ to the time before $\tau$, and of the set $y$ at the last time before $\tau_0$. Here $C'=1$ if $\Gamma_a$ is not present in all slices. The filling lies at a distance of at most $f|\Gamma_a|$ from $\Gamma_a$. Operators of different components commute at equal times, since they act on disjoint sets, and by the lemma $\operatorname{lk}$ is then symmetric. Hence two components $\Gamma_a,\Gamma_{a'}$ of this size have linking number $0$ if $\operatorname{dist}(\Gamma_a,\Gamma_{a'})>f\min(|\Gamma_a|,|\Gamma_{a'}|)$. The proof of the main theorems uses only Lemma~\ref{lem:delete}. Lemma~\ref{lem:linking} explains its meaning, and it has not been formalized.

As in \cite[Eq.~(4.9)]{YLKR}, we call two components $\Gamma_a\ne\Gamma_{a'}$ of a history \emph{neighbors} if $\operatorname{dist}(\Gamma_a,\Gamma_{a'})\le f\min(|\Gamma_a|,|\Gamma_{a'}|)$. This is necessary for a nonzero linking number, but not sufficient. A \emph{cluster} of $\Gamma$ is the union of a maximal family of components that is connected by this relation. A cluster is valid by Lemma~\ref{lem:erase}. For $m\le3\cdot2^k$ any two bits have distance at most $f2^k$, so all components of size at least $2^k$ belong to one cluster.

We erase components in order of increasing size. Yin et al.\ group all large components together by definition \cite[Eq.~(4.12)]{YLKR}. Here the bound $m\le3\cdot2^k$ already makes them neighbors.

\begin{proposition}[Factorization]\label{prop:factor}
Let $m\le3\cdot2^k$. If $Q_1,\dots,Q_r$ are the clusters of a valid $\Gamma$, then $w(\Gamma)=\prod_jw(Q_j)$.
\end{proposition}
\begin{proof}
By \eqref{eq:words} it suffices to prove $\varphi(\Gamma,\xi)=\prod_j\varphi(Q_j,\xi)$ for every $\xi$, because the numbers $\mathsf c_a$ and the choices of $\xi_a$ are independent for different components. We prove this more generally for every union $\Gamma'$ of components of $\Gamma$, with $Q_j\cap\Gamma'$ in place of $Q_j$, by induction on the number of components. Let $\Gamma_a$ be a component of $\Gamma'$ of smallest size, and let $Q$ be the cluster of $\Gamma$ that contains it. If $|\Gamma_a|\ge2^k$, then all components of $\Gamma'$ have size at least $2^k$ and lie in $Q$, and there is nothing to prove. Otherwise every component $\Gamma_{a'}$ of $\Gamma'$ with $\operatorname{dist}(\Gamma_a,\Gamma_{a'})\le f|\Gamma_a|$ is a neighbor of $\Gamma_a$, because $|\Gamma_a|\le|\Gamma_{a'}|$, and hence lies in $Q$. So the phase $\theta$ in Lemma~\ref{lem:delete} is the same for $\Gamma'$ and for $Q\cap\Gamma'$:
\[
 \varphi(\Gamma',\xi)=\theta\,\varphi(\Gamma'\setminus\Gamma_a,\xi),\qquad \varphi(Q\cap\Gamma',\xi)=\theta\,\varphi((Q\cap\Gamma')\setminus\Gamma_a,\xi).
\]
The induction hypothesis for $\Gamma'\setminus\Gamma_a$ gives the claim.
\end{proof}

\subsection{Convergence}\label{sec:convergence}

We use the counting argument of \cite[Lemma~5.3]{YLKR} on the graph of bits in space, scale and imaginary time. The constant $K$ is chosen so that at most $K^n$ clusters of size $n$ contain a given bit.

\begin{theorem}[Expansion with constants independent of temperature]\label{thm:expansion}
Let $K=(2\mathfrak d)^{4(f+1)}$, $\beta_0=4+2\log(5K)$, $\kappa\ge(4\nc+4)\beta_0$ and $\normvol{V}{\kappa}\le1$. For $\beta_0\le\beta_1\le2\beta_0$ and $m\le3\cdot2^k$ the polynomial
\[
 \Xi_m(z)=\sum_{\Gamma\text{ valid}}w(\Gamma)z^{|\Gamma|},\qquad \Xi_m(1)=\tfrac12\tr e^{-m\beta_1H},
\]
has no zeros in $|z|\le2$. Its logarithm $\log\Xi_m(z)=\sum_{i\ge1}a_iz^i$ satisfies $|a_i|\le|\mathcal V_m|\,2^{-i}$. For every bit $v\in\mathcal V_m$,
\begin{equation}\label{eq:marked}
 \Bigl|\frac{\sum_{\Gamma\ni v}w(\Gamma)}{\Xi_m(1)}\Bigr|\le e^{-n},\qquad n=\min\{|\Gamma|:\Gamma\text{ valid},\ v\in\Gamma\},
\end{equation}
where $n=\infty$ if there is no such $\Gamma$.
\end{theorem}
\begin{proof}
\step{A polymer model.} A \emph{polymer} is a valid set $Q$ that consists of a single cluster. Two polymers $Q,Q'$ are \emph{compatible} if no bit of $Q$ is equal or tied to a bit of $Q'$ and no component of $Q$ is a neighbor of a component of $Q'$. By Lemma~\ref{lem:erase} the valid sets correspond to the sets of pairwise compatible polymers, and by Proposition~\ref{prop:factor} the weight of a valid set is the product of the weights of its polymers. So $\Xi_m(z)$ is the partition function of a polymer model with activities $w(Q)z^{|Q|}$. By \eqref{eq:weight} and the choice of $\beta_0$,
\begin{equation}\label{eq:activity}
 |w(Q)|\le e^{-\beta_0|Q|/2}=(5e^2K)^{-|Q|}.
\end{equation}

\step{Counting.} We claim that, for every polymer $Q_0$ and every $n\ge1$, at most $|Q_0|K^n$ polymers $Q$ with $|Q|=n$ are incompatible with $Q_0$, and that at most $K^n$ polymers of size $n$ contain a given bit. The components of $Q$ are connected by a tree whose edges are pairs of neighbors. Two neighbors $\Gamma_a$ and $\Gamma_{a'}$ are joined by a path of length at most $f\min(|\Gamma_a|,|\Gamma_{a'}|)$ in $\cG_m$. Assigning every edge of the tree to the component further from a root shows that these paths have total length at most $fn$. A component is connected in $\cG_m$ because tied bits are joined. Hence $Q$ lies in a connected set of at most $(f+1)n$ vertices. If $Q$ is incompatible with $Q_0$, then a path of length at most $fn$ joins $Q$ to a bit $v_0$ of $Q_0$, and $Q$ lies in a connected set $Y\ni v_0$ with at most $(2f+1)n$ vertices. A connected set of at most $j$ vertices that contains $v_0$ is visited by a walk of $2j$ steps from $v_0$, where a step may stay in place, so there are at most $\mathfrak d^{2j}$ such sets. Each has at most $2^{j}$ subsets. With $j=(2f+1)n$ the number of $Q$ is at most $(2\mathfrak d^2)^{(2f+1)n}\le K^n$ for every $v_0$. The second claim follows in the same way.

\step{Convergence.} For $|z|\le2$ and every polymer $Q_0$, \eqref{eq:activity} and the counting bound give
\begin{equation}\label{eq:KP}
 \sum_{Q\text{ incompatible with }Q_0}|w(Q)z^{|Q|}|\,e^{|Q|}\le|Q_0|\sum_{n\ge1}K^n\Bigl(\frac{2e}{5e^2K}\Bigr)^n=|Q_0|\sum_{n\ge1}\Bigl(\frac{2}{5e}\Bigr)^n\le\frac{|Q_0|}{4}.
\end{equation}
This is the criterion of Koteck\'y and Preiss \cite{KP} with the function $|Q|$. It implies that $\Xi_m(z)\ne0$ and that $\log\Xi_m(z)$ is the sum of a series whose absolute value is at most $\sum_Q|w(Q)z^{|Q|}|e^{|Q|}\le\frac14|\mathcal V_m|$. Cauchy's estimate on the circle $|z|=2$ gives the bound on $a_i$. The criterion also implies that removing from the model all polymers incompatible with a given $Q$ changes the logarithm of the partition function by at most $|Q|$.

\step{A marked bit.} A valid $\Gamma\ni v$ has exactly one polymer $Q\ni v$, and the others are compatible with $Q$. The ratio in \eqref{eq:marked} is therefore at most $\sum_{Q\ni v}|w(Q)|e^{|Q|}$. Each such $Q$ is valid and contains $v$, so $|Q|\ge n$, and the sum is at most $\sum_{j\ge n}K^j(5eK)^{-j}=\sum_{j\ge n}(5e)^{-j}\le e^{-n}$.
\end{proof}

No constant in the theorem depends on $m$, that is, on the temperature. The bound $m\le3\cdot2^k$ is needed in Proposition~\ref{prop:factor}. Up to Section~\ref{sec:storage} $\beta_0$ is the constant of the theorem, and
\begin{equation}\label{eq:kappa}
 \kappa=\max\{(4\nc+4)\beta_0,\ R_0+1+\log4\}.
\end{equation}
The second entry bounds the velocity \eqref{eq:velocity} of propagation. A set of qubits with pairwise distances at most $R_0$ has at most $n_0$ elements, where $n_0$ bounds the number of qubits in a ball of radius $R_0$. So a perturbation of range $R_0$ and strength $J$ satisfies $\normvol{V}{\kappa}\le e^{\kappa n_0}J$, and Theorem~\ref{thm:main} follows from Theorem~\ref{thm:decay} with
\begin{equation}\label{eq:epsilon}
 \varepsilon=e^{-\kappa n_0}.
\end{equation}
Up to Section~\ref{sec:storage} we assume $\normvol{V}{\kappa}\le1$.

We put
\begin{equation}\label{eq:bstar}
 \bstar=\beta_02^k .
\end{equation}
For $m\le3\cdot2^k$ we have $|\mathcal V_m|\le M_k=C_1C_2^k$ with constants $C_1,C_2\ge1$ that do not depend on $k$, because the number of elements is at most exponential in $k$. Moreover, $\norm V\le N$ since $\normvol{V}{\kappa}\le1$, and $\norm{H_0}$ is at most twice the number of checks. We choose $C_1$ and $C_2$ so large that $M_k$ also bounds $N$ and $\norm H$. A factor $M_k$, or any fixed power of it, is harmless next to $e^{-c2^k}$ for large $k$.

\subsection{Bad syndromes are rare}

An excitation at level $\ell_0$ requires at least $c_02^k$ physical excitations by \eqref{eq:bad}. This allows us to apply \eqref{eq:marked} to a single bit of the record.

\begin{proposition}[Bad syndromes are rare]\label{prop:rare}
For $\beta_0\le\beta\le\bstar$,
\[
 \tr[(1-G)\rho_\beta]\le M_k\,e^{-c_02^k}.
\]
\end{proposition}
\begin{proof}
Write $\beta=m\beta_1$ with an integer $m\le2^k$ and $\beta_0\le\beta_1\le2\beta_0$, for example with $m=\lfloor\beta/\beta_0\rfloor$. The record of a bad syndrome contains an excitation $v$ of level $\ell_0$. There are at most $M_k$ possibilities for $v$. Let $P^{(v)}$ be the sum of $P_s$ over all $s$ whose record contains $v$. Then $1-G\le\sum_vP^{(v)}$, and by \eqref{eq:Z}
\[
 \tr[P^{(v)}\rho_\beta]=\frac{\sum_{\Gamma\ni v}w(\Gamma)}{\Xi_m(1)},
\]
where $v$ also denotes the corresponding bit at time $\tau=0$. By \eqref{eq:bad}, every valid $\Gamma$ that contains this bit has $|\Gamma|\ge|s_0|\ge c_02^k$, and \eqref{eq:marked} bounds each term by $e^{-c_02^k}$.
\end{proof}

\subsection{Analyticity of the free energy}\label{sec:analytic}

As in \cite[Thm.~11.1]{YLKR}, the expansion implies that the free energy is analytic. As noted there, the proof does not use that $V$ is Hermitian. It does not use that $\beta$ is real either. Let $V_1,\dots,V_n$ be interactions as in Theorem~\ref{thm:decay} with $\normvol{V_i}{\kappa}\le1$. Their number $n$ is fixed, and they may depend on $k$ in an arbitrary way. For $h\in\CC^n$ let $V(h)=\sum_ih_iV_i$ and
\begin{equation}\label{eq:free}
 f_k(\beta,h)=-\frac1{\beta N}\log\tr e^{-\beta(H_0+V(h))}.
\end{equation}
If $h$ is not real, then $V(h)$ is in general not Hermitian. Let $\mathcal P=\{h\in\CC^n:\sum_i|h_i|<1+1/\beta_0\}$ and
\[
 \mathcal D=\bigl\{\beta\in\CC:\ \operatorname{Re}\beta>\beta_0-1,\ |\operatorname{Im}\beta|<\beta_0^{-1/2}\operatorname{Re}\beta\bigr\},\qquad
 \mathcal D_k=\{\beta\in\mathcal D:\ \operatorname{Re}\beta<2\bstar\}.
\]
Thus $\mathcal D$ is a neighborhood of the half-line $\beta\ge\beta_0$, and its width grows in proportion to $\beta$. The set $\mathcal P$ contains all real $h$ with $\sum_i|h_i|\le1$ in its interior.

\begin{proposition}[Analyticity]\label{prop:analytic}
For every $k$ the function $f_k$ extends from real to complex arguments as an analytic function on $\mathcal D_k\times\mathcal P$, and $|f_k|\le(1+\nc)/\beta_0$ there. Every sequence $k\to\infty$ has a subsequence along which $f_k$ converges to an analytic function on $\mathcal D\times\mathcal P$, locally uniformly and with all derivatives. If $f_k(\beta,h)$ converges for all real $\beta>\beta_0$ and all real $h\in\mathcal P$, then the whole sequence converges in this sense.
\end{proposition}
\begin{proof}
\step{Slices.} Let $\beta\in\mathcal D_k$ and $h\in\mathcal P$, so that $\normvol{V(h)}{\kappa}\le1+1/\beta_0$. Let $m$ be the integer part of $\operatorname{Re}\beta/(\beta_0-1)$, and $\beta_1=\beta/m$. We have $\beta_0\ge4$. Hence $1\le m\le3\cdot2^k$ and
\[
 \operatorname{Re}\beta_1\ge\beta_0-1,\qquad |\beta_1|\le2(\beta_0-1)(1+1/\beta_0)^{1/2}\le2\beta_0-1 .
\]
We use \eqref{eq:T} and \eqref{eq:Z} with this $\beta_1$ and with $V(h)$. The proof of Lemma~\ref{lem:slice} estimates $V$ only by the norms $\norm{V_F}$. In the first two factors of its bound $\beta_1$ is now replaced by $\operatorname{Re}\beta_1$, and in the sum over words by $|\beta_1|$. Since $n_R\le\nc|R|$, the exponent is at most
\[
 -2\operatorname{Re}\beta_1\,|s|+\bigl((\operatorname{Re}\beta_1+|\beta_1|)\nc+(1+1/\beta_0)|\beta_1|-\kappa\bigr)|R|\le-2(\beta_0-1)(|s|+|R|),
\]
because $\operatorname{Re}\beta_1\le2(\beta_0-1)$ and $\kappa\ge(4\nc+4)\beta_0$. As $\frac12<\log2$, the bound \eqref{eq:weight} is replaced by
\begin{equation}\label{eq:complexweight}
 |w(\Gamma)|\le e^{-(\beta_0-1)|\Gamma|/2}\le2^{|\Gamma|}\,e^{-\beta_0|\Gamma|/2}.
\end{equation}

\step{Factorization.} The remaining steps up to Proposition~\ref{prop:factor} are algebraic and hold without change. Validity and ties do not depend on $\beta_1$ or $V$. Lemmas~\ref{lem:local} and~\ref{lem:words} use only that $V_F$ acts on $F$ and vanishes unless $F$ is connected. Lemma~\ref{lem:delete} concerns only Pauli operators.

\step{Convergence.} The factor $2^{|\Gamma|}$ in \eqref{eq:complexweight} is the factor $|z|^{|\Gamma|}$ with $|z|=2$ in \eqref{eq:KP}. So \eqref{eq:KP} holds for the present weights at $z=1$. Hence $\Xi_m(1)\ne0$, and $\log\Xi_m(1)$, defined by the convergent series, is at most $\sum_Q|w(Q)|e^{|Q|}$ in absolute value. Every polymer contains a point of some $R_\tau$ or an excitation of some $s_\tau$, because the record of the empty syndrome is empty. There are at most $m(1+\nc)N$ such bits, and the polymers that contain a given one contribute at most $\frac14$. Therefore $|\log\Xi_m(1)|\le\frac14m(1+\nc)N$.

\step{Continuation.} The function $\tr e^{-\beta(H_0+V(h))}=2\,\Xi_m(1)$ is entire in $(\beta,h)$ and has no zeros in the convex set $\mathcal D_k\times\mathcal P$. So it has a unique analytic logarithm there that is real for $h=0$ and real $\beta$. This logarithm is real at all real points, since the trace is positive there, and with it \eqref{eq:free} defines the extension of $f_k$. It is equal to $\log2+\log\Xi_m(1)$. Indeed, for fixed $m$ both are continuous on a convex set that is symmetric under complex conjugation, they differ by a multiple of $2\pi i$, and both are real for $h=0$ and real $\beta$. With $m\le|\beta|/(\beta_0-1)$, $N\ge2$ and $\beta_0\ge4$ we obtain
\[
 |f_k|\le\frac{\log2}{|\beta|N}+\frac{m(1+\nc)}{4|\beta|}\le\frac{1+\nc}{\beta_0}.
\]

\step{Limits.} The regions $\mathcal D_k$ increase to $\mathcal D$. By the uniform bound, Montel's theorem and a diagonal sequence give the subsequence. Two limits that agree at all real points with $\beta>\beta_0$ agree on $\mathcal D\times\mathcal P$, and this gives the last claim.
\end{proof}

Hence no limit of the free energy densities has a singularity at real $\beta\ge\beta_0$ and real $h\in\mathcal P$, and weak perturbations do not cause a phase transition in this region. The proposition does not say whether there is a memory. The properties that distinguish this region from high temperatures are the subject of Section~\ref{sec:phase}. On compact subsets of $\mathcal D\times\mathcal P$ the derivatives of $f_k$ of every order, such as the energy density and the specific heat, are bounded uniformly in $k$ for large $k$. We do not claim that the limit exists, since the codes are not translation invariant and the $V_i$ may depend on $k$. In the variable $T=1/\beta$ the region $\mathcal D$ lies in a sector with vertex $T=0$, and we claim no analyticity in $T$ at $T=0$.

\textbf{The ground state energy.} Let $h\in\mathcal P$ be real. Then $e^{-\bstar E_1}\le\tr e^{-\bstar H}\le2^Ne^{-\bstar E_1}$, that is,
\[
 0\le\frac{E_1}N-f_k(\bstar,h)\le\frac{\log2}{\bstar}.
\]
The functions $f_k(\bstar,\cdot\,)$ are analytic on $\mathcal P$ and bounded uniformly in $k$. So every sequence $k\to\infty$ has a subsequence along which $E_1/N$ converges for all real $h\in\mathcal P$, and the limit extends to an analytic function on $\mathcal P$. For finite $k$ the function $E_1$ itself need not be analytic, because the two lowest eigenvalues can cross. For example, if $V(h)=h\,e^{-\kappa|F|}L$ with a logical Pauli operator $L$ supported on a connected set $F$, then $E_1=-|h|e^{-\kappa|F|}$. We make no statement about the eigenvalues of $H$ for complex $h$, since the proof of Theorem~\ref{thm:two} uses that the Gibbs weights are nonnegative.

The argument does not cover the perturbations of Section~\ref{sec:diameter}. We have no convergent expansion for them, and the proof there uses that $V$ is Hermitian. The results of this subsection have not been formalized in Lean.

\section{Stability of the ground states}\label{sec:equilibrium}

\subsection{Section outline}

At the temperature $1/\bstar$ thermal excitations are exponentially rare, and what remains are two nearly degenerate states that are dressed by virtual fluctuations. In this section we show that the ground state subspace and the spectral gap are stable. We determine the low-energy spectrum of $H$ from the convergent expansion of Section~\ref{sec:clusters}, and with Lemma~\ref{lem:ball} on protected balls we show that single-qubit operators cannot distinguish the two lowest eigenstates.

\emph{Spectrum.} We compare the circles of imaginary time of length $\bstar$, $2\bstar$ and $3\bstar$ and prove \eqref{eq:sk-three} (Proposition~\ref{prop:three}),
\[
 \log\tfrac12Z(j\bstar)=j\,\log\tfrac12Z(\bstar)+O(e^{-c2^k}),\qquad j=2,3 .
\]
The circle of length $j\bstar$ consists of $j$ arcs with $2^k$ slices each. If a history has fewer than $2^k$ bits, there is a position at which all $j$ arcs are empty. There we cut the circle, and by property (i) (Lemma~\ref{lem:fill}) the weights of the $j$ parts multiply. For the Gibbs weights $p_i=e^{-\bstar E_i}/Z(\bstar)$ this means that
\[
 \sum_ip_i^2=\tfrac12+O(e^{-c2^k}),\qquad\sum_ip_i^3=\tfrac14+O(e^{-c2^k}) .
\]
By \eqref{eq:sk-moments} two of the weights are then close to $\frac12$ and the sum of all others is small (Lemma~\ref{lem:moments}). This leads to Theorem~\ref{thm:two},
\[
 E_2-E_1\le e^{-c2^k},\qquad E_3-E_2\ge\Delta .
\]
Yin et al.\ \cite[Thm.~10.1]{YLKR} obtain a spectral gap and a bound on the splitting by comparing the Gibbs state with a normalized projection onto the lowest levels. Here we use only the partition function. The purity $\sum_i p_i^2$ alone cannot identify the two low levels. For example, if one weight is $1/\sqrt{2}$ and the rest of the mass is spread uniformly over $M$ levels, the purity tends to $1/2$ as $M\to\infty$. The third moment then tends to $1/(2\sqrt{2})$ instead of $1/4$. Equation~\eqref{eq:sk-moments} uses both moments to exclude such distributions.

\emph{Local operators.} Let $\Pi$ be the projection onto the span of the two lowest eigenvectors. In the second part we show that
\[
 \norm{\Pi A\Pi-\alpha\Pi}\le e^{-c2^k}
\]
for every single-qubit Pauli operator $A$, with a number $\alpha$ that depends on $A$ (Lemma~\ref{lem:low}). To prove this local indistinguishability we use the dressed logical operators $L\otimes1$ on $\CC^2\otimes\CC^{\cS}$ of Section~\ref{sec:setting}. The unperturbed code and its decoder determine these operators for every $V$. The proof has three steps. First,
\[
 \norm{(1-G)\Pi}\le e^{-c2^k} ,
\]
since each of the two eigenvectors has Gibbs weight at least $\frac14$ at $\bstar$. Second, for $\norm L\le1$
\[
 \norm{(1-\Pi)(L\otimes1)\Pi}\le e^{-c2^k} .
\]
Indeed, on good syndromes the terms of $H$ do not act on the logical qubit, so that $L\otimes1$ almost commutes with $H$ on the range of $\Pi$, and the spectral gap gives the bound. Third, $A$ almost commutes with the operators $L\otimes1$, which act irreducibly on the range of $\Pi$, and by Schur's lemma $\Pi A\Pi$ is almost a multiple of $\Pi$.

\subsection{Three partition functions}

\begin{proposition}[Three partition functions]\label{prop:three}
Let $Z(\beta)=\tr e^{-\beta H}$. For $j=2,3$,
\[
 \bigl|\log\tfrac12Z(j\bstar)-j\log\tfrac12Z(\bstar)\bigr|\le\delta,\qquad\delta=8M_k\,2^{-2^k}.
\]
\end{proposition}
\begin{proof}
Take $\beta_1=\beta_0$ and $m=2^k$. We show that $\Xi_{jm}(z)$ and $\Xi_m(z)^j$ have the same coefficients of $z^i$ for all $i<m$. Then $\log\Xi_{jm}$ and $j\log\Xi_m$ agree to this order, and by the bound on the coefficients in Theorem~\ref{thm:expansion} they differ at $z=1$ by at most $(1+j)M_k\sum_{i\ge m}2^{-i}\le8M_k2^{-m}$. The logarithms are the branches that vanish at $z=0$. Since $\Xi_m(1)$ and $\Xi_{jm}(1)$ are positive, the real parts of $\log\Xi_{jm}$ and $j\log\Xi_m$ at $z=1$ are $\log\tfrac12Z(j\bstar)$ and $j\log\tfrac12Z(\bstar)$.

\step{Cutting a short history.} Let $\Gamma$ be a valid history on the circle $\ZZ_{jm}$ with $|\Gamma|<m$. Then some residue modulo $m$ is not the time of any bit of $\Gamma$. Let $\tau_1$ be the smallest one. At the $j$ times congruent to $\tau_1$ the history is empty: the syndrome is $0$ and $V$ acts on no qubit. We cut there. Let $\Gamma^{(n)}$ be the part of $\Gamma$ at the $m$ consecutive times that start at $\tau_1+(n-1)m$, with times reduced modulo $m$. This gives an ordered family $\Gamma^{(1)},\dots,\Gamma^{(j)}$ of valid histories on circles of length $m$, each empty at time $\tau_1$, with $|\Gamma|=\sum_n|\Gamma^{(n)}|$. They are valid: at the last time of each part the next syndrome in \eqref{eq:valid} is empty before and after the cutting, and at all other times nothing changes. Conversely, let $\Gamma^{(1)},\dots,\Gamma^{(j)}$ be valid histories on $\ZZ_m$ with $\sum_n|\Gamma^{(n)}|<m$. Then some time is unoccupied in all of them, and gluing at the first such time inverts the map, which is therefore a bijection.

\step{Weights.} The weight of $\Gamma$ is $\tfrac12\tr$ of a product of $j$ blocks, where each block is a product $P_0\sT(\emptyset)P_{s_{\tau_1+1}}\sT(R_{\tau_1+1})\cdots P_{s_{\tau_1-1}}\sT(R_{\tau_1-1})P_0$ over one period. The operators in it belong to the algebra generated by the checks and by Pauli operators on fewer than $2^k$ qubits, namely those in the sets $R_\tau$ of this block. A check commutes with a Pauli operator up to a sign and is a number next to $P_0$. So the block is a linear combination of operators $P_0\sigma P_0$ with Pauli operators $\sigma$ on these qubits. Such an operator vanishes if $\partial_1\sigma\ne0$. If $\partial_1\sigma=0$, then $\sigma$ is a product of checks up to a phase, by Lemma~\ref{lem:fill}, and $P_0\sigma P_0$ is a multiple of $P_0$. Hence the $n$-th block equals $\zeta_nP_0$ with $\zeta_n=\tfrac12\tr(\zeta_nP_0)=w(\Gamma^{(n)})$, and $w(\Gamma)=\tfrac12\tr\prod_n\zeta_nP_0=\prod_nw(\Gamma^{(n)})$.
\end{proof}

\subsection{The spectrum}

Moments of this form force two weights close to $\tfrac12$ and all others close to $0$.

\begin{lemma}[Three moments]\label{lem:moments}
Let $p_1\ge p_2\ge\cdots\ge0$ with $\sum_ip_i=1$ and $\varsigma=\sum_ip_i(p_i-\tfrac12)^2\le10^{-4}$. Then $p_2\ge\tfrac14$, $(p_1-p_2)^2\le8\varsigma$ and $\sum_{i\ge3}p_i\le16\varsigma$.
\end{lemma}
\begin{proof}
The indices with $p_i\le\tfrac14$ have $(p_i-\frac12)^2\ge\frac1{16}$, so their total weight is at most $16\varsigma<1$, and at least $p_1>\tfrac14$. If only $p_1>\tfrac14$, then $p_1\ge1-16\varsigma$ and $\varsigma\ge p_1(p_1-\tfrac12)^2>10^{-4}$, a contradiction. If three weights exceed $\tfrac14$, the smallest of them lies in $(\tfrac14,\tfrac13]$ and contributes at least $\tfrac14\cdot\tfrac1{36}>10^{-4}$, again a contradiction. So exactly $p_1$ and $p_2$ exceed $\tfrac14$. The others have total weight at most $16\varsigma$, and $(p_1-p_2)^2\le2\sum_{i\le2}(p_i-\tfrac12)^2\le8\sum_{i\le2}p_i(p_i-\tfrac12)^2\le8\varsigma$.
\end{proof}

\begin{theorem}[The two lowest energies]\label{thm:two}
Let $p_i=e^{-\bstar E_i}/Z(\bstar)$. There is $c>0$, independent of $k$ and $V$, such that for all large $k$
\begin{gather*}
 p_2\ge\tfrac14,\qquad E_2-E_1\le e^{-c2^k},\qquad E_3-E_2\ge\Delta=\frac{\log2}{4\beta_0},\\
 \sum_{i\ge3}\frac{e^{-\beta E_i}}{Z(\beta)}\le e^{-c2^k}\qquad\text{for all }\beta\ge\bstar.
\end{gather*}
\end{theorem}
\begin{proof}
Since $\sum_ip_i^j=Z(j\bstar)/Z(\bstar)^j$, Proposition~\ref{prop:three} gives $\sum_ip_i^2=\tfrac12e^{\delta_2}$ and $\sum_ip_i^3=\tfrac14e^{\delta_3}$ with $|\delta_2|,|\delta_3|\le\delta$. For large $k$ we have $\delta\le1$, and
\[
 \sum_ip_i(p_i-\tfrac12)^2=\sum_ip_i^3-\sum_ip_i^2+\tfrac14=\tfrac14(e^{\delta_3}-1)-\tfrac12(e^{\delta_2}-1)\le2\delta .
\]
For large $k$ this is at most $10^{-4}$, and Lemma~\ref{lem:moments} applies with $\varsigma\le2\delta$. It gives $p_2\ge\tfrac14$, $p_1-p_2\le4\sqrt\delta$ and $\sum_{i\ge3}p_i\le32\delta$. With $\log(p_1/p_2)\le(p_1-p_2)/p_2$ we get
\[
 E_2-E_1=\bstar^{-1}\log\frac{p_1}{p_2}\le16\,\bstar^{-1}\sqrt\delta,\qquad
 E_3-E_2=\bstar^{-1}\log\frac{p_2}{p_3}\ge\bstar^{-1}\log\frac1{128\,\delta}.
\]
The first quantity is at most $e^{-c2^k}$ for large $k$. In the second, $\log(1/\delta)=2^k\log2-\log(8M_k)$ and $M_k$ is exponential in $k$, so the logarithm is at least $\tfrac14\log2\cdot2^k=\bstar\Delta$ for large $k$. For the last claim, $\sum_{i\ge3}e^{-\beta E_i}/Z(\beta)\le\sum_{i\ge3}e^{-\beta(E_i-E_1)}$ decreases in $\beta$, and at $\bstar$ it equals $\sum_{i\ge3}p_i/p_1\le128\delta$.
\end{proof}

This proves \eqref{eq:spectrum}.

\subsection{Local operators on the two lowest states}

In this and the following section $c$ and $C$ denote positive constants, independent of $k$, $\beta$ and $V$, that may change from line to line. We first remove from $H$ the terms that act on very many qubits. Let
\begin{equation}\label{eq:Hprime}
 r=c'\,4^k,\qquad c'=\frac{2^{-\ell_0}}{\max\{1,R_0\}},\qquad H'=H_0+\sum_{|F|\le r}V_F .
\end{equation}
Then $\norm{H-H'}\le e^{-\kappa r}N$. A nonzero term $V_F$ with $|F|\le r$ acts on a ball of radius $R_0r$, since $F$ is connected, and a check on a ball of radius $r_1$. Since $\lambda\ge2$, we have $\max\{1,R_0\}\,r\le\lambda^{2k-\ell_0}$, and for large $k$ also $r_1\le\lambda^{2k-\ell_0}$. So all terms of $H'$ act on balls to which Lemma~\ref{lem:ball} applies.

Let $\psi_1,\psi_2$ be orthonormal eigenvectors for $E_1,E_2$ and $\Pi$ the projection onto their span. Let $L_{ij}$, $i,j\in\{1,2\}$, be the matrix units of the logical factor, acting as $L_{ij}\otimes1$.

\begin{lemma}[The two lowest states]\label{lem:low}
For large $k$ the following holds.
\begin{enumerate}
\item[(i)] $\norm{(1-G)\Pi}\le e^{-c2^k}$.
\item[(ii)] $\norm{(1-\Pi)L_{ij}\Pi}\le e^{-c2^k}$ for all $i,j$.
\item[(iii)] For every single-qubit Pauli operator $A$ there is $\alpha\in[-1,1]$ with $\norm{\Pi A\Pi-\alpha\Pi}\le e^{-c2^k}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\step{(i)} At $\bstar$,
\[
 \sum_ip_i\norm{(1-G)\psi_i}^2=\tr[(1-G)\rho_{\bstar}]\le M_ke^{-c_02^k}
\]
by Proposition~\ref{prop:rare}, and $p_1,p_2\ge\tfrac14$ by Theorem~\ref{thm:two}. So $\norm{(1-G)\psi_i}^2\le4M_ke^{-c_02^k}$ for $i=1,2$. This bound does not refer to $\beta$.

\step{(ii)} By Lemma~\ref{lem:ball}, applied to the terms of $H'$, we have $[H',L_{ij}]G=0$. Hence
\[
 \norm{[H,L_{ij}]\Pi}\le2\norm{H-H'}+2\norm{H'}\,\norm{(1-G)\Pi}\le e^{-c2^k}.
\]
On the other hand $(1-\Pi)[H,L_{ij}]\psi_l=(H-E_l)(1-\Pi)L_{ij}\psi_l$ for $l=1,2$, and $H-E_l\ge\Delta$ on the range of $1-\Pi$. Therefore $\norm{(1-\Pi)L_{ij}\psi_l}\le\Delta^{-1}e^{-c2^k}$.

\step{(iii)} Let $\epsilon_k$ be the larger of the bounds in (i) and (ii), and $m_{ij}=\Pi L_{ij}\Pi$. Inserting $\Pi+(1-\Pi)$ between factors and using $L_{ij}^\dagger=L_{ji}$, we get $\norm{m_{ij}m_{jl}-m_{il}}\le\epsilon_k^2$ and $\norm{m_{ij}m_{nl}}\le\epsilon_k^2$ for $j\ne n$, and $\sum_im_{ii}=\Pi$. Thus $m_{11}$ is a positive $2\times2$ matrix with $\norm{m_{11}^2-m_{11}}\le\epsilon_k^2$, and $|\tr m_{11}-\tr m_{22}|\le4\epsilon_k^2$ because $m_{11}$ and $m_{22}$ are close to $m_{12}m_{21}$ and $m_{21}m_{12}$. Since the traces add up to $2$, $m_{11}$ has one eigenvalue near $1$ and one near $0$, and $\norm{m_{11}-\ket\chi\bra\chi}\le4\epsilon_k^2$ for a unit vector $\chi$ in the range of $\Pi$. Let $a=\Pi A\Pi$. A single site lies in a protected ball, so $[A,L_{ij}]G=0$ by Lemma~\ref{lem:ball}. With (i) and (ii) this gives $\norm{[a,m_{ij}]}\le C\epsilon_k$. Put $\alpha=\langle\chi,a\chi\rangle\in[-1,1]$. Then, with errors at most $C\epsilon_k$,
\[
 a=\sum_im_{ii}a\approx\sum_im_{i1}m_{1i}a\approx\sum_im_{i1}a\,m_{1i}\approx\sum_im_{i1}m_{11}a\,m_{11}m_{1i}\approx\alpha\sum_im_{i1}m_{11}m_{1i}\approx\alpha\Pi .\qedhere
\]
\end{proof}

\section{The memory lifetime in the stable phase}\label{sec:storage}

\subsection{Section outline}

In this section we prove the bound \eqref{eq:storage} on the memory lifetime. We use the results of Sections~\ref{sec:clusters} and~\ref{sec:equilibrium} and Lemma~\ref{lem:ball} on protected balls. At the end of the section we combine the results and prove Theorems~\ref{thm:main} and~\ref{thm:decay}, and we discuss codes with several logical qubits. Following \cite[Thm.~1]{CLBT}, we start from an encoded state that is close to equilibrium, and we bound the error at time $t$ by $t$ times the rate at time zero (Lemma~\ref{lem:rate}),
\[
 \norm{\cR\,e^{t\cL_\beta}\,\cE_\beta-\id}_\diamond\le t\,\norm{\cL_\beta\cE_\beta}_\diamond .
\]
We show that $\norm{\cL_\beta\cE_\beta}_\diamond\le e^{-c2^k}$ for all $\beta\ge\beta_0$. To this end we write the encoding map as
\[
 \cE_\beta(X)=\tr_{q'}[W(X\otimes\rho_\beta)W] ,
\]
where $W$ exchanges the logical qubit with an external qubit $q'$ that carries the input. Since $\rho_\beta$ is stationary, $\cL_\beta\cE_\beta$ is given by the commutator of $\cL_\beta$ with the conjugation by $W$, and it vanishes if the operators in $\cL_\beta$ do not act on the logical qubit. We distinguish two ranges of temperature.

\emph{Temperatures above $1/\bstar$} (Proposition~\ref{prop:warm}). By a Lieb--Robinson bound the jump operators can be replaced by operators $A'_\omega$ in a ball of radius $r$ of order $4^k$. These commute with $W$ on good syndromes by Lemma~\ref{lem:ball}, and bad syndromes are rare by Proposition~\ref{prop:rare},
\[
 \norm{A_\omega-A'_\omega}\le C\,e^{-cr/\beta}\le e^{-c2^k},\qquad[A'_\omega,W]\,G=0,\qquad\tr[(1-G)\rho_\beta]\le e^{-c2^k} .
\]
The first bound follows from the time representation of the jump operators in Appendix~\ref{app:generator}. For $V\ne0$, the projection $G$ need not commute with $\rho_\beta$, so the error estimate involves the square root of the probability of bad syndromes. Liu, Ma and Fang use this argument for the four-dimensional toric code \cite[Sec.~S6]{LMF}. Their locality estimate \cite[Prop.~S7]{LMF} is uniform on a fixed interval of inverse temperatures. Here we need it up to $\bstar=\beta_02^k$.

\emph{Temperatures below $1/\bstar$} (Proposition~\ref{prop:cold}). By Theorem~\ref{thm:two} and Lemma~\ref{lem:low}(ii) the encoded state is supported on the range of $\Pi$, up to $e^{-c2^k}$. By Lemma~\ref{lem:low}(iii) $\Pi A\Pi$ is almost equal to $\alpha\Pi$, and the number $\alpha$ drops out of the Lindbladian. What remains are transitions to higher levels. They require at least the energy $\Delta$ and are suppressed, since
\[
 \beta\Delta\ge\bstar\Delta=\tfrac14\log2\cdot2^k .
\]
For $V=0$ and an encoding into the ground states this mechanism is described in \cite[Sec.~8]{CLBT}.

\subsection{The error rate at time zero}

\begin{lemma}[Error rate]\label{lem:rate}
For $t\ge0$,\quad $\norm{\cR e^{t\cL_\beta}\cE_\beta-\id}_\diamond\le\norm{e^{t\cL_\beta}\cE_\beta-\cE_\beta}_\diamond\le t\,\norm{\cL_\beta\cE_\beta}_\diamond$.
\end{lemma}
\begin{proof}
The first step uses $\cR\cE_\beta=\id$ and $\norm\cR_\diamond=1$. For the second, $e^{t\cL_\beta}\cE_\beta-\cE_\beta=\int_0^te^{u\cL_\beta}\cL_\beta\cE_\beta\,du$, and $e^{u\cL_\beta}$ is a quantum channel, so it does not increase the diamond norm.
\end{proof}

It remains to show $\norm{\cL_\beta\cE_\beta}_\diamond\le e^{-c2^k}$ for all $\beta\ge\beta_0$. Appendix~\ref{app:generator} writes the generator as
\begin{equation}\label{eq:generator}
 \cL_\beta(\rho)=-i[H,\rho]+\gamma\sum_A\Bigl(-i[B_A,\rho]+\int\!d\nu(\omega)\,\bigl(A_\omega\rho A_\omega^\dagger-\tfrac12\{A_\omega^\dagger A_\omega,\rho\}\bigr)\Bigr),
\end{equation}
where $A$ runs over the $3N$ single-qubit Pauli operators, $\nu$ is the Gaussian probability measure of variance $1$ centered at $-1$, and
\begin{equation}\label{eq:coherent}
 (B_A)_{ij}=\tfrac i2\tanh\!\bigl(\tfrac{\beta(E_i-E_j)}4\bigr)(D_A)_{ij},\qquad D_A=\int\!d\nu(\omega)\,A_\omega^\dagger A_\omega .
\end{equation}
All these operators have norm bounded by a constant, uniformly in $\beta$. We enlarge $C_1$ and $C_2$, depending on $\gamma$, so that $M_k$ also bounds $\norm{\cL_\beta}_\diamond$ for all $\beta$.

\subsection{Temperatures above \texorpdfstring{$1/\bstar$}{1/beta*}}

\begin{lemma}[The generator is local]\label{lem:localgen}
Let $r$ and $H'$ be as in \eqref{eq:Hprime}. There is a constant $c>0$ such that for large $k$ and all $\beta_0\le\beta\le\bstar$ there is an operator $\cL'$ of the form \eqref{eq:generator} with $H,A_\omega,B_A$ replaced by $H',A'_\omega,B'_A$ and
\[
 \norm{\cL_\beta-\cL'}_\diamond\le M_k\,e^{-c2^k}.
\]
Here all $A'_\omega$ and $B'_A$ belong to the algebra of operators on the ball of radius $r$ around the site of $A$. These balls, and the balls on which the terms of $H'$ act, have radius at most $\lambda^{2k-\ell_0}$.
\end{lemma}
\begin{proof}
We have $\norm{H-H'}\le e^{-\kappa r}N$. For the jump operators we use the time domain. By Appendix~\ref{app:generator},
\begin{equation}\label{eq:time}
 A_\omega=\int\!du\,\frac{e^{-u^2}}{\sqrt\pi}\,e^{-iu\omega}A(\beta u),\qquad
 B_A=\iint\!du\,du'\,\mathsf h(u,u')\,A(\beta u)A(\beta u'),
\end{equation}
where $A(\theta)=e^{iH\theta}Ae^{-iH\theta}$ and $|\mathsf h(u,u')|\le C_he^{-c_h(|u|+|u'|)}$. Let $A'(\theta)$ be the evolution of $A$ under the sum of those terms of $H$ that act inside the ball of radius $r$ around the site of $A$. By Lemma~\ref{lem:LR} in Appendix~\ref{app:propagation}, there is a velocity $\vel$, independent of $k$ and $V$, with
\begin{equation}\label{eq:speed}
 \norm{A(\theta)-A'(\theta)}\le\min\{2,\,e^{\vel|\theta|-r}\}.
\end{equation}
Define $A'_\omega$ and $B'_A$ by \eqref{eq:time} with $A'$ in place of $A$. Splitting the integrals at $|u|=r/(2\vel\beta)$ gives
\[
 \norm{A_\omega-A'_\omega}\le e^{-r/2}+2e^{-(r/(2\vel\beta))^2},\qquad
 \norm{B_A-B'_A}\le C\bigl(e^{-r/2}+e^{-cr/(\vel\beta)}\bigr).
\]
Since $\beta\le\beta_02^k$ and $r=c'\,4^k$, we have $r/(\vel\beta)\ge c2^k$, and all these errors are at most $e^{-c2^k}$ for large $k$. The norm of a Lindblad term changes by at most a constant times the change of its operators, and there are $3N$ values of $A$. This gives the first claim. The statement about the radii was proved after \eqref{eq:Hprime}.
\end{proof}

\begin{proposition}[Temperatures above $1/\bstar$]\label{prop:warm}
For large $k$ and $\beta_0\le\beta\le\bstar$, $\norm{\cL_\beta\cE_\beta}_\diamond\le e^{-c2^k}$.
\end{proposition}
\begin{proof}
\step{The encoder is a swap.} Let the input $X$, with $\norm X_1\le1$, live on a qubit $q'$ and a reference. Let $W$ be the unitary that exchanges $q'$ with the logical factor $\CC^2$. By \eqref{eq:encoder}, $\cE_\beta(X)=\tr_{q'}[W(X\otimes\rho_\beta)W]$. Since $\cL_\beta(\rho_\beta)=0$,
\begin{equation}\label{eq:commutator}
 \cL_\beta\cE_\beta(X)=\tr_{q'}\bigl[\cL_\beta\bigl(WYW\bigr)-W\cL_\beta(Y)W\bigr],\qquad Y=X\otimes\rho_\beta .
\end{equation}
Here $\cL_\beta$ acts on the memory only, and the rate measures the commutator of the generator with conjugation by $W$.

\step{The generator commutes with the swap on good syndromes.} Let $Y_G=X\otimes G\rho_\beta G$ and let $\cL'$ be as in Lemma~\ref{lem:localgen}. We claim that $\cL'(WY_GW)=W\cL'(Y_G)W$. The swap is $W=\tfrac12\sum_{j=0}^3\sigma_j\otimes L_j$, where $\sigma_j$ are the Pauli matrices on $q'$ and $L_j$ the same matrices on the logical factor. If $O$ acts on one of the balls in Lemma~\ref{lem:localgen}, then $(OL_j-L_jO)G=0$ by Lemma~\ref{lem:ball}, and hence $OWG=WOG$. Taking adjoints, $GWO'=GO'W$ for every operator $O'$ on such a ball. Every term of $\cL'(\rho)$ has the form $O\rho O'$ where $O$ and $O'$ act on one of these balls, since products of operators on the same ball are operators on this ball. Hence each term commutes with conjugation by $W$ on $Y_G$, which proves the claim.

\step{Errors.} By Proposition~\ref{prop:rare}, $p=\tr[(1-G)\rho_\beta]\le M_ke^{-c_02^k}$. The Cauchy--Schwarz inequality for the trace norm gives $\norm{\rho_\beta-G\rho_\beta G}_1\le2\sqrt p$, hence $\norm{Y-Y_G}_1\le2\sqrt p$. We replace $\cL_\beta$ by $\cL'$ and $Y$ by $Y_G$ in both terms of \eqref{eq:commutator}. By the claim the result vanishes, so
\[
 \norm{\cL_\beta\cE_\beta(X)}_1\le2\norm{\cL_\beta-\cL'}_\diamond+4\norm{\cL'}_\diamond\sqrt p\le e^{-c2^k}
\]
for large $k$, uniformly in $X$ and in the reference.
\end{proof}

The operators of the bath are spread over a distance of order $\beta$, at most of order $2^k$ in this range, while the protected balls have radius at least of order $4^k$. The ratio is at least of order $2^k$, and this gives the rate $e^{-c2^k}$.

\subsection{Temperatures below \texorpdfstring{$1/\bstar$}{1/beta*}}

\begin{proposition}[Temperatures below $1/\bstar$]\label{prop:cold}
For large $k$ and all $\beta\ge\bstar$, $\norm{\cL_\beta\cE_\beta}_\diamond\le e^{-c2^k}$.
\end{proposition}
\begin{proof}
\step{The encoded state lies in the span of the two lowest states.} With $W$ as in the proof of Proposition~\ref{prop:warm}, Lemma~\ref{lem:low}(ii) gives $\norm{(1-\Pi)W\Pi}\le e^{-c2^k}$, since $W$ is a sum of four terms $\ket j\bra i\otimes L_{ij}$. By Theorem~\ref{thm:two}, $\norm{\rho_\beta-\Pi\rho_\beta\Pi}_1\le e^{-c2^k}$. Hence $\cE_\beta(X)=\tr_{q'}[W(X\otimes\rho_\beta)W]$ differs from
\[
 Y=\tr_{q'}\bigl[\Pi W(X\otimes\Pi\rho_\beta\Pi)W\Pi\bigr]
\]
by at most $e^{-c2^k}$ in trace norm, for $\norm X_1\le1$. Here $\norm Y_1\le1$ and $Y=\Pi Y\Pi$. Since $\norm{\cL_\beta}_\diamond\le M_k$, it remains to bound $\norm{\cL_\beta(Y)}_1$.

\step{Centering.} We have $\norm{[H,Y]}_1\le2(E_2-E_1)\le e^{-c2^k}$. Fix a single-qubit Pauli operator $A$, let $\alpha$ be as in Lemma~\ref{lem:low}(iii), and put $\hat A=A-\alpha$. Let $\hat A_\omega$ be given by \eqref{eq:jump} with $\hat A$ in place of $A$. The filter multiplies the identity by the number $\phi(\omega)=e^{-\omega^2/4}$, so $A_\omega=\hat A_\omega+\alpha\phi(\omega)$. Expanding the dissipator gives, for each $\omega$,
\begin{equation}\label{eq:centered}
 A_\omega YA_\omega^\dagger-\tfrac12\{A_\omega^\dagger A_\omega,Y\}=\hat A_\omega Y\hat A_\omega^\dagger-\tfrac12\{\hat A_\omega^\dagger\hat A_\omega,Y\}+\tfrac{\alpha\phi(\omega)}2\,[\hat A_\omega-\hat A_\omega^\dagger,Y].
\end{equation}
In the same way $D_A=\int d\nu\,\hat A_\omega^\dagger\hat A_\omega+\alpha\int d\nu\,\phi\,(\hat A_\omega+\hat A_\omega^\dagger)+\alpha^2\int d\nu\,\phi^2$. The last term is a multiple of the identity. It does not contribute to $B_A$ in \eqref{eq:coherent}, since $\tanh0=0$.

\step{What the bath can do from the two lowest states.} Let $\norm\cdot_2$ be the Hilbert--Schmidt norm and
\[
 \vartheta^2=\int d\nu(\omega)\bigl(\norm{\hat A_\omega\Pi}_2^2+\norm{\hat A_\omega^\dagger\Pi}_2^2\bigr).
\]
For an operator $M$ on the memory, $\norm{M\Pi Y}_1\le\norm{M\Pi}\,\norm Y_1\le\norm{M\Pi}_2$, also in the presence of the reference, and in the same way $\norm{Y\Pi M^\dagger}_1\le\norm{M\Pi}_2$. Every term on the right of \eqref{eq:centered} contains $\hat A_\omega$ or $\hat A_\omega^\dagger$ next to $\Pi$. Since $\norm{\hat A_\omega}\le2$, the Cauchy--Schwarz inequality for the measure $\nu$ shows that their integral has trace norm at most $C\vartheta$. The operator $\hat D_A=D_A-\alpha^2\int d\nu\,\phi^2$ satisfies $\norm{\hat D_A\Pi}_2\le C\vartheta$. Multiplying matrix elements by numbers of modulus at most one does not increase the Hilbert--Schmidt norm, so $\norm{B_A\Pi}_2\le C\vartheta$ and $\norm{[B_A,Y]}_1\le C\vartheta$. Hence
\[
 \norm{\cL_\beta(Y)}_1\le e^{-c2^k}+C\gamma N\max_A\vartheta .
\]

\step{The bound on $\vartheta$.} By \eqref{eq:jump} and a Gaussian integral, for $u=\beta(E_i-E_j)$,
\begin{equation}\label{eq:gauss}
 \int\!d\nu(\omega)\,|(\hat A_\omega)_{ij}|^2=\frac{e^{-(1+u)^2/4}}{\sqrt2}\,|\hat A_{ij}|^2,\qquad
 \int\!d\nu(\omega)\,|(\hat A_\omega^\dagger)_{ij}|^2=\frac{e^{-(1-u)^2/4}}{\sqrt2}\,|\hat A_{ij}|^2 .
\end{equation}
For $i,j\in\{1,2\}$, Lemma~\ref{lem:low}(iii) gives $|\hat A_{ij}|\le e^{-c2^k}$. For $j\in\{1,2\}$ and $i\ge3$ we have $u\ge\beta\Delta\ge\bstar\Delta=\tfrac14\log2\cdot2^k$. If $k$ is so large that $\beta\Delta\ge2$, both Gaussian factors are at most $e^{-(\beta\Delta)^2/16}\le e^{-c4^k}$, and $\sum_i|\hat A_{ij}|^2\le4$. So $\vartheta\le e^{-c2^k}$, and $\norm{\cL_\beta(Y)}_1\le e^{-c2^k}$.
\end{proof}

The bound holds for all $\beta\ge\bstar$ at once, whatever the size of $\beta(E_2-E_1)$.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:decay}]
By Theorem~\ref{thm:bdl}, whose proof does not use Sections~\ref{sec:clusters} to~\ref{sec:storage}, the BDL code is a hierarchical code with the properties (A) and (B), and it has one logical qubit. The constants are chosen in the following order. The constants $\lambda,r_1,\varrho$ in (G1)--(G3), the constant $r_0$ in Definition~\ref{def:AB} and the range $R_0$ determine $k_1,k_2$, $\nc$, $\mathfrak d$, $f$ and $K$ (see Appendix~\ref{app:constants}). These determine $\beta_0$ in Theorem~\ref{thm:expansion}, then $\kappa$ in \eqref{eq:kappa} and $\varepsilon$ in \eqref{eq:epsilon}. With $\Delta=\log2/(4\beta_0)$, Theorem~\ref{thm:two} gives \eqref{eq:spectrum}. For $\beta_0\le\beta\le\bstar$ Proposition~\ref{prop:warm}, and for $\beta\ge\bstar$ Proposition~\ref{prop:cold}, give $\norm{\cL_\beta\cE_\beta}_\diamond\le e^{-c2^k}$ for all large $k$, with $c$ and the lower bound on $k$ depending on $\gamma$ and on the constants above, but not on $V$ or $\beta$. Lemma~\ref{lem:rate} then gives \eqref{eq:storage}. This proves Theorem~\ref{thm:decay}. An interaction of range $R_0$ and strength $J\le\varepsilon$ satisfies its assumptions, as shown before \eqref{eq:epsilon}, and Theorem~\ref{thm:main} follows. The same proof applies to every hierarchical code with the properties (A) and (B) and one logical qubit.
\end{proof}

\subsection{Several logical qubits}\label{sec:several}

The restriction to one logical qubit is not essential. Let $\cC_{2k}$ be a hierarchical code with the properties (A) and (B) that encodes $n_{\mathrm L}$ qubits, and let $g=2^{n_{\mathrm L}}$ be the number of ground states of $H_0$. We indicate how the proof has to be changed. These remarks are not part of the Lean formalization.

Every $P_s$ has rank $g$, and in \eqref{eq:Z} and in the definition of the weights $\frac12$ is replaced by $\frac1g$. The results of Section~\ref{sec:clusters} then hold with the same constants, since $\frac1g$ of the trace of a logical Pauli operator is again $1$ or $0$. In Section~\ref{sec:equilibrium} one obtains $\sum_ip_i^2=\frac1ge^{\delta_2}$ and $\sum_ip_i^3=\frac1{g^2}e^{\delta_3}$ with $|\delta_2|,|\delta_3|\le\delta$, where $\delta$ is the bound in Proposition~\ref{prop:three}, and hence
\[
 \sum_ip_i\,(gp_i-1)^2=e^{\delta_3}-2e^{\delta_2}+1\le8\delta .
\]
If $g^2\delta$ is small, it follows that exactly $g$ of the weights are close to $\frac1g$ and that the sum of all others is at most of order $\delta$. All other errors in Sections~\ref{sec:equilibrium} and~\ref{sec:storage} are multiplied by at most a fixed power of $g$. So there is a constant $c_1>0$ such that the bounds \eqref{eq:spectrum} and \eqref{eq:storage} hold for
\[
 n_{\mathrm L}\le c_1\,2^k ,
\]
with constants that do not depend on $n_{\mathrm L}$, and with $E_g-E_1$ and $E_{g+1}-E_g$ in place of $E_2-E_1$ and $E_3-E_2$. Recall that $2^k$ is the lower bound on the code distance in Lemma~\ref{lem:fill}, and that it is at least a power of $N$.

If $n_{\mathrm L}$ grows with $k$, the coarsest code can no longer have bounded size, as was assumed in (G3). An example consists of $n_{\mathrm L}$ copies of the BDL code side by side, which are coupled by $V$. They are obtained from $n_{\mathrm L}$ copies of the five-qubit code. In $\cG$ one then joins elements of level $0$ only if their positions have distance at most $r_2$, so that the degree remains bounded, and one chooses the correction $e^{(0)}$ for each copy separately. Two elements have distance at most $4k+1+2n_{\mathrm L}$ in $\cG$, so that for $n_{\mathrm L}\le2^k$ all components with at least $2^k$ bits are still neighbors. For $n_{\mathrm L}$ of order $2^k$ the number of logical qubits is a power of $N$.

\section{Properties (A) and (B) of the BDL code}\label{sec:bdl}

\subsection{Section outline}

In this section we recall the construction of \cite{BDL} and show that the BDL code has the properties (A) and (B) of Definition~\ref{def:AB} (Theorem~\ref{thm:bdl}). The construction alternates between two replacements $\mathsf R_X$ and $\mathsf R_Z$. Under $\mathsf R_X$ every $X$ check and every qubit is replaced by a local configuration of qubits and checks, called a patch, which consists of two parallel sheets that are joined at the boundary, and every $Z$ check $z$ is replaced by two $Z$ checks $(z,1)$ and $(z,2)$, one for each sheet. Therefore the $X$ errors that come from the coarse code violate twice as many checks in the fine code.

We verify (A) and (B) separately for the two types of errors, that is, for the two complexes \eqref{eq:sk-css}. For one type the replacement is a \emph{sheet step}. The decoder moves all excitations of a patch to the copies $(z,1)$ and $(z,2)$ of coarse $Z$ checks, and this does not increase their number (Lemmas~\ref{lem:cleanA} and~\ref{lem:cleanT}). After that both sheets carry the same coarse syndrome $s'$, and a closed error $e$ gives one closed image on the coarse level for each sheet, $b_1$ and $b_2$. For the other type the replacement is a \emph{parity step}, in which an excited coarse check is represented by an odd number of excitations in its patch, and $e$ has one image $b$. We show (Propositions~\ref{prop:sheetA} and~\ref{prop:parity}, Lemma~\ref{lem:sheetB})
\begin{align*}
 \text{sheet step:}&\qquad2\,|s'|\le|s|,\qquad|b_1|+|b_2|\le|e| ,\\
 \text{parity step:}&\qquad\phantom{2\,}|s'|\le|s|,\qquad|b|\le|e| .
\end{align*}
Since the two replacements alternate, every type of error passes through one sheet step in every two steps, and this gives the factor of two in (A) and (B) (Theorem~\ref{thm:bdl}). The proofs use two topological facts. The patch of a qubit is connected, and the first homology and cohomology of the patch of a check vanish, because the graph formed by the qubits of a check is connected (Definition~\ref{def:regular}).

Property (A) contains a statement on metachecks. Every step of coarse-graining maps a metacheck $m$ to a metacheck $m'$ with $|m|\ge3\,|m'|$ (Proposition~\ref{prop:meta}). In a sheet step new metachecks of bounded size appear, for instance one that contains the two copies $(z,1)$ and $(z,2)$ of a coarse check. We take them as the local metachecks, and we show that the conditions of all other metachecks follow from those at the coarser levels (Lemma~\ref{lem:levelwise}). On the finer levels the local metachecks become metachecks of growing size, and all metachecks are generated in this way. On the Sierpinski carpet they are generated in a similar way, by the sets of bonds around the plaquettes and around the holes of all sizes.

The last part of the section is not used in the proof of Theorems~\ref{thm:main} and~\ref{thm:decay}, and it has not been formalized. We count the metachecks (Corollary~\ref{cor:count}), and we show that two parts of a syndrome that cannot be removed separately contain many excitations if they are far from each other (Proposition~\ref{prop:distant}).

Sums are modulo $2$ throughout, and we identify a set with its indicator function.

\subsection{One replacement}

\begin{definition}\label{def:regular}
Let $\cC$ be a stabilizer code with $X$ checks and $Z$ checks. For a check $x$ let the \emph{link} of $x$ be the graph whose vertices are the qubits of $x$ and whose edges join two qubits that both belong to a common check of the other type. We call $\cC$ \emph{regular} if
\begin{itemize}
\item[(R1)] an $X$ check and a $Z$ check that have a qubit in common have exactly two in common,
\item[(R2)] the link of every check is connected,
\item[(R3)] every qubit belongs to at least one $X$ check and one $Z$ check, and no check is empty.
\end{itemize}
\end{definition}

The first code $\cC_0$ has the qubits $0$ and $(i,j)$ with $i,j\in\{1,2\}$, two $X$ checks $\{0,(i,1),(i,2)\}$ and two $Z$ checks $\{0,(1,j),(2,j)\}$. The checks are independent, so it encodes one qubit. It is regular: the $X$ check $i$ and the $Z$ check $j$ share $0$ and $(i,j)$.

\begin{figure}[t]
\centering\includegraphics[width=\linewidth]{figures/patch.pdf}
\caption{One replacement. From left to right: an $X$ check $x$ with three qubits and three neighboring $Z$ checks; the disc $D_x$, here with arms of length $h=3$, which has one square for every neighboring $z$; one sheet of the star $T_q$ of the qubit $q$, which is attached to the rim of the discs of all checks $x$ that contain $q$; and one side of the rim on both sheets, with rungs and side faces between them. The patch $A_x$ consists of two copies of $D_x$ joined along the rim in this way, and $T_q$ of two copies of the star joined by rungs at the ends of the arms. Circles are qubits and squares are checks of the coarse code. Small dots are vertices of the star.}\label{fig:patch}
\end{figure}

Let $\cC$ be regular and $h\ge1$ an integer, the length of the arms. The replacement $\mathsf R_X\cC$ is built from the following pieces, see Fig.~\ref{fig:patch}.

\textbf{The patch $A_x$ of an $X$ check.} For each $z$ that shares qubits $q,q'$ with $x$ take a square $[0,h]^2$, divided into $h^2$ unit squares. The two sides of a square at $(0,0)$ belong to $q$ and to $q'$, and sides that belong to the same qubit are identified. The result is a complex $D_x$, a cone over the link of $x$. We call it a disc. It is one if the link is a cycle, as in Fig.~\ref{fig:patch}, or a path, but in general the link can be any connected graph. It has a center, an \emph{arm} of length $h$ for each qubit $q$ of $x$, whose end we call the \emph{tip} of $q$, and a \emph{corner} $(h,h)$ for each $z$. The \emph{rim} consists of the sides of the squares opposite to the center. The patch $A_x$ consists of two copies of $D_x$, called sheets, together with a \emph{rung} that joins the two copies of each vertex of the rim, and a \emph{side face} over each edge of the rim, bounded by the two copies of the edge and two rungs.

\textbf{The patch $T_q$ of a qubit.} A star with a center and an arm of length $h$ for each $Z$ check $z\ni q$, in two copies, with a rung that joins the two copies of the end of each arm. For $x\ni q$ the star is contained in the rim of $D_x$: its center is the tip of $q$, and its arm toward $z$ is the side from this tip to the corner $z$. In this way $T_q$ is identified with a subgraph of $A_x$ for each $x\ni q$.

The code $\mathsf R_X\cC$ has these qubits and checks:
\begin{center}\small
\begin{tabular}{@{}lL{.7\linewidth}@{}}
qubits & edges of the $A_x$, and vertices of the $T_q$\\
$X$ checks & a vertex $p$ of $A_x$: the edges of $A_x$ at $p$, and the vertices of $T_q$, $q\in x$, identified with $p$\\
$Z$ checks & a face of $A_x$: its four edges\\
 & an edge $t$ of $T_q$: its two endpoints in $T_q$, and the edges of $A_x$ identified with $t$, for all $x\ni q$\\
 & a pair $(z,\nu)$ with a sheet $\nu\in\{1,2\}$: the ends of the arms toward $z$ on sheet $\nu$ of $T_q$, for all $q\in z$
\end{tabular}
\end{center}
The replacement $\mathsf R_Z$ is the same construction with the roles of $X$ and $Z$ exchanged. The codes $\cC_1,\dots,\cC_{2k}$ are obtained from $\cC_0$ by applying $\mathsf R_X$ and $\mathsf R_Z$ in turn. The parent of an element of $A_x$ is $x$, that of an element of $T_q$ is $q$, and that of $(z,\nu)$ is $z$.

It is convenient to write errors as functions. An $X$ error of $\mathsf R_X\cC$ is a pair $(u,v)$, where $u$ is a function on the edges of all $A_x$ and $v$ on the vertices of all $T_q$. Let $\mathrm du$ be the sum of $u$ around each face, $(g_1u)(t)$ the sum of $u$ over all edges identified with $t$, $(\mathrm dv)(t)$ the sum of $v$ over the two ends of $t$, and $(g_2v)(z,\nu)$ the sum of $v$ over the ends of the arms toward $z$ on sheet $\nu$, for all $q\in z$. The syndrome of $(u,v)$ is
\begin{equation}\label{eq:syndrome}
 \partial_1(u,v)=\bigl(\mathrm du,\;g_1u+\mathrm dv,\;g_2v\bigr).
\end{equation}
A set $y$ of $X$ checks is a function on the vertices of all $A_x$. The product of these checks is the error $(\mathrm dy,g_0y)$, where $\mathrm dy$ is the sum of $y$ over the two ends of each edge, and $(g_0y)(p)$ is the sum of $y$ over all vertices identified with the vertex $p$ of $T_q$.

\begin{lemma}\label{lem:regular}
If $\cC$ is regular, then $\mathsf R_X\cC$ is a regular stabilizer code.
\end{lemma}
\begin{proof}
\step{(R1)} Let $p$ be a vertex of $A_x$, on sheet $\nu$. A face of $A_x$ that has a qubit in common with the check $p$ contains $p$, and they share the two edges of the face at $p$. If the check of an edge $t$ of $T_q$ meets the check $p$, then $q\in x$ and one end of $t$ is identified with $p$. They share this end and the edge of $A_x$ identified with $t$. If the check $(z,\nu')$ meets the check $p$, then $\nu'=\nu$ and $p$ is the corner $z$ of $D_x$. They share the ends of the arms toward $z$ of $T_q$ and $T_{q'}$, where $q,q'$ are the two qubits of $x$ in $z$. In particular all checks commute.

\step{(R2)} In the link of a vertex $p$, two edges at $p$ are joined if they bound a common face, and an edge of $A_x$ identified with $t\in T_q$ is joined to the end of $t$ at $p$. If $p$ is the center of $D_x$, the edges at $p$ form a copy of the link of $x$, which is connected. If $p$ is on an arm between the center and the tip, every face at $p$ contains one of the two edges along the arm, and each square at the arm joins these two edges through its edge that leaves the arm. If $p$ is a tip, every face of the sheet at $p$ contains the last edge of the arm, so the edges of the sheet at $p$ are connected in the link. At any other vertex of a sheet the faces of this sheet form a cycle or a path around it. At a tip or on the rim there is in addition a rung, which bounds a side face with each edge of the rim at $p$. The vertices of $T_q$ at $p$ are joined to edges at $p$, since every vertex of $T_q$ is the end of an edge of $T_q$. The link of a face is a cycle of length four. In the link of an edge $t$ of $T_q$ the two ends of $t$ are both joined to each edge of $A_x$ identified with $t$, and there is at least one by (R3). The link of $(z,\nu)$ is the link of $z$ in $\cC$: for $q,q'\in z$ that lie in a common $x$, the corner $z$ of $A_x$ contains the corresponding ends of $T_q$ and $T_{q'}$.

\step{(R3)} By (R3) for $\cC$, every edge of $A_x$ bounds a face, since every qubit of $x$ lies in some $z$, and every vertex of $T_q$ is the end of an edge and is identified with a vertex of some $A_x$. No check is empty.
\end{proof}

So the construction can be repeated, and the lemmas of this section apply at every level.

\subsection{Sheet step: \texorpdfstring{$X$}{X} errors under \texorpdfstring{$\mathsf R_X$}{RX}}

We use two topological facts. The graph $T_q$ is connected, since $q$ lies in some $Z$ check. If $\mathrm du=0$, then $u=\mathrm dy$ for some $y$. Indeed, the rim is a subdivision of the link of $x$, each sheet is a cone over it, and the rungs and side faces form a cylinder between the two rims. Hence $A_x$ is a subdivided suspension of the link. Its first cohomology and its first homology vanish because the link is connected.

For a coarse error $b$, a set of qubits of $\cC$, let $\iota b=(0,v)$, where $v=1$ on all vertices of $T_q$ for $q\in b$ and $v=0$ elsewhere. For a set $s$ of coarse $Z$ checks let $\iota s=\{(z,\nu):z\in s,\nu=1,2\}$. By \eqref{eq:syndrome}, $\partial_1(\iota b)=\iota(\partial_1 b)$.

The next lemma and Proposition~\ref{prop:parity}(ii) are the two steps of coarse-graining in the proof of \cite[Lemma~7.6]{BDL}.

\begin{lemma}[Closed errors in a sheet step]\label{lem:sheetB}
Let $(u,v)$ be a closed $X$ error of $\mathsf R_X\cC$. For $\nu=1,2$ let $b_\nu(q)$ be the value of $v$ at the center of sheet $\nu$ of $T_q$, plus the sum of $u$ over the arms of $q$ on sheet $\nu$ of all $A_x$ with $x\ni q$. Then $b_\nu$ is a closed error of $\cC$, and $2|b_\nu|\le|(u,v)|$ for one of the two values of $\nu$. If $b_\nu$ is the product of a set $y$ of checks, then $(u,v)$ is a product of checks in patches $A_x$ with $x\in y$ or $u\ne0$ on $A_x$.
\end{lemma}
\begin{proof}
The qubits that enter $b_1(q)$ and $b_2(q)$, for all $q$, are distinct. Therefore $|b_1|+|b_2|\le|(u,v)|$, which gives the bound. Since $\mathrm du=0$, there is $y_0$ with $u=\mathrm dy_0$. We may choose $y_0=0$ at the center of sheet $\nu$ of each $A_x$, since adding a constant on $A_x$ does not change $\mathrm dy_0$, and $y_0=0$ on every $A_x$ where $u=0$. Then the sum of $u$ over the arm of $q$ on sheet $\nu$ of $A_x$ is the value of $y_0$ at the tip. The function $v'=v+g_0y_0$ satisfies $\mathrm dv'=\mathrm dv+g_1\mathrm dy_0=\mathrm dv+g_1u=0$, so it is constant on each $T_q$. Its value at the center of sheet $\nu$ is $b_\nu(q)$. Hence
\[
 (u,v)=(\mathrm dy_0,g_0y_0)+\iota b_\nu .
\]
The first term is a product of checks and closed. So $\iota(\partial_1 b_\nu)=\partial_1(\iota b_\nu)=0$, and $b_\nu$ is closed. If $b_\nu$ is the product of the checks in $y$, let $y_1$ be equal to $1$ on all vertices of $A_x$ for $x\in y$. Then $\mathrm dy_1=0$ and $g_0y_1$ is constant on $T_q$, equal to the number of $x\in y$ that contain $q$, which is $b_\nu(q)$. So $(u,v)$ is the product of the checks in $y_0+y_1$.
\end{proof}

For property (A) we must \emph{clean} a patch, that is, move all its excitations to the copies $(z,\nu)$ of coarse checks, without creating many new ones. This is the content of the next two lemmas, which are \cite[Lemmas~4.8 and 4.12]{BDL} in our setting.

\begin{lemma}[Cleaning a check patch]\label{lem:cleanA}
Let $\zeta$ be a set of faces of $A_x$ with $\zeta=\mathrm du$ for some $u$. Then there is $u_0$ on the edges of $A_x$ with $\mathrm du_0=\zeta$ and $|g_1u_0|\le|\zeta|$.
\end{lemma}
\begin{proof}
We call the faces in $\zeta$ particles. Adding an edge to $u_0$ moves a particle across this edge, or creates or removes particles in the faces at the edge. Such an operation changes $g_1u_0$ only if the edge is identified with an edge of some $T_q$. An edge of the rim, on either sheet, is identified with one such edge and changes one bit. The rung at a corner $z$ is identified with a rung of $T_q$ and with one of $T_{q'}$, where $q,q'$ are the qubits shared by $x$ and $z$, and it changes two bits. We shall not use the rungs at the corners. All other edges change nothing.

For each square of $D_x$ there are four regions: the faces of the square on sheet $1$, those on sheet $2$, and the side faces over each of the two sides of the square on the rim. A particle moves freely within a region. It crosses from a sheet to one of the two side regions through an edge of the rim, at cost one. Let $\nu$ be the sheet that contains at most as many particles as the other sheet $\nu'$. We move all particles to sheet $\nu'$. Each particle on sheet $\nu$ crosses twice, and each particle in a side region once. The cost is at most twice the number on sheet $\nu$ plus the number in side regions, which is at most $|\zeta|$.

Now all particles are on sheet $\nu'$, and we collect those of each square in one face. Let $\pi$ be the set of squares with an odd number of particles. The parity of the total number of particles in the four regions of a square is changed only by edges on the arms and by the rungs at the tips. Such an edge changes it for all squares at this arm. The moves so far used no such edge, so $\pi$ is also the set of squares with an odd number of faces of $\zeta$. Since $\zeta=\mathrm du$, the set $\pi$ is a sum of sets of the form \{squares at the arm of $q$\}. Adding, for each $q$ in this sum, one edge of the arm of $q$ on sheet $\nu'$ makes all parities even, at no cost, and the remaining particles cancel in pairs within the squares.
\end{proof}

\begin{lemma}[Cleaning a qubit patch]\label{lem:cleanT}
Let $\zeta$ be a set of edges of $T_q$ with $\zeta=\mathrm dv$ for some $v$. Then there is $v_0$ on the vertices of $T_q$ with $\mathrm dv_0=\zeta$ such that $v_0=1$ on at most $|\zeta|$ of the ends of arms.
\end{lemma}
\begin{proof}
There are two solutions, $v$ and $v+1$. Suppose first that $v$ has the same value at the two centers. Choose $v_0$ to vanish there. If $v_0=1$ at an end, then the arm to this end contains an edge of $\zeta$, and different arms have different edges. Suppose now that $v$ has different values at the two centers. For each $z\ni q$ the two arms toward $z$ and the rung between their ends join the centers, so they contain an edge of $\zeta$. Hence $|\zeta|$ is at least the number of $z\ni q$. This number is half the number of ends, and one of the two solutions is $1$ on at most half of the ends.
\end{proof}

\begin{proposition}[Decoder in a sheet step]\label{prop:sheetA}
For every attainable $Z$ syndrome $s$ of $\mathsf R_X\cC$ there are an $X$ error $e$ and an attainable syndrome $s'$ of $\cC$ with $s=\partial_1 e+\iota s'$ and $2|s'|\le|s|$. Both are computed patch by patch.
\end{proposition}
\begin{proof}
Write $s=(\zeta,\zeta',\mu)$ as in \eqref{eq:syndrome}. By Lemma~\ref{lem:cleanA}, applied to each $A_x$, there is $u_0$ with $\mathrm du_0=\zeta$ and $|g_1u_0|\le|\zeta|$. The syndrome $s+\partial_1(u_0,0)=(0,\zeta'+g_1u_0,\mu)$ is attainable, say by $(u_1,v_1)$. Since $\mathrm du_1=0$, there is $y$ with $u_1=\mathrm dy$, and after subtracting the product of the checks in $y$ we may assume $u_1=0$, that is, $\zeta'+g_1u_0=\mathrm dv_1$. By Lemma~\ref{lem:cleanT}, applied to each $T_q$, there is $v_0$ with $\mathrm dv_0=\zeta'+g_1u_0$ and at most $|\zeta'|+|\zeta|$ ends with $v_0=1$. Let $e=(u_0,v_0)$. Then $s+\partial_1 e=(0,0,\mu')$ with $\mu'=\mu+g_2v_0$ and $|\mu'|\le|\mu|+|\zeta'|+|\zeta|=|s|$, since each end lies in one check $(z,\nu)$. This syndrome is produced by $(0,v_1+v_0)$, and $\mathrm d(v_1+v_0)=0$, so $v_1+v_0$ is constant on each $T_q$ and equals $\iota b$ for a coarse error $b$. Hence $\mu'=\iota(\partial_1 b)$. Both sheets carry the same syndrome $s'=\partial_1 b$, and $2|s'|=|\mu'|\le|s|$.

For every $A_x$ and every $\zeta$ of the form $\mathrm du$ we fix one such $u_0$, and for every $T_q$ and every argument of the form $\mathrm dv$ one such $v_0$, equal to $0$ if the argument is $0$. For all other arguments we put $u_0=0$ and $v_0=0$, and for every set of checks we define $s'(z)$ as the value of $\mu+g_2v_0$ at $(z,1)$. They do not occur for attainable syndromes, but in this way the maps are defined on all sets of checks, as Definition~\ref{def:AB} requires. The maps are local: $u_0$ on $A_x$ is determined by $\zeta$ on $A_x$, $v_0$ on $T_q$ by $\zeta'$ on $T_q$ and by $\zeta$ on the $A_x$ with $x\ni q$, and $s'(z)$ by $\mu(z,1)$ and by $v_0$ on the $T_q$ with $q\in z$.
\end{proof}

If $s$ is supported on the copies $(z,\nu)$, then $u_0=0$ and $v_0=0$, and $s$ is attainable only if both sheets carry the same attainable syndrome. This is the first fact used in Lemma~\ref{lem:pattern}.

\subsection{Parity step: \texorpdfstring{$Z$}{Z} errors under \texorpdfstring{$\mathsf R_X$}{RX}}

A $Z$ error of $\mathsf R_X\cC$ is again a pair $(u,v)$ of functions on edges and on vertices of the $T_q$. It violates the $X$ checks $p$ with $(\mathrm d^{\!*}u+g_0^*v)(p)=1$, where $(\mathrm d^{\!*}u)(p)$ is the sum of $u$ over the edges of $A_x$ at $p$, and $(g_0^*v)(p)$ is the sum of $v$ over the vertices of the $T_q$ identified with $p$.

Fix a vertex $p_x$, the center of the first sheet, in each $A_x$, and the center $t_q$ of the first sheet in each $T_q$. For a set $s$ of coarse $X$ checks let $\iota s=\{p_x:x\in s\}$. For a coarse error $b$ let $\iota b=(u,v)$, where $v=1$ at $t_q$ for $q\in b$, and $u$ on $A_x$ is the sum of fixed paths from $p_x$ to the vertices identified with these $t_q$. Then $\partial_1(\iota b)=\iota(\partial_1 b)$.

\begin{proposition}[Parity step]\label{prop:parity}
(i) For every attainable $X$ syndrome $s$ of $\mathsf R_X\cC$ let $s'(x)$ be the parity of the number of excitations of $s$ in $A_x$. Then $s'$ is attainable, $|s'|\le|s|$, and $s=\partial_1 e+\iota s'$ for a $Z$ error $e$ that is computed patch by patch.

(ii) For every closed $Z$ error $(u,v)$ let $b(q)$ be the parity of $v$ on $T_q$. Then $b$ is a closed error of $\cC$ and $|b|\le|(u,v)|$. If $b$ is the product of a set $y$ of checks, then $(u,v)$ is a product of checks $(z,1)$ with $z\in y$, of edges of those $T_q$ that contain a point of $v$ or belong to a $z\in y$, and of faces of the $A_x$ that meet these $T_q$ or contain an edge of $u$.
\end{proposition}
\begin{proof}
Let $(u,v)$ be any $Z$ error with syndrome $s$ and let $b(q)$ be the parity of $v$ on $T_q$. The sum of $\mathrm d^{\!*}u$ over the vertices of $A_x$ vanishes, since every edge has two ends. The sum of $g_0^*v$ over $A_x$ is $\sum_{q\in x}b(q)$. Hence the parity of $s$ on $A_x$ is $(\partial_1 b)(x)$. This shows that $s'=\partial_1 b$ in (i) and that $b$ is closed in (ii). The bounds on $|s'|$ and $|b|$ hold because an odd number is at least one. In (i) let $e=(u_0,0)$, where $u_0$ on $A_x$ is the sum of fixed paths from the excitations in $A_x$ to $p_x$. Then $s+\partial_1 e=\iota s'$. These formulas define $e$ and $s'$ for every set $s$ of $X$ checks, as Definition~\ref{def:AB} requires, and the empty set gives $e=0$ and $s'=\emptyset$.

In (ii) let $b$ be the product of the $Z$ checks in $y$, and let $v_1=1$ on the qubits of the checks $(z,1)$ with $z\in y$, counted modulo $2$. The parity of $v_1$ on $T_q$ is $b(q)$. So $v+v_1$ has even parity on the connected graph $T_q$ and is a sum of endpoints of paths. It is the $v$-part of a product of checks of edges $t\in T_q$, which we choose empty if $v=v_1$ on $T_q$. After multiplying $(u,v)$ by these checks and by the checks $(z,1)$ with $z\in y$ we have $v=0$ and $\mathrm d^{\!*}u=0$. Thus $u$ is a cycle on each $A_x$, and it is a sum of boundaries of faces, because the first homology of $A_x$ vanishes. This is a product of checks.
\end{proof}

If $s$ is supported on the vertices $p_x$, then $s=\iota s'$, and by (i) $s$ is attainable only if $s'$ is. This is the second fact used in Lemma~\ref{lem:pattern}.

\subsection{Metachecks}\label{sec:metachecks}

We now determine the metachecks of the codes $\cC_0,\dots,\cC_{2k}$ and show that the local ones are sufficient, as property (A) requires. A metacheck is a set of checks with product $1$. We consider the two types of checks separately, since the parts of a metacheck that consist of $X$ checks and of $Z$ checks are themselves metachecks. A set $m$ of checks of one type is a metacheck if and only if every qubit belongs to an even number of checks in $m$, and equivalently, if $m$ has an even number of elements in common with $\partial_1 b$ for every error $b$. The checks of $\cC_0$ are independent, so that $\cC_0$ has no nonempty metacheck. For a metacheck $m$ of level $\ell+1$ let $m'$ be the set \eqref{eq:mprime} of checks of level $\ell$. In a sheet step a coarse check $z$ belongs to $m'$ if $m$ contains exactly one of $(z,1)$ and $(z,2)$, and in a parity step $x\in m'$ if $p_x\in m$.

\begin{proposition}[Hierarchy of metachecks]\label{prop:meta}
There is a constant $C$ that depends only on the geometric bounds such that the following holds for each type of checks and all $0\le\ell<2k$.
\begin{enumerate}
\item[(i)] If $m$ is a metacheck of level $\ell+1$, then $m'$ is a metacheck of level $\ell$, and $|m|\ge3\,|m'|$.
\item[(ii)] Every metacheck of level $\ell$ equals $m'$ for a metacheck $m$ of level $\ell+1$ in the patches of the elements of $m'$, of their qubits and of the checks that contain these qubits. In particular $|m|\le C|m'|$. In a parity step $m$ is determined by $m'$.
\item[(iii)] In a sheet step every metacheck $m$ with $m'=\emptyset$ is a sum of metachecks with at most $C$ elements, each of which lies in the patches of one coarse qubit and of the coarse checks that contain it, or of one coarse check and its qubits.
\end{enumerate}
\end{proposition}

\begin{proof}
\step{(i)} For every set $u$ of checks of level $\ell$ the numbers $|m\cap\iota u|$ and $|m'\cap u|$ have the same parity. It was shown after \eqref{eq:mprime} that $m'$ is a metacheck.

Consider a sheet step, in the notation for $Z$ checks under $\mathsf R_X$. A vertex of $T_q$ belongs to the checks of the edges of $T_q$ at this vertex and, if it is the end of the arm toward $z$ on sheet $\nu$, to $(z,\nu)$. Therefore $m$ contains all edges of an arm or none. At the two ends of the arms toward $z$ the same rung enters. If $z\in m'$, then $m$ contains exactly one of $(z,1)$ and $(z,2)$, and it follows that $m$ contains exactly one of the two arms of $T_q$ toward $z$, for each $q\in z$. By (R1) and (R3) $z$ has at least two qubits. So every $z\in m'$ accounts for at least $1+2h\ge3$ elements of $m$, and these are different for different $z$. In a parity step $m$ is a set of vertices of the patches $A_x$. An edge of $A_x$ belongs only to the checks at its two ends. Since $A_x$ is connected, $m$ contains all vertices of $A_x$ or none, and all of them if $x\in m'$. There are at least $8$ of them, namely the center, two tips and a corner on each of the two sheets.

\step{(ii)} In a parity step $m$ is, by the last argument, the union of the vertex sets of the $A_x$ with $x\in m'$. Conversely, this union is a metacheck. An edge of $A_x$ belongs to two of its elements or to none, and a vertex of $T_q$ belongs to one check in every $A_x$ with $x\ni q$, and the number of $x\in m'$ that contain $q$ is even. In a sheet step let $m$ contain, for all $z\in m'$ and $q\in z$, the check $(z,1)$ and the edges of the arm of $T_q$ toward $z$ on the first sheet. Every vertex of $T_q$ belongs to an even number of these checks. At the center this holds because $q$ lies in an even number of $z\in m'$. For a check $x$ let $a_x$ be the set of those edges of $A_x$ that are identified with one of these edges. The set $a_x$ is a cycle in the rim of the first sheet: at the tip of $q\in x$ it has an even number of edges, and at the corner $z\in m'$ it has two, one for each of the two qubits in $x$ and $z$. The sheet is a cone, so that its first homology vanishes and $a_x$ is the boundary of a set of faces of the first sheet. We add these faces to $m$. Then every qubit belongs to an even number of checks in $m$. Only patches $A_x$ of checks $x$ that contain a qubit of some $z\in m'$ are involved, and this gives the location of $m$ and the bound on $|m|$.

\step{(iii)} Let $m'=\emptyset$. For a check $z$ let $m_z$ consist of $(z,1)$, $(z,2)$ and the rungs toward $z$ of all $T_q$ with $q\in z$. This is a metacheck. The end of an arm toward $z$ belongs to $(z,\nu)$ and to one rung. The rung of $A_x$ at the corner $z$ is identified with the rungs of $T_q$ and of $T_{q'}$, where $q,q'$ are the two qubits in $x$ and $z$. By assumption $m$ contains both of $(z,1)$ and $(z,2)$ or none of them. We add $m_z$ in the first case and obtain a metacheck without elements of the form $(z,\nu)$. Its edges in every $T_q$ form a cycle, that is, every vertex of $T_q$ belongs to an even number of them. The cycles in $T_q$ are generated by those that consist of the arms toward $z$ and $z_1$ on both sheets and the two rungs, for $z,z_1\ni q$. For such a cycle $a$ and every $x\ni q$, the edges of $A_x$ that are identified with $a$ form a cycle in $A_x$, which is the boundary of a set of faces, since the first homology of $A_x$ vanishes. The union of $a$ and these faces is a metacheck. Adding metachecks of this form, we obtain one that contains only faces. Its part in each $A_x$ is a metacheck, since the edges of $A_x$ belong only to faces of $A_x$ and to checks in some $T_q$. The number of elements is bounded in all three cases.
\end{proof}

We call a metacheck $m$ of level $\ell+1$ \emph{new} if $m'=\emptyset$. In a parity step only the empty set is new, since $m$ is determined by $m'$. In a sheet step the new metachecks are generated by those that were found in the proof of (iii), and we take these generators as the \emph{local metachecks} of level $\ell+1$. They include the metachecks $m_z$, which consist of the two copies $(z,1)$, $(z,2)$ of a coarse check $z$ and of the rungs toward $z$. So either both copies of $z$ are excited or none of them, unless an odd number of these rungs is excited.

\begin{lemma}[Local metachecks are sufficient]\label{lem:levelwise}
Let $t$ be a set of checks of level $\ell+1$ of one type that satisfies all local metachecks. Let $\mathsf D(t)$ be the set of checks of level $\ell$ that is computed from $t$ in Proposition~\ref{prop:sheetA} or~\ref{prop:parity}. Then
\[
 t=\partial_1e+\iota\mathsf D(t)\qquad\text{for some error }e .
\]
So a set $t$ of checks is attainable if and only if it satisfies all local metachecks and $\mathsf D(t)$ is attainable.
\end{lemma}
\begin{proof}
The set $t$ satisfies every new metacheck, since these are sums of local ones. A metacheck $m$ is new if and only if $|m\cap\iota u|$ is even for all sets $u$ of checks of level $\ell$, since $|m\cap\iota u|\equiv|m'\cap u|$. So by linear algebra $t=a+\iota u$ with an attainable $a$ and some $u$. We claim that $\mathsf D(t)=\mathsf D(a)+u$. In a sheet step $\iota u$ consists of pairs $(z,1),(z,2)$, and the functions $u_0$ and $v_0$ in the proof of Proposition~\ref{prop:sheetA} depend only on the other checks. In a parity step $\iota u$ contains the one vertex $p_c$ of the patch of every $c\in u$, and this changes the parity there. Since $a=\partial_1e+\iota\mathsf D(a)$ for an error $e$, we obtain $t=\partial_1e+\iota\mathsf D(t)$.

If $\mathsf D(t)=\partial_1b$, then $t=\partial_1(e+\iota b)$ is attainable. Conversely, an attainable $t$ satisfies all metachecks, and $\mathsf D(t)$ is attainable by Propositions~\ref{prop:sheetA} and~\ref{prop:parity}.
\end{proof}

It follows that $|m\cap t|\equiv|m'\cap\mathsf D(t)|$ modulo $2$ for every metacheck $m$ of level $\ell+1$. If the local metachecks are imposed at every level, the conditions of all other metachecks are therefore satisfied as well.

\subsection{The recursive construction}

\begin{theorem}[Properties (A) and (B) of the BDL code]\label{thm:bdl}
The codes $\cC_0,\dots,\cC_{2k}$ encode one qubit each. With the positions constructed in \cite{BDL} they form a hierarchical family, and $\cC_{2k}$ has the properties (A) and (B), where the constant $r_0$ depends only on those in (G1)--(G3).
\end{theorem}
\begin{proof}
The bounds (G1)--(G3) and the locality of the maps are discussed after the proof. By Lemma~\ref{lem:regular} all codes are regular. Under $\mathsf R_X$ the sheet step applies to $X$ errors and the parity step to $Z$ errors, and under $\mathsf R_Z$ the other way round. In each of two consecutive steps the number of excitations of neither type increases, and for each type it is halved in one of them. With the maps of Propositions~\ref{prop:sheetA} and~\ref{prop:parity}(i) this gives $s^{(\ell+1)}=\partial_1 e^{(\ell+1)}+\iota s^{(\ell)}$ and the bounds \eqref{eq:decode} for attainable $s^{(\ell+1)}$. By Lemma~\ref{lem:levelwise} the local metachecks and the attainability of $s^{(\ell)}$ decide whether $s^{(\ell+1)}$ is attainable. This is property (A). Property (B) is Lemma~\ref{lem:sheetB} and Proposition~\ref{prop:parity}(ii). The parent of the patch of each check that appears there is reached from an element of $y$, or from the parent of a patch that contains a qubit of the error, in at most two steps between a check and a qubit in it. So the distance of these checks in $\cG$ from the error or from $y$ is bounded.

For the number of logical qubits consider closed errors of one type modulo products of checks. In both steps the map from closed errors to their images, in the sheet step with $\nu=1$, is linear, and well defined modulo products of checks: the image of a product of checks is a product of checks. In the sheet step the image of the product of the checks in $y$ is the product of those $x$ for which $y=1$ at the center of the first sheet of $A_x$. In the parity step the image of a face or of an edge of $T_q$ is empty, and that of $(z,\nu)$ is $z$. The map is injective modulo checks by property (B), and surjective since the image of $\iota b$ is $b$. The number of logical qubits does not change.
\end{proof}

\textbf{Geometry.} Positions in $\RR^3$ for all elements of all levels are constructed in \cite[Sec.~3, Thm.~3.16, and Sec.~7.3]{BDL}. When a code is replaced, positions are dilated by a fixed factor and the elements of a patch are placed at bounded distance from the dilated position of its parent, with a density that is bounded uniformly in the level. This gives (G1)--(G3) with constants $\lambda$, $r_1$ and $\varrho$. Here $\lambda>2$, because each replacement multiplies the number of qubits by at least $9$, while by (G2) and (G3) level $\ell$ has at most of order $\lambda^{3\ell}$ elements. Indeed, a coarse qubit gives at least $4$ vertices of $T_q$ and at least $3$ edges, namely its arms and the rung at its tip in one $A_x$. Every pair $(x,z)$ with common qubits gives at least $5$ edges, four on the rims and the rung at the corner, and there are at least half as many such pairs as coarse qubits. The arm length $h$ is fixed. By construction each of the maps above reads and writes only in patches whose parents are equal, are a check and a qubit in it, or are two checks that share a qubit. By Proposition~\ref{prop:meta}(iii) a local metacheck lies in the patches of one coarse qubit or check and of its neighbors. So all distances involved are at most $3\lambda r_1$, and after replacing $r_1$ by $3r_1$ the maps are local in the sense of Section~\ref{sec:geometry}, and the checks of a local metacheck are near one element of the coarser level. This completes the verification of Definition~\ref{def:AB}.

As the coarse-graining rule of $z$ in a sheet step, in the sense of Section~\ref{sec:erasure}, we take the one that reads the copies $(z,1)$ and $(z,2)$, all edges of the $T_q$ with $q\in z$, and all faces of the $A_x$ with $x\ni q$ for some $q\in z$. In fact the value at $z$ does not depend on $(z,2)$, but we include it for symmetry. In a parity step the rule of $x$ reads all vertices of $A_x$.

\subsection{The number of metachecks}\label{sec:count}

The rest of this section is not used in the proof of Theorems~\ref{thm:main} and~\ref{thm:decay}. The map $m\mapsto m'$ is linear with respect to addition modulo $2$. By Proposition~\ref{prop:meta}(ii) we can choose for every metacheck of level $\ell$ a metacheck of level $\ell+1$, and by repeating this step a metacheck of the physical level. We call it a lift. Since $\cC_0$ has no metachecks, it follows by induction over the levels that every metacheck of $\cC_{2k}$ is a sum of lifts of local metachecks, one family for every sheet step. A lift of a local metacheck from level $\ell$ lies in a ball of radius of order $\lambda^{2k-\ell}$, and by Proposition~\ref{prop:meta}(i) it has at least $3^{2k-\ell}$ elements. For the finest levels one obtains the metachecks of bounded size. Corollary~\ref{cor:pieces} shows that the metachecks up to any fixed size are not sufficient to characterize the attainable syndromes.

We now count the metachecks. Metachecks are called independent if they are linearly independent with respect to addition modulo $2$. Let $\mathcal M_\ell$ be the vector space over $\ZZ_2$ of all metachecks of $\cC_\ell$, so that $\dim\mathcal M_\ell$ is the largest number of independent ones, and let $N_\ell$ be the number of qubits of $\cC_\ell$.

\begin{corollary}[Number of metachecks]\label{cor:count}
Let $\mathsf a=8h^2+16h+6$, where $h$ is the length of the arms. There are constants $c,C>0$ that depend only on the geometric bounds such that, for $1\le\ell\le2k$,
\[
 c\,\mathsf a^\ell\le N_\ell\le C\mathsf a^\ell,\qquad c\,\mathsf a^\ell\le\dim\mathcal M_\ell-\dim\mathcal M_{\ell-1}\le C\mathsf a^\ell .
\]
So, with other constants, the number of independent metachecks that first appear at level $\ell$ lies between $cN^{\ell/2k}$ and $CN^{\ell/2k}$, and the total number $\dim\mathcal M_{2k}$ lies between $cN$ and $CN$.
\end{corollary}
\begin{proof}
\step{Pairs of checks.} Let $p_\ell$ be the number of pairs of an $X$ check and a $Z$ check of $\cC_\ell$ that have a common qubit. We show that $p_{\ell+1}=\mathsf a\,p_\ell$. By symmetry it suffices to consider the step $\mathsf R_X$. By the proof of (R1) in Lemma~\ref{lem:regular}, the $Z$ checks that meet the vertex $v$ of $A_x$ are the faces of $A_x$ at $v$, the edges $t$ of the $T_q$ with $q\in x$ that have an end identified with $v$, and $(z,\nu)$ if $v$ is the corner $z$ on sheet $\nu$. We count the pairs that belong to a given pair $(x,z)$ of level $\ell$. There are $2h^2$ unit squares and $2h$ side faces, each with four vertices. For each of the two qubits $q$ in $x$ and $z$, the arms of $T_q$ toward $z$ on both sheets and the rung between their ends have together $2h+1$ edges, each with two ends. There are two corners. The sum is $4(2h^2+2h)+4(2h+1)+2=\mathsf a$. Since $p_0=4$, we have $p_\ell=4\mathsf a^\ell$.

\step{Qubits.} By (R3) every qubit belongs to both checks of at least one of these pairs, and by (R1) every pair has two qubits in common. So $N_\ell\le2p_\ell$. In the step from $\cC_{\ell-1}$ to $\cC_\ell$ each pair gives $4h^2$ edges of a patch $A_x$ that are neither on an arm of the discs $D_x$ nor rungs. Hence $N_\ell\ge4h^2p_{\ell-1}$, and this gives the first statement.

\step{Metachecks.} By Proposition~\ref{prop:meta} the linear map $m\mapsto m'$ from $\mathcal M_\ell$ to $\mathcal M_{\ell-1}$ is surjective, and in a parity step it is injective. The step from $\cC_{\ell-1}$ to $\cC_\ell$ is a sheet step for one type of checks. For this type the kernel contains the metachecks $m_z$ of the proof of (iii), one for each check $z$ of level $\ell-1$. They are independent, since $(z,1)$ belongs only to $m_z$. Every check has a qubit in common with a check of the other type, and with at most $C$ of them, so that the number of checks of each type at level $\ell$ lies between $cp_\ell$ and $p_\ell$. Therefore the dimension of the kernel is at least $cp_{\ell-1}$ and at most $2p_\ell$. This gives the second statement. The last one follows, because $\cC_0$ has no metachecks and $\sum_{\ell\le2k}\mathsf a^\ell\le2\mathsf a^{2k}$.
\end{proof}

By Proposition~\ref{prop:meta}(i) a metacheck of the physical level whose image at level $\ell$ is not empty has at least $3^{2k-\ell}$ elements. Let $0\le j<2k$. The metachecks with fewer than $3^j$ elements therefore have the image $\emptyset$ at level $2k-j$, and to generate all metachecks one needs at least $\dim\mathcal M_{2k-j}$ further ones. This number is of order $\mathsf a^{-j}N$.

\subsection{Loops}\label{sec:loops}

The loops of an attainable syndrome were defined in Section~\ref{sec:erasure} as the sets of physical excitations in the connected components of the incidence graph. We show two further properties of the loops of the BDL code.

\textbf{Corrections of loops.} Excitations from which the decoder computes the same bit of a correction are tied. Indeed, in a sheet step $u_0$ on $A_x$ depends only on the faces of $A_x$, and $v_0$ on $T_q$ depends only on the edges of $T_q$ and on the faces of the $A_x$ with $x\ni q$. In both cases these checks are read by the coarse-graining rule of a check $z$, by (R3). In a parity step $u_0$ on $A_x$ depends on the vertices of $A_x$, and they are read by the rule of $x$. At level $0$ we choose $e^{(0)}$ additive: an excited $Z$ check $\{0,(1,j),(2,j)\}$ is corrected by Pauli $X$ on the qubit $(1,j)$, and an excited $X$ check $\{0,(i,1),(i,2)\}$ by Pauli $Z$ on the qubit $(i,1)$. For different excitations of the same type these corrections act on different qubits. So every bit of a correction is computed from the excitations of one component. If $\mathfrak r_1,\mathfrak r_2,\dots$ are the components of $\operatorname{rec}(s)$, it follows that
\begin{equation}\label{eq:additive}
 c(s)=\sum_ic(s_{\mathfrak r_i}) .
\end{equation}
The loops can therefore be removed one after the other by their own corrections, and the product of these corrections is $C_s$, up to a phase. This is used in Section~\ref{sec:phase}.

\textbf{Distant pieces.} The next proposition complements Corollary~\ref{cor:pieces}. By that corollary there are pieces with $n$ excitations that have distance at least of order $n^2$ from all other excitations, if distances are measured through common qubits. We show that the distance in $\RR^3$ is at most a constant times a power of $n$.

\begin{proposition}[Distant pieces are large]\label{prop:distant}
There is a constant $c>0$ such that the following holds. Let an attainable physical syndrome of one type be the disjoint union of two sets $p$ and $r$, and suppose that $p$ is not attainable. Then, with $\zeta$ as in \eqref{eq:confinement},
\[
 \min\{|p|,|r|\}\ge c\,\bigl(1+\operatorname{dist}(p,r)\bigr)^{\zeta} ,
\]
where $\operatorname{dist}(p,r)$ is the smallest distance in $\RR^3$ of an element of $p$ from an element of $r$.
\end{proposition}
\begin{proof}
\step{Disjoint lifts of a metacheck.} In a sheet step, for a coarse check $z$ and a sheet $\nu$, let $\mathsf L_\nu z$ consist of $(z,\nu)$, of the edges on sheet $\nu$ of the arms toward $z$ of all $T_q$ with $q\in z$, and of the faces on sheet $\nu$ of the squares that belong to $z$ in all $A_x$. For a set $m$ of checks let $\mathsf L_\nu m$ be the union of the sets $\mathsf L_\nu z$ with $z\in m$. If $m$ is a metacheck, then so is $\mathsf L_\nu m$. Indeed, at the vertices of $T_q$ this was shown in the proof of Proposition~\ref{prop:meta}(ii). An edge of the rim belongs to one face and to one edge of a $T_q$ in $\mathsf L_\nu m$, or to none of them. An edge of an arm of $A_x$ toward the tip of $q$ belongs to one face for every $z\in m$ with $q\in z$, and their number is even. Every other edge belongs to two faces or to none. Moreover $(\mathsf L_\nu m)'=m$. In a parity step let $\mathsf Lm$ be the union of the vertex sets of the patches of all $x\in m$, which has the same two properties. The sets $\mathsf L_\nu z$ for different $(z,\nu)$ are disjoint, and so are the vertex sets of different patches. So from a metacheck $m$ of level $\ell$ we obtain, for every choice $\omega$ of one sheet in every sheet step above level $\ell$, a metacheck $\mathsf L_\omega m$ of the physical level. These sets are disjoint for different $\omega$, and their number is at least $2^{\lfloor(2k-\ell)/2\rfloor}$. For every set $u$ of checks of level $\ell$ we have $|\mathsf L_\omega m\cap\iota^{2k-\ell}u|\equiv|m\cap u|$.

\step{The level at which $p$ is open.} For a metacheck $\hat m$ of the physical level let $\hat m^{(\ell)}$ be its image at level $\ell$ under the maps $m\mapsto m'$, with $\hat m^{(2k)}=\hat m$. Since $p$ is not attainable, $|\hat m\cap p|$ is odd for some $\hat m$, and $\hat m^{(0)}=\emptyset$. Let $\ell$ be the largest level such that $|\hat m\cap p|$ is odd for some $\hat m$ with $\hat m^{(\ell-1)}=\emptyset$. We fix this $\hat m$ and put $m=\hat m^{(\ell)}$, a new metacheck. By the choice of $\ell$ the set $p$ has an even number of elements in common with every $\hat m_1$ for which $\hat m_1^{(\ell)}=\emptyset$. As in the proof of Lemma~\ref{lem:levelwise} it follows that $p=a+\iota^{2k-\ell}u$ with an attainable $a$ and a set $u$ of checks of level $\ell$. Then $|m\cap u|\equiv|\hat m\cap\iota^{2k-\ell}u|\equiv|\hat m\cap p|$ is odd. So there is also a local metacheck $m_1$ of level $\ell$ for which $|m_1\cap u|$ is odd.

\step{Conclusion.} For every $\omega$ we have $|\mathsf L_\omega m_1\cap p|\equiv|\mathsf L_\omega m_1\cap\iota^{2k-\ell}u|\equiv|m_1\cap u|$, which is odd. Since $p\cup r$ is attainable, $|\mathsf L_\omega m_1\cap r|$ is odd as well. The sets $\mathsf L_\omega m_1$ are disjoint, so $p$ and $r$ have at least $2^{\lfloor(2k-\ell)/2\rfloor}$ elements each. Each $\mathsf L_\omega m_1$ lies in a ball of radius $C\lambda^{2k-\ell}$, hence $\operatorname{dist}(p,r)\le C\lambda^{2k-\ell}$. Since $2^{1/2}=\lambda^{\zeta}$, this gives the claim.
\end{proof}

\section{Perturbations exponentially decaying in space}\label{sec:diameter}

\subsection{Section outline}

In this section we prove Theorem~\ref{thm:diameter} for the BDL code of Section~\ref{sec:bdl}. We allow the norm of $V_F$ to decay exponentially in the diameter $d_F$ of its support, even when the number of qubits in $F$ grows as $d_F^3$. The strength of the perturbation is measured by the norm $J_\mu=\normlin{V}{\mu}$ in \eqref{eq:Jmu}, for an arbitrary $\mu>0$. The results of this section have not been formalized in Lean.

The expansion of Section~\ref{sec:clusters} is not suited to this class. A term on a ball of radius $r$ acts on up to order $r^3$ qubits, and further excitations can be attached to each of them. If every history is estimated by its absolute value, these attachments contribute a factor $e^{Cr^3}$, and $e^{-\mu r}$ does not compensate for it. This estimate is too pessimistic, since the attachments are virtual fluctuations that occur also without this term. We therefore estimate the probability of excitations directly, by a Peierls argument for the quantum Gibbs state that needs no expansion. Our argument has four ingredients.

\emph{1. Energy--entropy balance.} For every operator $X\ne0$ the Gibbs state satisfies the inequality
\[
 \langle X^\dagger X\rangle\,\log\frac{\langle X^\dagger X\rangle}{\langle XX^\dagger\rangle}\le\beta\,\langle X^\dagger[H,X]\rangle,\qquad\langle\,\cdot\,\rangle=\tr[\,\cdot\,\rho_\beta] ,
\]
as we recall in Lemma~\ref{lem:eeb}. We apply it to operators $X$ that erase a union $\mathfrak r$ of components of the record. For $V=0$ let $X$ erase $\mathfrak r$ on all syndromes whose record contains $\mathfrak r$ as a union of components, and let $p=\langle X^\dagger X\rangle$ be the probability of these syndromes. Then
\[
 [H_0,X]=-2|s_{\mathfrak r}|X,\quad\langle XX^\dagger\rangle\le1\qquad\Longrightarrow\qquad p\log p\le-2\beta|s_{\mathfrak r}|\,p ,
\]
that is, $p\le e^{-2\beta|s_{\mathfrak r}|}$. So one recovers \eqref{eq:peierlszero}.

\emph{2. Localization.} For $V\ne0$ we have to estimate the energy of the terms $V_F$ that connect the erased part with the rest of the record. If one always erases the components that contain a given set $Q$ of excitations, a single term $V_F$ can join one of them to a large component and thereby change the erased part by a large amount. We therefore choose the erased part at random. Let $E_Q$ be the projection onto the syndromes that contain $Q$. For every syndrome $s\supseteq Q$ we choose $\mathfrak r$ with probabilities $q_s(\mathfrak r)$, and we use the operators
\[
 X_{\mathfrak r}=U_{\mathfrak r}M_{\mathfrak r},\qquad M_{\mathfrak r}=\sum_{s\supseteq Q}\sqrt{q_s(\mathfrak r)}\,P_s,\qquad\sum_{\mathfrak r}M_{\mathfrak r}^2=E_Q ,
\]
where $U_{\mathfrak r}$ erases $\mathfrak r$. The localization error is given by the identity
\[
 \sum_{\mathfrak r}\Bigl(M_{\mathfrak r}V_FM_{\mathfrak r}-\tfrac12\{M_{\mathfrak r}^2,V_F\}\Bigr)=-\tfrac12\sum_{\mathfrak r}[M_{\mathfrak r},[M_{\mathfrak r},V_F]] ,
\]
so we need to control how much $q_s$ changes when $V_F$ connects $s$ to another syndrome $s'$. We use the same random pairs of bits in both records to couple the two choices of the erased part (Lemma~\ref{lem:random}(ii)).

\emph{3. Signs.} The Pauli operator that erases $\mathfrak r$ may cross the support of a term $V_F$ that is far from $\mathfrak r$. In order that $U_{\mathfrak r}$ commutes with all such terms, this operator is multiplied by a sign that depends on the syndrome (Lemma~\ref{lem:sign}). The sign counts modulo $2$ how often the corrections for $s$ cross the operator that erases $\mathfrak r$. In general it is not of the form $\pm(-1)^{|y\cap s|}$ with a set $y$ of checks, so that $U_{\mathfrak r}$ is not a Pauli operator. A Pauli operator would not suffice. Let $\mathfrak r$ be the record of the pattern $\Sigma$ of Lemma~\ref{lem:pattern}. A Pauli operator that erases $\mathfrak r$ and commutes with all single-qubit operators far from $\Sigma$ is a product of operators near the pieces of $\Sigma$. By Corollary~\ref{cor:pieces}(i) these pieces are far apart, and each of them would be attainable, in contradiction to Lemma~\ref{lem:pattern}.

\emph{4. Sparse sets.} Let $p_Q$ be the probability that all checks in $Q$ are violated, and let $Q_F\subseteq Q$ contain the checks that do not meet $F$. The first three steps lead to Proposition~\ref{prop:peierls},
\[
 p_Q\le\max\Bigl\{e^{-\beta|Q|/4},\ (CJ_\mu)^2\max_{F:\,Q_F\ne Q}e^{-2\mu d_F}\,p_{Q_F}\Bigr\} .
\]
At zero temperature only the second alternative is relevant. By a local version of property (A), which we derive from the construction in Section~\ref{sec:bdl}, every bad syndrome contains a set $Q$ of excitations, the leaves of a binary tree, with
\[
 |Q|=c_02^k,\qquad|Q\cap B|\le C(1+d)^{1/2}\quad\text{for every ball $B$ of radius $d$.}
\]
The step from $Q$ to $Q_F$ therefore removes at most $C(1+d_F)^{1/2}$ elements, and it gains the factor $(CJ_\mu)^2e^{-2\mu d_F}$. If $J_\mu$ is sufficiently small, depending on $\mu$ and $\beta_0$, it follows by induction on $|Q|$ that $p_Q\le e^{-\beta_0|Q|/4}$. There are at most $C^{|Q|}$ such sets $Q$, and a union bound yields (Proposition~\ref{prop:rare2})
\[
 \tr[(1-G)\rho_\beta]\le C\,e^{-c_02^k},\qquad\beta\ge\beta_0 .
\]

For the energies we use the zero-temperature stability argument in \cite[Sec.~7 and App.~E]{BDL} (Proposition~\ref{prop:flow}). We need the resulting spectral estimates for the lifetime bound at $\beta\ge\beta_02^k$. The new part is the estimate for bad syndromes at positive temperature.

\subsection{Notation and Peierls estimate}

We use the notation $d_F=\operatorname{diam}F$ and $J_\mu=\normlin{V}{\mu}$, see \eqref{eq:Jmu}. No connectedness of $F$ is assumed. If $V$ is a sum of terms on lattice cubes, one for each cube, with norm at most $Je^{-\mu'r}$ for a cube of side $r$, then $J_\mu\le CJ$ for every $\mu<\mu'/\sqrt3$, with a constant $C$ that depends on $\mu$ and $\mu'$. This is the class of perturbations considered in \cite{BHM}. A perturbation of range $R_0$ and strength $J$ has $J_\mu\le e^{\mu R_0}J$, and for $V$ as in Theorem~\ref{thm:decay} we have $J_\mu\le e^{\mu R_0-\kappa}$ if $\mu R_0\le\kappa$. With $\mu=1$ we see that Theorem~\ref{thm:diameter} contains Theorems~\ref{thm:main} and~\ref{thm:decay}, except for the values of the constants.

In this section we drop the assumptions on $V$ made in Sections~\ref{sec:clusters} to~\ref{sec:storage}, and $\beta_0$ denotes a new constant. The constants are chosen in the following order: $\beta_0$ depends only on the code and its placement, $\varepsilon$ depends in addition on $\mu$, and $c$ and $k_0$ also on $\gamma$. We use that $V$ is Hermitian.

For a set $Q$ of physical checks let
\begin{equation}\label{eq:pQ}
 p_Q=\langle E_Q\rangle,\qquad E_Q=\sum_{s\supseteq Q}P_s,\qquad\langle\,\cdot\,\rangle=\tr[\,\cdot\,\rho_\beta],
\end{equation}
be the probability that all checks in $Q$ are violated. For a set $F$ of qubits let $Q_F$ be the set of those $c\in Q$ that contain no qubit of $F$. Throughout this section $C\ge1$ denotes constants that depend only on the code and its placement and may change from line to line. If they also depend on $\mu$ we write $C_\mu$.

\begin{proposition}[Peierls estimate]\label{prop:peierls}
There is $\beta_0$, depending only on the code and its placement, and for every $\mu>0$ there is $\varepsilon_\mu>0$ such that the following holds. If $J_\mu\le\varepsilon_\mu$, then for every $\beta\ge\beta_0$ and every nonempty $Q$
\begin{equation}\label{eq:peierls}
 p_Q\le\max\Bigl\{e^{-\beta|Q|/4},\ (CJ_\mu)^2\max_{F:\,Q_F\ne Q}e^{-2\mu d_F}\,p_{Q_F}\Bigr\}.
\end{equation}
\end{proposition}

In words, either the excitations in $Q$ have paid for their energy, or a single term $V_F$ accounts for those near $F$. The price of this term depends on its diameter. Nothing is said about other excitations near $F$, and for this reason the number of qubits in $F$ does not appear.

We use the energy--entropy balance inequality \cite{AS,FV} in the following finite-dimensional form.

\begin{lemma}[Energy--entropy balance]\label{lem:eeb}
For every operator $X\ne0$,
\[
 \langle X^\dagger X\rangle\,\log\frac{\langle X^\dagger X\rangle}{\langle XX^\dagger\rangle}\le\beta\,\langle X^\dagger[H,X]\rangle .
\]
\end{lemma}
\begin{proof}
In the eigenbasis of $H$, with Gibbs weights $p_i$, let $a_{ij}=p_j|X_{ij}|^2$ and $b_{ij}=p_i|X_{ij}|^2$. Then $\langle X^\dagger X\rangle=\sum a_{ij}$ and $\langle XX^\dagger\rangle=\sum b_{ij}$. Since $\beta(E_i-E_j)=\log(p_j/p_i)$, the right side is $\sum a_{ij}\log(a_{ij}/b_{ij})$, where the terms with $X_{ij}=0$ are omitted. By convexity this is at least $(\sum a_{ij})\log(\sum a_{ij}/\sum b_{ij})$.
\end{proof}

We shall choose for $X$ operators that erase a part of the record which contains $Q$. The next two subsections study how a term $V_F$ changes a record, and which part should be erased.

\subsection{How one term changes a record}

In this section $\cG$ is the space--scale graph with range $r_2=4\lambda^2r_1$. For two bits, of any level, let $\operatorname{dist}$ be the distance of their elements in $\cG$. There is a constant $\mathfrak b\ge2$ such that at most $\mathfrak b^{\,h+1}$ bits have distance at most $h$ from a given one. Moreover,
\begin{equation}\label{eq:climb}
 \operatorname{dist}(u,v)\le2\log_\lambda(1+a)+C
\end{equation}
if $u,v$ have the same level and positions at distance at most $a$. Indeed, by (G2) the ancestors $j$ levels up have distance at most $\lambda^{-j}a+4r_1$, and they are joined in $\cG$ once this is at most $r_2$, or at level $0$.

For every nonempty $F$ fix a qubit $x_F\in F$. Let $a_n$ be its ancestor at level $n$, and
\begin{equation}\label{eq:base}
 j_F=\min\{2k,\lceil\log_\lambda(1+d_F)\rceil\},\qquad n_F=2k-j_F,\qquad b_F=a_{n_F}.
\end{equation}
At the level of the element $b_F$ the ancestors of the qubits in $F$ lie in a ball of bounded radius. We call two attainable syndromes $s,s'$ \emph{$F$-equivalent} if $s+s'=\partial_1\sigma$ for an error $\sigma$ on $F$. The operator $V_F$ maps the range of $P_s$ into the sum of the ranges of $P_{s'}$ with $s'$ $F$-equivalent to $s$. We write $D(s,s')$ for the set of bits in which $\operatorname{rec}(s)$ and $\operatorname{rec}(s')$ differ.

\begin{lemma}[Changes follow the record]\label{lem:chain}
Let $s,s'$ be $F$-equivalent and $u\in D(s,s')$. Then $\operatorname{dist}(u,b_F)\le j_F+C$, or there are bits $w_1,\dots,w_i$ of $\operatorname{rec}(s)$ with
\[
 \operatorname{dist}(u,w_1)\le C,\qquad\operatorname{dist}(w_j,w_{j+1})\le C,\qquad\operatorname{dist}(w_i,b_F)\le C .
\]
\end{lemma}
\begin{proof}
Let $p_n=\lambda^{n-2k}x(x_F)$, a point at distance at most $2r_1$ from the position of $a_n$. As in \eqref{eq:cone}, the bits of $D(s,s')$ at level $n$ lie at distance at most $\lambda^{n-2k}d_F+C$ from $p_n$. At level $0$ this is trivial, since this level is a fixed finite set. For $n\ge n_F$ their ancestors at level $n_F$ lie within $C$ of $p_{n_F}$, or $n_F=0$. So \eqref{eq:climb} gives the first alternative.

For $n\le n_F$ the bits of $D(s,s')$ lie within $C$ of $p_n$. Let $t_n=s^{(n)}+s'^{(n)}$. It is attainable, as a sum of two attainable syndromes, and has at most $C$ excitations. Let $l_1$ be a constant integer, to be chosen, and suppose that for some $n$ with $l_1\le n\le n_F$ and all levels $n-l_1,\dots,n$ the record of $s$ has no excitation within a distance $C$ of the points $p_i$. Then $s'^{(n)}$ is the disjoint union of $t_n$ and $s^{(n)}$, and if the distance in the assumption is large enough, no output bit of the decoder depends on both sets. The decoder is local and sends $0$ to $0$, so it treats the two sets separately, and the same holds at the next $l_1$ levels. Hence $t_{n-1},\dots,t_{n-l_1}$ are obtained by decoding $t_n$ alone. By \eqref{eq:decode} the number of excitations is halved in every two steps, and $t_{n-l_1}=0$ if $l_1$ is large enough. Then $s$ and $s'$ have the same bits at all levels up to $n-l_1$.

Now let $u\in D(s,s')$ have level $n<n_F$. If $n>n_F-l_1$, then $\operatorname{dist}(u,b_F)\le C$ by \eqref{eq:climb}. Otherwise, by what we have shown, among any $l_1+1$ consecutive levels between $n$ and $n_F$ there is one at which $\operatorname{rec}(s)$ has an excitation within $C$ of $p_i$, and hence at distance at most $C$ from $a_i$ in $\cG$. These excitations, ordered by level, form the sequence $w_1,\dots,w_i$.
\end{proof}

The next lemma collects two properties of the maps $\iota$ of the BDL code. For errors $a,b$ of the same level let $\langle a,b\rangle\in\{0,1\}$ be $1$ if the corresponding Pauli operators anticommute. It is additive modulo $2$ in both arguments. For a set $y$ of checks let $\mathsf S(y)$ be the error of their product. Then $\langle\mathsf S(y),a\rangle=|y\cap\partial_1 a|$ modulo $2$.

\begin{lemma}\label{lem:iota}
(i) $\langle\iota a,\iota b\rangle=\langle a,b\rangle$. (ii) Let $x$ be an error of level $\ell+1$ with $\partial_1 x=\iota t$ for a set $t$ of checks of level $\ell$. Then $x=\mathsf S(y)+\iota x'$, where $\partial_1 x'=t$, $x'$ is supported near $x$, and the checks in $y$ have distance at most $C$ from $x$. If $x$ is closed, one can take for $x'$ the image of $x$ in property (B).
\end{lemma}
\begin{proof}
The two types of errors can be treated separately. We consider the replacement $\mathsf R_X$; for $\mathsf R_Z$ the types are exchanged. For an $X$ error $a$, $\iota a=(0,v)$ with $v=1$ on all vertices of $T_q$, $q\in a$. For a $Z$ error $b$, $\iota b=(u,v)$ with $v=1$ exactly at the points $t_q$, $q\in b$. The two sets have $|a\cap b|$ qubits in common, which proves (i).

For (ii) let first $x=(u,v)$ be an $X$ error. Since $\iota t$ consists of checks $(z,\nu)$, \eqref{eq:syndrome} gives $\mathrm du=0$ and $g_1u+\mathrm dv=0$. Only these two equations were used in the proof of Lemma~\ref{lem:sheetB} for $x=\mathsf S(y_0)+\iota b_\nu$, with $y_0=0$ on all $A_x$ on which $u=0$. If $x$ is closed we choose $\nu$ as in property (B). Let now $x=(u,v)$ be a $Z$ error, and let $b(q)$ be the parity of $v$ on $T_q$. By the proof of Proposition~\ref{prop:parity}, $(\partial_1 b)(x)$ is the parity of $\partial_1 x$ on $A_x$, so $\partial_1 b=t$. Then $x+\iota b$ is closed and its image is $b+b=0$. By Proposition~\ref{prop:parity}(ii) it is a product of checks near $x$. In both cases $\iota(\partial_1 x')=\partial_1(\iota x')=\partial_1 x=\iota t$, and $\partial_1 x'=t$ because $\iota$ is injective on sets of checks.
\end{proof}

We use the components of $\operatorname{rec}(s)$ defined in Section~\ref{sec:erasure}. Tied bits are joined in $\cG$. By Proposition~\ref{prop:removable}(b), every union $\mathfrak r$ of components of $\operatorname{rec}(s)$ is itself the record of an attainable syndrome $s_{\mathfrak r}$, a union of loops, and $s+s_{\mathfrak r}$ is the syndrome that remains when $\mathfrak r$ is erased. Let $c(\mathfrak r)=c(s_{\mathfrak r})$ be the correction \eqref{eq:correction}, and $C_{\mathfrak r}$ the Pauli operator with this error. It erases $\mathfrak r$, but it may cross the support of $V_F$ for terms $F$ far from all bits of $\mathfrak r$. The next lemma removes the resulting signs. The sum in it runs over all $s$ for which $\mathfrak r$ is a union of components of $\operatorname{rec}(s)$.

\begin{lemma}[Erasing commutes with distant terms]\label{lem:sign}
There are signs $\eta_{\mathfrak r}(s)=\pm1$ such that $U_{\mathfrak r}=\sum_s\eta_{\mathfrak r}(s)\,C_{\mathfrak r}P_s$ has the following property. Let $s,s'$ be $F$-equivalent, and let $\mathfrak r$ be a union of components of both records. Suppose that no bit of $\mathfrak r$ has distance at most $C$ from a bit of $D(s,s')$ or distance at most $j_F+C$ from $b_F$. Then $P_{s'}U_{\mathfrak r}^\dagger OU_{\mathfrak r}P_s=P_{s'}OP_s$ for every operator $O$ on $F$.
\end{lemma}
\begin{proof}
Let $s_{\mathfrak r}^{(n)}$ be the set of excitations in $\mathfrak r$ at level $n$, $e_{\mathfrak r}^{(n)}$ the correction that the decoder computes from it, and $c_n=\sum_{\ell\le n}\iota^{n-\ell}e_{\mathfrak r}^{(\ell)}$. Then $c_{2k}=c(\mathfrak r)$, $c_n=e_{\mathfrak r}^{(n)}+\iota c_{n-1}$, and $\partial_1 c_n=s_{\mathfrak r}^{(n)}$ by property (A). Let $e^{(n)}(s)$ be the corrections of $s$ and put
\[
 \eta_{\mathfrak r}(s)=(-1)^{\sum_n\langle e^{(n)}(s),c_n\rangle}.
\]
It suffices to consider a Pauli operator $O$ with error $\sigma$ on $F$. Both sides vanish unless $\partial_1\sigma=s+s'$, so we assume this. Moving $C_{\mathfrak r}$ through $O$ and multiplying by $\eta_{\mathfrak r}(s)\,\eta_{\mathfrak r}(s')$ gives the sign $(-1)^\theta$ with
\[
 \theta=\langle\sigma,c_{2k}\rangle+\sum_{n=0}^{2k}\langle b_n,c_n\rangle,\qquad b_n=e^{(n)}(s)+e^{(n)}(s').
\]
We have to show that $\theta$ is even.

\step{Descent through the levels.} Let $t_n=s^{(n)}+s'^{(n)}$ and $\sigma_{2k}=\sigma$, so that $\partial_1\sigma_{2k}=t_{2k}$. Suppose that $\partial_1\sigma_n=t_n$ for some $n\ge1$. By property (A), $\sigma_n+b_n$ has the syndrome $\iota t_{n-1}$. By Lemma~\ref{lem:iota}(ii) we can write $\sigma_n+b_n=\mathsf S(y_n)+\iota\sigma_{n-1}$ with $\partial_1\sigma_{n-1}=t_{n-1}$. This defines $\sigma_{n-1}$. By Lemma~\ref{lem:iota}(i), modulo $2$,
\[
 \langle\sigma_n,c_n\rangle+\langle b_n,c_n\rangle=\langle\mathsf S(y_n)+\iota\sigma_{n-1},\,c_n\rangle=|y_n\cap s_{\mathfrak r}^{(n)}|+\langle\iota\sigma_{n-1},e_{\mathfrak r}^{(n)}\rangle+\langle\sigma_{n-1},c_{n-1}\rangle .
\]
Summing over $n$ we obtain
\begin{equation}\label{eq:theta}
 \theta=\sum_{n=1}^{2k}\Bigl(|y_n\cap s_{\mathfrak r}^{(n)}|+\langle\iota\sigma_{n-1},e_{\mathfrak r}^{(n)}\rangle\Bigr)+\langle\sigma_0+b_0,e_{\mathfrak r}^{(0)}\rangle .
\end{equation}
Every term compares excitations or corrections of $\mathfrak r$ at one level with elements of this level at distance at most $C$ from $\sigma_n+b_n$.

\step{Location of these elements.} As in the proof of Lemma~\ref{lem:chain}, $\sigma_n$ and $b_n$ lie at distance at most $\lambda^{n-2k}d_F+C$ from $p_n$. So at levels $n\ge n_F-C$ they have distance at most $j_F+C$ from $b_F$. At levels $n<n_F$ they have distance at most $C$ from $a_n$. If $t_n\ne0$ at such a level, then $D(s,s')$ contains a bit at distance at most $C$ from $a_n$. It remains to consider the levels with $t_n=0$, if there are any. Let $n_*$ be the largest one. At and below it $s$ and $s'$ have the same bits, $b_n=0$ and $\sigma_n$ is closed. By Lemma~\ref{lem:iota}(ii) we may choose the $\sigma_{n-1}$ there as in property (B). At levels $n\le\min\{n_*,n_F\}$ the numbers of qubits in the $X$ part and in the $Z$ part of $\sigma_n$ are bounded, and each of them is halved at least once in every two steps. So for $n\le\min\{n_*,n_F\}-C$ we have $\sigma_n=0$, $y_n=\emptyset$ and $\sigma_{n-1}=0$, and these levels do not contribute. If level $0$ is reached before this happens, where $\sigma_0$ may act on the encoded qubit, then level $0$ is one of the remaining levels, and the following applies to it as well. If $n_*\ge n_F$, only levels $n\ge n_F-C$ remain. If $n_*<n_F$, the remaining levels lie at most $C$ below $n_*+1$, where $t_{n_*+1}\ne0$, and the elements considered are again at distance at most $C$ from a bit of $D(s,s')$.

Hence, if some term in \eqref{eq:theta} is odd, then $\mathfrak r$ has a bit at distance at most $C$ from $D(s,s')$ or at most $j_F+C$ from $b_F$, because a bit of $e_{\mathfrak r}^{(n)}$ is nonzero only near an excitation in $s_{\mathfrak r}^{(n)}$. This is excluded.
\end{proof}

\subsection{A random choice of the erased part}

Let $Q$ be a nonempty set of physical checks and $s\supseteq Q$ an attainable syndrome. We want to erase the components of $\operatorname{rec}(s)$ that contain $Q$. If we did exactly this, a single term $V_F$ could change the erased part by a large amount, namely if it joins one of these components to another one. The number of terms $V_F$ with this effect can be proportional to the size of the other component, which would not be erased. To avoid this we erase nearby components as well, with a probability that decreases with their distance.

Let $\bar C$ be the larger of the constants $C$ in the statements of Lemmas~\ref{lem:chain} and~\ref{lem:sign}, let $\alpha=2\log\mathfrak b$, and let $\rho=2\bar C$. We declare every pair $\{u,v\}$ of bits \emph{open} with probability
\begin{equation}\label{eq:open}
 \mathsf p(u,v)=\min\bigl\{1,e^{-\alpha(\operatorname{dist}(u,v)-\rho)}\bigr\},
\end{equation}
independently for different pairs. Let $\mathfrak r_s$ be the random set of all bits of $\operatorname{rec}(s)$ that are connected to $Q$ by a path of open pairs within $\operatorname{rec}(s)$, and let $q_s(\mathfrak r)$ be the probability that $\mathfrak r_s=\mathfrak r$. Pairs at distance at most $\rho$ are always open. Therefore $\mathfrak r_s$ is a union of components of $\operatorname{rec}(s)$, and $Q\subseteq s_{\mathfrak r_s}$. By the choice of $\alpha$ the sum $\sum_v\mathsf p(u,v)$ is bounded by a constant $S\ge1$ for all $u$. Let
\begin{equation}\label{eq:near}
 \mathsf h_F(s)=\mathbb E\sum_{v\in\mathfrak r_s}e^{-\alpha\operatorname{dist}(v,b_F)} .
\end{equation}
This number measures how close the erased part comes to $F$.

\begin{lemma}\label{lem:random}
\begin{enumerate}
\item[(i)] Let $\bar q(\mathfrak r)=\max_sq_s(\mathfrak r)$ and $\theta_0=1+\log S$. Then $\sum_{\mathfrak r}\bar q(\mathfrak r)\,e^{-\theta_0|\mathfrak r|}\le1$.
\item[(ii)] If $s,s'\supseteq Q$ are $F$-equivalent, then $\sum_{\mathfrak r}|q_s(\mathfrak r)-q_{s'}(\mathfrak r)|\le C(1+d_F)^C\,\mathsf h_F(s)$.
\item[(iii)] For $s\supseteq Q$, the probability that $\mathfrak r_s$ has a bit at distance at most $j_F+\bar C$ from $b_F$, or at distance at most $\bar C$ from $D(s',s'')$ for some $s',s''$ that are $F$-equivalent to $s$, is at most $C(1+d_F)^C\,\mathsf h_F(s)$.
\item[(iv)] For every bit $v$, $\sum_F(1+d_F)^C\norm{V_F}\,e^{-\alpha\operatorname{dist}(v,b_F)}\le C_\mu J_\mu$.
\end{enumerate}
\end{lemma}
\begin{proof}
\step{(i)} If $\mathfrak r_s=\mathfrak r$, then the open pairs within $\mathfrak r$ connect every bit of $\mathfrak r$ to $Q$. They contain a forest on $\mathfrak r$ in which every tree has exactly one bit in $Q$. So $\bar q(\mathfrak r)$ is at most the sum over all such forests of the product of $\mathsf p$ over their edges. The sum in (i) is thus at most $\prod_{v\in Q}\mathsf T_v$, where $\mathsf T_v$ is the sum over all finite trees that contain $v$, with a factor $e^{-\theta_0}$ for every bit and $\mathsf p$ for every edge. For trees of height at most $h$ with root $v$ this sum satisfies $\mathsf T^{(h+1)}\le e^{-\theta_0}\prod_u(1+\mathsf p(v,u)\mathsf T^{(h)})\le e^{-\theta_0+S\mathsf T^{(h)}}$, where $\mathsf T^{(h)}$ stands for the maximum over roots. By induction it is at most $1/S\le1$.

\step{(iii)} We have $e^{\alpha j_F}\le C(1+d_F)^C$. If $\mathfrak r_s$ has a bit within $j_F+C$ of $b_F$, then the sum in \eqref{eq:near} is at least $e^{-\alpha(j_F+C)}$. Suppose that $\mathfrak r_s$ has a bit $v$ within $\bar C$ of $u\in D(s',s'')$. Then $u\in D(s,s')$ or $u\in D(s,s'')$, and Lemma~\ref{lem:chain} applies to $s$. In the first alternative of the lemma we argue as before. In the second, $w_1,\dots,w_i$ are bits of $\operatorname{rec}(s)$, and the pairs $\{v,w_1\}$ and $\{w_j,w_{j+1}\}$ are open since their distance is at most $\rho$. So $w_i\in\mathfrak r_s$, and the sum in \eqref{eq:near} is at least $e^{-\alpha C}$. The claim follows from Markov's inequality.

\step{(ii)} Let $D=D(s,s')$, and let $K\subseteq\operatorname{rec}(s)$ be the union of the sequences $w_1,\dots,w_i$ from Lemma~\ref{lem:chain} for all $u\in D$ to which its second alternative applies. Each of them is connected by open pairs and has an element within $C$ of $b_F$. So the probability that $\mathfrak r_s$ meets $K$ is at most $C\,\mathsf h_F(s)$. If $Q$ meets $K$, this probability is $1$ and (ii) is trivial. Let $Q\cap K=\emptyset$. We also have $Q\cap D=\emptyset$. Use the same open pairs for $s$ and $s'$. Let $\mathfrak r^-$ be the set of bits that are connected to $Q$ by open pairs within $\operatorname{rec}(s)\setminus(K\cup D)=\operatorname{rec}(s')\setminus(K\cup D)$. If no open pair joins $\mathfrak r^-$ to $K\cup D$, then $\mathfrak r_s=\mathfrak r_{s'}=\mathfrak r^-$. The pairs between $\mathfrak r^-$ and $K\cup D$ are independent of $\mathfrak r^-$. Hence the left side of (ii) is at most
\[
 2\,\mathbb E\min\Bigl\{1,\sum_{v\in\mathfrak r^-}\sum_{u\in K\cup D}\mathsf p(v,u)\Bigr\}.
\]
Every $u\in D$ of the second kind has distance at most $C$ from some $w\in K$, so $\mathsf p(v,u)\le C\mathsf p(v,w)$, and each $w$ is used for at most $C$ values of $u$. The other $u\in D$ satisfy $\operatorname{dist}(u,b_F)\le j_F+C$. There are at most $C(1+d_F)^C$ of them, and for each $\mathsf p(v,u)\le C(1+d_F)^Ce^{-\alpha\operatorname{dist}(v,b_F)}$. Since $\mathfrak r^-\subseteq\mathfrak r_s$, they contribute at most $C(1+d_F)^C\mathsf h_F(s)$. What remains is at most $C\,\mathbb E\min\{1,\Sigma\}$ with $\Sigma=\sum_{v\in\mathfrak r^-}\sum_{w\in K}\mathsf p(v,w)$. Given $\mathfrak r^-$, the probability that some of these pairs is open is at least $1-e^{-\Sigma}\ge\frac12\min\{1,\Sigma\}$, and then $\mathfrak r_s$ meets $K$. So $\mathbb E\min\{1,\Sigma\}\le C\,\mathsf h_F(s)$.

\step{(iv)} Since $\operatorname{dist}(x_F,b_F)\le j_F$, we have $e^{-\alpha\operatorname{dist}(v,b_F)}\le C(1+d_F)^Ce^{-\alpha\operatorname{dist}(v,x_F)}$. So the sum is at most $\sum_{x\in\Lambda}e^{-\alpha\operatorname{dist}(v,x)}\sum_{F\ni x}C(1+d_F)^C\norm{V_F}$. The inner sum is at most $C_\mu J_\mu$, and $\sum_xe^{-\alpha\operatorname{dist}(v,x)}\le C$.
\end{proof}

\subsection{Proof of the Peierls estimate}

For a set $\mathfrak r$ of bits let
\[
 X_{\mathfrak r}=U_{\mathfrak r}M_{\mathfrak r},\qquad M_{\mathfrak r}=\sum_{s\supseteq Q}\sqrt{q_s(\mathfrak r)}\,P_s .
\]
The operator $U_{\mathfrak r}$ maps the ranges of the $P_s$ isometrically to the mutually orthogonal ranges of the $P_{s+s_{\mathfrak r}}$. Therefore
\begin{equation}\label{eq:iso}
 X_{\mathfrak r}^\dagger X_{\mathfrak r}=M_{\mathfrak r}^2,\qquad\sum_{\mathfrak r}X_{\mathfrak r}^\dagger X_{\mathfrak r}=E_Q,\qquad X_{\mathfrak r}X_{\mathfrak r}^\dagger\le\bar q(\mathfrak r).
\end{equation}
Let $p_{\mathfrak r}=\langle X_{\mathfrak r}^\dagger X_{\mathfrak r}\rangle$, so that $\sum_{\mathfrak r}p_{\mathfrak r}=p_Q$, and let $\mathsf N=\sum_{\mathfrak r}p_{\mathfrak r}\,|s_{\mathfrak r}|$ be the mean number of erased excitations. Since $Q\subseteq s_{\mathfrak r}$ whenever $p_{\mathfrak r}\ne0$, we have $\mathsf N\ge|Q|\,p_Q$. By Lemma~\ref{lem:record}, $|\mathfrak r|\le4|s_{\mathfrak r}|$.

\begin{proof}[Proof of Proposition~\ref{prop:peierls}]
We may assume $p_Q>0$. We add the inequalities of Lemma~\ref{lem:eeb} for $X=X_{\mathfrak r}$.

\step{Entropy.} By \eqref{eq:iso}, $\langle X_{\mathfrak r}X_{\mathfrak r}^\dagger\rangle\le\bar q(\mathfrak r)$. By convexity and Lemma~\ref{lem:random}(i),
\[
 \sum_{\mathfrak r}p_{\mathfrak r}\log\frac{p_{\mathfrak r}}{\bar q(\mathfrak r)}=\sum_{\mathfrak r}p_{\mathfrak r}\log\frac{p_{\mathfrak r}}{\bar q(\mathfrak r)e^{-\theta_0|\mathfrak r|}}-\theta_0\sum_{\mathfrak r}p_{\mathfrak r}|\mathfrak r|\ge p_Q\log p_Q-4\theta_0\mathsf N .
\]

\step{Energy.} The left side in Lemma~\ref{lem:eeb} is real, and so is the right side. Hence the sum of the right sides is
\[
 \beta\sum_{\mathfrak r}\Bigl\langle X_{\mathfrak r}^\dagger HX_{\mathfrak r}-\tfrac12\{X_{\mathfrak r}^\dagger X_{\mathfrak r},H\}\Bigr\rangle=-2\beta\mathsf N+\beta\sum_F\langle\mathcal T_F\rangle,\quad
 \mathcal T_F=\sum_{\mathfrak r}\Bigl(X_{\mathfrak r}^\dagger V_FX_{\mathfrak r}-\tfrac12\{X_{\mathfrak r}^\dagger X_{\mathfrak r},V_F\}\Bigr),
\]
because $U_{\mathfrak r}$ removes the $|s_{\mathfrak r}|$ excitations of $\mathfrak r$ and creates none.

\step{Terms that do not meet $Q$.} Let $Q_F=Q$. Then $V_F$ commutes with the checks in $Q$. The attainable $s\supseteq Q$ form full classes of $F$-equivalent syndromes, and both $V_F$ and $X_{\mathfrak r}^\dagger V_FX_{\mathfrak r}$ preserve the sum of the ranges of $P_s$ over each class. So $\mathcal T_F$ is the sum of its restrictions to the classes, and we can treat each class separately. We claim that
\begin{equation}\label{eq:TF}
 |\langle\mathcal T_F\rangle|\le C(1+d_F)^C\norm{V_F}\sum_{s\supseteq Q}\langle P_s\rangle\,\mathsf h_F(s).
\end{equation}
Fix a class $\mathsf c$ and let $P_{\mathsf c}$ be the sum of its $P_s$. Let $\mathsf B$ be the family of those $\mathfrak r$ that come as close to $b_F$, or to $D(s',s'')$ for some $s',s''\in\mathsf c$, as in Lemma~\ref{lem:random}(iii). For $\mathfrak r\notin\mathsf B$ Lemma~\ref{lem:sign} shows that $M_{\mathfrak r}U_{\mathfrak r}^\dagger V_FU_{\mathfrak r}M_{\mathfrak r}=M_{\mathfrak r}V_FM_{\mathfrak r}$ on the class. If we make this replacement for $\mathfrak r\in\mathsf B$ too, the error in $\langle\mathcal T_F\rangle$ is at most $2\norm{V_F}\sum_{\mathfrak r\in\mathsf B}\langle M_{\mathfrak r}^2P_{\mathsf c}\rangle$, because $\pm M_{\mathfrak r}OM_{\mathfrak r}\le\norm O\,M_{\mathfrak r}^2$ for Hermitian $O$. By Lemma~\ref{lem:random}(iii) this is bounded as in \eqref{eq:TF}.

It remains to estimate $\sum_{\mathfrak r}M_{\mathfrak r}V_FM_{\mathfrak r}-V_F$ on the class. For $s\in\mathsf c$ let $\psi_s$ be the unit vector with components $\sqrt{q_s(\mathfrak r)}$ in the real space $\ell^2$ over the sets $\mathfrak r$. Fix $s_0\in\mathsf c$ and put
\[
 \mathcal Y=\sum_{s\in\mathsf c}P_s\otimes\ket{\psi_s-\psi_{s_0}},\qquad\mathcal K=\mathcal Y^\dagger\mathcal Y=\sum_{s\in\mathsf c}\norm{\psi_s-\psi_{s_0}}^2P_s .
\]
Since $\langle\psi_{s_0},\psi_s-\psi_{s_0}\rangle=-\frac12\norm{\psi_s-\psi_{s_0}}^2$, expanding $\sum_{s,s'}\langle\psi_{s'},\psi_s\rangle P_{s'}V_FP_s$ gives
\[
 \Bigl(\sum_{\mathfrak r}M_{\mathfrak r}V_FM_{\mathfrak r}-V_F\Bigr)P_{\mathsf c}=\mathcal Y^\dagger(V_F\otimes1)\mathcal Y-\tfrac12(V_F\mathcal K+\mathcal KV_F).
\]
Let $\bar{\mathsf k}$ be the largest value of $\norm{\psi_s-\psi_{s_0}}^2$ for $s\in\mathsf c$. The expectation of the first term is at most $\norm{V_F}\langle\mathcal K\rangle\le\norm{V_F}\,\bar{\mathsf k}\,\langle P_{\mathsf c}\rangle$. For the second we use $\mathcal K\le\bar{\mathsf k}\,P_{\mathsf c}$, the Cauchy--Schwarz inequality and $V_FP_{\mathsf c}=P_{\mathsf c}V_F$, which give $|\langle V_F\mathcal K\rangle|\le\langle V_F\mathcal KV_F\rangle^{1/2}\langle\mathcal K\rangle^{1/2}\le\norm{V_F}\,\bar{\mathsf k}\,\langle P_{\mathsf c}\rangle$. Now $\norm{\psi_s-\psi_{s_0}}^2\le\sum_{\mathfrak r}|q_s(\mathfrak r)-q_{s_0}(\mathfrak r)|$. Comparing $s$ and $s_0$ with a third element $s'$ of the class, Lemma~\ref{lem:random}(ii) gives $\bar{\mathsf k}\le C(1+d_F)^C\mathsf h_F(s')$ for every $s'\in\mathsf c$. So $\bar{\mathsf k}\,\langle P_{\mathsf c}\rangle\le C(1+d_F)^C\sum_{s'\in\mathsf c}\langle P_{s'}\rangle\mathsf h_F(s')$. Summing over the classes proves \eqref{eq:TF}.

We sum \eqref{eq:TF} over $F$, insert \eqref{eq:near} and use Lemma~\ref{lem:random}(iv). The result is at most $C_\mu J_\mu\sum_{\mathfrak r}p_{\mathfrak r}|\mathfrak r|\le C_\mu J_\mu\mathsf N$.

\step{Terms that meet $Q$.} Let $Q_F\ne Q$. The first part of $\mathcal T_F$ has expectation at most $\norm{V_F}\,p_Q$, by \eqref{eq:iso}. For the second, $V_F$ changes only checks that contain a qubit of $F$, so $E_QV_F=E_QV_FE_{Q_F}$, and the Cauchy--Schwarz inequality gives $|\langle E_QV_F\rangle|\le\norm{V_F}\sqrt{p_Q\,p_{Q_F}}$. A check has at most $C$ qubits. Therefore
\[
 \sum_{F:\,Q_F\ne Q}|\langle\mathcal T_F\rangle|\le CJ_\mu|Q|\,\bigl(p_Q+\sqrt{p_Q}\,\Phi\bigr),\qquad\Phi=\max_{F:\,Q_F\ne Q}e^{-\mu d_F}\sqrt{p_{Q_F}} .
\]

\step{Conclusion.} Altogether
\[
 \bigl(2\beta-4\theta_0-\beta C_\mu J_\mu\bigr)\,\mathsf N\le p_Q\log\frac1{p_Q}+\beta CJ_\mu|Q|\bigl(p_Q+\sqrt{p_Q}\,\Phi\bigr).
\]
We require $\beta_0\ge8\theta_0$, and $J_\mu$ so small that $C_\mu J_\mu\le\frac12$ and $CJ_\mu\le\frac14$. Then the left side is at least $\beta\mathsf N\ge\beta|Q|p_Q$, and
\[
 \tfrac34\beta|Q|\,p_Q\le p_Q\log\frac1{p_Q}+\beta CJ_\mu|Q|\sqrt{p_Q}\,\Phi .
\]
If $p_Q>e^{-\beta|Q|/4}$, the first term on the right is less than $\frac14\beta|Q|p_Q$. Hence $\sqrt{p_Q}\le2CJ_\mu\Phi$, and this is \eqref{eq:peierls}.
\end{proof}

\subsection{Bad syndromes are rare at all low temperatures}

\begin{proposition}\label{prop:rare2}
There is $\beta_0$, and for every $\mu>0$ there is $\varepsilon>0$, such that for $J_\mu\le\varepsilon$, all $\beta\ge\beta_0$ and all large $k$
\[
 \tr[(1-G)\rho_\beta]\le Ce^{-c_02^k}.
\]
\end{proposition}
\begin{proof}
We first fix $\beta_0$, at least as large as in Proposition~\ref{prop:peierls} and large enough for the last step, and then $\varepsilon\le\varepsilon_\mu$.

\step{Bad syndromes contain sparse sets.} Let $s$ be attainable and $\ell\le2k-2$. We assign to every excitation of $s^{(\ell)}$ two excitations of $s^{(\ell+2)}$ at bounded distance, such that all assigned excitations are distinct. In the parity step this is clear, with one excitation, since the patch of $x\in s'$ contains an odd number of them. In the sheet step both copies $(z,\nu)$ of $z\in s'$ belong to $\mu'=\mu+g_2v_0$, in the notation of the proof of Proposition~\ref{prop:sheetA}. If $(z,\nu)\in\mu$ we assign this excitation. Otherwise $v_0=1$ at an end of an arm toward $z$ on sheet $\nu$. By Lemma~\ref{lem:cleanT} we can assign to these ends distinct edges of the same $T_q$ on which $\zeta'+g_1u_0=1$. Such an edge belongs to $\zeta'$, or it is changed by $u_0$ on some $A_x$, and we choose one such $x$ for every edge. By Lemma~\ref{lem:cleanA} we can assign to the edges changed on $A_x$ distinct faces in $\zeta$ on $A_x$.

Let $s$ be bad and $w_0\in s^{(\ell_0)}$. Following the assignment through $m=k-\ell_0/2$ double steps we obtain a set $Q\subseteq s$ of $2^m=c_02^k$ physical excitations, the leaves of a binary tree with root $w_0$. There are at most $C^{2^m}$ such sets, for all roots together, since level $\ell_0$ has a bounded number of elements. Let $r\ge0$ and consider a ball of radius $r$. Let $j$ be the smallest integer with $\lambda^{2j}\ge1+r$. The ancestors of the leaves in this ball, $j$ double steps up in the tree, lie in a ball of radius $C$. Different vertices of the tree are different elements, so there are at most $C$ such ancestors. Each has $2^j$ leaves, and $2^{j-1}\le(1+r)^{1/2}$ because $\lambda\ge2$. If the tree has fewer than $j$ double steps, then $|Q|\le2^j$. In all cases
\begin{equation}\label{eq:sparse}
 \text{a ball of radius $r$ contains at most }C(1+r)^{1/2}\text{ elements of }Q .
\end{equation}

\step{Sparse sets are unlikely.} Let $\delta=e^{-\beta_0/4}$. We show that $p_{Q'}\le\delta^{|Q'|}$ for every subset $Q'$ of such a $Q$, by induction on $|Q'|$. For $Q'=\emptyset$ this is trivial. If the first alternative holds in \eqref{eq:peierls}, then $p_{Q'}\le e^{-\beta|Q'|/4}\le\delta^{|Q'|}$. Otherwise there is $F$ with $p_{Q'}\le(CJ_\mu)^2e^{-2\mu d_F}p_{Q'_F}$ and $Q'_F\ne Q'$. The checks in $Q'\setminus Q'_F$ lie in a ball of radius $d_F+r_1$, so by \eqref{eq:sparse} there are at most $C(1+d_F)^{1/2}$ of them. By induction
\[
 p_{Q'}\le\delta^{|Q'|}\,(CJ_\mu)^2\exp\Bigl(-2\mu d_F+\tfrac{\beta_0}4C(1+d_F)^{1/2}\Bigr).
\]
The factor after $\delta^{|Q'|}$ is at most $1$ for all $d_F\ge0$ if $J_\mu\le\varepsilon$, where $\varepsilon$ depends only on $\mu$, $\beta_0$ and the code.

\step{Union bound.} We obtain $\tr[(1-G)\rho_\beta]\le\sum_Qp_Q\le(C\delta)^{2^m}\le e^{-2^m}$ for our choice of $\beta_0$.
\end{proof}

The square root in \eqref{eq:sparse} makes the argument work. A term of diameter $d$ can create only of order $d^{1/2}$ of the excitations that are needed for a bad syndrome, and it costs $e^{-2\mu d}$. In other words, at the level at which $F$ has bounded size, $V_F$ acts like a local term.

\subsection{Energies and storage}

We need the relative bound on the transformed perturbation that enters the proof of stability at zero temperature.

\begin{proposition}[{\cite[App.~E]{BDL}}]\label{prop:flow}
For every $\mu>0$ there are $\varepsilon,c>0$ such that for $J_\mu\le\varepsilon$ and all large $k$ there are a unitary $\mathcal U$, a number $\xi$ and Hermitian operators $W'$ and $E'$ with
\begin{equation}\label{eq:flow}
 \mathcal U^\dagger H\,\mathcal U=\xi+H_0+W'+E',\qquad\norm{W'\psi}\le\tfrac12\norm{H_0\psi}\ \text{for all }\psi,\qquad\norm{E'}\le e^{-cL/\log^2L},
\end{equation}
where $L$ is the diameter of the set of positions of the qubits.
\end{proposition}
\begin{proof}
In \cite[Sec.~7.3]{BDL} the positions are dilated by a fixed factor and moved by a bounded distance to points of $\ZZ^3$. This changes $d_F$ into at most $C(1+d_F)$. The class of perturbations considered there contains all $V$ with $J_\mu\le\varepsilon$, with a rate of decay that is smaller by a constant factor and with strength $C_\mu J_\mu$. To see this, put $V_F$ on a cube of side at most $C(1+d_F)$ that contains $F$. The sum of the terms on a cube of side $r$ then has norm at most $C_\mu J_\mu(1+r)^3e^{-\mu r/C}$. Lemmas~7.4 and~7.5 of \cite{BDL} verify the hypotheses of Theorem~7.3 there for balls of radius up to a constant times $L$. The proof in Appendix~E of that work follows Bravyi and Hastings \cite{BHshort}. For a sum of commuting projections it gives \eqref{eq:flow} with the unitary $\mathcal U$ of exact quasi-adiabatic continuation and a relative bound proportional to the perturbation strength. We apply this to $\frac12H=\sum_c\frac12(1-S_c)+\frac12V$ and multiply by $2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diameter}]
\step{Energies.} We use Proposition~\ref{prop:flow}. Every replacement multiplies the number of qubits by at least $9$, as shown after Theorem~\ref{thm:bdl}, so that there are at least $5\cdot81^k$ qubits. Their density is bounded, so $L\ge c\,4.3^k$, and $\norm{E'}\le e^{-2^k}$ for large $k$. The second relation in \eqref{eq:flow} says that $W'^2\le\frac14H_0^2$. The square root preserves operator inequalities, so $|W'|\le\frac12H_0$. By the minimax principle the $i$-th eigenvalue of $H$ is at least $\xi-\norm{E'}$ plus half the $i$-th eigenvalue of $H_0$, and $E_1,E_2\le\xi+\norm{E'}$, because $W'$ vanishes on the ground space of $H_0$. This gives
\[
 E_2-E_1\le2e^{-2^k},\qquad E_3-E_2\ge\Delta=\tfrac12 .
\]
Let $\bstar=\beta_02^k$. The number of eigenvalues of $H_0$ equal to $2m$ is at most $2M^m$, where $M$ is the number of checks, and $M$ is at most exponential in $k$. Therefore, for all $\beta\ge\bstar$ and large $k$,
\begin{equation}\label{eq:excited}
 \sum_{i\ge3}\frac{e^{-\beta E_i}}{Z(\beta)}\le\sum_{i\ge3}e^{-\bstar(E_i-E_1)}\le e^{2\bstar\norm{E'}}\sum_{m\ge1}2M^me^{-\bstar m}\le e^{-c2^k}.
\end{equation}
In particular the two largest Gibbs weights at $\bstar$ are at least $\frac14$. So all statements of Theorem~\ref{thm:two} hold.

\step{Propagation.} The bound \eqref{eq:telescope} contains a factor $4^{|Z|}$, which is too large here. Let $\mathbb E_z(Y)=\frac14\sum_\sigma\sigma Y\sigma$, with the sum over the four Pauli matrices at $z$, including the identity. Then $\norm{Y-\mathbb E_z(Y)}\le n_z(Y)$, and the composition of the maps $\mathbb E_z$, $z\in Z$, sends $Y$ to an operator that commutes with $h_Z$. Hence
\[
 \norm{[h_Z,Y]}\le2\norm{h_Z}\sum_{z\in Z}n_z(Y).
\]
We use this in place of \eqref{eq:telescope}, and the weight $e^{a|x-y|}$ with $a=\min\{1,\mu/2\}$ in place of $e^{|x-y|}$. The proof of Lemma~\ref{lem:LR} then gives $\norm{A(\theta)-A'(\theta)}\le e^{\vel|\theta|-ar}$ with
\[
 \vel=4\max_z\sum_{Z\ni z}|Z|\,e^{a\operatorname{diam}Z}\norm{h_Z}\le C_\mu,
\]
since $|Z|\le C(1+\operatorname{diam}Z)^3$.

\step{Storage.} In \eqref{eq:Hprime} and Lemma~\ref{lem:localgen} we now take $r=2^{-\ell_0}4^k$ and $H'=H_0+\sum_{d_F\le r}V_F$, so that $\norm{H-H'}\le NJ_\mu e^{-\mu r}$. Every remaining term acts on a ball of radius $r\le\lambda^{2k-\ell_0}$. The rest of the proof is unchanged, with $r$ replaced by $ar$ in the exponents, and the lemma holds. Since $\norm V\le NJ_\mu$, the number $M_k$ still bounds $N$, $\norm H$ and $\norm{\cL_\beta}_\diamond$. Apart from this, Proposition~\ref{prop:warm} uses only Lemma~\ref{lem:localgen}, Lemma~\ref{lem:ball} and the bound on bad syndromes, which is Proposition~\ref{prop:rare2} here. Lemma~\ref{lem:low} and Proposition~\ref{prop:cold} use in addition only the statements of Theorem~\ref{thm:two}, which we have verified, and that $\bstar\Delta$, now equal to $\frac12\beta_02^k$, is at least $c2^k$. Hence $\norm{\cL_\beta\cE_\beta}_\diamond\le e^{-c2^k}$ for all $\beta\ge\beta_0$ and large $k$, and Lemma~\ref{lem:rate} gives \eqref{eq:storage}.
\end{proof}

The bound on bad syndromes in Proposition~\ref{prop:rare2} is uniform in $\beta\ge\beta_0$, and its proof uses neither slices of imaginary time nor signs of histories. For perturbations of finite range it is a second proof of Proposition~\ref{prop:rare}, up to the constants. The proof of Theorems~\ref{thm:main} and~\ref{thm:decay} in Sections~\ref{sec:clusters} to~\ref{sec:storage} is independent of it and of Proposition~\ref{prop:flow}. That proof also controls the two lowest energies, and it is the one that has been formalized.

\section{The stable phase and its boundary}\label{sec:phase}

\subsection{Section outline}

Theorems~\ref{thm:main} and~\ref{thm:decay} give a long memory lifetime at low temperature and weak perturbation strength. For the BDL code we study how the Gibbs states at low and high temperatures differ in their entanglement, their relation to the ground states under local channels, and the expectation values of dressed Wilson loops. We also bound the memory lifetime at high temperature.

\emph{Long-range entanglement.} For all $\beta\ge\beta_0$ and all weak perturbations the Gibbs state is long-range entangled. We show that
\[
 \norm{\rho_\beta-\rho'}_1\ge\delta
\]
for all mixtures $\rho'$ of states that are prepared from product states by a local circuit, if the range of the circuit is smaller than a certain fraction of the linear size of the system (Theorem~\ref{thm:phase}(i)). The proof uses the obstruction to preparing topological order by a short circuit \cite{BHV}. Consider a state $\Phi=U\ket{0\cdots0}$ that is prepared by such a circuit. It is the unique state for which $U^{-1}\Phi$ is $\ket0$ in every ball of a certain radius. By \eqref{eq:sk-C} a logical operator cannot be detected in these balls if the syndrome is good. If the syndrome of $\Phi$ were good with probability close to $1$, then $\Phi$ would therefore be almost an eigenvector of all logical operators, which is impossible since they do not commute. At high temperature the Gibbs state is a mixture of product states \cite[Thm.~1.5]{BLMT}.

\emph{The memory lifetime at high temperature.} For $\beta\le\beta_{\mathrm h}$ and the encoding that we use at low temperature, the memory lifetime is at most $14/\gamma$, uniformly in $N$ and $V$ and for every readout $\cD$ (Theorem~\ref{thm:phase}(ii)),
\[
 \norm{\cD\,e^{t\cL_\beta}\,\cE_\beta-\id}_\diamond\ge\tfrac12,\qquad t\ge14/\gamma .
\]
For the proof we show that correlations between an operator at time $t$ and any operator at time zero decay in the Gibbs state at a rate that does not depend on $N$ (Lemma~\ref{lem:gns}), and we express the entanglement fidelity of the stored qubit by such correlations. For other encodings this argument is not sufficient, since the initial state can be far from equilibrium. For example, a classical bit that is stored in a repetition code survives independent depolarization of all qubits for a time of order $\log N$. From the decay of the relative entropy we obtain that the lifetime for an arbitrary encoding is at most of order $\log N$. For $V=0$ it is bounded uniformly in $N$ for every encoding, because after a time of order $1/\gamma$ the evolution destroys all entanglement of the memory with a reference system (Proposition~\ref{prop:encodings}). We do not know whether this is true for $V\ne0$.

\emph{Dressed Wilson loops.} To test whether an excitation survives to a given scale, we apply the decoder down to level $\ell$ and measure a check $c$ of $\cC_\ell$. The result is $-1$ precisely when the coarse syndrome $s^{(\ell)}$ contains $c$. We call the corresponding observable on the physical qubits a \emph{dressed Wilson loop},
\[
 \widetilde S_c=\sum_s(-1)^{s^{(\ell)}(c)}P_s .
\]
Its linear size grows exponentially with $2k-\ell$ and is at most of order $\lambda^{2k-\ell}$. For all weak perturbations we show (Theorem~\ref{thm:dressed})
\[
 1-\langle\widetilde S_c\rangle\le C\,e^{-c'2^{(2k-\ell)/2}}\quad\text{for }\beta\ge\beta_0,\qquad|\langle\widetilde S_c\rangle|\le e^{-2^{2k-\ell-1}}\quad\text{for }\beta\le\beta_{\mathrm h} .
\]
The first bound follows from the expansion of Section~\ref{sec:clusters}. For the second one we show that the expectation value of a product of Pauli matrices is exponentially small in their number, and that this property is passed on to the coarser levels, with a better constant after every two steps.

\emph{The tension of large loops.} For $V=0$ we show in addition that an equilibrium quantity becomes singular as $k\to\infty$, at a temperature between $1/\beta_0$ and $1/\beta_{\mathrm h}$ (Theorem~\ref{thm:charge}). In the Ising model the tension of a domain wall is obtained from the change of the free energy when the sign of the interaction is reversed on a surface, so that every configuration contains a wall that passes through the whole system. Here we proceed in the same way. The coarsest pair of sheets is that of the first step $\cC_1=\mathsf R_X\cC_0$, and a loop on this scale pierces both of them. Let $Q_k$ be the set of the $2^{k-1}$ physical excitations that come from only one of the two sheets. It is not attainable, since it is only half of a loop. We reverse the sign of the checks in $Q_k$ in the Hamiltonian $H_0$, so that every state contains an \emph{open loop}, which enters the space between the two coarsest sheets and does not leave it. It is not attainable, and therefore it is not a loop in the sense of Section~\ref{sec:erasure}. The change $F_k$ of the free energy satisfies
\begin{align*}
 F_k(\beta)&\ge\Bigl(1-\frac{\log2}\beta\Bigr)\,|Q_k|&&\text{for }\beta\ge\beta_0,\\
 0\le\beta F_k(\beta)&\le2^k\,2^{-3^{2k-1}}&&\text{for }\beta\le\beta_{\mathrm h} .
\end{align*}
We regard $F_k/|Q_k|$ as the tension of the loop. Every limit along a sequence $k\to\infty$ is positive at low temperature and vanishes at high temperature, and it is not analytic. At low temperature $F_k$ grows as a power of $N$, and this is the reason why loops of this size are rare and the memory is protected. At high temperature a loop on the largest scale costs no free energy. The reason is that the syndromes with an open loop satisfy the parity conditions of all metachecks with fewer than $3^{2k-1}$ elements (Proposition~\ref{prop:meta}), so that the opening of the loop is not visible on smaller scales. If all checks are independent, then every set of checks is attainable, and the corresponding free energy is zero at all temperatures.

\emph{Relation to the ground states.} Let $\cE^0(X)$ be the ground state of $H_0$ that encodes the state $X$ of the logical qubit. We construct local channels $\cD$ and $\mathcal P$ with
\[
 \norm{\cD\,\cE_\beta-\cE^0}_\diamond\le\frac1N,\qquad\norm{\mathcal P\,\cE^0-\cE_\beta}_\diamond\le\frac1N .
\]
The channel $\cD$ depends neither on $\beta$ nor on $V$, and the first bound holds for all $\beta\ge\beta_0$ (Theorem~\ref{thm:channels}). It is the decoder of \cite{BDL}, restricted to small components of the record. A similar restriction enters the recovery map in the proof of \cite[Thm.~2]{DLV}. For $V=0$ the channel in the opposite direction applies a random Pauli correction. The corresponding construction in \cite[Sec.~3.2]{DLV} uses randomness shared by all qubits. We show that independent variables at the sites are sufficient, so that the channel is local. For $V\ne0$ a random correction is not sufficient, because the thermal states contain coherent superpositions of different syndromes. In this case $\mathcal P$ prepares the state of the syndrome on ancillas by a local circuit and then writes it into the memory without destroying the superpositions (Theorem~\ref{thm:reverse}). The thresholds for the temperature and the perturbation can then be smaller than those in Theorem~\ref{thm:decay}.

The two bounds put the encoded states and the corresponding ground states of $H_0$ in the same phase under local channels. For geometrically local codes satisfying (i) and (ii), Yin et al.\ prove a two-way conversion for Gibbs states \cite[Thm.~11.2]{YLKR}. Here the reverse channel must preserve the stored qubit. We construct it from an expansion of $e^{-\beta H/2}$ on an interval of imaginary time.

We do not know whether the free energy density or the expectation values of local observables are singular between $1/\beta_0$ and $1/\beta_{\mathrm h}$; compare Conjecture~\ref{conj:transition}. We also do not show that the memory lifetime, the dressed Wilson loops and the tension change their behavior at the same temperature, and we do not have an analog of Theorem~\ref{thm:charge} for $V\ne0$. The results of this section have not been formalized in Lean. In this section the code is the BDL code, and we use its construction in Section~\ref{sec:bdl}. We use the notation of Sections~\ref{sec:code} to~\ref{sec:storage}, and $C$ denotes constants that do not depend on $k$, $\beta$ and $V$.

\subsection{Long-range entanglement}

Let ancillas of arbitrary finite dimension be placed at the positions of the qubits. We say that a state of the memory is \emph{prepared with range $r$} if it is a convex combination of states that are obtained in the following way. One starts from a pure product state of all qubits and ancillas, applies a unitary operator $U$, and discards the ancillas. Here we require for all $p\in\RR^3$ and $r'\ge0$ that $UOU^{-1}$ acts on the ball of radius $r'+r$ around $p$ if $O$ acts on the ball of radius $r'$ around $p$. A circuit of depth $n$ that consists of unitary operators with supports of diameter at most $d$ has this property with $r=nd$. Circuits of local channels are included, since every channel can be written as a unitary operator that acts also on ancillas. Let $L_k$ be the linear size of the system, that is, the largest distance of two qubits.

\begin{theorem}[Boundary of the phase]\label{thm:phase}
Fix $R_0$ and $\gamma>0$, and let $\varepsilon$ and $\beta_0$ be as in Theorem~\ref{thm:main}. There are constants $a,\delta,\beta_{\mathrm h}>0$ such that the following holds for all large $k$ and every interaction $V$ of range $R_0$ and strength $J\le\varepsilon$. They do not depend on $\gamma$.
\begin{enumerate}
\item[(i)] Let $\beta\ge\beta_0$. If $\rho'$ is prepared with range at most $aL_k$, then $\norm{\rho_\beta-\rho'}_1\ge\delta$.
\item[(ii)] Let $0<\beta\le\beta_{\mathrm h}$. Then $\rho_\beta$ is a convex combination of product states. For every quantum channel $\cD$ from the memory to a qubit and all $t\ge14/\gamma$,
\begin{equation}\label{eq:lost}
 \norm{\cD\,e^{t\cL_\beta}\,\cE_\beta-\id}_\diamond\ge\tfrac12 .
\end{equation}
\end{enumerate}
\end{theorem}

With the encoding $\cE_\beta$ the memory lifetime is thus at least $\exp(cN^\eta)$ for $\beta\ge\beta_0$. For $\beta\le\beta_{\mathrm h}$ the error is at least $\frac12$ from the time $14/\gamma$ on, even if the readout is chosen in the best possible way. So the lifetime is at most $14/\gamma$ for every tolerance below $\frac12$. Parts (i) and (ii) together imply that $\beta_{\mathrm h}<\beta_0$. For every weak perturbation the phase therefore has a boundary at a nonzero temperature, between $1/\beta_0$ and $1/\beta_{\mathrm h}$. The theorem does not say whether the two properties are lost at the same temperature. The two regions are also distinct with respect to local channels. If a channel consists of the addition of ancillas in a product state, a unitary operator $U$ as above and the removal of ancillas, then it maps mixtures of product states to states that are prepared with range $r$. So by (i) and (ii) no such channel with range at most $aL_k$ maps a Gibbs state with $\beta\le\beta_{\mathrm h}$ to a state at distance less than $\delta$ from a Gibbs state with $\beta\ge\beta_0$. Part (i) and its proof hold also for the interactions of Theorem~\ref{thm:decay}, and for the encoded states $\cE_\beta(X)$ in place of $\rho_\beta$. They hold for the interactions of Theorem~\ref{thm:diameter} as well, with the constants of that theorem, if Proposition~\ref{prop:rare2} is used for \eqref{eq:badall}.

\begin{proof}[Proof of (i)]
\step{Bad syndromes are rare at all low temperatures.} We claim that
\begin{equation}\label{eq:badall}
 \tr[(1-G)\rho_\beta]\le e^{-c2^k}\qquad\text{for all }\beta\ge\beta_0
\end{equation}
and all large $k$. For $\beta\le\bstar$ this is Proposition~\ref{prop:rare}. For $\beta\ge\bstar$ the projection $\Pi$ onto the two lowest levels commutes with $\rho_\beta$. The left side is at most $\norm{(1-G)\Pi}^2+\tr[(1-\Pi)\rho_\beta]$, and Lemma~\ref{lem:low}(i) and Theorem~\ref{thm:two} give the claim.

\step{Covering.} Let $r=\lambda^{2k-\ell_0}$ be the radius in Lemma~\ref{lem:ball}. By (G2) a physical element whose ancestor at level $0$ is $v$ has distance at most $\sum_{i=1}^{2k}\lambda^ir_1\le2\lambda^{2k}r_1$ from $\lambda^{2k}x(v)$. The diameter of $\cC_0$ is at most $4r_1$ by (G1), since the qubit $0$ belongs to all four checks. Hence $L_k\le8r_1\lambda^{2k}$. It follows that the system is covered by $M_0$ balls $B_1,\dots,B_{M_0}$ of radius $r/2$, where $M_0$ does not depend on $k$, and that $aL_k\le r/2$ for $a=1/(16r_1\lambda^{\ell_0})$.

\step{States that are prepared with a small range are bad.} Let $\Phi=U\ket0$, where $\ket0$ is a product state of all qubits and ancillas and $U$ has range at most $r/2$. We show that
\begin{equation}\label{eq:shortbad}
 p=\norm{(1-G)\Phi}^2\ge\frac1{8M_0} .
\end{equation}
Let $q_i$ be the projection $1-\ket0\bra0$ on the qubits and ancillas in $B_i$, and $O_i=Uq_iU^{-1}$. Then $O_i$ acts on a ball of radius $r$, and $O_i\Phi=0$. Since $\sum_iq_i\ge1-\ket0\bra0$ on the whole system, we have
\begin{equation}\label{eq:parent}
 \sum_iO_i\ge1-\ket\Phi\bra\Phi .
\end{equation}
Let $L$ be the Pauli matrix $\sigma_x$ or $\sigma_z$ on the logical factor. Lemma~\ref{lem:ball} is linear in $O$, so it holds also for operators that act on the ancillas in the ball, and $(O_iL-LO_i)G=0$. Therefore
\[
 O_iL\Phi=O_iLG\Phi+O_iL(1-G)\Phi=LO_iG\Phi+O_iL(1-G)\Phi=-LO_i(1-G)\Phi+O_iL(1-G)\Phi ,
\]
and $\norm{O_iL\Phi}\le2\sqrt p$. By \eqref{eq:parent}, applied to the unit vector $L\Phi$,
\[
 1-\langle\Phi,L\Phi\rangle^2\le\sum_i\norm{O_iL\Phi}^2\le4M_0\,p .
\]
Since $\sigma_x$ and $\sigma_z$ anticommute, the sum of the squares of their expectation values in any state is at most $1$. Adding the two inequalities we get $1\le8M_0\,p$.

\step{Conclusion.} If $\rho'$ is prepared with range at most $aL_k$, then $\tr[(1-G)\rho']\ge1/(8M_0)$ by \eqref{eq:shortbad}. Since $1-G$ is a projection, $\norm{\rho_\beta-\rho'}_1\ge2\tr[(1-G)(\rho'-\rho_\beta)]$, and by \eqref{eq:badall} this is at least $\delta=1/(8M_0)$ for large $k$. For $\cE_\beta(X)$ the proof is the same, because $G$ acts on the factor $\CC^{\cS}$ and $\tr[(1-G)\cE_\beta(X)]=\tr[(1-G)\rho_\beta]$ for every state $X$.
\end{proof}

The proof of part (ii) is given in the next subsection.

\subsection{The memory lifetime at high temperature}

Let $T_t=e^{t\cL_\beta}$, and let $T_t^*$ and $\cL_\beta^*$ be the adjoint maps, which act on operators. We write $\langle X\rangle=\tr(\rho_\beta X)$ and use the inner product $\langle X^\dagger Y\rangle$ with the norm $\norm X_\beta=\langle X^\dagger X\rangle^{1/2}$. Let
\begin{equation}\label{eq:rate0}
 a_0=\int\!d\nu(\omega)\,e^{-\omega^2/2}=\frac{e^{-1/4}}{\sqrt2} .
\end{equation}

\begin{lemma}[Decay of correlations in time]\label{lem:gns}
If $\beta_{\mathrm h}$ is sufficiently small, then for $0<\beta\le\beta_{\mathrm h}$, every interaction $V$ as in Theorem~\ref{thm:phase}, every operator $B$ and all $t\ge0$
\[
 \norm{T_t^*B-\langle B\rangle}_\beta\le e^{-a_0\gamma t/4}\,\norm{B-\langle B\rangle}_\beta .
\]
\end{lemma}

The part of $\cL_\beta^*$ other than the commutator with $H$, which includes the operators $B_A$, is self-adjoint with respect to the inner product $\tr(\rho_\beta^{1/2}X^\dagger\rho_\beta^{1/2}Y)$ \cite{CKG}, and for this inner product a spectral gap at high temperature is known \cite[Thm.~II.1]{RFA}. The correlations in the proof of Theorem~\ref{thm:phase}(ii) have both operators on the same side of $\rho_\beta$. The two norms can differ by a factor that is exponential in $N$. Therefore we estimate the variance directly in the norm $\norm\cdot_\beta$.

\begin{proof}
Up to a multiple of the identity let $H=\sum_Zh_Z$ as in Appendix~\ref{app:propagation}. There are constants $q,R,h$ that depend only on the code, its placement and $R_0$ such that $|Z|\le q$ and $\operatorname{diam}Z\le R$ whenever $h_Z\ne0$, and $\sum_{Z\ni x}\norm{h_Z}\le h$ for every qubit $x$. In this proof $c,C>0$ denote constants that depend only on these numbers and on the density of the qubits.

\step{Imaginary time.} For a Pauli matrix $A$ at the qubit $x$ let $A^{\pm}=e^{\pm\beta H/2}Ae^{\mp\beta H/2}$. We expand $A^\pm$ in nested commutators with the $h_Z$. In the term of order $n$ the $j$-th commutator involves only sets $Z$ that meet a set of at most $1+(j-1)q$ qubits. So this term has norm at most
\[
 \frac{(\beta/2)^n}{n!}\prod_{j=1}^n2h\bigl(1+(j-1)q\bigr)\le(\beta hq)^n ,
\]
and it acts on qubits at distance at most $nR$ from $x$. In particular $\norm{A^\pm-A}\le C\beta$ for small $\beta$.

\step{Variance and commutators.} For an operator $X$ let $\mathsf G(X)=\sum_A\norm{[A,X]}_\beta^2$, where $A$ runs over the $3N$ single-qubit Pauli operators. We show that
\begin{equation}\label{eq:variance}
 2\,\norm{X-\langle X\rangle}_\beta^2\le \mathsf G(X) .
\end{equation}
For a qubit $x$ let $b_x(X)=\frac14\sum_AA[A,X]$ with the sum over the three Pauli matrices at $x$. This is the difference of $X$ and its average over conjugations with the four matrices $1,\sigma_x,\sigma_y,\sigma_z$ at $x$. So the maps $b_x$ are idempotent and commute, and an operator is a multiple of the identity if and only if all $b_x$ map it to zero. Let $b_x^*$ be the adjoint of $b_x$ with respect to the inner product $\langle X^\dagger Y\rangle$, and $\mathcal W=\sum_xb_x^*b_x$. The map $X\mapsto X\rho_\beta^{1/2}$ is an isometry onto the Hilbert--Schmidt operators. It transforms $X\mapsto AXA$ into the multiplication by $A$ from the left and by $A^+$ from the right, and the adjoint of this map into the multiplication by $A$ from the left and by $A^-$ from the right. Multiplications from the left and from the right commute. For $x\ne y$, multiplications by Pauli matrices at $x$ and at $y$ from the same side commute, and so do multiplications from the right by a term of order $n$ of $A^+$ at $x$ and a term of order $n'$ of $A'^-$ at $y$ if $(n+n')R$ is smaller than the distance $|x-y|$. By the first step this gives $\norm{[b_x,b_y^*]}\le C\beta e^{-c|x-y|}$ in the operator norm of the inner product, if $\beta$ is small. For $x=y$ we have $\norm{b_x^*-b_x}\le C\beta$, also by the first step, and hence $\norm{[b_x,b_x^*]}\le C\beta$. The density of the qubits is bounded, and hence $\sum_y\norm{[b_x,b_y^*]}\le C\beta$. We obtain
\begin{align*}
 \norm{\mathcal WX}_\beta^2&=\sum_{x,y}\bigl\langle(b_xX)^\dagger\,b_xb_y^*b_yX\bigr\rangle
 =\sum_{x,y}\norm{b_xb_yX}_\beta^2+\sum_{x,y}\bigl\langle(b_xX)^\dagger\,[b_x,b_y^*]\,b_yX\bigr\rangle\\
 &\ge(1-C\beta)\sum_x\norm{b_xX}_\beta^2=(1-C\beta)\,\langle X^\dagger\,\mathcal WX\rangle ,
\end{align*}
where in the first sum we kept only the terms with $x=y$, for which $b_xb_x=b_x$. So for small $\beta$ the nonzero eigenvalues of $\mathcal W$ are at least $\frac12$. Its kernel consists of the multiples of the identity, and $X-\langle X\rangle$ is orthogonal to them. Hence
\[
 \tfrac12\norm{X-\langle X\rangle}_\beta^2\le\sum_x\norm{b_xX}_\beta^2\le\tfrac3{16}\,\mathsf G(X) ,
\]
by the Cauchy--Schwarz inequality and since multiplication by $A$ from the left does not change the norm. This implies \eqref{eq:variance}.

\step{The Gaussian filter.} The jump operators $A_\omega$ are averages of $A(\theta)=e^{iH\theta}Ae^{-iH\theta}$ over times $\theta$ of order $\beta$. An error of order $\beta$ for each of them would be too large, since there are $3N$ jump operators. Therefore we consider all of them together. For fixed $X$ let $F(\theta)$ be the vector with components $[A(\theta),X]$, and $\norm{F(\theta)}^2=\sum_A\norm{[A(\theta),X]}_\beta^2$, so that $\norm{F(0)}^2=\mathsf G(X)$. We claim that
\begin{equation}\label{eq:allsites}
 \norm{F(\theta)-F(0)}\le\bigl(e^{C|\theta|}-1\bigr)\,\mathsf G(X)^{1/2} .
\end{equation}
The derivative of $A(\theta)$ is the evolution of $i[H,A]$. For $A$ at $x$ this is a sum over $Z\ni x$ of $4^{|Z|}$ products of Pauli matrices at the qubits in $Z$, with coefficients of absolute value at most $2\norm{h_Z}$. The evolution of a product $A_1\cdots A_j$ is $A_1(\theta)\cdots A_j(\theta)$, and its commutator with $X$ is the sum over $i$ of
\[
 A_1(\theta)\cdots A_{i-1}(\theta)\,[A_i(\theta),X]\,A_{i+1}(\theta)\cdots A_j(\theta) .
\]
The unitary factors on the left do not change the norm. A factor $A'(\theta)$ on the right increases it at most by $\norm{\rho_\beta^{-1/2}A'(\theta)\rho_\beta^{1/2}}=\norm{A'^+}\le1+C\beta$, because the evolution commutes with $\rho_\beta$. So the norm of a component of $F'(\theta)$ is at most a linear combination of the norms of the components of $F(\theta)$. The coefficients form a matrix whose row and column sums are bounded by a constant, since they vanish unless the two qubits belong to a common $Z$. Hence $\norm{F'(\theta)}\le C\norm{F(\theta)}$, and \eqref{eq:allsites} follows by integration.

By \eqref{eq:time} the operators $[A_\omega,X]$ are the components of $\int du\,\pi^{-1/2}e^{-u^2}e^{-iu\omega}F(\beta u)$. If we replace $F(\beta u)$ by $F(0)$ in this integral, we obtain $e^{-\omega^2/4}F(0)$. By \eqref{eq:allsites} the difference has norm at most $C\beta\,\mathsf G(X)^{1/2}$, uniformly in $\omega$. The triangle inequality in $L^2(\nu)$ and \eqref{eq:variance} give for small $\beta$
\begin{equation}\label{eq:dirichlet}
 \sum_A\int\!d\nu(\omega)\,\norm{[A_\omega,X]}_\beta^2\ge\bigl(\sqrt{a_0}-C\beta\bigr)^2\mathsf G(X)\ge\tfrac{a_0}2\,\norm{X-\langle X\rangle}_\beta^2 .
\end{equation}

\step{Decay.} Let $X_t=T_t^*B$. Since $\rho_\beta$ is stationary, $\langle X_t\rangle=\langle B\rangle$ and $\langle\cL_\beta^*(X_t^\dagger X_t)\rangle=0$. In the identity
\[
 \cL_\beta^*(X^\dagger X)-\cL_\beta^*(X^\dagger)X-X^\dagger\cL_\beta^*(X)=\gamma\sum_A\int\!d\nu(\omega)\,[A_\omega,X]^\dagger[A_\omega,X]
\]
the commutators with $H$ and $B_A$ cancel. Therefore
\[
 \frac d{dt}\,\norm{X_t-\langle B\rangle}_\beta^2=-\gamma\sum_A\int\!d\nu(\omega)\,\norm{[A_\omega,X_t]}_\beta^2\le-\tfrac{a_0\gamma}2\,\norm{X_t-\langle B\rangle}_\beta^2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}(ii)]
We write $H$, up to a multiple of the identity, as a sum of products of Pauli matrices. Their number per qubit and their supports are bounded, and the coefficients are at most $2$, with bounds that depend only on the code, its placement and $R_0$. We apply \cite[Thm.~1.5]{BLMT} to $H/2$ at the inverse temperature $2\beta$. It says that $\rho_\beta$ is a mixture of product states if $\beta$ is smaller than a constant.

\step{The fidelity as a sum of correlations.} Let $L_i=\sigma_i\otimes1$, where $\sigma_1,\sigma_2,\sigma_3$ are Pauli matrices on the logical factor with respect to axes that we choose such that $\langle L_1\rangle=\langle L_2\rangle=0$ and $\langle L_3\rangle=r$ with $0\le r\le1$. Let $\Psi=\cD T_t\cE_\beta$, let $Y_i=T_t^*\cD^*(\sigma_i)$, a Hermitian operator with $\norm{Y_i}\le1$, and let $\tau_i=\frac12\tr[\sigma_i\Psi(\sigma_i)]$. With $L_0=1$ we have $\sum_{b=0}^3L_b\,\rho_\beta L_b=2\otimes\rho_\beta^{\cS}$, and by \eqref{eq:encoder} $\cE_\beta(\sigma_i)=\frac12\sum_bL_iL_b\,\rho_\beta L_b$. Therefore, for cyclic $(i,j,l)$,
\begin{equation}\label{eq:threepoint}
 \tau_i=\tfrac14\sum_{b=0}^3\langle L_bY_iL_iL_b\rangle=\tfrac12\operatorname{Re}\bigl(\langle L_iY_i\rangle+i\,\langle L_jY_iL_l\rangle\bigr) .
\end{equation}
Indeed, the terms with $b=0$ and $b=i$ are complex conjugates of each other, and so are the terms with $b=j$ and $b=l$, since $L_iL_j=iL_l$ and $L_iL_l=-iL_j$.

\step{Bounds on the correlations.} Let $u=e^{-a_0\gamma t/4}$. By Lemma~\ref{lem:gns} and the Cauchy--Schwarz inequality,
\[
 \bigl|\langle L_jY_i\rangle-\langle L_j\rangle\langle Y_i\rangle\bigr|\le u\qquad\text{for all }i,j .
\]
For $i=1$ the second term in \eqref{eq:threepoint} contains $\langle L_2Y_1L_3\rangle=\langle L_2Y_1(L_3-r)\rangle+r\langle L_2Y_1\rangle$. The first part is at most $\norm{L_3-r}_\beta=(1-r^2)^{1/2}$ in absolute value, and the second one is at most $ru$. The same bound holds for $i=2$, where $L_3$ is on the left. For $i=3$ the second term is at most $1$. Altogether
\[
 \tau_1+\tau_2+\tau_3\le\tfrac12\bigl(2\sqrt{1-r^2}+2(1+r)u+r+u+1\bigr)\le\tfrac12\bigl(1+\sqrt5+5u\bigr) .
\]

\step{Conclusion.} If $\Psi$ is applied to one qubit of a maximally entangled pair, the result has the fidelity $\frac14(1+\tau_1+\tau_2+\tau_3)$ with the original state of the pair. Hence
\[
 \norm{\Psi-\id}_\diamond\ge2-\tfrac12\bigl(1+\tau_1+\tau_2+\tau_3\bigr)\ge\tfrac14\bigl(5-\sqrt5-5u\bigr) .
\]
This is at least $\frac12$ if $u\le(3-\sqrt5)/5$, which holds for $t\ge14/\gamma$ since $e^{-14a_0/4}<0.146$.
\end{proof}

The proof uses the encoding $\cE_\beta$ only through \eqref{eq:threepoint}. For other encodings we have the following results.

\begin{proposition}[Arbitrary encodings]\label{prop:encodings}
If $\beta_{\mathrm h}$ is sufficiently small, there is a constant $C$, independent of $k$, $V$ and $\gamma$, such that the following holds for $0<\beta\le\beta_{\mathrm h}$. Let $\cE$ and $\cD$ be quantum channels from a qubit to the memory and from the memory to a qubit.
\begin{enumerate}
\item[(i)] If $V$ is as in Theorem~\ref{thm:phase} and $t\ge C\log N/\gamma$, then $\norm{\cD\,e^{t\cL_\beta}\,\cE-\id}_\diamond\ge\frac12$.
\item[(ii)] If $V=0$ and $t\ge C/\gamma$, then $e^{t\cL_\beta}$ is entanglement breaking, that is, no state remains entangled with a reference system. In particular $\norm{\cD\,e^{t\cL_\beta}\,\cE-\id}_\diamond\ge1$.
\item[(iii)] If $V=0$, then $\norm{\cD\,e^{t\cL_\beta}\,\cE_\beta-\id}_\diamond\ge1-e^{-2a_0\gamma dt}$ for all $t\ge0$, where $d\ge2^k$ is the distance of the code.
\end{enumerate}
\end{proposition}

By (iii) the lifetime of the thermally encoded qubit is for $V=0$ at most of order $1/(\gamma d)$, so that it tends to zero as the system grows. Every logical operator acts on at least $d$ qubits, and at high temperature the bath acts on each of them almost independently. In (ii) the information can be stored in operators that act on few qubits, and therefore the bound does not depend on $d$. For example, if the qubit is stored in one physical qubit and the readout reverses the evolution $e^{-iH_0t}$, then the error is at most $C\gamma t$. So the order $1/\gamma$ in (ii) is optimal. We do not know whether the bound in (i) is optimal for $V\ne0$. The proof of (ii) in Appendix~\ref{app:breaking} allows the commutator with $H_0$ to be large compared with $\gamma$.

\begin{proof}[Proof of (i)]
For states $\sigma$ let $S(\sigma\Vert\rho_\beta)=\tr[\sigma(\log\sigma-\log\rho_\beta)]$ be the relative entropy. Consider the generator \eqref{eq:generator} with $\gamma=1$ and without the term $-i[H,\cdot\,]$. For a Hamiltonian of finite range on a box in a cubic lattice, and for $\beta$ smaller than a constant, it reduces the relative entropy to the Gibbs state by a factor $e^{-c't}$ in time $t$, with a constant $c'>0$ that does not depend on the size of the box \cite[Thm.~3.2(ii)]{CDL}. After the substitution $\omega\to\omega/\beta$ the jump operators in that theorem agree with $A_\omega$ up to a factor that turns their weights into $d\nu(\omega)$, and the generator, including the coherent term, is the same as here. By (G3) the qubits of the memory can be placed on different sites of a cubic lattice, with a bounded change of the distances after rescaling. We add qubits on the remaining sites on which $H$ does not act, in the maximally mixed state. The generator is then a sum of the one for the memory and one for the additional qubits, whose state does not change, so that the statement holds for the memory. The unitary evolution $e^{-iHt}$ preserves $\rho_\beta$ and hence the relative entropy to it. By the Trotter product formula
\[
 S\bigl(e^{t\cL_\beta}(\sigma)\Vert\rho_\beta\bigr)\le e^{-c'\gamma t}\,S(\sigma\Vert\rho_\beta)\le e^{-c'\gamma t}\,\log\norm{\rho_\beta^{-1}}\le e^{-c'\gamma t}\,CN ,
\]
where we used $\norm{\rho_\beta^{-1}}\le2^Ne^{2\beta\norm H}$. By Pinsker's inequality $\norm{e^{t\cL_\beta}(\sigma)-\rho_\beta}_1\le\frac14$ for all states $\sigma$ if $t\ge C\log N/\gamma$. Let $\Psi=\cD e^{t\cL_\beta}\cE$ for such $t$. For the two states $\ket0$ and $\ket1$ of the qubit, $\norm{\Psi(\ket0\bra0)-\Psi(\ket1\bra1)}_1\le\frac12$, while $\norm{\ket0\bra0-\ket1\bra1}_1=2$. Hence $\Psi-\id$ changes one of the two states by at least $\frac34$ in trace norm.
\end{proof}

\begin{proof}[Proof of (iii)]
\step{Logical operators.} Let $L=\sigma_z\otimes1$, and let $\bar L$ be a Pauli operator on the physical qubits that acts in the same way on the code space. On the range of $P_s$ we have $L=\pm\bar L$, because the correction $C_s$ is a Pauli operator. The projections $P_s$ are linear combinations of products of checks. So $L$ belongs to the span $\mathcal V$ of the operators $\bar LS$, where $S$ is a product of checks. Every $\bar LS$ acts on at least $d$ qubits, and it commutes with $H_0$.

\step{The generator on $\mathcal V$.} For a single-qubit Pauli operator $A$ let $\Delta_A=AH_0A-H_0$. This is twice the sum of the checks that anticommute with $A$. Since all checks commute, $A(\theta)=Ae^{i\theta\Delta_A}$, and by \eqref{eq:time} and \eqref{eq:coherent}
\begin{equation}\label{eq:commuting}
 A_\omega=A\,e^{-(\omega-\beta\Delta_A)^2/4},\qquad D_A=\tfrac1{\sqrt2}\,e^{-(1+\beta\Delta_A)^2/4},\qquad B_A=0 .
\end{equation}
Therefore, for $\sigma=\bar LS$,
\[
 \cL_\beta^*\sigma=-2\gamma\sum_{A:\,A\sigma=-\sigma A}\sigma D_A .
\]
There are $2|\supp\sigma|$ terms in this sum. The operator $D_A-a_0$ is a linear combination of products of boundedly many checks, and the sum of the absolute values of its coefficients is at most $C\beta$. Hence $\cL_\beta^*$ maps $\mathcal V$ into itself. In the basis of the different operators $\bar LS$ the column of $\sigma$ differs from that of the diagonal matrix with entries $-4a_0\gamma|\supp\sigma|$ by at most $4C\beta\gamma|\supp\sigma|$ in the $\ell^1$ norm. If $\beta$ is small, all eigenvalues of $\cL_\beta^*$ on $\mathcal V$ therefore have real part at most $-2a_0\gamma d$, by Gershgorin's theorem.

\step{Decay.} The operators in $\mathcal V$ commute with $\rho_\beta$. So the inner product $\langle X^\dagger Y\rangle$ agrees on $\mathcal V$ with the one for which the dissipative part of $\cL_\beta^*$ is self-adjoint \cite{CKG}, and the commutator with $H_0$ vanishes there. It follows that $\norm{T_t^*L}_\beta\le e^{-2a_0\gamma dt}$. Self-adjointness also means that the dissipative part of $\cL_\beta$ maps $\rho_\beta^{1/2}X\rho_\beta^{1/2}$ to $\rho_\beta^{1/2}(\cL_\beta^*X)\rho_\beta^{1/2}$. For $X\in\mathcal V$ these operators are $\rho_\beta X$ and $\rho_\beta\cL_\beta^*X$, and $\cL_\beta^*X\in\mathcal V$. Therefore $T_t(\rho_\beta L)=\rho_\beta T_t^*L$. For $V=0$ we have $\cE_\beta(\sigma_z)=2\rho_\beta L$, and with $\Psi=\cD T_t\cE_\beta$
\[
 \norm{\Psi(\sigma_z)}_1\le2\,\norm{\rho_\beta T_t^*L}_1\le2\,\norm{T_t^*L}_\beta\le2e^{-2a_0\gamma dt} .
\]
Since $\norm{\sigma_z}_1=2$, this gives $\norm{\Psi-\id}_\diamond\ge\frac12\norm{\Psi(\sigma_z)-\sigma_z}_1\ge1-e^{-2a_0\gamma dt}$.
\end{proof}

\subsection{Dressed Wilson loops}\label{sec:dressed}

For a set $y$ of checks of $\cC_\ell$ let $S_y=\prod_{c\in y}S_c$, and let $|S_y|$ be the number of qubits of $\cC_\ell$ on which $S_y$ acts. The products of checks are the closed operators that correspond to contractible Wilson loops. The \emph{dressed} operator is
\begin{equation}\label{eq:dressed}
 \widetilde S_y=\sum_s(-1)^{|y\cap s^{(\ell)}|}\,P_s ,
\end{equation}
where the sum is over the attainable syndromes of the memory, and $s^{(\ell)}$ is the syndrome of $\cC_\ell$ that the decoder assigns to $s$. For $y=\{c\}$ we write $\widetilde S_c$. For $\ell=2k$ there is no dressing, $\widetilde S_y=S_y$. For $\ell<2k$ the operator $\widetilde S_c$ is a product of physical checks, whose linear size is at most of order $\lambda^{2k-\ell}$, multiplied by a sign that takes into account the corrections of the decoder near it. Every Pauli operator in its expansion acts on at least $4^{\lfloor(2k-\ell)/2\rfloor}$ qubits, by the proof of \eqref{eq:dressedhigh} below. Since the density of the qubits is bounded, the linear size is at least of order $2^{(2k-\ell)/3}$. We write $\langle\,\cdot\,\rangle=\tr[\,\cdot\,\rho_\beta]$.

\begin{theorem}[Dressed Wilson loops]\label{thm:dressed}
Let $\varepsilon$ and $\beta_0$ be as in Theorem~\ref{thm:main}, and decrease the constant $\beta_{\mathrm h}$ of Theorem~\ref{thm:phase} if necessary. There are constants $c',C>0$ such that for all large $k$, all $0\le\ell\le2k$, every check $c$ of $\cC_\ell$ and every interaction $V$ of range $R_0$ and strength $J\le\varepsilon$
\begin{gather}
 0\le1-\langle\widetilde S_c\rangle\le C\exp\bigl(-c'\,2^{(2k-\ell)/2}\bigr)\qquad\text{for }\beta\ge\beta_0,\label{eq:dressedlow}\\
 |\langle\widetilde S_c\rangle|\le\exp\bigl(-2^{2k-\ell-1}\bigr)\qquad\text{for }0<\beta\le\beta_{\mathrm h}.\label{eq:dressedhigh}
\end{gather}
\end{theorem}

So the expectation value of a dressed Wilson loop tends to $1$ with the size of the loop in the stable phase, and to $0$ at high temperature. The operators depend neither on $\beta$ nor on $V$. In particular no limit of $\langle\widetilde S_c\rangle$ along a sequence with $2k-\ell\to\infty$ is an analytic function of $\beta>0$. The bound \eqref{eq:dressedlow} holds also for the interactions of Theorem~\ref{thm:decay}. The term Wilson loop refers to the role of the operator as an order parameter. Its support need not be a curve. Dressing a logical Pauli operator with the decoder gives $L\otimes1$, the counterpart of a noncontractible loop \cite[Sec.~3.1]{DLV}. The temperature at which the limit of $\langle\widetilde S_c\rangle$ changes may depend on the decoder, so that it need not be a thermodynamic transition.

\begin{proof}[Proof of \eqref{eq:dressedlow}]
The quantity $1-\langle\widetilde S_c\rangle$ is twice the probability that $s^{(\ell)}(c)=1$. In this case $|s|\ge n$ with $n=2^{\lfloor(2k-\ell)/2\rfloor}$, by Lemma~\ref{lem:record}. For $\beta\le\bstar$ the probability is at most $e^{-n}$ by \eqref{eq:marked}. For $\beta\ge\bstar$ let $P$ be the projection onto the syndromes with $s^{(\ell)}(c)=1$. Since each of the two lowest eigenvectors has Gibbs weight at least $\frac14$ at $\bstar$, we have $\norm{P\psi_i}^2\le4e^{-n}$ for $i=1,2$, and with Theorem~\ref{thm:two} the probability is at most $4e^{-n}+e^{-c''2^k}$ with a constant $c''>0$. Since $n\ge2^{(2k-\ell-1)/2}$ and $2^k\ge2^{(2k-\ell)/2}$, this gives the claim.
\end{proof}

At high temperature we first consider the physical level.

\begin{lemma}[Correlations at high temperature]\label{lem:pauli}
For every $\eta\in(0,1)$ there is a constant $\beta_\eta>0$ such that for $0<\beta\le\beta_\eta$, every $V$ as in Theorem~\ref{thm:dressed} and every product $P$ of Pauli matrices at $|P|$ different qubits
\[
 |\langle P\rangle|\le\eta^{|P|} .
\]
\end{lemma}
\begin{proof}
Up to a multiple of the identity we write $H=\sum_Qa_QQ$ as a sum over products $Q$ of Pauli matrices at $|Q|\le q$ qubits. There are such $q$ and $h$ with $\sum_{Q\ni x}|a_Q|\le h$ for every qubit $x$ that depend only on the geometric bounds, $R_0$ and $\varepsilon$, and not on $k$ or $V$. Let $P\ne1$, and let $A$ be a Pauli matrix at one of its qubits that anticommutes with $P$. We put $\delta=e^{\beta H}Ae^{-\beta H}-A$. Then $A\rho_\beta=\rho_\beta(A+\delta)$, and therefore
\[
 -\langle P\rangle=\langle APA\rangle=\tr[A\rho_\beta AP]=\langle P\rangle+\langle\delta AP\rangle,\qquad\text{that is,}\qquad\langle P\rangle=-\tfrac12\langle\delta AP\rangle .
\]
We expand $\delta$ in nested commutators of $A$ with the terms $a_QQ$. In the term of order $n\ge1$ the $j$-th commutator involves only $Q$ that meet a set of at most $1+(j-1)q\le jq$ qubits. So $\delta A=\sum_Bd_BB$ is a sum of products $B$ of Pauli matrices. Those of order $n$ have $|B|\le1+nq$, and the sum of the absolute values of their coefficients is at most $\frac{\beta^n}{n!}\prod_{j=1}^n2hjq=(2\beta hq)^n$. Hence
\[
 \sum_B|d_B|\,\eta^{-|B|}\le\frac1\eta\sum_{n\ge1}\bigl(2\beta hq\,\eta^{-q}\bigr)^n\le1
\]
if $\beta$ is sufficiently small. Let $g$ be the maximum of $|\langle P\rangle|\,\eta^{-|P|}$ over all $P$, including $P=1$, so that $g\ge1$. For $P\ne1$ we have $|\langle BP\rangle|\le g\,\eta^{|P|-|B|}$, since $BP$ acts on at least $|P|-|B|$ qubits, and thus
\[
 |\langle P\rangle|\,\eta^{-|P|}\le\tfrac12\sum_B|d_B|\,\eta^{-|B|}\,g\le\tfrac12g .
\]
So the maximum is attained at $P=1$, and $g=1$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:dressedhigh}]
We consider one type of checks. Suppose that at level $\ell+1$, for some $\eta\in(0,1]$,
\begin{equation}\label{eq:inherit}
 |\langle\widetilde S_y\rangle|\le\eta^{|S_y|}\qquad\text{for all sets $y$ of checks of this type.}
\end{equation}
We show that \eqref{eq:inherit} holds at level $\ell$ with $\eta^4$ in place of $\eta$ if the step from $\cC_\ell$ to $\cC_{\ell+1}$ is a parity step for these checks, and with $K\eta$ if it is a sheet step. Here $K\ge1$ is a constant. Let $y$ be a set of checks of level $\ell$ and $b$ the set of the $|S_y|$ qubits on which $S_y$ acts. By symmetry we may take the step $\mathsf R_X$.

\step{Parity step.} Let $y$ consist of $X$ checks, and let $\hat y$ be the union of the sets of vertices of the $A_x$ with $x\in y$. Since $s^{(\ell)}(x)$ is the parity of the number of excitations of $s^{(\ell+1)}$ in $A_x$, we have $\widetilde S_y=\widetilde S_{\hat y}$. The product of the checks at all vertices of $A_x$ acts on all vertices of $T_q$ for $q\in x$ and on no edge. So $S_{\hat y}$ acts on all vertices of $T_q$ for $q\in b$ and nowhere else. Since $T_q$ has at least four vertices, $|S_{\hat y}|\ge4\,|S_y|$.

\step{Sheet step.} Let $y$ consist of $Z$ checks. We construct a set $\hat y$ of $Z$ checks of level $\ell+1$ that contains the $(z,1)$ with $z\in y$ and otherwise only faces of patches $A_x$ and edges of patches $T_q$, such that $S_{\hat y}$ acts on at most $C|b|$ qubits. The product of the checks $(z,1)$ with $z\in y$ acts on an even number of vertices of $T_q$ if $q\notin b$, and on an odd number if $q\in b$. Since $T_q$ is connected, after multiplication with checks of edges of $T_q$ only the center $t_q$ of the first sheet remains for $q\in b$, and no vertex for $q\notin b$. The resulting operator commutes with the $X$ checks at the vertices of $A_x$. Hence it acts on the edges of $A_x$ in a set whose boundary consists of the points identified with the $t_q$, $q\in b\cap x$. Since the first homology of $A_x$ vanishes, we can multiply with faces of $A_x$ such that at most $C$ edges remain, and none if $b\cap x=\emptyset$.

Let $s=s^{(\ell+1)}=\partial_1 e+\iota s^{(\ell)}$, where $e$ is the correction of the decoder. Since $\hat y\cap\iota s^{(\ell)}=\{(z,1):z\in y\cap s^{(\ell)}\}$, and since $|\hat y\cap\partial_1 e|$ is odd if and only if $S_{\hat y}$ anticommutes with the error $e$,
\[
 (-1)^{|y\cap s^{(\ell)}|}=(-1)^{|\hat y\cap s|}\,\chi(s),\qquad\chi(s)=(-1)^{|\hat y\cap\partial_1 e|} .
\]
The sign $\chi$ depends only on the bits of $e$ on the at most $C|b|$ qubits on which $S_{\hat y}$ acts. By Proposition~\ref{prop:sheetA} each of them is determined by a bounded number of excitations at faces and at edges of patches $T_q$. So $\chi$ is a function of at most $C|b|$ bits of $s$, and its Fourier expansion has the form
\[
 \chi(s)=\sum_a\hat\chi(a)\,(-1)^{|a\cap s|},\qquad\sum_a|\hat\chi(a)|\le2^{C|b|} ,
\]
where the $a$ are sets of faces and of edges of patches $T_q$. Hence $\widetilde S_y=\sum_a\hat\chi(a)\,\widetilde S_{\hat y+a}$, with the sum of sets modulo $2$. A face acts on no vertex of the $T_q$, and an edge of $T_q$ acts on two of them. Therefore $S_{\hat y+a}$ acts on an odd number of vertices of $T_q$ for every $q\in b$, so that $|S_{\hat y+a}|\ge|b|=|S_y|$. With $K=2^C$ we obtain $|\langle\widetilde S_y\rangle|\le(K\eta)^{|S_y|}$.

\step{Iteration.} At level $2k$ the bound \eqref{eq:inherit} is Lemma~\ref{lem:pauli}. Every type of checks passes alternately through sheet steps and parity steps. In two consecutive steps $\eta$ is replaced by a number that is at most $(K\eta)^4$, and $K^{4/3}(K\eta)^4=(K^{4/3}\eta)^4$. We choose $\eta$ at level $2k$ such that $K^{4/3}\eta=e^{-1}$. Then all numbers that take the place of $\eta$ are at most $1$. We decrease $\beta_{\mathrm h}$ such that $\beta_{\mathrm h}\le\beta_\eta$. After $2j$ steps \eqref{eq:inherit} holds with $K^{-4/3}\exp(-4^j)$. One further step gives at most $\exp(-4^j)$. With $j=\lfloor(2k-\ell)/2\rfloor$ we have $4^j\ge2^{2k-\ell-1}$, and $|S_c|\ge1$ gives \eqref{eq:dressedhigh}.
\end{proof}

\subsection{The tension of large loops}

In this subsection $V=0$. The code $\cC_1=\mathsf R_X\cC_0$ has for every $Z$ check $z$ of $\cC_0$ two copies $(z,1)$ and $(z,2)$, one on each sheet. An excitation of $(z,1)$ alone is not attainable, by the remark after Proposition~\ref{prop:sheetA}. It corresponds to a loop that enters the space between the two sheets and does not leave it. We call it an open loop, as in the section outline. We place this excitation on the physical level and obtain the set
\begin{equation}\label{eq:Qk}
 Q_k=\iota^{2k-1}\{(z,1)\}
\end{equation}
of physical $Z$ checks. The number of $Z$ excitations is doubled in the steps from $\cC_\ell$ to $\cC_{\ell+1}=\mathsf R_X\cC_\ell$ and stays the same in the other steps. There are $k-1$ steps of the first kind after level $1$, so $|Q_k|=2^{k-1}$. The set $Q_k$ is one of the two halves in Corollary~\ref{cor:halves}, and the other half is far away. Let
\begin{equation}\label{eq:FQ}
 H_0^{Q}=\sum_{c\notin Q}(1-S_c)+\sum_{c\in Q}(1+S_c),\qquad
 r_k(\beta)=\frac{\tr e^{-\beta H_0^{Q_k}}}{\tr e^{-\beta H_0}},\qquad F_k(\beta)=-\frac1\beta\log r_k(\beta) .
\end{equation}
On the syndrome $s$ the energy of $H_0^Q$ is $2|s+Q|$, with sums modulo $2$ as before. So $r_k$ compares the configurations $s+Q_k$, which contain such an open loop, with the attainable syndromes, which consist of closed loops. We call $F_k$ the free energy of the open loop, and $F_k/|Q_k|$ its tension.

\begin{theorem}[Tension of large loops]\label{thm:charge}
Let $V=0$, let $\beta_0$ be as in Theorem~\ref{thm:main}, and decrease the constant $\beta_{\mathrm h}$ of Theorem~\ref{thm:phase} if necessary. Then for all $k\ge1$
\begin{gather}
 (\beta-\log2)\,|Q_k|\le\beta F_k(\beta)\le2\beta\,|Q_k|\qquad\text{for }\beta\ge\beta_0,\label{eq:confined}\\
 0\le\beta F_k(\beta)\le2^{k}\,2^{-3^{2k-1}}\qquad\text{for }0<\beta\le\beta_{\mathrm h}.\label{eq:deconfined}
\end{gather}
The function $\beta F_k(\beta)$ is nondecreasing in $\beta$. Every sequence $k\to\infty$ has a subsequence along which $\beta F_k(\beta)/|Q_k|$ converges for all $\beta>0$. For every such limit there is $\beta_{\mathrm c}\in[\beta_{\mathrm h},\beta_0]$ such that the limit vanishes for $\beta<\beta_{\mathrm c}$ and is positive for $\beta>\beta_{\mathrm c}$. In particular it is not analytic at $\beta_{\mathrm c}$.
\end{theorem}

So in the unperturbed model the tension of large loops vanishes at a nonzero temperature, and this is visible in a ratio of partition functions. In the two-dimensional toric code on a torus one can reverse the sign of a single check, and the corresponding free energy of an anyon tends to zero as $N\to\infty$ at every $T>0$. Indeed, the only nonempty metacheck among the $M$ checks of one type contains all of them, and \eqref{eq:relations} below gives $r=(1-\tanh^M\!\beta)/(1+\tanh^M\!\beta)$. The theorem does not imply that the free energy density is singular, since $|Q_k|$ is much smaller than $N$. We also do not know whether $\beta_{\mathrm c}$ is the same for all subsequences. We have considered loops of violated $Z$ checks. For $X$ checks and $k\ge2$ the same argument applies to the set $\iota^{2k-2}\{(x,1)\}$, where $x$ is an $X$ check of $\cC_1$ and $(x,1)$ is one of its two copies in $\cC_2$. This set also has $2^{k-1}$ elements, and the exponent $2k-1$ in \eqref{eq:deconfined} is replaced by $2k-2$.

\begin{proof}
\step{The energy of an open loop.} We claim that every attainable syndrome $s$ satisfies
\begin{equation}\label{eq:openloop}
 |s+Q_k|\ge|Q_k| .
\end{equation}
We may assume that $s$ contains only $Z$ excitations. Let $s$ be an attainable $Z$ syndrome of level $\ell+1$ with image $s'$ under the decoder, and let $u$ be any set of $Z$ checks of level $\ell$. In a parity step $s'+u$ is the parity of $s+\iota u$ on each patch, so $|s'+u|\le|s+\iota u|$. In a sheet step, in the notation of the proof of Proposition~\ref{prop:sheetA}, $s=(\zeta,\zeta',\mu)$ and $\iota s'=\mu+g_2v_0$ with $|g_2v_0|\le|\zeta|+|\zeta'|$. Hence
\[
 2|s'+u|=|\iota s'+\iota u|\le|\mu+\iota u|+|\zeta|+|\zeta'|=|s+\iota u| .
\]
We apply this in the $2k-1$ steps from the physical level to level $1$. It gives $|s+Q_k|\ge2^{k-1}\,|s^{(1)}+\{(z,1)\}|$. The syndrome $s^{(1)}$ is attainable and $\{(z,1)\}$ is not, so the last factor is not zero.

\step{Low temperature.} All attainable syndromes have multiplicity $2$, hence
\[
 r_k(\beta)=\frac{\sum_se^{-2\beta|s+Q_k|}}{\sum_se^{-2\beta|s|}} ,
\]
where the sums are over attainable syndromes. Since $|s+Q_k|\le|s|+|Q_k|$, we have $r_k\ge e^{-2\beta|Q_k|}$ for all $\beta>0$. For the lower bound on $F_k$ let $\mathfrak r(s)$ be the union of the components of $\operatorname{rec}(s)$ that contain an excitation in $Q_k$. By Proposition~\ref{prop:removable}(b), $s=s_1+s_{\mathfrak r}$ with an attainable syndrome $s_1$ that is disjoint from $s_{\mathfrak r}$ and from $Q_k$. So $|s+Q_k|=|s_1|+|s_{\mathfrak r}+Q_k|$. For fixed $\mathfrak r$ the syndrome $s_1$ determines $s$, and therefore
\[
 r_k(\beta)\le\sum_{\mathfrak r}e^{-2\beta|s_{\mathfrak r}+Q_k|} .
\]
By \eqref{eq:openloop} and Lemma~\ref{lem:record}, $|s_{\mathfrak r}+Q_k|$ is at least $|Q_k|$ and at least $\frac14|\mathfrak r|-|Q_k|$. The sum of $\frac34$ of the first bound and $\frac14$ of the second is
\[
 |s_{\mathfrak r}+Q_k|\ge\tfrac12|Q_k|+\tfrac1{16}|\mathfrak r| .
\]
Each component of $\mathfrak r$ contains an element of $Q_k$, to which we assign it, and at most $K_0^n$ connected sets of $n$ bits contain a given element. Hence
\[
 r_k(\beta)\le e^{-\beta|Q_k|}\Bigl(1+\sum_{n\ge1}K_0^n\,e^{-\beta n/8}\Bigr)^{|Q_k|}\le e^{-\beta|Q_k|}\,2^{|Q_k|}
\]
if $\beta\ge8\log(2K_0)$. This holds for $\beta\ge\beta_0$, because we may take $K_0=\mathfrak d^2$, and $\beta_0\ge2\log K\ge64\log(2\mathfrak d)$. This proves \eqref{eq:confined}.

\step{Expansion in metachecks.} Let $M$ be the number of checks and $\theta=\tanh\beta$. Expanding $e^{\pm\beta S_c}=\cosh\beta\,(1\pm\theta S_c)$ we obtain
\begin{equation}\label{eq:relations}
 \tr e^{-\beta H_0^Q}=2^N(e^{-\beta}\cosh\beta)^M\sum_{m}(-1)^{|m\cap Q|}\,\theta^{|m|} ,
\end{equation}
where the sum is over all metachecks, that is, all sets of checks with product $1$. Indeed, the trace of a product of checks is zero unless the product is a multiple of the identity, and for products of $X$ checks and $Z$ checks this multiple is $1$. We call a set of checks connected if it cannot be divided into two nonempty parts without a common qubit. Every metacheck is in a unique way a union of connected metachecks that have no qubits in common, and we call them its components. Let $\operatorname{Prob}_\theta$ be the probability distribution on the metachecks with weights proportional to $\theta^{|m|}$. By \eqref{eq:relations},
\begin{equation}\label{eq:odd}
 1-r_k(\beta)=2\operatorname{Prob}_\theta\bigl[\,|m\cap Q_k|\text{ is odd}\,\bigr] .
\end{equation}
If a connected metacheck $m_1$ is a component of $m$, then $m\setminus m_1$ is a metacheck, and it determines $m$. Hence the probability that $m_1$ is a component of $m$ is at most $\theta^{|m_1|}$.

\step{Metachecks that see the open loop are large.} Let $m$ be a metacheck for which $|m\cap Q_k|$ is odd. We may assume that $m$ consists of $Z$ checks. We apply \eqref{eq:mprime} in the $2k-1$ steps from the physical level to level $1$. Since $|m\cap\iota u|$ and $|m'\cap u|$ have the same parity for every set $u$, we obtain a metacheck of level $1$ that contains $(z,1)$. So it is not empty, and Proposition~\ref{prop:meta}(i) gives $|m|\ge3^{2k-1}$.

\step{High temperature.} If $|m\cap Q_k|$ is odd, then $|m_1\cap Q_k|$ is odd for a component $m_1$ of $m$. So $m_1$ contains an element of $Q_k$, and it has at least $3^{2k-1}$ elements. There is a constant $C\ge1$ such that at most $C^n$ connected sets of $n$ checks contain a given check. Let $\beta_{\mathrm h}$ be so small that $C\tanh\beta_{\mathrm h}\le\frac14$. Then \eqref{eq:odd} gives, for $\beta\le\beta_{\mathrm h}$,
\[
 1-r_k(\beta)\le2\,|Q_k|\sum_{n\ge3^{2k-1}}(C\theta)^n\le\tfrac83\,|Q_k|\,4^{-3^{2k-1}}\le\tfrac12 ,
\]
and \eqref{eq:deconfined} follows from $-\log r_k\le2(1-r_k)$.

\step{Monotonicity.} In \eqref{eq:relations} every metacheck is the union of one that consists of $X$ checks and one that consists of $Z$ checks. Since $Q_k$ contains only $Z$ checks, $r_k=\mathcal Z_-/\mathcal Z_+$, where
\[
 \mathcal Z_\pm=\sum_{\sigma\in\{1,-1\}^N}\exp\Bigl(\beta\sum_c\eta_c^\pm\sigma^c\Bigr),\qquad\sigma^c=\prod_{q\in c}\sigma_q ,
\]
the sum is over the $Z$ checks, $\eta_c^+=1$ for all $c$, and $\eta^-_c=-1$ if and only if $c\in Q_k$. Let $\langle\cdot\rangle_\pm$ be the expectation values in these classical models. Then
\[
 \frac{d}{d\beta}\log r_k=\sum_c\bigl(\eta_c^-\langle\sigma^c\rangle_--\langle\sigma^c\rangle_+\bigr)\le0 ,
\]
because $|\langle\sigma^c\rangle_-|\le\langle\sigma^c\rangle_+$. This is a case of the inequalities of Ginibre \cite{Ginibre}. Indeed, with the substitution $\sigma'=\sigma\tau$,
\[
 \mathcal Z_+\mathcal Z_-\bigl(\langle\sigma^c\rangle_+\mp\langle\sigma^c\rangle_-\bigr)=\sum_{\tau}(1\mp\tau^c)\sum_\sigma\sigma^c\exp\Bigl(\beta\sum_{c'}(1+\eta^-_{c'}\tau^{c'})\,\sigma^{c'}\Bigr)\ge0 ,
\]
since $1+\eta^-_{c'}\tau^{c'}\ge0$ and the expansion of the exponential contains only sums over $\sigma$ of products of the $\sigma_q$, which are not negative. So $\beta F_k=-\log r_k$ is nondecreasing. It vanishes at $\beta=0$, and therefore it is not negative.

\step{Limits.} The functions $\beta F_k(\beta)/|Q_k|$ are nondecreasing with values in $[0,2\beta]$. By Helly's theorem every sequence has a subsequence that converges for all $\beta>0$. The limit is nondecreasing. By \eqref{eq:deconfined} it vanishes for $\beta\le\beta_{\mathrm h}$, and by \eqref{eq:confined} it is at least $\beta-\log2>0$ for $\beta\ge\beta_0$. This gives $\beta_{\mathrm c}$. A function that is analytic at $\beta_{\mathrm c}$ and vanishes for $\beta<\beta_{\mathrm c}$ vanishes in a neighborhood of $\beta_{\mathrm c}$.
\end{proof}

\subsection{Relation to the ground states}

Let $\cE^0(X)=X\otimes\ket\emptyset\bra\emptyset$ be the encoding of a qubit into the ground states of $H_0$, where $\emptyset$ denotes the empty syndrome. It is the limit of $\cE_\beta$ for $V=0$ and $\beta\to\infty$. We consider channels of the following form. One measures the checks, or adds independent random variables at the sites, and then applies to every qubit a Pauli operator that depends only on the outcomes and variables at distance at most $r$ from this qubit. We call them \emph{local corrections} of range $r$. If $r$ is at most a power of $\log N$, then such a channel can be written as a circuit of local channels whose depth and range are also at most powers of $\log N$.

\begin{theorem}[Local channels]\label{thm:channels}
There is a constant $b>0$ such that the following holds for all large $k$.
\begin{enumerate}
\item[(i)] There is a local correction $\cD$ of range $(\log N)^b$, which depends neither on $V$ nor on $\beta$, with
\[
 \norm{\cD\,\cE_\beta-\cE^0}_\diamond\le\frac1N
\]
for every $V$ as in Theorem~\ref{thm:decay} and all $\beta\ge\beta_0$.
\item[(ii)] Let $V=0$ and $\beta\ge\beta_0$. There is a local correction $\cD'$ of range $(\log N)^b$ with
\[
 \norm{\cD'\,\cE^0-\cE_\beta}_\diamond\le\frac1N .
\]
\end{enumerate}
\end{theorem}

For $V=0$ the encoded states at all temperatures $0<T\le1/\beta_0$ and the ground states are therefore connected by local channels in both directions. The proof of (i) also gives
\begin{equation}\label{eq:gibbsback}
 \norm{\cD(\rho_\beta)-\cE^0(\cR(\rho_\beta))}_1\le\frac1N
\end{equation}
for the Gibbs state itself, where $\cR(\rho_\beta)$ is the state of its logical qubit. Indeed, the measurement of the checks followed by the full correction maps $\rho_\beta$ to $\cE^0(\cR(\rho_\beta))$, and $\cD$ applies the full correction except with a probability of at most $1/(2N)$. For $V\ne0$ we have the following result in the opposite direction. The \emph{range} of a unitary circuit is the number of its layers times the largest diameter of the support of an operator in it.

\begin{theorem}[Preparation of thermal states from ground states]\label{thm:reverse}
Fix $R_0$. There are constants $\beta_{\mathrm r}\ge\beta_0$, $\kappa_{\mathrm r}\ge\kappa$ and $b>0$ such that the following holds for all large $k$, all $\beta\ge\beta_{\mathrm r}$ and every interaction $V$ such that $\normvol{V}{\kappa_{\mathrm r}}\le1$ and $V_F=0$ unless $F$ is connected. There is a quantum channel $\mathcal P$ that consists of the addition of ancillas in a product state, a unitary circuit of range at most $(\log N)^b$ and the removal of ancillas, with
\begin{equation}\label{eq:reverse}
 \norm{\mathcal P\,\cE^0-\cE_\beta}_\diamond\le\frac1N .
\end{equation}
Moreover, $\norm{\rho_\beta-\cE_\beta(\cR(\rho_\beta))}_1\le1/N$.
\end{theorem}

The theorem is proved in Appendix~\ref{app:reverse}. It includes all interactions of finite range $R_0$ with sufficiently small strength. Together with Theorem~\ref{thm:channels}(i) it shows that for $T\le1/\beta_{\mathrm r}$ and for every state $X$ of the stored qubit the states $\cE_\beta(X)$ and $\cE^0(X)$ belong to the same phase under local channels. The channels act as the identity on the stored qubit, also if it is entangled with a reference system. By \eqref{eq:gibbsback} and the last statement of the theorem, $\rho_\beta$ and the state $\cE^0(\cR(\rho_\beta))$ in the ground space of $H_0$ belong to the same phase as well. This is a statement about states. It does not by itself imply a bound on the memory lifetime. The channel $\mathcal P$ depends on $\beta$ and $V$. The operators in the circuit act on balls whose radius is a power of $\log N$, and we do not discuss how they can be composed of operators on few qubits. We do not know whether the theorem holds for all $\beta\ge\beta_0$, and whether it holds for all interactions in Theorem~\ref{thm:diameter}.

For $V\ne0$ the channel $\mathcal P$ cannot in general be replaced by a local correction. Let $V=\epsilon A$ with a single-qubit Pauli operator $A$ that violates $j\ge1$ checks and a small $\epsilon>0$. A local correction maps every state in the ground space of $H_0$ to a mixture of states with definite syndromes, and in such a mixture $A$ has the expectation value zero. On the sum of the ranges of $P_s$ and $P_{s+\partial_1 A}$, on the other hand, $H$ is a multiple of the identity plus $\delta_s\sigma_z+\epsilon\sigma_x$ with $|\delta_s|\le j$, and $A$ acts as $\sigma_x$. With $u_s=(\delta_s^2+\epsilon^2)^{1/2}$ the expectation value of $A$ in the Gibbs state is therefore an average of the numbers $-\epsilon\tanh(\beta u_s)/u_s$. Hence
\[
 |\tr(A\rho_\beta)|\ge\frac{\epsilon\tanh(\beta\epsilon)}{(j^2+\epsilon^2)^{1/2}} ,
\]
and for fixed $\beta$ this does not tend to zero as $N\to\infty$. So for $\beta\ge\beta_{\mathrm r}$ there is no local correction $\cD'$ for which $\norm{\cD'\cE^0-\cE_\beta}_\diamond$ tends to zero, because by the last statement of Theorem~\ref{thm:reverse} the state $\cD'\cE^0(\cR(\rho_\beta))$ would then be close to $\rho_\beta$.

\begin{proof}[Proof of (i)]
\step{The truncated decoder.} Let $n$ be the smallest integer with $n\ge3\log N$. For an attainable syndrome $s$ let $\tilde C_s$ be the product of the corrections of all components of $\operatorname{rec}(s)$ with at most $n$ bits. The channel $\cD$ measures all checks and applies $\tilde C_s$. By \eqref{eq:additive} the correction of $s$ is the sum of the corrections of its loops. So $\tilde C_s=C_s$, up to a phase, if no component has more than $n$ bits.

\step{Range.} By Lemma~\ref{lem:record} a component with at most $n$ bits has bits only at levels $\ell$ with $2k-\ell\le2\log_2n+1$. As shown before \eqref{eq:confinement}, its diameter and the distance of its correction are at most $Cn^{b'}$ with $b'=2\log_2\lambda$. By locality of the decoder the bits at these levels are determined by the physical excitations at distance at most $C\lambda^{2k-\ell}\le Cn^{b'}$. The bits that are tied to such a component are at most one level coarser, so that the same holds for them. Therefore the excitations at distance at most $Cn^{b'}$ from a qubit determine which components with at most $n$ bits have a correction that acts on this qubit. For large $k$ this distance is at most $(\log N)^b$ if $b>b'$.

\step{Error.} Let $p$ be the probability in the Gibbs state $\rho_\beta$ that $\operatorname{rec}(s)$ has a component with more than $n$ bits. In the state $\cE_\beta(X)=X\otimes\rho_\beta^{\cS}$ the outcome $s$ has the probability $\tr(P_s\rho_\beta)$, independent of $X$, and after the measurement the state is $X\otimes\ket s\bra s$. If $\tilde C_s=C_s$, the correction maps it to $\cE^0(X)$. Hence $\norm{\cD\cE_\beta-\cE^0}_\diamond\le2p$.

\step{Large components are rare.} Let first $\beta\le\bstar$, and write $\beta=m\beta_1$ as in the proof of Proposition~\ref{prop:rare}. Whether the component of a bit $v$ in $\operatorname{rec}(s_0)$ has more than $n$ bits depends only on the polymer $\mathcal Q$ of $\Gamma$ that contains $v$ at time $\tau=0$, and in this case $|\mathcal Q|>n$. As in the last step of the proof of Theorem~\ref{thm:expansion}, the probability of this event is therefore at most $\sum_{\mathcal Q\ni v,\,|\mathcal Q|>n}|w(\mathcal Q)|e^{|\mathcal Q|}\le\sum_{j>n}(5e)^{-j}\le e^{-n}$. There are at most $CN$ bits at one time, because the number of qubits is multiplied by at least $9$ in every replacement (Section~\ref{sec:bdl}), and every qubit belongs to a bounded number of checks. So $p\le CNe^{-n}\le CN^{-2}$. For $\beta\ge\bstar$ we proceed as in Lemma~\ref{lem:low}(i). Let $P$ be the projection onto the syndromes in question. Since $\psi_1$ and $\psi_2$ have Gibbs weight at least $\frac14$ at $\bstar$, we have $\norm{P\psi_i}^2\le4CN^{-2}$ for $i=1,2$, and with Theorem~\ref{thm:two} $p=\tr(P\rho_\beta)\le4CN^{-2}+e^{-c2^k}$. In both cases $2p\le1/N$ for large $k$.
\end{proof}

\begin{proof}[Proof of (ii)]
For $V=0$ the Gibbs state is $\rho_\beta=\frac12\otimes\sum_sp(s)\ket s\bra s$, where $p(s)$ is proportional to $e^{-2\beta|s|}$. Hence
\[
 \cE_\beta(X)=\sum_sp(s)\,C_s\,\cE^0(X)\,C_s^{-1} ,
\]
and we have to generate a random syndrome with the distribution $p$, or rather its correction, by a local rule from independent random variables. We use the representation of a polymer model by a loss network, which is due to Fern\'andez, Ferrari and Garcia \cite{FFG}.

\step{Polymers.} A \emph{polymer} is here a nonempty record $\mathfrak r$ that consists of one component. Two polymers are compatible if no bit of one is equal or tied to a bit of the other. By Proposition~\ref{prop:removable} the attainable syndromes correspond to the sets of pairwise compatible polymers, and $e^{-2\beta|s|}$ is the product of the activities $w(\mathfrak r)=e^{-2\beta|s_{\mathfrak r}|}$. By Lemma~\ref{lem:record} and the choice of $\beta_0$ we have $w(\mathfrak r)\le(5e^2K)^{-|\mathfrak r|}$. As in the proof of Theorem~\ref{thm:expansion}, at most $|\mathfrak r_0|K^j$ polymers with $j$ bits are incompatible with $\mathfrak r_0$, and at most $K^j$ contain a given bit. Therefore
\begin{equation}\label{eq:loss}
 \sum_{\mathfrak r\text{ incompatible with }\mathfrak r_0}2w(\mathfrak r)\,e^{2|\mathfrak r|}\le|\mathfrak r_0|\sum_{j\ge1}2\cdot5^{-j}=\tfrac12|\mathfrak r_0| .
\end{equation}

\step{The loss network.} For times in $(-\infty,0]$ let every polymer $\mathfrak r$ be born at the times of a Poisson process with rate $w(\mathfrak r)$, and let it live for an exponentially distributed time with mean $1$, all independently. A polymer that is born is \emph{kept} if it is compatible with all kept polymers that are present at its birth. This is well defined, since there are finitely many polymers and almost surely there are arbitrarily early times at which none is present. The set of kept polymers that are present is a stationary Markov process. In this process a polymer is added with rate $w(\mathfrak r)$ if it is compatible with those present, and every polymer is removed with rate $1$. The process is irreducible and reversible with respect to $p$. So the kept polymers present at time $0$ have the distribution $p$.

\step{Ancestors.} Whether a polymer $\mathfrak r_0$ that is present at time $0$ is kept depends only on the polymers in chains of the following form. Let $\mathfrak r_0,\dots,\mathfrak r_j$ have birth times $0>t_0>\dots>t_j$, let $\mathfrak r_0$ be present at time $0$, and let $\mathfrak r_i$ be present at time $t_{i-1}$ and incompatible with $\mathfrak r_{i-1}$ for $i\ge1$. The expected number of chains, each counted with the weight $\exp(\sum_i|\mathfrak r_i|+\frac12|t_j|)$, is
\[
 \sum_{j\ge0}\ \sum_{\mathfrak r_0,\dots,\mathfrak r_j}\ \prod_{i=0}^j2w(\mathfrak r_i)\,e^{|\mathfrak r_i|}\le CN .
\]
Here we used that a polymer born at time $t$ is present at $t+u$ with probability $e^{-u}$, and that $\int_0^\infty e^{-u}e^{u/2}du=2$. The bound follows by summing over $\mathfrak r_j,\mathfrak r_{j-1},\dots$ in turn with \eqref{eq:loss} and $|\mathfrak r_i|\le e^{|\mathfrak r_i|}$, which gives a factor $\frac12$ for every $i\ge1$, and then over $\mathfrak r_0$. By Markov's inequality all chains satisfy $\sum_i|\mathfrak r_i|\le n$ and $|t_j|\le2n$ with probability at least $1-CNe^{-n}$. We choose $n\ge3\log N$ as in (i).

\step{The local rule.} We assign every polymer with at most $n$ bits to a qubit in one of its excited checks. The births and lifetimes of the polymers assigned to a qubit during the times $[-2n,0]$ are the random variable at this site. The variables of different sites are independent. For every qubit we consider the polymers with at most $n$ bits that are present at time $0$ and have a correction that acts on this qubit. For each of them we collect all polymers that occur in chains with $\sum_i|\mathfrak r_i|\le n$ and $|t_j|\le2n$, and we decide in the order of their births which of them are kept. Then we apply the corrections of the polymers that are kept at time $0$. The polymers in such a chain have together a diameter of at most $Cn^{b'+1}$, by the bound on the diameter of a component in the proof of (i). So the rule is local with range $(\log N)^b$ if $b>b'+1$. One can also use independent random variables with finitely many values, at the cost of an additional error $N^{-2}$. To see this, fix the distributions of the variables at all sites except one. The distribution of the resulting Pauli operator is the average of its conditional distributions, given the variable at this site. These are elements of a finite-dimensional simplex. Therefore the average can be approximated by a finite convex combination of them with an error of at most $N^{-3}$ in the $\ell^1$ norm, and we replace the distribution at this site accordingly. We repeat this step for all sites. By \eqref{eq:additive} the resulting Pauli operator is equal, with the original variables, with probability at least $1-CNe^{-n}$ and up to a phase, to $C_s$ for a syndrome $s$ with distribution $p$. Hence $\norm{\cD'\cE^0-\cE_\beta}_\diamond\le2CNe^{-n}+2N^{-2}\le1/N$ for large $k$.
\end{proof}

\appendix
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\section{The thermal generator}\label{app:generator}

This appendix collects the facts that we use about the generator \eqref{eq:generator}, which is that of \cite{CKG} with the evolution $-i[H,\cdot\,]$ added. Let $A$ be a single-qubit Pauli operator and $A_\omega$ the operator \eqref{eq:jump}. For $u,u'\in\RR$ let
\begin{equation}\label{eq:kernel}
 \mathsf k(u,u')=\int\!d\nu(\omega)\,e^{-(\omega-u)^2/4}e^{-(\omega-u')^2/4}
 =\frac1{\sqrt2}\exp\Bigl(-\frac14\Bigl(1+\frac{u+u'}2\Bigr)^2-\frac{(u-u')^2}8\Bigr).
\end{equation}
The case $u=u'$ is \eqref{eq:gauss}. The kernel satisfies $\mathsf k(-u,-u')=e^{(u+u')/2}\,\mathsf k(u,u')$. In the eigenbasis of $H$, for every matrix $\rho$,
\begin{align*}
 \Bigl(\int\!d\nu\,A_\omega\rho A_\omega^\dagger\Bigr)_{ij}&=\sum_{l,n}A_{il}\,\rho_{ln}\,\overline{A_{jn}}\;\mathsf k\bigl(\beta(E_i-E_l),\beta(E_j-E_n)\bigr),\\
 (D_A)_{ij}&=\sum_l\overline{A_{li}}\,A_{lj}\;\mathsf k\bigl(\beta(E_l-E_i),\beta(E_l-E_j)\bigr).
\end{align*}

\textbf{Channel.} The matrix $D_A$ is Hermitian, and so is $B_A$ in \eqref{eq:coherent}, because the factor $\tfrac i2\tanh(\beta(E_i-E_j)/4)$ changes into its complex conjugate when $i$ and $j$ are exchanged. Therefore $\cL_\beta$ has the form of Gorini, Kossakowski, Sudarshan and Lindblad, and $e^{t\cL_\beta}$ is a quantum channel for $t\ge0$.

\textbf{The Gibbs state is stationary.} Let $p_i=e^{-\beta E_i}/Z(\beta)$. Since $A$ is Hermitian, the symmetry of $\mathsf k$ gives
\[
 \Bigl(\int\!d\nu\,A_\omega\rho_\beta A_\omega^\dagger\Bigr)_{ij}=\sum_lA_{il}\,p_l\,A_{lj}\,\mathsf k\bigl(\beta(E_i-E_l),\beta(E_j-E_l)\bigr)=\sqrt{p_ip_j}\,(D_A)_{ij}.
\]
The anticommutator contributes $-\frac12(p_i+p_j)(D_A)_{ij}$. With $y=\beta(E_i-E_j)/2$ we have $p_i=\sqrt{p_ip_j}\,e^{-y}$ and $p_j=\sqrt{p_ip_j}\,e^{y}$, and the commutator with $B_A$ contributes
\[
 -i(B_A)_{ij}(p_j-p_i)=\tfrac12\tanh(\tfrac y2)\,(p_j-p_i)(D_A)_{ij}=\sqrt{p_ip_j}\,(\cosh y-1)\,(D_A)_{ij},
\]
since $\tanh(y/2)\sinh y=\cosh y-1$. The three terms add up to zero, and $[H,\rho_\beta]=0$. This proves $\cL_\beta(\rho_\beta)=0$.

\textbf{Time domain.} From $e^{-w^2/4}=\pi^{-1/2}\int du\,e^{-u^2}e^{iuw}$ with $w=\beta(E_i-E_j)-\omega$ we obtain the first formula in \eqref{eq:time}, because $A(\theta)_{ij}=e^{i\theta(E_i-E_j)}A_{ij}$. In particular $\norm{A_\omega}\le1$ and $\norm{D_A}\le1$. For the second formula, \eqref{eq:coherent} says that
\[
 (B_A)_{ij}=\sum_l\overline{A_{li}}\,A_{lj}\;\mathsf b\bigl(\beta(E_l-E_i),\beta(E_l-E_j)\bigr),\qquad \mathsf b(u,u')=\tfrac i2\tanh\bigl(\tfrac{u'-u}4\bigr)\mathsf k(u,u').
\]
As a function of $(u+u')/2$ the function $\mathsf b$ is Gaussian. As a function of $u-u'$ it is a Gaussian times a hyperbolic tangent, which is analytic and integrable in the strip $|\mathrm{Im}(u-u')|\le\pi$. Shifting the contour of integration shows that the Fourier transform $\mathsf h$ of $\mathsf b$, defined by
\[
 \mathsf b(u,u')=\iint\!d\theta\,d\theta'\,\mathsf h(\theta,\theta')\,e^{-i\theta u+i\theta'u'},
\]
satisfies $|\mathsf h(\theta,\theta')|\le C_he^{-c_h(|\theta|+|\theta'|)}$ with numerical constants. Since $(A(\beta\theta)^\dagger)_{il}=e^{-i\beta\theta(E_l-E_i)}\,\overline{A_{li}}$ and $A(\beta\theta)$ is Hermitian, this is the second formula in \eqref{eq:time}. In particular $\norm{B_A}\le\iint|\mathsf h|$, uniformly in $\beta$ and in the system.

\section{Propagation}\label{app:propagation}

We prove \eqref{eq:speed}, a bound of Lieb--Robinson type \cite{LR}, in the form needed here. Write $H=\sum_Zh_Z$ up to a multiple of the identity, where $h_Z$ acts on the set $Z$ of qubits. The terms are the checks and the $V_F$. Let $\operatorname{diam}Z$ be the diameter of the positions, and let
\begin{equation}\label{eq:velocity}
 \vel=2\max_z\sum_{Z\ni z}|Z|\,4^{|Z|}e^{\operatorname{diam}Z}\norm{h_Z}.
\end{equation}
The checks contribute a constant that depends on their number per qubit, their size and their diameter. For the perturbation, $|F|\le e^{|F|}$, and $\operatorname{diam}F\le R_0|F|$ because $F$ is connected, so its contribution is at most $2\normvol{V}{\kappa}\le2$ by the second entry in \eqref{eq:kappa}. So $\vel$ is bounded independently of $k$ and $V$.

\begin{lemma}\label{lem:LR}
Let $A$ be a Pauli operator at a site $y$, let $A(\theta)=e^{iH\theta}Ae^{-iH\theta}$, and let $A'(\theta)$ be the evolution of $A$ under the sum of the terms $h_Z$ whose sites all have distance at most $r$ from $y$. Then $\norm{A(\theta)-A'(\theta)}\le e^{\vel|\theta|-r}$.
\end{lemma}
\begin{proof}
It suffices to consider $\theta\ge0$, since $-H$ satisfies the same assumptions. For an operator $Y$ and a site $x$ let $n_x(Y)$ be the largest norm of $[\sigma,Y]$ over the Pauli matrices $\sigma$ at $x$. If $\sigma$ is a product of Pauli matrices on $Z$, then $\norm{[\sigma,Y]}\le\sum_{z\in Z}n_z(Y)$. Expanding $h_Z$ in at most $4^{|Z|}$ such products with coefficients at most $\norm{h_Z}$ gives
\begin{equation}\label{eq:telescope}
 \norm{[h_Z,Y]}\le4^{|Z|}\norm{h_Z}\sum_{z\in Z}n_z(Y).
\end{equation}
For $\sigma$ at $x$, the derivative of $[\sigma,A(\theta)]$ is $i[H,[\sigma,A(\theta)]]+i[[\sigma,H],A(\theta)]$. The first term generates a unitary evolution, which preserves the norm. The second involves only the terms $[\sigma,h_Z]$ with $Z\ni x$, which have norm at most $2\norm{h_Z}$. By \eqref{eq:telescope} applied to them, $n_x(\theta)=n_x(A(\theta))$ satisfies
\[
 n_x(\theta)\le n_x(0)+\sum_{Z\ni x}2\cdot4^{|Z|}\norm{h_Z}\sum_{z\in Z}\int_0^\theta n_z(\theta')\,d\theta' .
\]
Let $n(\theta)=\sum_xe^{|x-y|}n_x(\theta)$, where $|x-y|$ is the distance of the positions. Since $|x-y|\le|z-y|+\operatorname{diam}Z$ for $x,z\in Z$, summation over $x$ gives $n(\theta)\le n(0)+\vel\int_0^\theta n$. As $n(0)\le2$, Gr\"onwall's inequality gives $n(\theta)\le2e^{\vel\theta}$.

The difference $A(\theta)-A'(\theta)$ is an integral over $\theta'\in[0,\theta]$ of unitary conjugates of $i[h_Z,A(\theta')]$, summed over the omitted terms $Z$. An omitted $Z$ has a site at distance more than $r$ from $y$, so $|z-y|\ge r-\operatorname{diam}Z$ for all $z\in Z$. By \eqref{eq:telescope},
\[
 \norm{A(\theta)-A'(\theta)}\le\int_0^\theta\sum_z e^{-r+|z-y|}n_z(\theta')\sum_{Z\ni z}4^{|Z|}e^{\operatorname{diam}Z}\norm{h_Z}\,d\theta'\le\frac{\vel}2e^{-r}\int_0^\theta2e^{\vel\theta'}d\theta'\le e^{\vel\theta-r}.\qedhere
\]
\end{proof}

\section{The pieces of a loop are far apart}\label{app:distance}

This appendix is not used in the proof of Theorems~\ref{thm:main} and~\ref{thm:decay}. It contains the proof that the pieces of a loop in the BDL code can be far from each other in space, although they cannot be erased one at a time, and that the general theorems discussed in Section~\ref{sec:comparison} do not apply. Proposition~\ref{prop:distant} gives a bound in the other direction: the number of excitations in a piece grows at least as a power of its distance from the rest.

\begin{lemma}[One scale is not enough]\label{lem:pattern}
For the BDL code let $\Sigma$ be the physical syndrome obtained from one excitation of $\cC_0$ by placing it on the finer levels, $\Sigma=\iota^{2k}s^{(0)}$ with $|s^{(0)}|=1$. Then $|\Sigma|=2^k$, $\Sigma$ is attainable, and no other nonempty subset of $\Sigma$ is attainable.
\end{lemma}
\begin{proof}
We use the remarks after Propositions~\ref{prop:sheetA} and~\ref{prop:parity}. In a sheet step $\iota$ puts every excitation on two sheets, and a syndrome supported on such copies is attainable only if both sheets carry the same coarse syndrome and this one is attainable. In a parity step $\iota$ puts every excitation on one chosen vertex of its patch, and a syndrome supported on these vertices is attainable only if the coarse one is. So an attainable subset of $\iota^{\ell+1}s^{(0)}$ is $\iota$ of an attainable subset of $\iota^{\ell}s^{(0)}$. By induction over $\ell$, starting from a single excitation, the only nonempty one is the whole pattern. A single excitation of $\cC_0$ is attainable because the four checks of $\cC_0$ are independent. The pattern is then attainable because $\partial_1(\iota e)=\iota(\partial_1 e)$. Its size doubles in every sheet step, and there are $k$ of them for each type of excitation.
\end{proof}

By Proposition~\ref{prop:removable}(b) the loops of $\Sigma$ are attainable. So $\Sigma$ is a single loop.

The distance of two checks of a code is the smallest $n$ for which there are checks $a_0,\dots,a_n$ from one to the other such that $a_{i-1}$ and $a_i$ have a qubit in common.

\begin{lemma}\label{lem:grow}
Let $\cC$ be regular and $h$ the length of the arms in $\mathsf R_X\cC$. For $Z$ checks $z,z'$ of $\cC$ the distance of $(z,\nu)$ and $(z',\nu')$ in $\mathsf R_X\cC$ is at least $2h$ times the distance of $z$ and $z'$. For $X$ checks $x,x'$ the distance of $p_x$ and $p_{x'}$ is at least $2h$ times the distance of $x$ and $x'$. The same holds for $\mathsf R_Z$ with $X$ and $Z$ exchanged.
\end{lemma}
\begin{proof}
\step{A square complex.} Take one point for every check and every qubit of $\cC$. For every pair $(x,z)$ with common qubits $q,q'$ take a square with side length $h$ and corners $x,q,z,q'$ in cyclic order. Two squares with a common side $\{x,q\}$ or $\{q,z\}$ are glued along it. In every square use the $\ell^1$ metric, and let $\mathcal K$ be the resulting space with its path metric. Each disc $D_x$ is a union of such squares, with center $x$, tips $q$ and corners $z$. We map the checks of $\mathsf R_X\cC$ to $\mathcal K$ as follows. A vertex of $A_x$ goes to its position in $D_x$, a face of a sheet to its midpoint, and a side face to the midpoint of the edge of the rim below it. An edge of $T_q$ goes to the midpoint of the edge of the rim with which it is identified, and a rung of $T_q$ toward $z$ goes to $z$. The check $(z,\nu)$ goes to $z$.

If two checks have a qubit in common, their images have distance at most $1$. Indeed, if the qubit is an edge of a disc, the checks go to its ends, to midpoints of faces that contain it, or to its midpoint, and any two of these points have distance at most $1$. If the qubit is a rung over a vertex $p$ of the rim, or a vertex of a $T_q$ identified with $p$, the checks go to $p$ or to midpoints of edges at $p$. Hence the distance of two checks is at least the distance of their images in $\mathcal K$.

\step{Distances in $\mathcal K$.} We show that the distance in $\mathcal K$ of two points that are checks or qubits of $\cC$ is at least $h$ times the number of sides on a shortest path of sides between them. This implies the lemma. A path of sides between two checks passes alternately through checks and qubits, and consecutive checks on it have a qubit in common. So it has at least twice as many sides as the distance of the two checks. We may assume that the two points lie in the same component of $\mathcal K$. Let $z_0$ be the first of them. We assign to every check and every qubit in this component $h$ times the number of sides on a shortest path of sides from $z_0$, and we extend this function to every square by bilinear interpolation. On a common side of two squares both extensions are linear, so they agree, and we obtain a function on the component. Its values at the two ends of a side differ by at most $h$, and therefore its partial derivatives in every square are at most $1$ in absolute value. So the function changes along every path by at most the length of the path in the $\ell^1$ metric. It vanishes at $z_0$, and this proves the claim.
\end{proof}

\begin{corollary}\label{cor:halves}
Let $\Sigma$ be the pattern of Lemma~\ref{lem:pattern}. Its first doubling divides it into two halves with $2^{k-1}$ excitations each. Every excitation of one half has distance at least $2^{2k-2}$ from every excitation of the other. If a metacheck with $n<2^{2k-2}$ elements contains no smaller nonempty metacheck, then it contains an even number of excitations of each half.
\end{corollary}
\begin{proof}
The two copies of the first excitation after the first doubling are different checks, so they have distance at least $1$. At least $2k-2$ replacements follow. In each of them $\iota$ replaces an excitation $z$ by its copies $(z,\nu)$, or an excitation $x$ by $p_x$, and Lemma~\ref{lem:grow} with $h\ge1$ at least doubles all distances between the halves.

The elements of a minimal metacheck are connected through common qubits, so any two of them have distance less than $n$, and they contain excitations of at most one half. The number of excitations of $\Sigma$ among them is even, because $\Sigma$ is attainable.
\end{proof}

The next statement shows that metachecks of bounded size are not sufficient, already for sets of bounded size.

\begin{corollary}[Pieces of bounded size]\label{cor:pieces}
Let $n\ge1$, and let $k$ be so large that $2^k>2\sqrt n$.
\begin{enumerate}
\item[(i)] Join two excitations of $\Sigma$ if their distance is at most $n$. Then every connected component of $\Sigma$ has at most $2\sqrt n$ elements, and it is not attainable. The same holds, with a constant that depends on $a$ in place of $2\sqrt n$ and for all large $k$, if two excitations are joined when their positions in $\RR^3$ have distance at most $a$.
\item[(ii)] There is a set of at most $2\sqrt n$ checks that is not attainable, although it has an even number of elements in common with every metacheck of at most $n$ elements.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $m\ge1$ be the integer with $2^{m-1}\le n<2^m$. Then $m<2k$, and $\Sigma=\iota^m\Sigma'$ with $\Sigma'=\iota^{2k-m}s^{(0)}$. Different excitations of $\Sigma'$ have distance at least $1$, and by Lemma~\ref{lem:grow} their images under $\iota^m$ have distance at least $2^m>n$ from each other. The image of a single excitation has at most $2^{\lceil m/2\rceil}\le2\cdot2^{(m-1)/2}\le2\sqrt n$ elements, since $\iota$ doubles the number of excitations only in every second step.

\step{(i)} In the first case a connected component is contained in the image of a single excitation of $\Sigma'$. It has fewer elements than $\Sigma$, and by Lemma~\ref{lem:pattern} it is not attainable. For the second case we note that $\Sigma$ is the set of leaves of a binary tree in which one generation corresponds to two steps. The proof of \eqref{eq:sparse} applies to it, so that a ball of radius $r$ contains at most $C(1+r)^{1/2}$ elements of $\Sigma$. If a component has at least $n'$ elements, then $n'$ of them lie in a ball of radius $an'$, and $n'\le C(1+an')^{1/2}$. Hence the number of elements is bounded by a constant that depends on $a$, and the component is not attainable if $k$ is large.

\step{(ii)} Let $\Sigma_1$ be the image of one excitation of $\Sigma'$, which is not attainable by Lemma~\ref{lem:pattern}. A metacheck with at most $n$ elements is a disjoint union of minimal ones. A minimal metacheck is connected through common qubits, as in the proof of Corollary~\ref{cor:halves}, so any two of its elements have distance less than $n$, and it meets the image of at most one excitation of $\Sigma'$. It has an even number of elements in common with $\Sigma$, because $\Sigma$ is attainable. Hence the number of elements in common with $\Sigma_1$ is even as well.
\end{proof}

Part (i) rules out syndrome removability as in \cite{LMF,YLKR}. Part (ii) rules out Assumption~2 of \cite{DLV} for every choice of the metachecks. The proofs there use the weaker Assumption~$2'$. Its first part says the following. An attainable set that is not the union of two nonempty, nonadjacent attainable sets is either connected, or the size of each of its components is above a bound that grows at least logarithmically with the system. Here two checks are adjacent if they share a qubit or belong to the same metacheck. By Lemma~\ref{lem:pattern} the set $\Sigma$ is not such a union. If the metachecks are minimal, adjacent checks have bounded distance, and by (i) the components of $\Sigma$ have bounded size. So this condition is violated as well. For other choices of the metachecks we do not discuss it.

\section{Loss of entanglement at high temperature}\label{app:breaking}

In this appendix we prove Proposition~\ref{prop:encodings}(ii). Let $V=0$ and $T_t=e^{t\cL_\beta}$. At $\beta=0$ the bath depolarizes every qubit independently of the others, and after a time of order $1/\gamma$ the entanglement of each qubit with a reference system is destroyed. We treat the difference of the generators at $\beta$ and at $0$ as a perturbation. Its norm is proportional to $N$, and therefore we expand the evolved operators in contributions of connected sets of qubits and show that the sum is positive. The commutator with $H_0$ is not small in units of $\gamma$, and it is not expanded.

\step{Reduction to a statement on positivity.} For an operator $X$ on one qubit
\[
 X=\frac13\sum_P\sum_{s=\pm1}\tr\bigl[\tfrac12(1+sP)X\bigr]\,\tfrac12(1+3sP) ,
\]
where $P$ runs over the three Pauli matrices. We apply this identity to every qubit. It is linear, so that it holds also for states that are entangled with a reference system. We obtain
\begin{equation}\label{eq:pos}
 T_t(X)=\sum_{P,s}\tr[M_{P,s}X]\;\varrho_{P,s},\qquad M_{P,s}=3^{-N}\prod_{x\in\Lambda}\tfrac12(1+s_xP_x),\qquad
 \varrho_{P,s}=2^{-N}\,T_t\Bigl(\prod_{x\in\Lambda}(1+3s_xP_x)\Bigr) ,
\end{equation}
where the sum is over the choices of a Pauli matrix $P_x$ and a sign $s_x$ for every qubit $x$. The operators $M_{P,s}$ are positive and their sum is $1$. The operators $\varrho_{P,s}$ have trace one. If all of them are positive, then $T_t$ is a measurement followed by the preparation of a state, and no entanglement with a reference system remains. The fidelity with a maximally entangled pair is then at most $\frac12$ after any encoding and decoding, and $\norm{\cD T_t\cE-\id}_\diamond\ge1$. It is sufficient to prove positivity for one time $t_1/\gamma$, because $T_t$ preserves it for later times.

\step{The generator.} We measure time in units of $1/\gamma$. For a Pauli operator $\sigma$ let $|\sigma|$ be the number of qubits on which it acts. Then $\gamma^{-1}\cL_\beta=\mathcal M+\sum_xR_x$ with
\[
 \mathcal M(\sigma)=-i\gamma^{-1}[H_0,\sigma]-4a_0\,|\sigma|\,\sigma ,
\]
where $R_x$ is the difference between the dissipators at $\beta$ and at $0$ of the three Pauli matrices at $x$. Let $\mathcal B(x)$ be the set that consists of $x$ and of all qubits that have a check in common with $x$, let $\mathcal B(U)=\bigcup_{x\in U}\mathcal B(x)$, and let $n_1$ be an upper bound for the number of elements of the sets $\mathcal B(x)$. By \eqref{eq:commuting} the map $R_x$ acts only on the qubits in $\mathcal B(x)$. It maps Hermitian operators to Hermitian operators, and its norm with respect to the Hilbert--Schmidt norm is at most $C\beta$.

\step{Expansion.} We expand the last product in \eqref{eq:pos} into the operators $3^{|S|}\sigma_S$ with $\sigma_S=\prod_{x\in S}s_xP_x$, $S\subseteq\Lambda$, and the evolution up to time $t_1$ in the maps $R_x$. The result is the sum over $S$ and over all finite sequences $x_1,\dots,x_m$ of qubits of the terms
\begin{equation}\label{eq:duhamel}
 3^{|S|}\int_{0<t'_1<\dots<t'_m<t_1}e^{(t_1-t'_m)\mathcal M}R_{x_m}\cdots e^{(t'_2-t'_1)\mathcal M}R_{x_1}e^{t'_1\mathcal M}\sigma_S .
\end{equation}
Let $\mathcal A=\bigcup_i\mathcal B(x_i)$ and $U=S\cup\mathcal A$. We write all operators as linear combinations of Pauli operators. The commutator with $H_0$ multiplies a Pauli operator $\sigma$ by checks that anticommute with $\sigma$. A check that contains no qubit of $U$ commutes with $\sigma_S$, and with all Pauli operators that occur later, because multiplication by a check does not change the commutation relations with other checks, and $R_{x_i}$ changes $\sigma$ only on $\mathcal B(x_i)\subseteq U$. So only checks that contain a qubit of $U$ occur, and all Pauli operators that occur act on $\mathcal B(U)$.

Conversely, let $\sigma$ be a Pauli operator that occurs at some time. A check that contains no qubit of $\supp\sigma\cup\mathcal A$ commutes with $\sigma$. No step changes this relation, so that the check commutes also with all earlier operators, and it was not used as a factor. Hence $\sigma_S$ is obtained from $\sigma$ by multiplication with checks that contain a qubit of $\supp\sigma\cup\mathcal A$ and by changes on $\mathcal A$, and $S\subseteq\mathcal B(\supp\sigma\cup\mathcal A)$. Hence $|S|\le n_1(|\sigma|+|\mathcal A|)$, that is,
\begin{equation}\label{eq:weightbound}
 |\sigma|\ge|S|/n_1-|\mathcal A| .
\end{equation}

\step{A bound on each term.} We normalize the Hilbert--Schmidt norm so that Pauli operators have norm one. The commutator with $H_0$ does not contribute to the derivative of this norm, and by \eqref{eq:weightbound} the second term of $\mathcal M$ reduces it at a rate of at least $4a_0(|S|/n_1-|\mathcal A|)$. An operator on $\mathcal B(U)$ has operator norm at most $2^{n_1|U|/2}$ times its Hilbert--Schmidt norm. Therefore \eqref{eq:duhamel} has operator norm at most
\begin{equation}\label{eq:termbound}
 2^{n_1|U|/2}\,3^{|S|}\,e^{-4a_0t_1|S|/n_1+4a_0t_1|\mathcal A|}\,\frac{t_1^m}{m!}\,(C\beta)^m .
\end{equation}

\step{Connected sets.} We call two qubits $x,y$ adjacent if $\mathcal B(x)\cap\mathcal B(y)\ne\emptyset$. Each set $\mathcal B(x)$ is connected in this sense, and a qubit is adjacent to fewer than $n_1^2$ qubits. For a nonempty connected set $U$ let $\mathsf w(U)$ be the sum of the terms \eqref{eq:duhamel} with $S\cup\mathcal A=U$. It is a Hermitian operator on $\mathcal B(U)$. Let $\mu\ge4a_0t_1$, and let $\beta$ be so small that $C\beta\le t_1^{-1}e^{-\mu n_1}$. Since $|\mathcal A|\le n_1m$ and $U\setminus S\subseteq\mathcal A$, we have
\[
 (C\beta)^me^{4a_0t_1|\mathcal A|}\le t_1^{-m}e^{-(\mu-4a_0t_1)|\mathcal A|}\le t_1^{-m}e^{-(\mu-4a_0t_1)|U\setminus S|} .
\]
There are at most $|U|^m$ sequences of $m$ qubits in $U$. Summing \eqref{eq:termbound} over $m$ and over $S\subseteq U$ we obtain
\begin{equation}\label{eq:wU}
 \norm{\mathsf w(U)}\le\theta^{|U|},\qquad\theta=2^{n_1/2}\,e\,\bigl(3e^{-4a_0t_1/n_1}+e^{-\mu+4a_0t_1}\bigr) .
\end{equation}
We choose $t_1$ large, then $\mu$ large, and then $\beta_{\mathrm h}$ small, so that $\theta$ is as small as we need below. All these choices depend only on $n_1$ and the constant in the bound on $R_x$.

If $U$ is not connected, let $U_1,\dots,U_n$ be its connected components. The sets $\mathcal B(U_i)$ are disjoint. A check that occurs contains qubits of exactly one of the $U_i$. It acts on $\mathcal B(U_i)$ and commutes with the Pauli operators on the other sets $\mathcal B(U_j)$. A check that contains no qubit of $U$ commutes with each factor separately, as we see from the argument above for each $U_i$ alone. So $\mathcal M$ acts on the factors separately, as a derivation. Each $\mathcal B(x_i)$ is contained in one component, and the sum over the orderings of the times for different components gives the product of the integrals. Hence the sum of all terms with $S\cup\mathcal A=U$ is $\mathsf w(U_1)\cdots\mathsf w(U_n)$. For $Y\subseteq\Lambda$ and $0\le\xi\le1$ let
\[
 \mathsf Z_\xi(Y)=\sum_{\{U_1,\dots,U_n\}}\ \prod_{i=1}^n\xi\,\mathsf w(U_i) ,
\]
where the sum is over all sets of nonempty connected subsets of $Y$ of which no two have equal or adjacent elements, and the empty set of subsets contributes $1$. The factors commute, and $\varrho_{P,s}=2^{-N}\,\mathsf Z_1(\Lambda)$ for $t=t_1/\gamma$.

\step{Positivity.} We show by induction on $|Y|$ that $\mathsf Z_\xi(Y)$ is invertible and that
\begin{equation}\label{eq:ratio}
 \norm{\mathsf Z_\xi(Y)\,\mathsf Z_\xi(Y\setminus\{x\})^{-1}-1}\le\tfrac12\qquad\text{for all }x\in Y .
\end{equation}
The operator $\mathsf Z_\xi(\emptyset)=1$ is invertible. Let $\mathcal B_2(U)$ be the set of all qubits that belong to $U$ or are adjacent to an element of $U$. In every term of $\mathsf Z_\xi(Y)$ at most one of the sets $U_i$ contains $x$. Therefore
\[
 \mathsf Z_\xi(Y)=\mathsf Z_\xi(Y\setminus\{x\})+\sum_{U\ni x}\xi\,\mathsf w(U)\,\mathsf Z_\xi\bigl(Y\setminus\mathcal B_2(U)\bigr) ,
\]
where the sum is over the connected sets $U\subseteq Y$ that contain $x$. By the induction hypothesis the inverse of $\mathsf Z_\xi(Y')\mathsf Z_\xi(Y'\setminus\{y\})^{-1}$ has norm at most $2$ if $Y'$ has fewer elements than $Y$. We remove the elements of $\mathcal B_2(U)$ from $Y\setminus\{x\}$ one after the other. Since $\mathcal B_2(U)$ has at most $n_1^2|U|$ elements, we get
\[
 \norm{\mathsf Z_\xi(Y\setminus\mathcal B_2(U))\,\mathsf Z_\xi(Y\setminus\{x\})^{-1}}\le2^{n_1^2|U|} .
\]
At most $n_1^{4n}$ connected sets with $n$ elements contain $x$. So the left side of \eqref{eq:ratio} is at most $\sum_{n\ge1}(n_1^4\,2^{n_1^2}\,\theta)^n$, which is at most $\frac12$ if $\theta$ is sufficiently small. This proves \eqref{eq:ratio}, and it follows that $\mathsf Z_\xi(Y)$ is invertible.

The operators $\mathsf Z_\xi(\Lambda)$ are Hermitian and depend continuously on $\xi$. For $\xi=0$ we have $\mathsf Z_0(\Lambda)=1$. Since no eigenvalue vanishes for $0\le\xi\le1$, all eigenvalues of $\mathsf Z_1(\Lambda)$ are positive. This completes the proof.\hfill$\square$

\section{Preparation of thermal states from ground states}\label{app:reverse}

In this appendix we prove Theorem~\ref{thm:reverse}. For $V=0$ the channel in Theorem~\ref{thm:channels}(ii) applies a random Pauli correction. For $V\ne0$ this is not possible, because the syndrome is in a state that is not diagonal, as explained after Theorem~\ref{thm:reverse}. We therefore prepare a purification of $\rho_\beta^{\cS}$ on ancillas and transfer it to the memory coherently. The purification is, up to small errors, the normalized vector with the entries of $e^{-\beta H/2}$. The proof has the following steps.
\begin{itemize}
\item We expand $e^{-\beta H/2}$ in histories on an interval of imaginary time and omit all histories with a large component (Lemma~\ref{lem:trunc}). What remains acts trivially on the logical qubit, and its weights factorize also near the two ends of the interval (Lemma~\ref{lem:open}).
\item By taking the logarithm we write the vector in the form $e^S\ket0$, where $S$ is a sum of local operators that create excitations (Lemma~\ref{lem:exp}).
\item The operator $e^S$ is not unitary. We construct a unitary evolution with a local generator that leads from $\ket0$ to the normalized vector (Lemma~\ref{lem:path}), and we approximate it by a circuit (Lemma~\ref{lem:circuit}).
\item Finally the syndrome is written into the memory by controlled corrections, and the ancillas are reset. For temperatures below $1/\bstar$ we use the state that was prepared for $\bstar$.
\end{itemize}

\textbf{Constants.} We use the notation of Section~\ref{sec:clusters}. Let $\bar\beta\ge\beta_0$ be a constant that depends only on the code, its placement and $R_0$ and is chosen in the proof of Lemma~\ref{lem:exp}. We put $\beta_{\mathrm r}=2\bar\beta$ and $\kappa_{\mathrm r}=\max\{\kappa,(4\nc+4)\bar\beta\}$, and we assume that $\normvol{V}{\kappa_{\mathrm r}}\le1$ and that $V_F=0$ unless $F$ is connected. All statements in Section~\ref{sec:clusters} up to Theorem~\ref{thm:expansion} and its proof remain valid if $\beta_0$ is replaced by $\bar\beta$ in the conditions on the length of the slices and on $\kappa$ and in the bounds of Lemma~\ref{lem:slice}, \eqref{eq:weight} and \eqref{eq:activity}, where the equality in \eqref{eq:activity} becomes an upper bound. The definition $\bstar=\beta_02^k$ is not changed. Until the last part of this appendix let $2\bar\beta\le\beta\le\bstar$. Let $m$ be the integer part of $\beta/(2\bar\beta)$ and $\beta_1=\beta/(2m)$. Then $\bar\beta\le\beta_1\le2\bar\beta$ and $2m\le2^k$. Let $n$ be the smallest integer with $n\ge(\log N)^2$. We write $\delta_N$ for quantities that are at most $Ce^{-c(\log N)^2}$, where the constants $c,C>0$ do not depend on $k$, $\beta$ and $V$ and may change from line to line. A product of $\delta_N$ and a fixed power of $N$ is again of this form. We denote by $\norm\cdot_2$ the Hilbert--Schmidt norm.

\subsection{Histories on an interval}

As in \eqref{eq:T} and \eqref{eq:Z} we have
\begin{equation}\label{eq:openK}
 \mathsf K=e^{-\beta H/2}=\sum_\Gamma\mathsf K_\Gamma,\qquad \mathsf K_\Gamma=P_{s_0}\sT(R_0)P_{s_1}\sT(R_1)\cdots\sT(R_{m-1})P_{s_m} .
\end{equation}
The sum is over all choices of attainable syndromes $s_0,\dots,s_m$ and sets $R_0,\dots,R_{m-1}$. Here $R_0$ is the set at the time $0$ and not the range. An \emph{open history} $\Gamma$ is the union of the records of the $s_\tau$ and of the sets $R_\tau$, with the times as labels. It is valid if \eqref{eq:valid} holds for $0\le\tau<m$. Otherwise $\mathsf K_\Gamma=0$, and from now on all open histories are valid. Ties and components are defined as before, for the times $0,\dots,m$, and Lemmas~\ref{lem:local} and~\ref{lem:erase} hold with the same proofs. Since $\sT(R)$ is Hermitian, Lemma~\ref{lem:slice} bounds both $\norm{P_s\sT(R)}$ and $\norm{\sT(R)P_{s'}}$, and the geometric mean of the two bounds is
\[
 \norm{P_s\sT(R)P_{s'}}\le e^{-\bar\beta(|s|+|s'|+2|R|)} .
\]
With \eqref{eq:size} we obtain
\begin{equation}\label{eq:openweight}
 \norm{\mathsf K_\Gamma}\le e^{-\bar\beta|\Gamma|/4} .
\end{equation}
Let $\hat{\mathsf K}$ be the sum of $\mathsf K_\Gamma$ over all open histories whose components have at most $n$ bits each.

\begin{lemma}[Truncation]\label{lem:trunc}
$\norm{\mathsf K-\hat{\mathsf K}}_2\le\delta_N\norm{\mathsf K}_2$.
\end{lemma}
\begin{proof}
\step{Closing the interval.} We have $\norm{\mathsf K}_2^2=\tr e^{-\beta H}=2\,\Xi_{2m}(1)$, and $\norm{\mathsf K-\hat{\mathsf K}}_2^2$ is the sum of $\tr(\mathsf K_\Gamma\mathsf K_{\Gamma'}^\dagger)$ over all pairs of omitted open histories. The trace vanishes unless $\Gamma$ and $\Gamma'$ have the same syndromes at both ends. In this case it is equal to $2w(\bar\Gamma)$, where $\bar\Gamma$ is the history on the circle $\ZZ_{2m}$ that is obtained by following $\Gamma$ forward and $\Gamma'$ backward. It has the syndromes $s_\tau$ at the times $\tau$ and $s'_\tau$ at the times $2m-\tau$ for $0\le\tau\le m$, and the sets $R_\tau$ at the times $\tau$ and $R'_\tau$ at the times $2m-1-\tau$ for $0\le\tau<m$. Condition \eqref{eq:valid} is symmetric in $s_\tau$ and $s_{\tau+1}$, so that every valid history on the circle arises from exactly one pair. Two bits of $\Gamma$ are tied if and only if the corresponding bits of $\bar\Gamma$ are tied. The bits of different polymers of $\bar\Gamma$ are not tied. So $\Gamma$ is omitted if and only if $\bar\Gamma$ contains a polymer whose part in the first half of the circle has a component with more than $n$ bits. Here the first half consists of the records at the times $0,\dots,m$ and the sets at the times $0,\dots,m-1$. Let $\mathcal M_1$ be the set of all polymers with this property. Let $\mathcal M_2$ be the corresponding set for the second half, which consists of the records at the times $m,\dots,2m$ and the sets at the times $m,\dots,2m-1$, where the time $2m$ is $0$.

\step{Histories with a marked polymer.} For a set $\mathcal M$ of polymers let $p(\mathcal M)$ be the sum of $w(\bar\Gamma)$ over all valid $\bar\Gamma$ that contain a polymer in $\mathcal M$, divided by $\Xi_{2m}(1)$. By inclusion and exclusion
\[
 p(\mathcal M)=\sum_{\emptyset\ne\mathcal A\subseteq\mathcal M}(-1)^{|\mathcal A|+1}\,\frac{\Xi^{\mathcal A}}{\Xi_{2m}(1)}\prod_{Q\in\mathcal A}w(Q) ,
\]
where the sum is over sets $\mathcal A$ of pairwise compatible polymers, and $\Xi^{\mathcal A}$ is the partition function of the polymers that are compatible with all elements of $\mathcal A$. If one removes from the model, or from the model with a part of the polymers, all polymers incompatible with a given $Q$, then the logarithm of the partition function changes by at most $|Q|$, as we saw in the proof of Theorem~\ref{thm:expansion}. Hence the quotient is at most $\exp(\sum_{Q\in\mathcal A}|Q|)$ in absolute value, and
\[
 |p(\mathcal M)|\le\exp\Bigl(\sum_{Q\in\mathcal M}|w(Q)|\,e^{|Q|}\Bigr)-1 .
\]
All polymers in $\mathcal M_1\cup\mathcal M_2$ have more than $n$ bits. By \eqref{eq:activity} and the counting in the proof of Theorem~\ref{thm:expansion} the sum in the exponent is for $\mathcal M=\mathcal M_1\cup\mathcal M_2$ at most $|\mathcal V_{2m}|\sum_{j>n}(5e)^{-j}\le\delta_N$. Here we used that $|\mathcal V_{2m}|\le M_k$ is at most a power of $N$, because the number of qubits grows at least as $81^k$.

\step{Conclusion.} Both halves are omitted, and therefore
\[
 \norm{\mathsf K-\hat{\mathsf K}}_2^2/\norm{\mathsf K}_2^2=p(\mathcal M_1)+p(\mathcal M_2)-p(\mathcal M_1\cup\mathcal M_2)\le\delta_N .
\]
The square root of $\delta_N$ is again of the form $\delta_N$.
\end{proof}

\subsection{Factorization near the ends}

\textbf{The phases of the corrections.} The corrections $C_s$ have been defined up to phases. If one changes the phases, the basis vectors $\ket s$ of $\CC^{\cS}$ are multiplied by phases, and the maps $\cE_\beta$, $\cE^0$ and $\cR$ do not change. In this appendix we choose the phases in the following way. For a record $\mathfrak r$ that consists of one component let $C_{\mathfrak r}$ be the product of matrices $\sigma_x,\sigma_y,\sigma_z$ at different qubits that is equal to the correction of $s_{\mathfrak r}$, up to a phase. We order these records by their number of bits, and in an arbitrary way if the numbers are equal. We define $C_s$ as the ordered product of the $C_{\mathfrak r}$ over the components $\mathfrak r$ of $\operatorname{rec}(s)$, with the smallest one on the left. By \eqref{eq:additive} this is the correction of $s$.

\textbf{Neighbors.} Let $D$ be a constant. For two different components $\Gamma_a,\Gamma_{a'}$ of an open history let $j=\min\{|\Gamma_a|,|\Gamma_{a'}|\}$. We call them \emph{neighbors} if they contain bits at times $\tau,\tau'$ and elements $v,v'$ with
\begin{equation}\label{eq:openlink}
 |\tau-\tau'|\le D\,j\qquad\text{and}\qquad\operatorname{dist}(v,v')\le D\log(1+j) ,
\end{equation}
where the distance is that in $\cG$. In space this condition is stronger than the one in Section~\ref{sec:signs}, and we need this because a distance of order $j$ in $\cG$ can correspond to a distance in $\RR^3$ that is exponential in $j$. Clusters are defined with this relation. We use below that by Lemma~\ref{lem:record} a component with $j$ bits has bits only at levels $\ell$ with $2k-\ell\le2\log_2j+1$. So its correction at any time acts on at most $Cj^C$ qubits, and the distance of these qubits in $\cG$ from the bits of the component is at most $C\log(1+j)$.

\begin{lemma}[Factorization of open histories]\label{lem:open}
Let $D$ be sufficiently large, depending only on the code, its placement and $R_0$, and let $N$ be large. For every open history $\Gamma$ whose components have at most $n$ bits there is a number $w(\Gamma)$ with
\[
 C_{s_0}^{-1}\,\mathsf K_\Gamma\,C_{s_m}=w(\Gamma)\qquad\text{on the code space}.
\]
If $Q_1,\dots,Q_j$ are the clusters of $\Gamma$, then $w(\Gamma)=\prod_iw(Q_i)$. Moreover $|w(\Gamma)|\le e^{-\bar\beta|\Gamma|/4}$.
\end{lemma}

In the decomposition $\CC^2\otimes\CC^{\cS}$ the vector $\psi\otimes\ket s$ is $C_s\psi$. Hence $\mathsf K_\Gamma=w(\Gamma)\,(1\otimes\ket{s_0}\bra{s_m})$, and
\begin{equation}\label{eq:matrixA}
 \hat{\mathsf K}=1\otimes\mathsf A,\qquad\mathsf A_{ss'}=\sum_\Gamma w(\Gamma) ,
\end{equation}
where the sum is over the open histories with $s_0=s$ and $s_m=s'$ whose components have at most $n$ bits.

\begin{proof}
As in Lemma~\ref{lem:words} the operator $C_{s_0}^{-1}\mathsf K_\Gamma C_{s_m}$ is on the code space equal to $\sum_\xi(\prod_a\mathsf c_a(\xi_a))\,\varphi(\Gamma,\xi)$ with
\begin{equation}\label{eq:openword}
 \varphi(\Gamma,\xi)=C_{s_0}^{-1}\,\sigma_0\sigma_1\cdots\sigma_{m-1}\,C_{s_m},\qquad\sigma_\tau=\prod_a\sigma_{\tau,a},\qquad\partial_1\sigma_{\tau,a}=s_{\tau,a}+s_{\tau+1,a} .
\end{equation}
The proof is the same, since it treats every slice separately. We claim the following. If $\Gamma_a$ is a component of $\Gamma$ with the smallest number of bits, then $\varphi(\Gamma,\xi)=\theta\,\varphi(\Gamma\setminus\Gamma_a,\xi)$, where the phase $\theta$ depends only on $\Gamma_a$ and $\xi_a$, and on the neighbors $\Gamma_{a'}$ of $\Gamma_a$ and their $\xi_{a'}$. The claim implies the lemma. Indeed, as in the proof of Proposition~\ref{prop:factor} it follows by induction that $\varphi(\Gamma,\xi)=\prod_i\varphi(Q_i,\xi)$, and since $\varphi(\emptyset)=1$, all these operators are phases. The bound on $w(\Gamma)$ is \eqref{eq:openweight}.

For the proof of the claim let $j=|\Gamma_a|\le n$.

\step{Corrections at the ends.} In $C_{s_0}^{-1}$ and in $C_{s_m}$ the factors with few bits are next to the operators $\sigma_\tau$. We move the factors that belong to $\Gamma_a$ through the other factors until they are next to the $\sigma_\tau$. They pass only factors $C_{\mathfrak r}$ for which $\mathfrak r$ has at most $j$ bits, although the component of $\Gamma$ that contains $\mathfrak r$ can be much larger. An exchange gives a sign only if the two operators act on a common qubit. Then the two records have bits at the same time and at a distance of at most $C\log(1+j)$ in $\cG$. So the component that contains $\mathfrak r$ is a neighbor of $\Gamma_a$ if $D$ is sufficiently large.

\step{Collecting $\Gamma_a$.} The times at which $\Gamma_a$ has bits form an interval with at most $j$ elements. We move all operators that belong to $\Gamma_a$ to one place. If $\Gamma_a$ has bits at time $0$, this is the place to the right of the remaining factors of $C_{s_0}^{-1}$. If it has bits at time $m$ but not at time $0$, it is the place to the left of the remaining factors of $C_{s_m}$. Otherwise it is the place before $\sigma_{\tau_0}$, where $\tau_0$ is the first time of $\Gamma_a$. If $\Gamma_a$ has bits at both ends, then $m\le j$, and its factors of both corrections are moved to the first place. In all cases the operators of $\Gamma_a$ pass only operators $\sigma_{\tau',a'}$ at times that differ by at most $j$ from a time of $\Gamma_a$, and an exchange gives a sign only if there is a common qubit. By the same argument as before, $\Gamma_{a'}$ is then a neighbor of $\Gamma_a$.

\step{The product $O_a$ of the operators of $\Gamma_a$.} By \eqref{eq:openword} the syndromes of the $\sigma_{\tau,a}$ add up to $s_{0,a}+s_{m,a}$, and this is cancelled by the corrections at the ends. So $\partial_1 O_a=0$. The operator $O_a$ acts on at most $Cj^C<2^k$ qubits. By Lemma~\ref{lem:fill} it is equal to a phase times $\prod_{c\in y}S_c$, where the checks $c\in y$ have distance at most $C\log(1+j)$ in $\cG$ from the qubits on which $O_a$ acts. We fix one such choice for every operator $O_a$. The operators to the right of $O_a$ map the code space to the range of $P_{s'}$, where $s'$ is the syndrome of $\Gamma\setminus\Gamma_a$ at the time where $O_a$ has been collected. So the product of checks is $(-1)^{|y\cap s'|}$, and an excitation in $y\cap s'$ belongs to a neighbor of $\Gamma_a$. What remains is $\varphi(\Gamma\setminus\Gamma_a,\xi)$.
\end{proof}

\subsection{Exponential form}

We place an ancilla qubit at the position of every physical check, in two copies. A pair $s,s'$ of syndromes corresponds to the basis vector $\ket{s,s'}$ in which the qubits of $s$ in the first copy and of $s'$ in the second copy are in the state $\ket1$ and all others in the state $\ket0$. Let
\[
 \ket{\mathsf A}=\sum_{s,s'}\mathsf A_{ss'}\ket{s,s'} .
\]
For a set $X$ of ancillas let $\mathsf r_X$ be the product of the operators $\ket1\bra0$ over the qubits in $X$. We have $\mathsf r_X\mathsf r_Y=\mathsf r_{X\cup Y}$ if $X\cap Y=\emptyset$, and $\mathsf r_X\mathsf r_Y=0$ otherwise. For constants $\alpha\in(0,1]$ and $\mu>0$ let
\begin{equation}\label{eq:eX}
 \mathsf e_X=\exp\bigl(2|X|+\mu(\operatorname{diam}X)^\alpha\bigr) .
\end{equation}

\begin{lemma}[Exponential form]\label{lem:exp}
If $\bar\beta$ and $N$ are sufficiently large, there are constants $\alpha$ and $\mu$ that depend only on the code, its placement and $R_0$, a number $c_\emptyset$ and an operator $S=\sum_{X\ne\emptyset}u_X\mathsf r_X$ with
\begin{equation}\label{eq:exp}
 \ket{\mathsf A}=e^{c_\emptyset}\,e^S\ket0,\qquad\sup_i\sum_{X\ni i}|X|\,\mathsf e_X\,|u_X|\le\tfrac14 .
\end{equation}
\end{lemma}
\begin{proof}
\step{Polymers.} A polymer is here an open history that consists of a single cluster and whose components have at most $n$ bits. Compatibility is defined as in the proof of Theorem~\ref{thm:expansion}. Let $\mathcal V_m$ and $\cG_m$ now be defined with the times $0,\dots,m$, where only consecutive times in this interval are joined. Two neighbors are joined by a path of length at most $Cj$ in $\cG_m$, where $j$ is the size of the smaller component. As in that proof there is a constant $K_1$ such that at most $|Q_0|K_1^j$ polymers with $j$ bits are incompatible with a polymer $Q_0$, and at most $K_1^j$ of them contain a given bit. Consider a set of polymers that is connected by incompatibility, with $j$ bits in total. All these bits lie on levels $\ell\ge2k-2\log_2j-1$, and one can pass from each of them to every other one by at most $Cj$ steps between bits that are tied or belong to neighbors or to incompatible polymers. Each of these leads over at most $C\log(1+j)$ steps in $\cG$. The paths visit only levels $\ell\ge2k-C\log(1+j)$. As in Section~\ref{sec:erasure} we use the physical positions $\lambda^{2k-\ell}x(v)$. Every step changes them by at most $C\lambda^{C\log(1+j)}$, which is at most $C'j^{C'}$. So all bits lie in a ball of radius $C_1j^{q_1}$ with constants $C_1\ge1$ and $q_1\ge1$. We put $\alpha=1/q_1$ and $\mu=(2C_1)^{-\alpha}$.

\step{A formal logarithm.} Let $z_Q$ be commuting variables, one for each polymer. For a set $\mathcal U$ of polymers let $\Xi(\mathcal U)$ be the sum of $\prod_{Q\in\mathcal A}z_Q$ over all sets $\mathcal A\subseteq\mathcal U$ of pairwise compatible polymers. For a power series in the $z_Q$ let $\norm\cdot_z$ be the sum of the absolute values of its coefficients, each multiplied by the product of the numbers $y_Q=|w(Q)|\,e^{6|Q|}$ that correspond to its variables. We have $\norm{f_1f_2}_z\le\norm{f_1}_z\norm{f_2}_z$. By Lemma~\ref{lem:open} we can choose $\bar\beta$ so large that $\sum_{j\ge1}(K_1e^{7-\bar\beta/4})^j\le\frac14$. Then
\begin{equation}\label{eq:yQ}
 \sum_{Q\text{ incompatible with }Q_0}y_Q\,e^{|Q|}\le\tfrac14|Q_0|,\qquad\sum_{Q\ni v}y_Q\,e^{|Q|}\le\tfrac14
\end{equation}
for every polymer $Q_0$ and every bit $v$. We claim that
\begin{equation}\label{eq:logdiff}
 \norm{\log\Xi(\mathcal U)-\log\Xi(\mathcal U\setminus\{Q\})}_z\le y_Q\,e^{|Q|}\qquad\text{for }Q\in\mathcal U .
\end{equation}
We use induction on the number of elements of $\mathcal U$. Let $\mathcal U'$ be the set of those elements of $\mathcal U$ that are different from $Q$ and compatible with $Q$. Then
\[
 \frac{\Xi(\mathcal U)}{\Xi(\mathcal U\setminus\{Q\})}=1+z_Q\,\frac{\Xi(\mathcal U')}{\Xi(\mathcal U\setminus\{Q\})} .
\]
We obtain $\mathcal U'$ from $\mathcal U\setminus\{Q\}$ by removing the polymers incompatible with $Q$ one after the other. By the induction hypothesis and \eqref{eq:yQ} the logarithm of the last quotient has norm at most $\frac14|Q|$. So the second term on the right has norm at most $y_Qe^{|Q|/4}\le\frac14$, and the logarithm of the right side has norm at most $2y_Qe^{|Q|/4}\le y_Qe^{|Q|}$.

The difference in \eqref{eq:logdiff} is the sum of all terms of $\log\Xi(\mathcal U)$ that contain $z_Q$. Moreover, the polymers in every term of $\log\Xi(\mathcal U)$ are connected by incompatibility, since $\Xi$ is a product if a set of polymers consists of two parts such that all elements of one part are compatible with those of the other.

\step{Substitution.} Let $\partial Q$ be the set of ancillas that correspond to the physical excitations of $Q$ at time $0$, in the first copy, and at time $m$, in the second copy. If two polymers are compatible, these sets are disjoint. By Lemmas~\ref{lem:erase} and~\ref{lem:open}, $\ket{\mathsf A}$ is obtained from the vector $\ket0$ by the operator $\Xi$ of all polymers, in which $z_Q$ is replaced by $w(Q)\,\mathsf r_{\partial Q}$. These operators commute and have norm at most $|w(Q)|\le y_Q$, so that the series for the logarithm converges. Every term of it becomes a multiple of $1$, of one operator $\mathsf r_X$, or $0$. This gives the first statement in \eqref{eq:exp}. If a term with $j$ bits in total is a multiple of $\mathsf r_X$, then $|X|\le j$ and $\operatorname{diam}X\le2C_1j^{q_1}$, and hence $|X|\,\mathsf e_X\le e^{4j}$. If $i\in X$, then the term contains a polymer $Q$ with $i\in\partial Q$. The product of the numbers $|w(Q')|$ over the polymers in the term is $e^{-6j}$ times the product of the $y_{Q'}$. Hence the sum in \eqref{eq:exp} is at most $\sum_{Q:\,i\in\partial Q}y_Qe^{|Q|}\le\frac14$ by \eqref{eq:logdiff} and \eqref{eq:yQ}.
\end{proof}

\subsection{A unitary evolution with a local generator}

\begin{lemma}[Unitary evolution]\label{lem:path}
Let $S$ be as in Lemma~\ref{lem:exp}. For $0\le t\le1$ there are operators $J(t)=\sum_XJ_X(t)$, where every $J_X(t)$ is anti-Hermitian, acts on $X$ and depends continuously on $t$, with
\begin{equation}\label{eq:localJ}
 \sup_i\sum_{X\ni i}|X|\,e^{\mu(\operatorname{diam}X)^\alpha}\,\norm{J_X(t)}\le1 ,
\end{equation}
such that the solution of $U'(t)=J(t)U(t)$ with $U(0)=1$ satisfies $U(1)\ket0=e^S\ket0/\norm{e^S\ket0}$, up to a phase.
\end{lemma}
\begin{proof}
For a family $v=(v_X)_{X\ne\emptyset}$ of complex numbers let
\[
 G(v)=\sum_Xv_X\mathsf r_X,\qquad\norm v=\sup_i\sum_{X\ni i}\mathsf e_X|v_X| .
\]
We define a number $\zeta_t(v)$ and a family $\Phi_t(v)$ by
\begin{equation}\label{eq:Phi}
 e^{-tS}\,G(v)^\dagger\,e^{tS}\ket0=\bigl(\zeta_t(v)+G(\Phi_t(v))\bigr)\ket0 .
\end{equation}

\step{The generator.} We show below that
\begin{equation}\label{eq:contraction}
 \norm{\Phi_t(v)}\le\tfrac12\norm v\qquad\text{for }0\le t\le1 .
\end{equation}
The map $\Phi_t$ is linear over the real numbers and depends continuously on $t$. So the equation $v-\Phi_t(v)=u$ has a unique solution $v(t)$, which is continuous in $t$, and $\norm{v(t)}\le2\norm u\le\frac12$. Let $J(t)=G(v(t))-G(v(t))^\dagger$, that is, $J_X(t)=v_X(t)\,\mathsf r_X-\overline{v_X(t)}\,\mathsf r_X^\dagger$. Since $G(v)$ commutes with $S$, \eqref{eq:Phi} gives
\[
 J(t)\,e^{tS}\ket0=e^{tS}\bigl(G(v(t))-G(\Phi_t(v(t)))-\zeta_t(v(t))\bigr)\ket0=\bigl(S-\zeta_t(v(t))\bigr)e^{tS}\ket0 .
\]
Therefore $U(t)\ket0=\exp\bigl(-\int_0^t\zeta_{t'}(v(t'))\,dt'\bigr)\,e^{tS}\ket0$, because both sides solve the same differential equation. The operators $U(t)$ are unitary, and this gives the last statement. The bound \eqref{eq:localJ} follows from $\norm{J_X(t)}\le2|v_X(t)|$ and $|X|\le e^{2|X|}$.

\step{The structure of $\Phi_t$.} Fix a set $X$ and consider $e^{-tS}\mathsf r_X^\dagger e^{tS}\ket0$. The terms $u_Y\mathsf r_Y$ of $S$ with $X\cap Y=\emptyset$ commute with $\mathsf r_X^\dagger$ and cancel. The vector $e^{tS}\ket0$ is the sum of $\prod_{Y\in\mathcal A}(tu_Y\mathsf r_Y)\ket0$ over all sets $\mathcal A$ of pairwise disjoint sets $Y$. The operator $\mathsf r_X^\dagger$ gives zero unless $X\subseteq\bigcup\mathcal A$, and then the qubits in $(\bigcup\mathcal A)\setminus X$ remain in the state $\ket1$. The operator $e^{-tS}$ adds a second set $\mathcal B$ of pairwise disjoint sets that do not meet $(\bigcup\mathcal A)\setminus X$. All elements of $\mathcal A$ and $\mathcal B$ meet $X$. The qubits that are finally in the state $\ket1$ form the set
\[
 W=\bigl((\textstyle\bigcup\mathcal A)\setminus X\bigr)\cup\textstyle\bigcup\mathcal B,\qquad|W|=\sum_{Y\in\mathcal A}|Y|+\sum_{Y\in\mathcal B}|Y|-|X| .
\]
Two points of $W$ belong to at most two of the sets $Y$, and these sets meet $X$. With $(a+b)^\alpha\le a^\alpha+b^\alpha$ we obtain
\begin{equation}\label{eq:eW}
 \mathsf e_W\le\mathsf e_X\,e^{-4|X|}\prod_{Y\in\mathcal A}\mathsf e_Y\prod_{Y\in\mathcal B}\mathsf e_Y .
\end{equation}

\step{Proof of \eqref{eq:contraction}.} Let $b_Y=\mathsf e_Y|u_Y|$, so that $\sum_{Y\ni i}|Y|b_Y\le\frac14$ for all $i$. The sum of $\prod_{Y\in\mathcal A}b_Y$ over all sets $\mathcal A$ of pairwise disjoint sets that meet $X$ is at most
\[
 \prod_{x\in X}\Bigl(1+\sum_{Y\ni x}b_Y\Bigr)\le\bigl(\tfrac54\bigr)^{|X|} ,
\]
since we can assign to the elements of $\mathcal A$ different points of $X$. If $i\in W$, then $i$ belongs to an element $Y$ of $\mathcal A$ or of $\mathcal B$, and $Y$ contains a point $x\in X$. By \eqref{eq:eW}
\[
 \sum_{W\ni i}\mathsf e_W\,|\Phi_t(v)_W|\le2\sum_{Y\ni i}b_Y\sum_{x\in Y}\ \sum_{X\ni x}\mathsf e_X\,|v_X|\,e^{-4|X|}\bigl(\tfrac54\bigr)^{2|X|}\le2\cdot\tfrac14\,\norm v .\qedhere
\]
\end{proof}

\subsection{A circuit}

\begin{lemma}[Circuit]\label{lem:circuit}
Let $U(t)$ be as in Lemma~\ref{lem:path}, and add a spare copy of all ancillas. There are a constant $b_1$ and, for large $N$, a unitary circuit $\hat U$ of range at most $(\log N)^{b_1}$ on the ancillas and their spare copy with
\[
 \norm{\hat U-U(1)\otimes U(1)^\dagger}\le\delta_N .
\]
\end{lemma}
\begin{proof}
\step{Reduction to local operators.} Let $U=U(1)$, let $W_i$ exchange the ancilla $i$ with its spare copy, and put $W=\prod_i W_i$. Since $W$ exchanges the two registers, $W(U^\dagger\otimes1)W=1\otimes U^\dagger$. Multiplying on the left by $U\otimes1$ and distributing the conjugation over the factors of $W$ gives
\begin{equation}\label{eq:swaps}
 U\otimes U^\dagger=\Bigl(\prod_i(U\otimes1)\,W_i\,(U^\dagger\otimes1)\Bigr)\prod_iW_i ,
\end{equation}
and the factors in the first product commute with each other.

\step{Propagation.} Let $O$ be an operator with $\norm O\le1$ on the ancilla $i$ and its spare copy, and $O_t=(U(t)\otimes1)\,O\,(U(t)^\dagger\otimes1)$. Let $|i-j|$ be the distance of the positions of $i$ and $j$, and let $n_j(t)$ be the largest norm of $[\sigma,O_t]$ for the Pauli matrices $\sigma$ at $j$. Since $\frac d{dt}O_t=[J(t),O_t]$, we obtain as in the proof of Lemma~\ref{lem:LR}, with the improvement in the proof of Theorem~\ref{thm:diameter},
\[
 n_j(t)\le n_j(0)+4\int_0^t\sum_{X\ni j}\norm{J_X(t')}\sum_{z\in X}n_z(t')\,dt' .
\]
We multiply by $e^{\mu|i-j|^\alpha}$, sum over $j$, and use $|i-j|^\alpha\le|i-z|^\alpha+(\operatorname{diam}X)^\alpha$ and \eqref{eq:localJ}. By Gr\"onwall's inequality $\sum_je^{\mu|i-j|^\alpha}n_j(t)\le2e^4$ for $0\le t\le1$. The same bound holds if some of the $J_X$ are omitted. Let $U_i$ be the evolution up to time $1$ that is generated by the $J_X$ for which $X$ lies in the ball of radius $r$ around $i$. An omitted set $X$ contains a point at distance more than $r$ from $i$, so that $r^\alpha\le|i-z|^\alpha+(\operatorname{diam}X)^\alpha$ for all $z\in X$. Hence
\[
 \norm{(U\otimes1)\,O\,(U^\dagger\otimes1)-(U_i\otimes1)\,O\,(U_i^\dagger\otimes1)}\le\int_0^1\sum_zn_z(t)\sum_{X\ni z,\ X\text{ omitted}}2\norm{J_X(t)}\,dt\le4e^4\,e^{-\mu r^\alpha} ,
\]
where $n_z(t)$ belongs to the evolution without the omitted terms.

\step{The circuit.} We choose $r$ such that $\mu r^\alpha=(\log N)^2$, and we replace the factors in the first product in \eqref{eq:swaps} by $(U_i\otimes1)W_i(U_i^\dagger\otimes1)$. The number of factors is at most $CN$, and the error is at most $\delta_N$. The new factors act on balls of radius $r$. Since the density of the ancillas is bounded, they can be divided into at most $C(1+r)^3$ classes such that the balls in one class are disjoint. Before the replacement the factors commute, and we order them according to the classes. This gives a circuit with $C(1+r)^3+1$ layers, whose operators act on sets of diameter at most $2r$. Since $r$ is a constant times $(\log N)^{2/\alpha}$, its range is at most $(\log N)^{b_1}$ for $b_1>8/\alpha$ and large $N$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:reverse}}

\step{The state of the ancillas.} Let $2\bar\beta\le\beta\le\bstar$. The circuit $\hat U$ of Lemma~\ref{lem:circuit} is applied to the product vector in which all ancillas and spare ancillas are in the state $\ket0$, and then the spare copy and the second of the two copies of the checks are removed. By Lemmas~\ref{lem:exp} to~\ref{lem:circuit} the first copy is up to an error $\delta_N$ in trace norm in the state
\[
 \tau=\frac{\mathsf A\mathsf A^\dagger}{\tr\mathsf A\mathsf A^\dagger} .
\]
For operators $X,Y$ with $\norm X_2=\norm Y_2=1$ we have $\norm{XX^\dagger-YY^\dagger}_1\le2\norm{X-Y}_2$. We apply this to $\mathsf K/\norm{\mathsf K}_2$ and $\hat{\mathsf K}/\norm{\hat{\mathsf K}}_2$, whose distance is at most $\delta_N$ by Lemma~\ref{lem:trunc}. Since $\mathsf K\mathsf K^\dagger=e^{-\beta H}$, and by \eqref{eq:matrixA},
\begin{equation}\label{eq:product}
 \norm{\rho_\beta-\tfrac12\otimes\tau}_1\le\delta_N,\qquad\norm{\rho_\beta^{\cS}-\tau}_1\le\delta_N .
\end{equation}

\step{Controlled corrections.} The state $\tau$ is supported on the span of vectors $\ket s$ for which all components of $\operatorname{rec}(s)$ have at most $n$ bits. For such $s$ we have to apply $C_s$, including its phase. As in the proof of Theorem~\ref{thm:channels}(i) the components with at most $n$ bits whose correction acts on a given qubit $q$ are determined by the bits of $s$ at distance at most $Cn^{b'}$ from $q$. Each $C_{\mathfrak r}$ is a product of Pauli matrices at different qubits, and the order of the records is fixed. So $C_s$ is the product over $q$ of the ordered products of the Pauli matrices of these corrections at $q$, without an additional phase, and the factor for $q$ is a function of the bits near $q$. We apply it to $q$ under the control of the ancillas. For all other configurations of these bits we apply the identity, so that we obtain a unitary operator for every $q$. The operators for different qubits $q$ commute. They can be arranged in at most $C(1+n^{b'})^3$ layers. On a state $\psi$ in the code space and an ancilla state $\ket s$ the result is $C_s\psi\otimes\ket s$.

\step{Reset of the ancillas.} For every check $c$ we apply $\frac12(1+S_c)\otimes1+\frac12(1-S_c)\otimes\sigma_x$, where the second factor acts on the ancilla of $c$. Since $C_s\psi$ has the syndrome $s$, this maps $C_s\psi\otimes\ket s$ to $C_s\psi\otimes\ket0$. The result of the last two steps is therefore the map
\[
 \psi\otimes\ket s\mapsto C_s\psi\otimes\ket0
\]
for all $s$ in question, and by linearity for all superpositions, also if the logical qubit is entangled with a reference system. After removal of the ancillas the state $\cE^0(X)\otimes\tau$ has become $X\otimes\tau$ in the decomposition $\CC^2\otimes\CC^{\cS}$. Let $\mathcal P$ be the composition of all steps. The error in the state of the ancillas and \eqref{eq:product} give $\norm{\mathcal P\cE^0-\cE_\beta}_\diamond\le\delta_N$. The number of layers and the diameters of the supports of all operators in the circuit are at most powers of $\log N$.

\step{Temperatures below $1/\bstar$.} For $\beta\ge\bstar$ we use the channel for $\bstar$. Let $\tau$ be the state above for $\bstar$, and let $\Pi$ be the projection onto the two lowest eigenvectors $\psi_1,\psi_2$ of $H$. By Theorem~\ref{thm:two} we have $\tr[(1-\Pi)\rho_\beta]\le e^{-c2^k}$ for all $\beta\ge\bstar$, and $\psi_1,\psi_2$ have weight at least $\frac14$ in $\rho_{\bstar}$. By \eqref{eq:product} $\tr[\Pi(\frac12\otimes\tau)]\ge1-\delta_N$. The left side is at most the sum of the two largest eigenvalues of $\frac12\otimes\tau$, which is the largest eigenvalue of $\tau$. Let $\eta$ be the corresponding eigenvector. Then $\norm{\tau-\ket\eta\bra\eta}_1\le\delta_N$. For $P=1\otimes\ket\eta\bra\eta$ it follows with \eqref{eq:product} that $\tr[(1-P)\rho_{\bstar}]\le\delta_N$, hence $\norm{(1-P)\psi_i}^2\le\delta_N$ for $i=1,2$, and
\begin{equation}\label{eq:cold}
 \tr[(1-P)\rho_\beta]\le\delta_N\qquad\text{for all }\beta\ge\bstar .
\end{equation}
The left side is $1-\langle\eta,\rho_\beta^{\cS}\eta\rangle$. So $\rho_\beta^{\cS}$ has distance at most $\delta_N$ from $\ket\eta\bra\eta$ and from $\tau$, and $\norm{\mathcal P\cE^0-\cE_\beta}_\diamond\le\delta_N$ for the channel $\mathcal P$ that was constructed for $\bstar$.

\step{The Gibbs state.} For $\beta\le\bstar$ it follows from \eqref{eq:product} that $\rho_\beta$ has distance at most $\delta_N$ from the product of its partial traces. For $\beta\ge\bstar$ let $\rho_\beta'=P\rho_\beta P$. By \eqref{eq:cold} $\norm{\rho_\beta-\rho'_\beta}_1\le\delta_N$, and $\rho_\beta'$ is of the form $X\otimes\ket\eta\bra\eta$. Therefore $\rho_\beta$ has distance at most $\delta_N$ from the product of its partial traces also in this case. This product is $\cE_\beta(\cR(\rho_\beta))$. Since $\delta_N\le1/N$ for large $k$, the theorem is proved.\hfill$\square$

\section{Constants}\label{app:constants}

\begin{center}\small
\begin{tabular}{@{}L{.13\linewidth}L{.55\linewidth}L{.24\linewidth}@{}}
\toprule
Constant & Meaning & Fixed by\\
\midrule
$\lambda,r_1,\varrho$ & dilation, displacement and density of the placement & (G1)--(G3)\\
$r_0$ & distance of checks in (B) & Definition~\ref{def:AB}\\
$\nc$ & number of checks per physical qubit & placement\\
$R_0,\gamma$ & range of the perturbation, rate of the bath & given\\
$r_2,\mathfrak d$ & range of the space--scale graph, degree of $\cG_m$ & \eqref{eq:r2}, Section~\ref{sec:clusters}\\
$k_1,k_2,\ell_0,c_0$ & coarse level that decides whether a syndrome is good & Section~\ref{sec:code}, \eqref{eq:level0}\\
$c'$ & $2^{-\ell_0}/\max\{1,R_0\}$, so that $r=c'4^k$ & \eqref{eq:Hprime}\\
$C_*,f,K$ & size of a record ($C_*=4$), neighboring components, counting & Lemma~\ref{lem:record}, \eqref{eq:f}, Theorem~\ref{thm:expansion}\\
$\beta_0$ & $4+2\log(5K)$ & Theorem~\ref{thm:expansion}\\
$\kappa$ & $\max\{(4\nc+4)\beta_0,R_0+1+\log4\}$ & \eqref{eq:kappa}\\
$\varepsilon$ & $e^{-\kappa n_0}$, with $n_0$ the number of qubits in a ball of radius $R_0$ & \eqref{eq:epsilon}\\
$\Delta$ & $\log2/(4\beta_0)$ & Theorem~\ref{thm:two}\\
$\vel$ & velocity of propagation & \eqref{eq:velocity}\\
$C_1,C_2$ & number of bits, and norms, at most $M_k=C_1C_2^k$ & Sections~\ref{sec:convergence} and~\ref{sec:storage}\\
$c,k_0$ & rate and smallest size in Theorem~\ref{thm:main} & Section~\ref{sec:storage}\\
\bottomrule
\end{tabular}
\end{center}

No constant in the table depends on a later one, on $k$, $V$ or $\beta$, and only $C_1,C_2,c,k_0$ depend on $\gamma$. The numbers in Section~\ref{sec:main} follow from simple lower bounds. Every patch $A_x$ has at least $11$ edges, $8$ vertices and $4$ faces. A bit is joined to all bits in its patch at the same time and at the two neighboring times, so $\mathfrak d>60$. With $f\ge7$ and $\nc\ge3$ we have $\log K\ge32\log120>153$. This gives $\beta_0>300$, $\kappa\ge16\beta_0>4800$ and $\varepsilon<e^{-4800}$.

\bigskip
\begin{small}
\noindent\textsc{Shankar Balasubramanian and Margarita Davydova}, Walter Burke Institute for Theoretical Physics and Institute for Quantum Information and Matter, California Institute of Technology, Pasadena, CA 91125, USA

\medskip
\noindent\textsc{Ting-Chun Lin}, Department of Physics, Stanford University, Stanford, CA 94305, USA
\end{small}

\clearpage
\begin{thebibliography}{99}\raggedright\small\interlinepenalty=10000\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{DKLP} E. Dennis, A. Kitaev, A. Landahl, J. Preskill, \emph{Topological quantum memory}, J. Math. Phys. \textbf{43}, 4452 (2002), \href{https://arxiv.org/abs/quant-ph/0110143}{arXiv:quant-ph/0110143}.
\bibitem{Brown} B. J. Brown, D. Loss, J. K. Pachos, C. N. Self, J. R. Wootton, \emph{Quantum memories at finite temperature}, Rev. Mod. Phys. \textbf{88}, 045005 (2016), \href{https://arxiv.org/abs/1411.6643}{arXiv:1411.6643}.
\bibitem{BDL} S. Balasubramanian, M. Davydova, T.-C. Lin, \emph{A passive self-correcting quantum memory in three dimensions}, \href{https://arxiv.org/abs/2605.10943}{arXiv:2605.10943} (2026), version 2.
\bibitem{Kitaev} A. Yu. Kitaev, \emph{Fault-tolerant quantum computation by anyons}, Ann. Phys. \textbf{303}, 2 (2003), \href{https://arxiv.org/abs/quant-ph/9707021}{arXiv:quant-ph/9707021}.
\bibitem{AFH} R. Alicki, M. Fannes, M. Horodecki, \emph{On thermalization in Kitaev's 2D model}, J. Phys. A \textbf{42}, 065303 (2009), \href{https://arxiv.org/abs/0810.4584}{arXiv:0810.4584}.
\bibitem{BT} S. Bravyi, B. Terhal, \emph{A no-go theorem for a two-dimensional self-correcting quantum memory based on stabilizer codes}, New J. Phys. \textbf{11}, 043029 (2009), \href{https://arxiv.org/abs/0810.1983}{arXiv:0810.1983}.
\bibitem{AHHH} R. Alicki, M. Horodecki, P. Horodecki, R. Horodecki, \emph{On thermal stability of topological qubit in Kitaev's 4D model}, Open Syst. Inf. Dyn. \textbf{17}, 1 (2010), \href{https://arxiv.org/abs/0811.0033}{arXiv:0811.0033}.
\bibitem{Yoshida} B. Yoshida, \emph{Feasibility of self-correcting quantum memory and thermal stability of topological order}, Ann. Phys. \textbf{326}, 2566 (2011), \href{https://arxiv.org/abs/1103.1885}{arXiv:1103.1885}.
\bibitem{Haah13} J. Haah, \emph{Commuting Pauli Hamiltonians as maps between free modules}, Commun. Math. Phys. \textbf{324}, 351 (2013), \href{https://arxiv.org/abs/1204.1063}{arXiv:1204.1063}.
\bibitem{Haah} J. Haah, \emph{Local stabilizer codes in three dimensions without string logical operators}, Phys. Rev. A \textbf{83}, 042330 (2011), \href{https://arxiv.org/abs/1101.1962}{arXiv:1101.1962}.
\bibitem{BH3D} S. Bravyi, J. Haah, \emph{Quantum self-correction in the 3D cubic code model}, Phys. Rev. Lett. \textbf{111}, 200501 (2013), \href{https://arxiv.org/abs/1112.3252}{arXiv:1112.3252}.
\bibitem{Mich} K. Michnicki, \emph{3-d quantum stabilizer codes with a power law energy barrier}, \href{https://arxiv.org/abs/1208.3496}{arXiv:1208.3496} (2012).
\bibitem{WB} D. J. Williamson, N. Baspin, \emph{Layer codes}, Nat. Commun. \textbf{15}, 9528 (2024), \href{https://arxiv.org/abs/2309.16503}{arXiv:2309.16503}.
\bibitem{SY} K. Siva, B. Yoshida, \emph{Topological order and memory time in marginally self-correcting quantum memory}, Phys. Rev. A \textbf{95}, 032324 (2017), \href{https://arxiv.org/abs/1603.07805}{arXiv:1603.07805}.
\bibitem{Baspin} N. Baspin, \emph{The free energy barrier: An Eyring--Polanyi bound for stabilizer Hamiltonians, with applications to quantum error correction}, \href{https://arxiv.org/abs/2509.17356}{arXiv:2509.17356} (2025).
\bibitem{Brell} C. G. Brell, \emph{A proposal for self-correcting stabilizer quantum memories in 3 dimensions (or slightly less)}, New J. Phys. \textbf{18}, 013050 (2016), \href{https://arxiv.org/abs/1411.7046}{arXiv:1411.7046}.
\bibitem{LWH} T.-C. Lin, H.-P. Wang, M.-H. Hsieh, \emph{Proposals for 3D self-correcting quantum memory}, \href{https://arxiv.org/abs/2411.03115}{arXiv:2411.03115} (2024).
\bibitem{Yuan} A. C. Yuan, \emph{Almost optimal self-correcting quantum memories in $D\ge3$ dimensions}, \href{https://arxiv.org/abs/2612.02133}{arXiv:2612.02133} (2026).
\bibitem{BHM} S. Bravyi, M. B. Hastings, S. Michalakis, \emph{Topological quantum order: stability under local perturbations}, J. Math. Phys. \textbf{51}, 093512 (2010), \href{https://arxiv.org/abs/1001.0344}{arXiv:1001.0344}.
\bibitem{BHshort} S. Bravyi, M. B. Hastings, \emph{A short proof of stability of topological order under local perturbations}, Commun. Math. Phys. \textbf{307}, 609 (2011), \href{https://arxiv.org/abs/1001.4363}{arXiv:1001.4363}.
\bibitem{MZ} S. Michalakis, J. P. Zwolak, \emph{Stability of frustration-free Hamiltonians}, Commun. Math. Phys. \textbf{322}, 277 (2013), \href{https://arxiv.org/abs/1109.1588}{arXiv:1109.1588}.
\bibitem{NSY} B. Nachtergaele, R. Sims, A. Young, \emph{Quasi-locality bounds for quantum lattice systems. Part II. Perturbations of frustration-free spin models with gapped ground states}, Ann. Henri Poincar\'e \textbf{23}, 393 (2022), \href{https://arxiv.org/abs/2010.15337}{arXiv:2010.15337}.
\bibitem{LMF} J. Liu, D. Ma, J. Fang, \emph{Robust quantum memory in thermal equilibrium}, \href{https://arxiv.org/abs/2611.36879}{arXiv:2611.36879} (2026).
\bibitem{DLV} W. De Roeck, A. Lucas, N. Vandenbosch, \emph{Robust thermal topological order in sound quantum codes}, \href{https://arxiv.org/abs/2612.17064}{arXiv:2612.17064} (2026).
\bibitem{YLKR} C. Yin, Y. Li, V. Khemani, T. Rakovszky, \emph{Provably stable quantum thermal phases of matter}, \href{https://arxiv.org/abs/2612.17294}{arXiv:2612.17294} (2026).
\bibitem{HI} P. Hayden, \emph{Robust passive quantum memory in three dimensions, Part I: Thermal and zero-temperature perturbative stability}, \href{https://arxiv.org/abs/2611.21749}{arXiv:2611.21749} (2026).
\bibitem{HII} P. Hayden, \emph{Passive quantum memory in three dimensions, Part II: Robust thermal stability}, Lean formalization (2026), \url{https://github.com/pmhayden/passive-quantum-memory}.
\bibitem{CKG} C.-F. Chen, M. J. Kastoryano, A. Gily\'en, \emph{An efficient and exact noncommutative quantum Gibbs sampler}, \href{https://arxiv.org/abs/2311.09207}{arXiv:2311.09207} (2023).
\bibitem{CLBT} S. Chesi, D. Loss, S. Bravyi, B. M. Terhal, \emph{Thermodynamic stability criteria for a quantum memory based on stabilizer and subsystem codes}, New J. Phys. \textbf{12}, 025013 (2010), \href{https://arxiv.org/abs/0907.2807}{arXiv:0907.2807}.
\bibitem{Vezzani} A. Vezzani, \emph{Spontaneous magnetization of the Ising model on the Sierpinski carpet fractal, a rigorous result}, J. Phys. A \textbf{36}, 1593 (2003), \href{https://arxiv.org/abs/cond-mat/0212497}{arXiv:cond-mat/0212497}.
\bibitem{KP} R. Koteck\'y, D. Preiss, \emph{Cluster expansion for abstract polymer models}, Commun. Math. Phys. \textbf{103}, 491 (1986).
\bibitem{AS} H. Araki, G. L. Sewell, \emph{KMS conditions and local thermodynamical stability of quantum lattice systems}, Commun. Math. Phys. \textbf{52}, 103 (1977).
\bibitem{FV} M. Fannes, A. Verbeure, \emph{Correlation inequalities and equilibrium states}, Commun. Math. Phys. \textbf{55}, 125 (1977).
\bibitem{BHV} S. Bravyi, M. B. Hastings, F. Verstraete, \emph{Lieb--Robinson bounds and the generation of correlations and topological quantum order}, Phys. Rev. Lett. \textbf{97}, 050401 (2006), \href{https://arxiv.org/abs/quant-ph/0603121}{arXiv:quant-ph/0603121}.
\bibitem{BLMT} A. Bakshi, A. Liu, A. Moitra, E. Tang, \emph{High-temperature Gibbs states are unentangled and efficiently preparable}, \href{https://arxiv.org/abs/2403.16850}{arXiv:2403.16850} (2024).
\bibitem{RFA} C. Rouz\'e, D. Stilck Fran\c{c}a, \'A. M. Alhambra, \emph{Efficient thermalization and universal quantum computing with quantum Gibbs samplers}, \href{https://arxiv.org/abs/2403.12691}{arXiv:2403.12691} (2024).
\bibitem{CDL} H. Chen, Z. Ding, J. Lu, \emph{Size-independent logarithmic Sobolev inequalities for quantum Gibbs samplers}, \href{https://arxiv.org/abs/2610.31571}{arXiv:2610.31571} (2026).
\bibitem{Ginibre} J. Ginibre, \emph{General formulation of Griffiths' inequalities}, Commun. Math. Phys. \textbf{16}, 310 (1970).
\bibitem{FFG} R. Fern\'andez, P. A. Ferrari, N. L. Garcia, \emph{Loss network representation of Peierls contours}, Ann. Probab. \textbf{29}, 902 (2001), \href{https://arxiv.org/abs/math/9806131}{arXiv:math/9806131}.
\bibitem{LR} E. H. Lieb, D. W. Robinson, \emph{The finite group velocity of quantum spin systems}, Commun. Math. Phys. \textbf{28}, 251 (1972).
\end{thebibliography}
\end{document}